\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{array,booktabs}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.pathreplacing,positioning}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}            
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\step}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\bal}{bal}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Vp}{V^{+}}                      
\newcommand{\Vm}{V^{-}}                      
\newcommand{\En}{\mathcal{E}}                
\newcommand{\Dt}{\mathcal{D}}                
\DeclareMathOperator{\Nb}{Nb}                
\newcommand{\cP}{\mathcal{P}}                
\newcommand{\cT}{\mathcal{T}}                
\newcommand{\cB}{\mathcal{B}}                
\DeclareMathOperator{\bd}{bd}                
\DeclareMathOperator{\capn}{cap}             
\newcommand{\Yfull}{Y^{\mathrm{full}}}       
\newcommand{\Yres}{Y^{\mathrm{res}}}         
\newcommand{\Ybg}{Y^{\mathrm{bg}}}           
\newcommand{\Ytr}{Y^{\mathrm{tr}}}           
\newcommand{\Ysc}{Y^{\mathrm{sc}}}           
\newcommand{\Ycap}{Y^{\mathrm{cap}}}         
\newcommand{\Yhold}{Y^{\mathrm{hold}}}       
\newcommand{\Ymov}{Y^{\mathrm{mov}}}         
\newcommand{\Min}{M_{\mathrm{in}}}           
\newcommand{\Mout}{M_{\mathrm{out}}}         
\newcommand{\dfo}{\mathrm{def}^{\mathrm{out}}_i}  
\newcommand{\dfi}{\mathrm{def}^{\mathrm{in}}_i}
\newcommand{\dfu}{\mathrm{def}^{\mathrm{unc}}_i}
\newcommand{\dft}{\mathrm{def}_i}            
\newcommand{\ty}{\mathsf t}                    
\newcommand{\Occ}{\mathcal X}                 
\newcommand{\Lcut}{L_{\mathrm{cut}}}         
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\Mlev}{M^{=}}                    
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\tikzset{
  ev/.style={circle,draw,fill=white,inner sep=0pt,minimum size=5pt},
  od/.style={circle,draw,fill=black,inner sep=0pt,minimum size=5pt},
  any/.style={circle,draw=gray!70!black,fill=gray!45,inner sep=0pt,minimum size=5pt},
  mat/.style={red!75!black,line width=1.3pt},
  add/.style={blue!70!black,line width=1.1pt},
  cub/.style={gray!60,line width=0.4pt},
  box/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,font=\footnotesize},
  arr/.style={-{Latex[length=2mm]},gray!60!black},
}

\makeatletter
\newcommand{\leandef}[2]{\expandafter\edef\csname lean@#1\endcsname{\noexpand\texttt{\detokenize{#2}}}}
\newcommand{\lean}[1]{\@ifundefined{lean@#1}%
  {\PackageError{lean-names}{Unknown Lean name `#1'}{Add it to lean-names.tex.}}%
  {\csname lean@#1\endcsname}}
\makeatother

\newcommand{\leanversion}{4.36.0}                 
\leandef{prefix}{Combined}                        
\leandef{file-statement}{Audit/Standalone.lean}
\leandef{file-equivalence}{Audit/Equivalence.lean}
\leandef{file-article}{ARTICLE.md}                
\newcommand{\leankernelcommand}{\texttt{lake env leanchecker}}  
\leandef{file-check}{check.sh}                    

\leandef{AsymptoticRuskeySavage}{RSAudit.AsymptoticRuskeySavage}
\leandef{AsymptoticRS}{AsymptoticRS}
\leandef{asymptoticRS}{asymptoticRS}
\leandef{freeExp}{freeExp}

\leandef{three_cases}{Proofs.three_cases}
\leandef{toolLists}{toolLists}
\leandef{goodPair}{Detour.goodPair}
\leandef{FinalData}{FinalData}
\leandef{Wiring}{Wiring}
\leandef{ManyTypes}{ManyTypes}
\leandef{finalData_perfect}{finalData_perfect}
\leandef{toolPoincare}{toolPoincare}
\leandef{toolTwoValues}{toolTwoValues}
\leandef{toolRelay}{toolRelay}
\leandef{gap_region}{Proofs.gap_region}
\leandef{gap_relay}{Proofs.gap_relay}
\leandef{TestFamily}{TestFamily}
\leandef{toolTests}{toolTests}
\leandef{testFamily_sum}{Proofs.testFamily_sum}
\leandef{toolDispersion}{toolDispersion}
\leandef{toolMean}{toolMean}
\leandef{toolDiffusion}{toolDiffusion}
\leandef{toolChoice}{toolChoice}
\leandef{choice_labelled}{Proofs.choice_labelled}
\leandef{stepReserve}{Reserve.stepReserve}
\leandef{exists_scaling}{Reserve.exists_scaling}
\leandef{deficit}{Reserve.Cut.deficit}
\leandef{concentration}{Reserve.Cut.concentration}
\leandef{lem_plaf}{Reserve.lem_plaf}
\leandef{margin}{Reserve.margin}
\leandef{exists_forest_optimum}{Ranks.exists_forest_optimum}
\leandef{stepOptimum}{Ranks.stepOptimum}
\leandef{exists_mult}{Ranks.exists_mult}
\leandef{stepGrid}{stepGrid}
\leandef{stepExtremes}{Extremes.stepExtremes}
\leandef{DrawData}{DrawData}
\leandef{stepDrawData_of}{stepDrawData_of}

\leandef{interfaceT}{Draw.interfaceT}
\leandef{deg_cov_nonpos}{Draw.deg_cov_nonpos}
\leandef{treeW_mgf}{Draw.treeW_mgf}
\leandef{treeW_prod_mgf}{Draw.treeW_prod_mgf}
\leandef{qc_le}{Draw.SForest.qc_le}
\leandef{point_two}{Draw.point_two}
\leandef{danger}{Draw.danger}
\leandef{late_exp}{Draw.late_exp}
\leandef{law_forbidden}{Draw.IData.law_forbidden}
\leandef{marg_law_block}{Draw.IData.marg_law_block}
\leandef{law_boundR}{Draw.IData.law_boundR}
\leandef{law_boundL}{Draw.IData.law_boundL}
\leandef{law_exactR}{Draw.IData.law_exactR}
\leandef{product_le}{Draw.IData.product_le}
\leandef{core}{Draw.Inst.core}
\leandef{chord_core}{Draw.Inst.chord_core}
\leandef{chordTest_one_edge}{Draw.Inst.chordTest_one_edge}
\leandef{mgf_boundary}{Draw.mgf_boundary}
\leandef{lists_bound}{Draw.Inst.lists_bound}
\leandef{stepFlow}{Flow.stepFlow}
\leandef{toolStars}{Flow.toolStars}
\leandef{stepNets}{Flow.stepNets}
\leandef{stepCutTests}{Flow.stepCutTests}
\leandef{stars_correct}{Proofs.stars_correct}
\leandef{stepOpen}{stepOpen}
\leandef{stepMarks}{stepMarks}
\leandef{exists_blockLaw}{Proofs.Pl.exists_blockLaw}
\leandef{stepPlaces}{stepPlaces}
\leandef{toolSmall}{toolSmall}
\leandef{stepCross}{stepCross}
\leandef{finalData_one_region_exp}{finalData_one_region_exp}
\leandef{stepTypes}{stepTypes}
\leandef{finalData_of_steps}{finalData_of_steps}

\leandef{stepSkeleton_of}{stepSkeleton_of}
\leandef{stepOneCycle_of}{stepOneCycle_of}
\leandef{stepJoin_of}{stepJoin_of}
\leandef{stepLevels}{stepLevels}
\leandef{stepMix}{stepMix}
\leandef{lem_demi}{Paths.lem_demi}
\leandef{exists_good}{Landmarks.exists_good}
\leandef{stepCircuitsFixed}{stepCircuitsFixed}
\leandef{log_det}{Circuits.log_det}
\leandef{det_pos}{Circuits.det_pos}
\leandef{cofactor}{Circuits.cofactor}
\leandef{gen_eq}{Circuits.gen_eq}
\leandef{toolDispersionSeq}{toolDispersionSeq}
\leandef{LandmarkData}{LandmarkData}
\leandef{Access}{Access}
\leandef{stepLandmarks}{stepLandmarks}
\leandef{cyc_count}{Landmarks.cyc_count}
\leandef{seg_count}{Landmarks.seg_count}
\leandef{stepCandidates}{stepCandidates}
\leandef{stepPaths}{stepPaths}
\leandef{remaining}{Skel.remaining}
\leandef{access_of}{Skel.access_of}
\leandef{sameCyc_exch}{sameCyc_exch}
\leandef{exists_oneCyc}{exists_oneCyc}
\leandef{not_oneCycle_of_perfect}{Old.not_oneCycle_of_perfect}
\leandef{fewFree}{FewHoles.fewFree}
\leandef{finkThm}{RuskeySavage.finkThm}
\leandef{localLemma_pos}{localLemma_pos}
\leandef{localLemma_cond}{localLemma_cond}
\leandef{toolFlow}{Flow.toolFlow}
\leandef{toolRounding}{Flow.toolRounding}
\leandef{toolRemoval}{toolRemoval}
\leandef{energy_loss}{Proofs.energy_loss}

\pdftrailerid{}

\hypersetup{pdftitle={Every matching of a high-dimensional hypercube extends to a Hamilton cycle},pdfauthor={Emma Vine}}

\begin{document}

\title[Matchings in high-dimensional hypercubes]{Every matching of a high-dimensional hypercube\\ extends to a Hamilton cycle}
\author{Emma Vine}
\email{emma.vine000@gmail.com}


\begin{abstract}
Ruskey and Savage asked in 1993 whether every matching of the $n$-dimensional hypercube $Q_n$, $n\ge2$, is contained in a Hamilton cycle. We prove this for all sufficiently large $n$. We give no explicit threshold, so finitely many dimensions remain undecided. After making the matching maximal, we supply the missing degrees in two ways: by a forest, whose edges are selected at random, and by a fractional weight that is spread thinly over the edges outside the matching and absorbs the errors. A linear program splits the degrees between the two. Its dual solution orders the vertices so that a cycle of selected edges requires a rare event at its highest and another one at its lowest rank, and we can prevent almost all such pairs of events without changing the probability of any edge. We then join the resulting paths into cycles that all meet one connected system of squares, and merge the cycles by exchanging opposite sides of these squares.
The proof has also been formalized in Lean~4.
\end{abstract}

\maketitle
\markboth{\MakeUppercase{Matchings in high-dimensional hypercubes}}{\MakeUppercase{Matchings in high-dimensional hypercubes}}

\setcounter{tocdepth}{1}
{\footnotesize\tableofcontents}

\section{Introduction}\label{sec:intro}

Write down all bitstrings of length $n$ in a circle so that neighboring strings differ in exactly one bit. Such a list is called a cyclic binary Gray code. Now suppose that some transitions are imposed in advance: we are given disjoint pairs of strings, the two strings of a pair differing in one bit, and we ask that the members of each pair be neighbors in the list. Is there always such a list? For $n=3$ we can impose the three transitions drawn in red in Figure~\ref{fig:Q3}(a). They leave the strings $000$ and $111$ alone, and no further disjoint transition can be imposed, as these two strings differ in all three bits. Figure~\ref{fig:Q3}(b) shows a solution.

The \emph{$n$-dimensional hypercube} $Q_n$ has vertex set $\{0,1\}^n$, two vertices being adjacent if they differ in exactly one bit. A cyclic Gray code is a \emph{Hamilton cycle} of $Q_n$, that is, a cycle through all vertices. A \emph{matching} is a set of pairwise disjoint edges. The question above is due to Ruskey and Savage~\cite{RS93}, and it is usually stated as a conjecture.

\begin{conjecture}[Ruskey--Savage]
Every matching of $Q_n$, $n\ge2$, is contained in a Hamilton cycle of $Q_n$.
\end{conjecture}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05,every node/.style={font=\scriptsize}]
\foreach \pic/\lab in {0/{(a) a maximal matching $M$},1/{(b) a Hamilton cycle containing $M$}}{
\begin{scope}[xshift=\pic*5.6cm]
\foreach \nm/\ang in {000/90,010/45,110/0,111/-45,011/-90,001/-135,101/180,100/135}{
  \coordinate (v\nm) at (\ang:1.15);
}
\foreach \a/\b in {000/001,010/011,100/110,101/111,000/010,110/111,111/011,001/101,100/000}{\draw[cub] (v\a)--(v\b);}
\foreach \a/\b in {100/101,010/110,001/011}{\draw[mat] (v\a)--(v\b);}
\ifnum\pic=1
  \foreach \a/\b in {100/000,000/010,110/111,111/011,001/101}{\draw[add] (v\a)--(v\b);}
\fi
\foreach \nm/\ang in {000/90,010/45,110/0,111/-45,011/-90,001/-135,101/180,100/135}{
  \node at (\ang:1.55) {$\nm$};
}
\foreach \nm in {000,011,101,110}{\node[ev] at (v\nm) {};}
\foreach \nm in {100,010,001,111}{\node[od] at (v\nm) {};}
\node at (0,-2.05) {\small\lab};
\end{scope}}
\end{tikzpicture}
\caption{The cube $Q_3$. The three red edges form a matching to which no edge can be added. The five blue edges complete it to a Hamilton cycle. White and black vertices have an even and an odd number of ones. White, black and red have this meaning in all figures.}
\label{fig:Q3}
\end{figure}

We prove the conjecture in all sufficiently large dimensions.

\begin{maintheorem}\label{thm:main}
There is an integer $n_0$ such that, for every $n\ge n_0$, every matching of $Q_n$ is contained in a Hamilton cycle of $Q_n$.
\end{maintheorem}

The proof is given in full. It yields a finite value of $n_0$, but no useful one: the threshold is far beyond any dimension that could be treated by computer.
The result therefore leaves finitely many dimensions undecided, and in those that are not covered by earlier work the conjecture remains open.

\subsection{Why the problem is difficult, and what the proof adds}\label{subsec:difficulty}
The conjecture asks for two things at once. Every vertex has to receive the right number of further edges, and the result has to be one cycle rather than several. The first requirement is a flow problem, and it has been solved: every matching of $Q_n$ is contained in a union of disjoint cycles that covers all vertices~\cite{Fin19}. The second one is a global condition, and the matching may leave very little room for it. Since the matching is arbitrary, there may be many free edges that no completion can use, because the vertices nearby need everything that their neighbors can give. Such edges cannot be set aside for later repairs, and we do not know in advance which ones they are. Moreover, the degrees of $Q_n$ are only logarithmic in the number of its vertices. A random choice that fails at a given vertex with probability $\exp(-n^c)$, where $c<1$, may still fail at many of the $2^n$ vertices, so that errors have to be prevented, or repaired, close to where they occur.

Two ingredients of our proof are, to our knowledge, new in this context. The first one is a reserve of fractional weight that is spread thinly over the free edges and absorbs later errors. We show that such a reserve exists for every maximal matching. The obvious candidate may be concentrated on few edges, but a comparison of the ranks of certain signed matrices shows that this can only happen where the demands leave some slack, and there a second weight can be placed (Section~\ref{sec:reserve}). The second ingredient is the use of linear programming duality to locate the places where a cycle can close. The dual solution of a suitable program orders the vertices, and a cycle that closes too early requires a rare event at its highest and another one at its lowest place in this order (Sections~\ref{sec:ordering} and~\ref{sec:grid}). This makes it possible to select edges at random in such a way that almost no cycle closes, although every edge keeps its prescribed probability (Sections~\ref{sec:selection}--\ref{sec:selectionproof}).

Other parts of the proof bring known ideas into new surroundings. The signed adjacency matrix of the cube is the one that also appears in Huang's proof of the sensitivity conjecture~\cite{Hua19}, and the fractional matchings to which we apply it come from matrix scaling in the spirit of Sinkhorn and Knopp~\cite{SK67}. In the last part of the proof, a random process removes the unwanted cycles. Its analysis follows Moser and Tardos~\cite{MT10}, and it relies on the erasure of loops from random walks, which goes back to Lawler~\cite{Law80}. Merging two cycles by exchanging opposite sides of a square is a familiar device. Finally, if almost all edges of one direction belong to the matching, we reduce the problem to Fink's theorem on perfect matchings~\cite{Fin07}.

\subsection{Related work}\label{subsec:related}
Gray codes with many kinds of additional constraints have been studied; see the surveys~\cite{Sav97,Mue23}. We recall what is known about the conjecture itself.

\emph{Perfect matchings.} This case was singled out by Kreweras~\cite{Kre96} and settled by Fink~\cite{Fin07}, who proved more: the pairs that are imposed need not be edges of the cube, as long as they partition the vertex set. Versions with prescribed ends are studied in~\cite{GNS18,FH26,AAY26path,ABY26}.

\emph{Small dimensions.} Fink~\cite{Fin07} notes that the conjecture holds for $n\le4$. Wang and Zhao~\cite{WZ18} proved it for $n=5$. For $n=6$, Ali, Ali and Yang~\cite{AAY25six} treat matchings with at most $20$ edges. Computer-assisted proofs for $n=6$ and $n=7$, and for matchings with at most six directions in any dimension, are announced in~\cite{MathRSIweb}. According to their authors, these proofs have not been reviewed externally. We have not checked them and do not use them.

\emph{Few edges.} Dvo\v{r}\'ak~\cite{Dvo05} showed that a set of at most $2n-3$ edges of $Q_n$ is contained in a Hamilton cycle if and only if it forms disjoint paths. Wang and Zhang~\cite{WZ14} proved the conjecture for matchings with at most $2n-1$ edges. Larger linear bounds are proved in~\cite{WZ16,AAY26}, and a bound that is quadratic in $n$ in~\cite{DF19}.

\emph{Few directions.} Fink and Hotmar~\cite{FH26} proved the conjecture for matchings whose edges use at most five directions. Earlier and related results under additional conditions are in~\cite{WW24,AYAPM25}.

\emph{Weaker conclusions for all matchings.} Every matching of $Q_n$ is contained in a $2$-factor, that is, in a union of disjoint cycles covering all vertices. This was conjectured by Vandenbussche and West~\cite{VW13} and proved by Fink~\cite{Fin19}. Fink and M\"utze~\cite{FM25} proved that every matching is contained in a single cycle, which moreover visits at least two thirds of the vertices; see also~\cite{Dvo16}. The conjecture asks for both properties together: a single cycle, through all vertices.

\emph{Few uncovered vertices.} A public repository of November 2026~\cite{NPM26}, which describes itself as preliminary, announces the following result. There are $0<\eps<1$ and $n_0$ such that, for $n\ge n_0$, every matching of $Q_n$ that leaves at most $2^{\,n-n^{1-\eps}}$ vertices of each parity uncovered is contained in a Hamilton cycle. The announcement comes with a formalization in Lean, which takes several published theorems as hypotheses. It predates the present paper. We have not reviewed its proof and do not use it. Theorem~\ref{thm:main} differs from it in that it puts no condition on the number of uncovered vertices. This matters even if the matching is first enlarged as much as possible. For instance, write $Q_n=Q_3\times Q_{n-3}$, take the matching of Figure~\ref{fig:Q3}(a) in the copies of $Q_3$ over the even vertices of $Q_{n-3}$, and a perfect matching in the other copies. No edge can be added, and one eighth of the vertices are uncovered.

\emph{Complexity.} For arbitrary sets of disjoint paths in place of matchings, deciding whether a completion exists is NP-complete~\cite{LW26}. See also~\cite{FDGN17} for an overview of related extension problems.

\subsection{The idea of the proof}\label{subsec:idea}
We may add edges to the given matching as long as possible, so let $M$ be a \emph{maximal} matching. The edges outside $M$ are called \emph{free}. In a Hamilton cycle every vertex has degree two. A vertex covered by $M$ therefore needs one free edge, and an uncovered vertex needs two. By the $2$-factor theorem of Fink mentioned above, of which Remark~\ref{rem:twofactor} contains a short proof, free edges can always be chosen such that every vertex gets the right number. The outcome is a union of disjoint cycles, and the problem is to obtain a single one.

\emph{A forest and a reserve.} We do not choose all edges at once, but split the missing degrees into two parts. One part is a weighted \emph{forest} $f$, from which we will select edges at random. The other part is a \emph{reserve}: a weight $Y$ on the free edges, spread so thinly that no single edge matters. Write $r_v$ for the total reserve at $v$. The invariant that we keep throughout is
\begin{equation}\label{eq:spreadintro}
   Y_{uv}\le\eta\,r_ur_v\qquad\text{for all free edges }uv,\text{ with a small }\eta .
\end{equation}
Why this product, and not just a bound on $Y_{uv}$? Suppose that after some decision the reserve must supply $d_v$ instead of $r_v$. The natural attempt is to replace $Y_{uv}$ by $Y_{uv}\frac{d_u}{r_u}\frac{d_v}{r_v}$. Dividing by $d_ud_v$ gives exactly the old ratio $Y_{uv}/(r_ur_v)$. Thus~\eqref{eq:spreadintro} survives even if some $d_v$ are tiny, whereas a bound on $Y_{uv}$ alone does not.

\emph{An ordering that sees the cycles.} The splitting is the solution of a linear program. The dual solution attaches a number to every vertex, its \emph{rank}, and optimality turns into inequalities between ranks, which have the following consequence. Consider a cycle formed by $M$ and selected edges of the forest. Suppose for the moment that the rank goes up along every matching edge of this cycle, from the odd to the even end. (Along some matching edges it may stay the same or go down. The forest has almost no weight at the ends of these edges, and they are easy to control.) Among the selected edges of the cycle, look at one of highest rank and at one of lowest rank. Each of them touches an uncovered vertex that has received both of its edges. Hence we know where to look for a cycle that closes too early, namely at its two extremes in the ordering.

\emph{Selecting, repairing, joining.} We select every edge of the forest with probability equal to its weight, and coordinate the choices at different ranks so that the two events that close a cycle almost never occur together. The few cycles that do close contain a vertex where they can be opened again. After the selection the reserve has to supply new degrees $d_v$, which depend on the random choices. By the max-flow min-cut theorem this can only fail because of a set of vertices that demands more than its surroundings can give; we show that every such set is close to a member of a small family that was tested beforehand. We arrive at disjoint paths that contain $M$ and cover all vertices, whose ends can still be joined in many ways. We join them such that every cycle passes through a connected system of squares prepared in advance. If two opposite sides of a square lie in different cycles, exchanging them for the other two sides merges these cycles (Figure~\ref{fig:exchange}), and repeating this leaves a single cycle.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95,line cap=round,every node/.style={font=\footnotesize}]
\foreach \s in {0,7.2}{
  \begin{scope}[xshift=\s cm]
  \draw[gray!70!black,line width=.9pt] (0,0) .. controls (-2.1,-.55) and (-2.1,1.9) .. (0,1.35);
  \draw[gray!70!black,line width=.9pt] (1.55,0) .. controls (3.65,-.55) and (3.65,1.9) .. (1.55,1.35);
  \draw[cub] (0,0) rectangle (1.55,1.35);
  \end{scope}}
\foreach \x in {0,1.55}{\draw[add] (\x,0)--(\x,1.35);}
\foreach \y in {0,1.35}{\draw[add] (7.2,\y)--(8.75,\y);}
\foreach \s in {0,7.2}{
  \node[ev] at (\s,0) {}; \node[od] at (\s,1.35) {}; \node[od] at (\s+1.55,0) {}; \node[ev] at (\s+1.55,1.35) {};}
\draw[arr] (3.75,.675)--(4.95,.675);
\node at (.775,-.65) {two cycles};
\node at (7.975,-.65) {one cycle};
\end{tikzpicture}
\caption{Exchanging two opposite sides of a square merges two cycles. The gray arcs are the parts of the cycles that do not change.}
\label{fig:exchange}
\end{figure}

Two difficulties account for the length of the proof. First, the selection must avoid cycles \emph{without} changing the probability of any edge, since the reserve was computed for these probabilities. This forces us to correlate choices that are far apart. Second, the set that obstructs the flow is not known in advance. To control it, we need sums over large sets of vertices to be concentrated as sharply as if all choices were independent. The two requirements pull in opposite directions, and Sections~\ref{sec:selection}--\ref{sec:selectionproof} reconcile them.

\subsection{Formal verification}
Theorem~\ref{thm:main} has also been formalized in Lean~4 with Mathlib. The formal statement uses only Mathlib's notions of graph, matching and Hamilton cycle, and the proof depends on no axioms beyond the three standard ones.
This is a second check of the written proof, but not an independent one, since the two were developed together. Details are given in Section~\ref{sec:formal}. The written proof is self-contained: it does not refer to the formalization at any point, and it does not use any computation. The only result on hypercubes that we use without proof is Fink's theorem on perfect matchings, in Section~\ref{sec:nearlyfull}. Apart from this, we rely on standard textbook facts.

\subsection{How to read this paper}\label{subsec:reading}
Section~\ref{sec:overview} explains the entire proof without technical details, beginning with a small example. Section~\ref{sec:cases} reduces Theorem~\ref{thm:main} to three theorems. The first of them, Theorem~\ref{thm:paths}, constructs the disjoint paths and occupies Part~I; Theorem~\ref{thm:joining} joins them and occupies Part~II. Theorem~\ref{thm:nearlyfull} deals with matchings that nearly fill one direction. Its proof, in Section~\ref{sec:nearlyfull}, is short and uses nothing else from the paper except the elementary Lemma~\ref{lem:iso}. Parts~I and~II are independent of each other: the only connection between them is the list of properties (P1)--(P4) in Definition~\ref{def:prepared}. Section~\ref{sec:tools} collects the tools used in both, and Figure~\ref{fig:structure} shows the dependencies.

Within Part~I the random selection is isolated in the same way. Section~\ref{sec:selection} states what it achieves, Sections~\ref{sec:tree}--\ref{sec:selectionproof} prove it, and Sections~\ref{sec:flow}--\ref{sec:crossing} use only the statement. A reader who wants to see the idea only can stop after Section~\ref{sec:cases}, that is, after fourteen pages. The end of the proof can be read on its own: Section~\ref{sec:cases}, the statements of Section~\ref{sec:tools}, and Part~II make about 35 pages. On a first full reading we suggest to postpone Sections~\ref{sec:tree}--\ref{sec:selectionproof} and the appendices, which leaves about 90 pages.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=4mm and 7mm]
\node[box] (cases) {\S\ref{sec:cases} three cases, Theorems~\ref{thm:paths}, \ref{thm:joining}, \ref{thm:nearlyfull} $\Rightarrow$ Theorem~\ref{thm:main}};
\node[box,below=of cases] (tools) {\S\ref{sec:tools} tools};
\node[box,below left=9mm and -3mm of tools,text width=5.6cm] (a) {\S\ref{sec:reserve} reserve $\to$ \S\ref{sec:ordering} ordering $\to$ \S\ref{sec:grid} grid};
\node[box,below=of a,text width=5.6cm] (b) {\S\ref{sec:selection} selection: statement};
\node[box,left=of b,text width=2.6cm] (b2) {\S\S\ref{sec:tree}--\ref{sec:selectionproof} selection: proof};
\node[box,below=of b,text width=5.6cm] (c) {\S\ref{sec:flow} flow $\to$ \S\ref{sec:paths} paths $\to$ \S\ref{sec:crossing} two half-cubes};
\node[box,right=16mm of a,text width=4.2cm] (d) {\S\ref{sec:levels} levels};
\node[box,below=of d,text width=4.2cm] (e) {\S\ref{sec:circuits} local changes $\to$ \S\ref{sec:landmarks} landmarks};
\node[box,below=of e,text width=4.2cm] (f) {\S\ref{sec:merging} merging the cycles};
\node[box,right=12mm of tools] (nf) {\S\ref{sec:nearlyfull} Theorem~\ref{thm:nearlyfull}};
\draw[arr] (tools)--(a); \draw[arr] (tools)--(d);
\draw[arr] (a)--(b); \draw[arr] (b2)--(b); \draw[arr] (b)--(c);
\draw[arr] (d)--(e); \draw[arr] (e)--(f);
\node[font=\footnotesize\itshape,below=1.5mm of c] {Part I: Theorem \ref{thm:paths}};
\node[font=\footnotesize\itshape,below=1.5mm of f] {Part II: Theorem \ref{thm:joining}};
\end{tikzpicture}
\caption{Structure of the proof. The two columns and Section~\ref{sec:nearlyfull} can be read independently of each other.}
\label{fig:structure}
\end{figure}

\subsection{Notation}\label{subsec:notation}
The notation that is used across sections is listed in Table~\ref{tab:notation} on page~\pageref{tab:notation}. Every symbol is introduced where it is first needed, and all other notation is local to a section or to a proof. Logarithms are natural unless a base is indicated. The letters $a,B,C$, with or without indices, denote exponents or constants: ratios are at most $n^{-a}$, and weights are at least $n^{-B}$ where they are positive.

\section{Overview of the proof}\label{sec:overview}

This section explains the entire proof without technical details. Nothing in it is used later. We begin with the cube $Q_3$, where everything can be drawn. Then we follow the proof in large dimension, first up to a family of disjoint paths (Part~I), and then from these paths to a single cycle (Part~II). At the end we describe the matchings that need a separate argument (Part~III).

\subsection{A small example}\label{subsec:example}
Take the maximal matching $M$ of Figure~\ref{fig:Q3}(a), which leaves $000$ and $111$ uncovered. These two vertices need two free edges each, and the six covered vertices need one. We write $b_v\in\{1,2\}$ for this \emph{demand}. The total number of free edges is nine.

\emph{The demand as a fractional weight.} Give weight $\frac23$ to each of the six free edges at $000$ and $111$, and weight $\frac13$ to the other three. The total weight at $v$ is then exactly $b_v$. We split this weight into two parts (Figure~\ref{fig:example}(a)):
\begin{itemize}[leftmargin=2em]
\item the \emph{forest} $f$, with weight $\frac13$ on the six edges at $000$ and $111$. Its support consists of two stars;
\item the \emph{reserve} $Y$, with weight $\frac13$ on all nine free edges. Its degrees are $1$ at the uncovered vertices and $\frac23$ at the covered ones.
\end{itemize}

\emph{Ranks.} Give rank $0$ to the vertices of the star around $000$ and rank $1$ to those of the star around $111$. The ranks obey three rules.
\begin{itemize}[leftmargin=2em]
\item Along a forest edge the rank stays the same.
\item Along any free edge, the rank of the odd end is at most that of the even end.
\item Along a matching edge, the rank of the odd end is \emph{smaller} than that of the even end.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0,every node/.style={font=\scriptsize}]
\foreach \pic/\lab in {0/{(a) forest (bold gray)},1/{(b) closed too early},2/{(c) a single path}}{
\begin{scope}[xshift=\pic*4.6cm]
\foreach \nm/\ang in {000/90,010/45,110/0,111/-45,011/-90,001/-135,101/180,100/135}{\coordinate (v\nm) at (\ang:1.15);}
\foreach \a/\b in {000/001,010/011,100/110,101/111,000/010,110/111,111/011,001/101,100/000}{\draw[cub] (v\a)--(v\b);}
\ifnum\pic=0
  \foreach \a/\b in {000/100,000/010,000/001,111/110,111/101,111/011}{\draw[gray!75!black,line width=1.6pt] (v\a)--(v\b);}
\fi
\foreach \a/\b in {100/101,010/110,001/011}{\draw[mat] (v\a)--(v\b);}
\ifnum\pic=1 \foreach \a/\b in {000/100,000/010,111/101,111/110}{\draw[add] (v\a)--(v\b);}\fi
\ifnum\pic=2 \foreach \a/\b in {000/100,000/010,111/110,111/011}{\draw[add] (v\a)--(v\b);}\fi
\ifnum\pic=0
 \foreach \nm/\ang/\k in {000/90/0,010/45/0,110/0/1,111/-45/1,011/-90/1,001/-135/0,101/180/1,100/135/0}{\node at (\ang:1.5) {$\k$};}
\else
 \foreach \nm/\ang in {000/90,010/45,110/0,111/-45,011/-90,001/-135,101/180,100/135}{\node at (\ang:1.55) {$\nm$};}
\fi
\foreach \nm in {000,011,101,110}{\node[ev] at (v\nm) {};}
\foreach \nm in {100,010,001,111}{\node[od] at (v\nm) {};}
\node at (0,-2.05) {\small\lab};
\end{scope}}
\end{tikzpicture}
\caption{The example of Section~\ref{subsec:example}. In (a) the numbers are the ranks. In (b) and (c) the blue edges are selected from the forest. In (b) they close a cycle that misses $001$ and $011$. In (c) they form, together with $M$, one path from $101$ to $001$.}
\label{fig:example}
\end{figure}

\emph{Selecting.} Suppose that we select some edges of the forest. In Figure~\ref{fig:example}(b) we took two edges at each star, and a cycle closes that misses two vertices. In Figure~\ref{fig:example}(c) we again took two edges at each star, and all is well: $M$ and the selected edges form one path, whose ends $101$ and $001$ can be joined by a free edge.

\emph{Where the cycle is visible.} Walk along the cycle of Figure~\ref{fig:example}(b), in the direction in which the matching edge $010$--$110$ is traversed from its odd to its even end. The rank goes up. The next forest edge keeps the rank and leads to the odd vertex $111$. If this vertex were covered, a matching edge would follow, and the rank would go up again. The rank can only stop rising because $111$ is uncovered: there, two forest edges follow each other. In the same way the rank can only stop falling at an even uncovered vertex, here $000$. The same is true in general: apart from one special case, every cycle that is closed by selected edges has at its highest rank an odd uncovered vertex with two selected edges, and at its lowest rank an even one (Lemma~\ref{lem:extremes}).

In this small example the bad choice was avoidable. The forest has degree $1$ at $000$ and at $111$, so one edge at each star would have been enough, and then no cycle can close. In large dimension the degree of the forest at an uncovered vertex may have to exceed $1$ a little, and then two selected edges at one vertex cannot be excluded. This is why closed cycles are a real danger.

\subsection{Splitting the demand in large dimension}\label{subsec:large}
For large $n$ the same three objects exist, a forest, a reserve, and ranks, but none of them can be written down by hand.

\emph{The reserve} (Section~\ref{sec:reserve}) must be spread in the sense of~\eqref{eq:spreadintro}, with a ratio $\eta$ that is a negative power of $n$. In general we can only guarantee that its degrees are at least a small negative power of $n$, and this is why the ratio, and not the weight itself, is the quantity to control. We obtain a first candidate by translating the matching in all directions and averaging. It may be concentrated at some places. A comparison of the ranks of signed submatrices of the cube shows that this happens only where the demand leaves some slack, and there we can place another weight.

\emph{The forest and the ranks} (Section~\ref{sec:ordering}) come from a linear program, which moves as much degree as possible from the forest to the reserve at the covered vertices. At its optimum no further move is profitable, and this gives the three rules above. The moves have a price. They need additional weight on free edges near the matching, which we create by shifting weight around squares that have a matching edge as one side. The amount to be shifted depends on the solution of the program, and the program depends on this amount; a fixed point argument shows that the two can be made consistent. The third rule may fail for some matching edges, along which the rank stays the same or even goes down. At the ends of such an edge, however, the forest keeps almost no weight. The matching edges along which the rank goes down are the special case mentioned above.

\emph{How many edges at an uncovered vertex?} At an uncovered vertex the forest has degree at most $1+q$, where $q$ is a small negative power of $n$. If this degree were at most $1$, we could select at most one forest edge at every uncovered vertex, and by the remark on the extreme ranks no cycle would ever close. Some excess over $1$ cannot be avoided in general, as Appendix~\ref{app:twoedges} shows. But it can be made small, and then uncovered vertices with two selected edges are rare. We call them \emph{doubled}.

\subsection{Selecting edges and repairing the degrees}\label{subsec:overviewselection}
\emph{The selection} (Sections~\ref{sec:selection}--\ref{sec:selectionproof}) chooses a set $G$ of forest edges at random, each edge with probability equal to its weight. A cycle needs two doubled vertices, one at its highest and one at its lowest rank. If the ranks were independent, two such rare events would sometimes happen together, and there may be exponentially many potential cycles. We therefore correlate the ranks.

Here is the mechanism in its simplest form. Suppose that $g$ is doubled with probability $\alpha$ and $h$ with probability $\beta$, and that a cycle closes only if both are doubled. We can exclude this without changing either probability: let $g$ alone be doubled with probability $\alpha$, $h$ alone with probability $\beta$, and neither with probability $1-\alpha-\beta$. With many ranks we proceed in the same way, one pair after the other. The joint law is built on longer and longer intervals of ranks, and each time the two ends of the interval are coupled as above, given everything in between. This is possible as long as the vertices that could close a cycle with what is already known have small total probability. The key observation (Lemma~\ref{lem:watch}) concerns the order in which doubled vertices are announced: along any given course of events, all announcements at one end that could close a cycle with a given announcement at the other concern the same vertex.

For this argument, a doubled vertex must come as a small surprise at the moment when we learn about it. Inside a single tree this is not automatic. If the choices are revealed one after the other, an unlikely choice at one vertex may make it nearly certain that another vertex, further down in the tree, is doubled. We therefore reveal such chains of dependent choices together, in one step (Section~\ref{sec:tree}). A small number of doubled vertices still escapes our control. We call them \emph{unresolved}. Every cycle that remains contains one of them, and we open it there.

\emph{Chords.} Some free edges need special care. If $u$ and $v$ are the two ends of the same path of $M\cup G$, then using the free edge $uv$ would close this path. We call $uv$ a \emph{chord}. Chords have to be excluded from the reserve, and their weight is lost for the repair of the degrees. That only a small part of the weight is lost, on every list of edges fixed in advance, is the most delicate property of the selection, because the choices in all ranks together decide whether an edge becomes a chord.

\emph{The flow} (Section~\ref{sec:flow}). A selected edge counts with a weight $w$ slightly less than $1$, and the reserve has to supply the new degrees $d_v=b_v-w\deg_G(v)$. We have to show that no set of vertices demands more than its surroundings can give. For a set fixed before the selection, this follows from the concentration of sums. A set that depends on the selection is replaced by a member of a small family fixed in advance.

\emph{From weights to paths} (Section~\ref{sec:paths}). We cut the paths into short \emph{blocks} by removing a few selected edges at random. Then we decide in each block which selected edges are kept and which chords are used, with the right probabilities. The result is a \emph{linear forest} $\cP$, a set of disjoint paths covering all vertices. It contains $M$, and all remaining weight runs between different paths. Many matching edges and uncovered vertices have lost all their selected edges. They form very short paths, which we protect from now on, because they guarantee that the ends of the paths can be joined in many ways everywhere in the cube. Table~\ref{tab:stages} summarizes how the missing degrees are treated at each stage.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}L{3.9cm}L{5.4cm}L{4.9cm}@{}}
\toprule
Stage & Weight already assigned & Degree left to the reserve\\
\midrule
linear program, \S\ref{sec:ordering} & a forest with arbitrary weights & demand minus degree of the forest\\
rounding to a grid, \S\ref{sec:grid} & a forest whose weights are multiples of a small number & the same, and a little more at every edge of the forest\\
selection and flow, \S\S\ref{sec:selection}--\ref{sec:flow} & slightly less than one on every selected edge & a positive amount at every vertex\\
opening and cutting, \S\ref{sec:paths} & the same, on slightly fewer edges & the same, and one more for each edge removed at the vertex\\
deciding inside the blocks, \S\ref{sec:paths} & exactly one on every free edge of a linear forest that contains $M$ & one for every end of a path, and nothing elsewhere\\
two half-cubes, \S\ref{sec:crossing} & the same, after some crossing edges were added & one for every end of a path\\
joining, \S\S\ref{sec:levels}--\ref{sec:merging} & a Hamilton cycle & nothing\\
\bottomrule
\end{tabular}
\par\medskip
\caption{What is still missing after each stage. All weights are weights on free edges.}
\label{tab:stages}
\end{table}

\emph{Two half-cubes} (Section~\ref{sec:crossing}). A complication arises if almost all edges of some direction belong to $M$. Then the two half-cubes separated by this direction are connected by few free edges only, and weight cannot move easily from one half to the other. In this case we treat the two half-cubes as separate \emph{regions}, and control the free edges between them separately. At the end of Part~I we decide which of these edges are used; how many we need is determined by parity.

\subsection{From disjoint paths to one cycle}\label{subsec:overviewjoining}
Part~II starts from the linear forest $\cP$. An edge between the ends of two different paths, as far as the reserve offers it, is called a \emph{link}. If we choose one link at every end, we get a union of cycles that covers all vertices. The links have to be chosen such that only one cycle results.

\emph{Levels} (Section~\ref{sec:levels}). We orient the paths, so that each of them has an entry and an exit. We distribute them over a large constant number of \emph{levels}, numbered cyclically, and from now on we only use links from the exit of a path to the entry of a path in the next level. This has one purpose. We are going to change the links on a cycle step by step, and changes at different levels do not interfere with each other.

\emph{Landmarks} (Sections~\ref{sec:circuits} and~\ref{sec:landmarks}). We impose some links in advance and call them \emph{landmarks}. The remaining links have to be chosen such that every cycle contains a landmark. We begin with any choice. As long as there is a cycle without landmarks, or a long part of a cycle without landmarks, we change a few links on it at random. A single change exchanges the partners of a few paths of the same level. We choose these exchanges by a rule that is exactly reversible, so that we can count backwards: given the result of a change, there are few possibilities for what was changed. This implies that the process stops, by an argument in the style of Moser and Tardos.

\emph{Merging} (Section~\ref{sec:merging}). The landmarks are chosen as follows. We take many squares of the cube, far apart from each other, and impose two opposite sides of each. We also impose chains of links that connect these squares. If we add the two missing sides of every square, all landmarks belong to one connected graph. Since every cycle contains a landmark, there is, as long as there are two cycles, a square whose two imposed sides lie in different cycles. We exchange them for the other two sides, as in Figure~\ref{fig:exchange}, and the two cycles become one (Figure~\ref{fig:joining}). In the end there is a single cycle through all paths. The paths of $\cP$ and the links on this cycle together form a Hamilton cycle of $Q_n$ that contains $M$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.98,line cap=round,every node/.style={font=\footnotesize}]
\tikzset{one/.style={blue!70!black},two/.style={gray!75!black},side/.style={line width=1.9pt},arc/.style={line width=.9pt}}
\foreach \pic/\lab/\cb/\cc in {0/{(a) three cycles}/two/two,1/{(b) after one exchange}/one/two,2/{(c) after two exchanges}/one/one}{
\begin{scope}[xshift=\pic*5.3cm]
\ifnum\pic=0
 \draw[cub,densely dashed] (1,0)--(1.7,0) (1,.7)--(1.7,.7);
 \draw[one,side] (1,0)--(1,.7); \draw[two,side] (1.7,0)--(1.7,.7);
\else
 \draw[cub,densely dashed] (1,0)--(1,.7) (1.7,0)--(1.7,.7);
 \draw[one,side] (1,0)--(1.7,0) (1,.7)--(1.7,.7);
\fi
\ifnum\pic=2
 \draw[cub,densely dashed] (2.9,0)--(2.9,.7) (3.6,0)--(3.6,.7);
 \draw[one,side] (2.9,0)--(3.6,0) (2.9,.7)--(3.6,.7);
\else
 \draw[cub,densely dashed] (2.9,0)--(3.6,0) (2.9,.7)--(3.6,.7);
 \draw[\cb,side] (2.9,0)--(2.9,.7); \draw[\cc,side] (3.6,0)--(3.6,.7);
\fi
\draw[one,arc] (1,.7) .. controls (.1,1.5) and (.1,-.8) .. (1,0);
\draw[\cb,arc] (1.7,.7) .. controls (2.0,1.35) and (2.6,1.35) .. (2.9,.7);
\draw[\cb,side] (1.7,0) to[bend right=38] (2.9,0);
\draw[\cc,arc] (3.6,.7) .. controls (4.5,1.5) and (4.5,-.8) .. (3.6,0);
\foreach \x in {1,1.7,2.9,3.6}{\foreach \y in {0,.7}{\node[any] at (\x,\y) {};}}
\node at (2.3,-1.0) {\lab};
\end{scope}}
\end{tikzpicture}
\caption{Merging, schematically. Vertices stand for paths, and bold lines for landmarks: two opposite sides of each of two squares, and a chain that connects the squares. In (a) every cycle contains a landmark. Exchanging the sides of the left square, and then those of the right one, leaves a single cycle (blue).}
\label{fig:joining}
\end{figure}

\subsection{Matchings that nearly fill a direction}\label{subsec:overviewfull}
If extremely few edges of some direction are free, then the two half-cubes are too weakly connected for the argument above. On the other hand, the matching is then almost perfect and has a very simple structure in most of the cube. This case is treated separately (Section~\ref{sec:nearlyfull}). Outside a small set $T$, all edges of the direction in question belong to $M$. We divide one half-cube into subcubes, and the other half-cube into subcubes with the complementary set of directions. Then every subcube of the first half is joined to every subcube of the second half by an edge of $M$, with few exceptions. Fink's theorem on perfect matchings, applied in one subcube after the other, joins everything outside $T$ into one cycle. Near $T$ we add edges by hand. To prevent cycles inside $T$ we order the pieces of $M$ in $T$, and let the new edges lead only downwards in this order or out of $T$.

\subsection{Why three objects}\label{subsec:three}
Let us come back to the beginning, and ask why none of the three objects of Part~I is sufficient on its own.
\begin{itemize}[leftmargin=2em]
\item \emph{Only a reserve.} A spread weight with degrees $b$ can be rounded to a union of cycles. Nothing prevents these cycles from being very short, or tells us how to merge them.
\item \emph{Only a forest.} If all missing degrees were given to a forest, every vertex would have to receive its edges exactly, and one wrong choice in a tree would propagate through the whole tree. The reserve absorbs such errors.
\item \emph{Forest and reserve without an ordering.} A cycle could close at any of its edges, and we would have to watch all of them. The probabilities of these events do not add up to something small. With the ordering, only the two extreme ranks matter.
\end{itemize}

\section{The cube, three cases, and three theorems}\label{sec:cases}

In this section we fix the basic notation, distinguish three kinds of matchings, and state three theorems, one for each part of the paper. We then deduce Theorem~\ref{thm:main} from them. The longest item is the definition of a \emph{prepared} linear forest (Definition~\ref{def:prepared}). It is the interface between the first two parts of the paper.

\subsection{Conventions}\label{subsec:conventions}
The matching is arbitrary, and it is fixed before anything else is chosen. All constants, including exponents, are independent of $n$ and of the matching. The phrase \emph{for $n$ large} means: for all $n$ above a threshold that depends only on constants fixed before. The symbols $o(1)$ and $O(\cdot)$ are used in the same uniform sense: an $o(1)$ is bounded in absolute value by a sequence that tends to zero and depends only on such constants. An event has probability $1-o(1)$ if this holds in the same sense. The final threshold $n_0$ is the maximum of finitely many thresholds, and Appendix~\ref{app:constants} lists the constants in the order in which they are chosen. A quantity is \emph{polynomially small} if it is $O(n^{-c})$ for some fixed $c>0$, and \emph{polynomially bounded} if it is $O(n^{C})$ for some fixed $C$.

\subsection{Maximal matchings and demands}\label{subsec:maximal}
Let $V=\{0,1\}^n$ be the vertex set of $Q_n$ and let $N=2^n$. For $v\in V$ we write $v^i$ for the vertex obtained by flipping bit $i$, and $v^{ij}=(v^i)^j$. The edge $vv^i$ has \emph{direction} $i$. Distances are taken in $Q_n$. A vertex is even or odd according to the number of its ones. We write $\Vp$ and $\Vm$ for the sets of even and odd vertices, and $\sigma_v=+1$ for $v\in\Vp$, $\sigma_v=-1$ for $v\in\Vm$. The neighborhood of $v$ in a graph $H$ is $\Nb_H(v)$.

Every matching is contained in a matching $M$ that is maximal with respect to inclusion, and a Hamilton cycle containing $M$ contains the original matching. \emph{From now on, $M$ is a fixed maximal matching of $Q_n$.} We write
\[
  U=\{v:\deg_M(v)=0\},\qquad R=Q_n\setminus M,\qquad b_v=2-\deg_M(v)=\begin{cases}1&v\notin U,\\2&v\in U.\end{cases}
\]
The vertices of $U$ are \emph{uncovered}, the others are \emph{covered}. For a covered vertex $v$, $M(v)$ is its partner in $M$. The edges of $R$ are \emph{free}. Our task is to give every vertex $v$ exactly $b_v$ free edges, and to do so with a single cycle.

Three simple facts will be used all the time. First, $U$ is independent in $Q_n$, since otherwise $M$ would not be maximal. Second, $U$ contains equally many even and odd vertices, because every matching edge covers one vertex of each parity. Consequently
\begin{equation}\label{eq:bbalanced}
   \sum_{v\in V}\sigma_vb_v=0 .
\end{equation}
Third, $|M|\ge N/4$. Indeed, the $N/2$ edges of one direction form a perfect matching, and each of them contains at most one vertex of $U$, so that $|U|\le N/2$.

\subsection{Weights}\label{subsec:weights}
A \emph{weight} on a graph is a family $Y=(Y_e)$ of nonnegative numbers indexed by its edges. We write $Y_{uv}=Y_{vu}$, and set $Y_{uv}=0$ if $uv$ is not an edge. The degree of $Y$ at $v$ is $\deg_Y(v)=\sum_uY_{uv}$. If all degrees $r_v=\deg_Y(v)$ are positive on the support of $Y$, the \emph{ratio} of $Y$ is
\begin{equation}\label{eq:ratio}
   \eta(Y)=\max_{uv:\,Y_{uv}>0}\frac{Y_{uv}}{r_ur_v}.
\end{equation}
A small ratio means that $Y$ is widely spread, even around vertices of small degree. A weight is \emph{bistochastic} if all its degrees are equal to one. For a set $D$ of vertices and a function $z$ on $V$, the \emph{balance} of $z$ on $D$ is
\[
   \bal_D(z)=\sum_{v\in D}\sigma_vz_v .
\]
The degrees of a weight have balance zero on $V$, since every edge has one end of each parity. For the same reason, only the edges leaving a set $D$ contribute to the balance of the degrees on $D$.

\subsection{Three cases}\label{subsec:threecases}
Every direction has $N/2$ edges. A direction in which almost all edges belong to $M$ is a potential obstacle, because few free edges cross from one side to the other. There is at most one such direction.

\begin{proposition}[Three cases]\label{prop:cases}
Let $n\ge7$. Exactly one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every direction has at least $N/100$ free edges.
\item Some direction has $m$ free edges, where $2^{n/1000}\le m<N/100$.
\item Some direction has fewer than $2^{n/1000}$ free edges.
\end{enumerate}
In cases \textup{(b)} and \textup{(c)} there is only one direction with fewer than $N/100$ free edges.
\end{proposition}

\begin{proof}
If two directions had fewer than $N/100$ free edges each, then $M$ would contain more than $2(N/2-N/100)>N/2$ edges, which is impossible. If (a) fails, there is therefore exactly one direction with $m<N/100$ free edges, and we are in case (b) or (c) according to the size of $m$. Note that $2^{n/1000}<N/100$ for $n\ge7$.
\end{proof}

The number $2^{n/1000}$ is a convenient choice. In case (b) we only use that $m$ is larger than any fixed power of $n$, if $n$ is large.

\subsection{Regions}\label{subsec:regions}
In case (a) there is one \emph{region}, namely $V$. In case (b) let $i_0$ be the direction with $m$ free edges. The edges of direction $i_0$ are called \emph{crossing} edges, and the \emph{regions} are the two half-cubes $V_0,V_1$ that they connect (Figure~\ref{fig:regions}). In case (b) we thus have
\begin{equation}\label{eq:mlarge}
   \text{the number $m$ of free crossing edges satisfies}\quad 2^{n/1000}\le m<N/100 .
\end{equation}
Edges inside a region are called \emph{horizontal}, so that in case (a) all edges are horizontal. For a region $\Lambda$ we write $n_\Lambda\in\{n-1,n\}$ for its dimension and $|\Lambda|=2^{n_\Lambda}$ for its size. The graph of free edges inside $\Lambda$ is $R_\Lambda$. A \emph{direction of} $\Lambda$ is a direction of horizontal edges. The definition of the regions ensures that inside a region no direction is nearly full.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.9,every node/.style={font=\footnotesize}]
\draw[rounded corners=4pt,fill=gray!7] (0,0) rectangle (4.2,2.4);
\node at (2.1,-.45) {case (a): one region};
\node at (2.1,1.9) {$V$};
\foreach \x/\y/\a/\b in {.6/.5/.7/0,1.9/.4/0/.6,2.9/.6/.7/0,.7/1.4/0/-.5,3.4/1.7/0/-.6}{\draw[mat] (\x,\y)--+(\a,\b);}
\begin{scope}[xshift=6.6cm]
\draw[rounded corners=4pt,fill=gray!7] (0,0) rectangle (5.6,.8);
\draw[rounded corners=4pt,fill=gray!7] (0,1.6) rectangle (5.6,2.4);
\node[left] at (0,.4) {$V_0$}; \node[left] at (0,2.0) {$V_1$};
\foreach \x in {.3,.7,1.1,1.5,2.3,2.7,3.1,3.5,4.3,4.7,5.1}{\draw[mat] (\x,.55)--(\x,1.85);}
\foreach \x in {1.9,3.9}{\draw[add,dashed] (\x,.55)--(\x,1.85);}
\node at (2.8,-.45) {case (b): two regions, $m$ free crossing edges (dashed)};
\end{scope}
\end{tikzpicture}
\caption{Regions. In case (b) all but $m<N/100$ of the crossing edges belong to $M$. The free crossing edges are the only free connection between the two half-cubes.}
\label{fig:regions}
\end{figure}

\begin{lemma}\label{lem:directions}
In cases \textup{(a)} and \textup{(b)}, every direction of a region $\Lambda$ has at least $|\Lambda|/100$ free edges in $\Lambda$.
\end{lemma}

\begin{proof}
For one region this is the definition of case (a). In case (b), the $N/2-m$ crossing edges in $M$ cover all but $2m$ vertices, so $M$ contains at most $m$ horizontal edges. A direction of $\Lambda$ has $|\Lambda|/2$ edges in $\Lambda$, and at least $|\Lambda|/2-m\ge0.48\,|\Lambda|$ of them are free, since $m<N/100=|\Lambda|/50$.
\end{proof}

\subsection{Short detours}\label{subsec:detours}
Later, most vertices of the cube will have become unavailable, and we will have to show that the remaining graph is still well connected, in the form of a lower bound for a spectral gap (Lemma~\ref{lem:relay}). This is the main purpose of the detours that we now describe. In Section~\ref{sec:levels} they also provide the squares that we use to merge cycles.

Two questions arise. How can we pass from $x$ to its neighbor $x^i$ without using the edge $xx^i$? And how can we pass from one neighbor of $x$ to another without using $x$? The natural answer is to move in parallel, one step away in a new direction $j$. This works unless the parallel edge belongs to $M$, and so we have to count parallel matching edges. For every such question we fix a list of possible detours. Later we only have to check that enough entries of each list are available.

Fix a region $\Lambda$. For $x\in\Lambda$ and a direction $i$ of $\Lambda$ let
\begin{equation}\label{eq:ti}
   t_i(x)=\#\bigl\{j\ne i\text{ a direction of }\Lambda:\ x^jx^{ij}\in M\bigr\}
\end{equation}
be the number of matching edges among the parallels of the pair $\{x,x^i\}$. Clearly $t_i(x)=t_i(x^i)$. The pair $\{x,x^i\}$, whether it is a free edge or a matching edge, is \emph{good} if $t_i(x)\le n_\Lambda/2$. The \emph{detour graph} $\Dt$ has as edges the free edges $xx^i$ of $\Lambda$ with $t_i(x)\le n/4$.

\begin{definition}[Four lists]\label{def:lists}
In the following lists, $j$ runs over the directions of $\Lambda$ that are transverse to all other directions in the picture. Each list consists of \emph{rows}, and a row is a set of one, two or three vertices (Figure~\ref{fig:lists}).
\begin{enumerate}[label=\textup{(L\arabic*)},leftmargin=3em]
\item For $x\in\Lambda$: the rows $\{a\}$ with $a\in\Nb_{\Dt}(x)$.
\item For a good pair $\{x,x^i\}$: the rows $\{x^j,x^{ij}\}$ such that $xx^j$ and $x^ix^{ij}$ are edges of $\Dt$ and $x^jx^{ij}$ is free.
\item For $x\in\Lambda$ and distinct $a,b\in\Nb_{\Dt}(x)$: the rows $\{a^j,x^j,b^j\}$ such that the four edges $aa^j$, $a^jx^j$, $x^jb^j$, $b^jb$ are free.
\item For a direction $i$ of $\Lambda$: the rows $\{x,x^i\}$ where $xx^i$ is a free edge of $\Lambda$.
\end{enumerate}
\end{definition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95,every node/.style={font=\footnotesize}]
\node[any] (x1) at (0,0) {}; \node[below=2pt] at (x1) {$x$};
\foreach \d in {-.8,0,.8}{\draw[add] (x1)--(\d,1.3); \node[draw=blue!70!black,circle,fill=blue!15,inner sep=0pt,minimum size=5.5pt] at (\d,1.3) {};}
\node[above=2pt] at (0,1.3) {$a$};
\node at (0,-1.0) {(L1)};
\begin{scope}[xshift=2.6cm]
\node[any] (x) at (0,0) {}; \node[any] (xi) at (1.5,0) {};
\coordinate (xj) at (0,1.3); \coordinate (xij) at (1.5,1.3);
\draw[gray,dashed] (x)--(xi); \draw[add] (x)--(xj)--(xij)--(xi);
\foreach \p in {xj,xij}{\node[draw=blue!70!black,circle,fill=blue!15,inner sep=0pt,minimum size=5.5pt] at (\p) {};}
\node[below=2pt] at (x) {$x$}; \node[below=2pt] at (xi) {$x^i$}; \node[above=2pt] at (xj) {$x^j$}; \node[above=2pt] at (xij) {$x^{ij}$};
\node at (.75,-1.0) {(L2)};
\end{scope}
\begin{scope}[xshift=6.3cm]
\node[any] (a) at (0,0) {}; \node[any] (x) at (1.4,0) {}; \node[any] (b) at (2.8,0) {};
\coordinate (aj) at (0,1.3); \coordinate (xj) at (1.4,1.3); \coordinate (bj) at (2.8,1.3);
\draw[gray,dashed] (a)--(x)--(b); \draw[add] (a)--(aj)--(xj)--(bj)--(b);
\foreach \p in {aj,xj,bj}{\node[draw=blue!70!black,circle,fill=blue!15,inner sep=0pt,minimum size=5.5pt] at (\p) {};}
\node[below=2pt] at (a) {$a$}; \node[below=2pt] at (x) {$x$}; \node[below=2pt] at (b) {$b$};
\node[above=2pt] at (aj) {$a^j$}; \node[above=2pt] at (xj) {$x^j$}; \node[above=2pt] at (bj) {$b^j$};
\node at (1.4,-1.0) {(L3)};
\end{scope}
\begin{scope}[xshift=11.2cm]
\coordinate (x) at (0,.65); \coordinate (xi) at (1.5,.65);
\draw[add] (x)--(xi);
\foreach \p in {x,xi}{\node[draw=blue!70!black,circle,fill=blue!15,inner sep=0pt,minimum size=5.5pt] at (\p) {};}
\node[below=2pt] at (x) {$x$}; \node[below=2pt] at (xi) {$x^i$};
\node at (.75,-1.0) {(L4)};
\end{scope}
\end{tikzpicture}
\caption{One row of each list. The blue vertices form the row, and their availability will be tested later. The gray vertices are fixed. List (L2) leads from $x$ to $x^i$ without the edge $xx^i$. List (L3) leads from $a$ to $b$ without the vertex $x$.}
\label{fig:lists}
\end{figure}

\begin{lemma}[The lists are long]\label{lem:lists}
The following holds in every region $\Lambda$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The pairs that are not good form a matching. At every vertex $x$ of $\Lambda$, at most four directions $i$ of $\Lambda$ are such that $xx^i$ is not an edge of $\Dt$. Every edge of $\Dt$ is a good pair.
\item If $n\ge40$, every list \textup{(L1)}, \textup{(L2)}, \textup{(L3)} has at least $n/4$ rows, and its rows are pairwise disjoint.
\item There are at most $n$ lists \textup{(L4)} in $\Lambda$. Each has at least $|\Lambda|/100$ rows, and its rows are pairwise disjoint.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Fix $x$. A neighbor $x^j$ lies in at most one matching edge, so $j$ is counted in $t_i(x)$ for at most one $i$. Hence
\[
  \sum_it_i(x)\le n_\Lambda .
\]
Two different directions cannot both satisfy $t_i(x)>n_\Lambda/2$, which means that every vertex lies in at most one pair that is not good. Similarly, at most three directions satisfy $t_i(x)>n/4$, and at most one direction is that of a matching edge at $x$. This gives the bound four. Edges of $\Dt$ are good, since $n/4\le(n-1)/2\le n_\Lambda/2$.

(ii) List (L1) has at least $n_\Lambda-4$ rows by (i). For (L2), consider the $n_\Lambda-1$ directions $j\ne i$. At most $n_\Lambda/2$ of them are lost because $x^jx^{ij}\in M$, at most four because $xx^j\notin\Dt$, and at most four because $x^ix^{ij}\notin\Dt$. At least $n_\Lambda/2-9\ge n/4$ remain. For (L3), there are $n_\Lambda-2$ directions $j$ transverse to $xa$ and $xb$. Each of the edges $ax$ and $bx$ of $\Dt$ has at most $n/4$ parallels in $M$, and each of the edges $aa^j$ and $bb^j$ belongs to $M$ for at most one $j$. At least $n_\Lambda-4-n/2\ge n/4$ directions remain. In each list, different directions $j$ give disjoint rows.

(iii) This is Lemma~\ref{lem:directions}.
\end{proof}

\subsection{Prepared linear forests}\label{subsec:prepared}
A \emph{linear forest} is a graph whose components are paths. Paths with a single vertex are allowed; we call them \emph{trivial}. All our linear forests are spanning subgraphs of $Q_n$ that contain $M$.

Let $\cP$ be such a linear forest. We give every path of $\cP$ two \emph{ends}. For a nontrivial path these are its two vertices of degree one. A trivial path consists of one uncovered vertex $v$, and it has two ends, both \emph{at} $v$. In all cases $2-\deg_{\cP}(v)$ is the number of ends at $v$. An end inherits its parity and its region from its vertex. A \emph{link} is a pair of ends at adjacent vertices of the same region that are joined by a free edge. Joining all ends by links, one link per end, turns $\cP$ into a union of cycles.

What Part~II needs is a graph on the ends of the paths that is regular, spread, and still well connected after most of its vertices have been deleted at random. The simplest example is the following.

\begin{example}\label{ex:perfect}
Let $M$ be a perfect matching in case (a), and take $\cP=M$. Every path is a matching edge, and every vertex carries exactly one end. Give the weight $\frac1{n-1}$ to every link. Then the total weight at each end is one, no single link is important, and by Lemma~\ref{lem:lists} there are many detours of every kind around every vertex.
\end{example}

In general, Part~I has to produce a situation that looks like this example in a small random part of the cube. We \emph{protect} some of the paths; the reader may think of a protected path as a single matching edge or a trivial path that has been left untouched. In the following definition, (P1) requires regularity and spread. Properties (P2) and (P3) say that protected paths are available near every vertex, and that many detours of each kind lead through them; they yield the spectral gap, and later the squares for the merging. Property (P4) provides paths with every combination of end types, which we need when we connect the squares. Figure~\ref{fig:prepared} illustrates the terms.

\begin{definition}[Prepared linear forest]\label{def:prepared}
Let $a,B,C>0$, and let $M$ be a maximal matching in case \textup{(a)} or \textup{(b)}, with its regions. A linear forest $\cP\supseteq M$ is \emph{$(a,B,C)$-prepared} if there are a set of links, called \emph{available}, a set of paths of $\cP$, called \emph{protected}, and sets $A_x$ of vertices, for all $x\in V$, with the following properties.
\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=3em]
\item \emph{Weight.} There is a weight on the available links that has total $1$ at every end and takes values in $[n^{-B},n^{-a}]$. In particular, every region has as many even as odd ends. No available link joins the two ends of the same path.
\item \emph{Access to protected paths.} If the two ends of a protected path are at different vertices of the same region, then these two vertices form an edge of $M$. A vertex that carries an end of a protected path is called protected, and at each protected vertex one such end is chosen and called \emph{preferred}. For every region $\Lambda$ and \emph{every} $x\in\Lambda$, whether or not there is an end at $x$, the set $A_x$ consists of at least $n^{3/5}$ protected vertices in $\Nb_{\Dt}(x)$, and every end at $x$ has available links to the preferred ends at all vertices of $A_x$.
\item \emph{Detours.} The lists of Definition~\ref{def:lists} are well represented:
 \begin{itemize}[leftmargin=1.2em]
 \item for every good pair $\{x,x^i\}$, at least $n^{3/5}$ rows $\{x^j,x^{ij}\}$ of its list \textup{(L2)} satisfy $x^j\in A_x$ and $x^{ij}\in A_{x^i}$, and the preferred ends at $x^j$ and $x^{ij}$ are joined by an available link;
 \item for every $x$ and distinct $a,b\in A_x$, at least $n^{3/5}$ rows $\{a^j,x^j,b^j\}$ of the list \textup{(L3)} consist of protected vertices, and the four edges $aa^j,a^jx^j,x^jb^j,b^jb$ carry available links between preferred ends;
 \item for every region $\Lambda$ and every direction $i$ of $\Lambda$, at least $|\Lambda|\,n^{-3}$ rows $\{x,x^i\}$ of the list \textup{(L4)} consist of protected vertices whose preferred ends are joined by an available link.
 \end{itemize}
\item \emph{All types of paths.} The \emph{type} of an end is its region together with its parity. If there is one region, at least $Nn^{-C}$ paths of $\cP$ have ends of opposite parities. If there are two regions, then for each of the four pairs
\[
  \{V_0^+,V_0^-\},\qquad\{V_1^+,V_1^-\},\qquad\{V_0^+,V_1^-\},\qquad\{V_1^+,V_0^-\}
\]
of types there are at least $Nn^{-C}$ paths of $\cP$ whose two ends have these types. Here $V_j^\pm$ is the set of even or odd vertices of $V_j$.
\end{enumerate}
\end{definition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05,line cap=round,every node/.style={font=\footnotesize}]
\tikzset{pref/.style={line width=2pt},oth/.style={line width=.7pt},prot/.style={fill=blue!10,rounded corners=4pt}}
\coordinate (p) at (.3,2.3); \coordinate (x) at (2.6,2.3); \coordinate (y) at (6.9,2.3);
\coordinate (a1) at (1.4,.95); \coordinate (b1) at (1.1,-.05);
\coordinate (a2) at (2.6,.75);
\coordinate (a3) at (3.8,.95); \coordinate (b3) at (4.1,-.05);
\coordinate (c1) at (6.2,.95); \coordinate (d1) at (5.9,-.05);
\coordinate (c2) at (7.7,.95); \coordinate (d2) at (8.0,-.05);
\foreach \u/\v in {a1/b1,a3/b3,c1/d1,c2/d2}{\draw[blue!10,line width=17pt] (\u)--(\v);}
\draw[blue!10,line width=17pt] (a2)--+(0,.001);
\draw[gray!70!black,line width=1pt] (p) .. controls (1.0,2.8) and (1.8,1.8) .. (x) .. controls (3.9,3.0) and (5.6,1.6) .. (y);
\foreach \v in {a1,a2,a3}{\draw[gray,densely dotted,line width=.8pt] (x)--(\v);}
\foreach \v/\s in {c1/-.17,c2/.17}{\draw[blue!70!black,densely dashed,line width=.8pt] ($(y)+(.32,.18)$)--($(\v)+(\s,.30)$);}
\foreach \u/\v in {a1/b1,a3/b3,c1/d1,c2/d2}{\draw[mat] (\u)--(\v);}
\draw[oth] (p)--+(-.3,.18); \draw[oth] (y)--+(.32,.18);
\draw[pref] (a1)--+(-.3,.18); \draw[pref] (a3)--+(.3,.18); \draw[pref] (c1)--+(-.17,.30); \draw[pref] (c2)--+(.17,.30);
\draw[pref] (b1)--+(-.3,-.12); \draw[pref] (b3)--+(.3,-.12); \draw[pref] (d1)--+(-.3,-.12); \draw[pref] (d2)--+(.3,-.12);
\draw[pref] (a2)--+(-.26,-.2); \draw[oth] (a2)--+(.26,-.2);
\foreach \v in {p,x,b1,b3,c1,c2}{\node[ev] at (\v) {};}
\foreach \v in {y,a1,a2,a3,d1,d2}{\node[od] at (\v) {};}
\node[above=3pt] at (x) {$x$}; \node[above=3pt] at (y) {$y$};
\node at (2.6,-.55) {vertices of $A_x$};
\node at (7.0,-.55) {vertices of $A_y$};
\end{tikzpicture}
\caption{A part of a prepared linear forest. Short strokes are ends, and bold strokes are the preferred ends of protected vertices. The protected paths have a blue background: four matching edges, and an uncovered vertex with two ends. The vertex $x$ lies in the interior of a long path (gray) and carries no end, but the set $A_x$ is defined for it as well. The vertex $y$ carries an end, which has available links (blue, dashed) to the preferred ends at all vertices of $A_y$.}
\label{fig:prepared}
\end{figure}

In Example~\ref{ex:perfect}, the linear forest $\cP=M$ is $(\frac12,2,1)$-prepared for $n$ large. All paths are protected, all links are available, and $A_x=\Nb_{\Dt}(x)$. Properties (P2) and (P3) are contained in Lemma~\ref{lem:lists}, and (P1) and (P4) are clear.

In Section~\ref{sec:levels} we will restrict the graph of available links to a random part of the protected paths. Properties (P2) and (P3) are made for this purpose: a list with $n^{3/5}$ rows still has available rows after such a restriction. In (P3) the first condition is required for all good pairs, including those that are matching edges. Remark~\ref{rem:goodpairs} explains why.

\subsection{Three theorems, and the proof of Theorem~\ref{thm:main}}\label{subsec:threetheorems}

\begin{maintheorem}[Paths]\label{thm:paths}
There are constants $a,B,C>0$ and $n_1$ such that, for every $n\ge n_1$, every maximal matching of $Q_n$ in case \textup{(a)} or \textup{(b)} of Proposition~\ref{prop:cases} is contained in an $(a,B,C)$-prepared linear forest.
\end{maintheorem}

\begin{maintheorem}[Joining]\label{thm:joining}
For all $a,B,C>0$ there is an integer $n_2=n_2(a,B,C)$ such that, for every $n\ge n_2$, every $(a,B,C)$-prepared linear forest in $Q_n$ is contained in a Hamilton cycle of $Q_n$.
\end{maintheorem}

\begin{maintheorem}[A nearly full direction]\label{thm:nearlyfull}
There is an integer $n_3$ such that, for every $n\ge n_3$, every maximal matching of $Q_n$ in case \textup{(c)} of Proposition~\ref{prop:cases} is contained in a Hamilton cycle of $Q_n$.
\end{maintheorem}

Theorem~\ref{thm:paths} is proved in Sections~\ref{sec:reserve}--\ref{sec:crossing} and Theorem~\ref{thm:joining} in Sections~\ref{sec:levels}--\ref{sec:merging}. The proof of Theorem~\ref{thm:nearlyfull} is different and much shorter. It is given in Section~\ref{sec:nearlyfull}.

\begin{proof}[Proof of Theorem~\ref{thm:main}, given Theorems~\ref{thm:paths}, \ref{thm:joining} and~\ref{thm:nearlyfull}]
Let $a,B,C$ be the constants of Theorem~\ref{thm:paths}, and let $n_0=\max(7,n_1,n_2(a,B,C),n_3)$. Let $n\ge n_0$, and let a matching of $Q_n$ be given. It is contained in a maximal matching $M$, and it suffices to find a Hamilton cycle containing $M$. By Proposition~\ref{prop:cases} we are in one of the cases (a), (b), (c). In case (c) we apply Theorem~\ref{thm:nearlyfull}. In cases (a) and (b), Theorem~\ref{thm:paths} gives an $(a,B,C)$-prepared linear forest $\cP\supseteq M$, and Theorem~\ref{thm:joining} gives a Hamilton cycle containing $\cP$.
\end{proof}

\section{Tools: prescribing degrees at random}\label{sec:tools}

Both Part~I and Part~II use one mechanism again and again. A spread weight is given, and random choices prescribe new degrees for it. The candidate that suggests itself has almost the right degrees, but the error at a single vertex is not small enough. After a few steps of a random walk along the weight, however, the errors of many vertices are averaged, and what is left is smaller than any fixed power of $1/n$. This allows us to restore the degrees exactly by changing every edge weight only by a factor close to one. In particular the ratio~\eqref{eq:ratio} is almost unchanged.

We first explain the mechanism in a model case (Section~\ref{subsec:model}). Then we provide its ingredients in the order in which they are used: free edges connect a region well (Section~\ref{subsec:gap}); many random events can be avoided at the same time (Section~\ref{subsec:tests}); short walks disperse (Section~\ref{subsec:walks}); small errors can be corrected (Section~\ref{subsec:correcting}). The general result is Theorem~\ref{thm:choice}. At a first reading, Section~\ref{subsec:model} and the statement of this theorem are sufficient; it is needed from Section~\ref{sec:grid} on, while Sections~\ref{sec:reserve} and~\ref{sec:ordering} use none of these tools. Proofs that would interrupt the text are given in Appendix~\ref{app:tools}, and tools that are used at one place only are introduced there.

\subsection{The model case}\label{subsec:model}
Let $Y$ be a weight with degrees $r$, and let random choices prescribe the new degrees $D_v=r_v\ell_v$, where the \emph{multipliers} $\ell_v\ge0$ have mean one. We want a weight with degrees exactly $D$ whose ratio is no larger than that of $Y$, up to a factor $1+o(1)$. This is possible only if $D$ has balance zero. In the simplest case the vertices change their degrees in pairs.

\begin{proposition}[Model case]\label{prop:model}
Let $a,A,B>0$ and $C\ge1$. There are constants $K$ and $n_1$, depending only on $a,A,B,C$, such that the following holds for $n\ge n_1$ in case \textup{(a)}.

Let $Y$ be a weight on $R$ with degrees $r_v$, with $\eta(Y)\le n^{-a}$, and with $Y_e\ge n^{-B}$ for every $e\in R$. Let disjoint pairs of vertices be given, each consisting of an even and an odd vertex that are not joined by a free edge. For every pair let a random variable with mean zero and finite range be given, and let these variables be independent. Let $D_v$ be $r_v$ plus the variable of the pair that contains $v$, and $D_v=r_v$ if $v$ belongs to no pair. Suppose that always $n^{-A}\le D_v\le C$ for all $v$. Then for some values of the variables there is a weight $W$ on $R$ with
\[
  \deg_W=D\qquad\text{and}\qquad\frac{W_{uv}}{D_uD_v}\le(1+Kn^{-a/4})\,\frac{Y_{uv}}{r_ur_v}\quad\text{for all }uv\in R .
\]
\end{proposition}

This is a special case of Theorem~\ref{thm:choice}; the deduction is given after the statement of the theorem. Here is the idea. The natural candidate is $Z_{uv}=Y_{uv}\ell_u\ell_v$. Relative to the new degrees, its ratio is that of $Y$. Its degree at $v$ is $\ell_v\sum_uY_{vu}\ell_u$, instead of $\ell_vr_v$. The neighbors of $v$ have the same parity, so they belong to different pairs, and the sum consists of many small independent terms with total mean $r_v$. The relative error is therefore polynomially small. This is not zero, and we have to correct it.

It is natural to move the errors along the walk of $Z$ for a few steps, until they have averaged out. But there is a catch. The error at $v$ depends on the $\ell_u$ with $u$ near $v$, and so does the walk of $Z$. We cannot treat the walk as fixed when we average the errors.

The remedy is to color the variables at random with two colors, $0$ and $1$. The error at $v$ is a sum of two parts, one caused by the neighbors of each color. We move the part caused by color $0$ along a walk that only visits vertices of color $1$, and vice versa. Given the variables of color $1$, this walk is fixed, while the errors that it carries are still random with mean zero. Now averaging works. This is the whole idea; the rest is bookkeeping.

\subsection{Free edges connect a region well}\label{subsec:gap}
Let $Y$ be a weight on a finite graph, with degrees $r_v$. For functions $f,g$ on the vertices let
\begin{equation}\label{eq:energy}
  \En_Y(f)=\sum_{uv}Y_{uv}(f_u-f_v)^2,\qquad \ip fg_r=\sum_vr_vf_vg_v,\qquad \norm f_r^2=\ip ff_r .
\end{equation}
In the \emph{energy} $\En_Y(f)$ every edge is counted once. For $\lambda_0\ge0$ we write $\lambda(Y)\ge\lambda_0$, and say that $Y$ has \emph{spectral gap} at least $\lambda_0$, if
\begin{equation}\label{eq:gap}
  \En_Y(f)\ \ge\ \lambda_0\,\min_{a\in\R}\sum_vr_v(f_v-a)^2\qquad\text{for every function }f .
\end{equation}
We use this convention also for a graph with at most one vertex, where it holds for every $\lambda_0$. If all degrees are positive, consider the walk $P_{vu}=Y_{vu}/r_v$. It is self-adjoint for $\ip\cdot\cdot_r$, and $\En_Y(f)=\ip f{(I-P)f}_r$. Hence~\eqref{eq:gap} says that all eigenvalues of $P$ except the largest one are at most $1-\lambda_0$. It says nothing about eigenvalues near $-1$, which are present because our graphs are bipartite.

Removing a matching from the cube costs almost nothing for functions without a component of degree one in the Fourier basis. A function of degree one could be affected, but each such component sees a single direction, and no direction of a region is nearly full.

\begin{proposition}[Poincar\'e inequality in a region]\label{prop:poincare}
The following holds in cases \textup{(a)} and \textup{(b)}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every region $\Lambda$ and every $g:\Lambda\to\R$ with mean $\bar g$,
\begin{equation}\label{eq:poincare}
  \sum_{v\in\Lambda}(g_v-\bar g)^2\le151\sum_{uv\in R_\Lambda}(g_u-g_v)^2 .
\end{equation}
\item Suppose that $g:V\to\{0,1\}$ takes different values at the two ends of at most $j_0$ free edges. Then there is a function $g_0$ that is constant on every region and differs from $g$ in at most $302\,j_0$ vertices. If $g_0$ is not constant on $V$, then $m\le302\,j_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) We may assume $\bar g=0$. For a set $S$ of directions of $\Lambda$ let $\chi_S(x)=(-1)^{\sum_{i\in S}x_i}$. These functions are an orthogonal basis. Write $g=\sum_{S\ne\emptyset}c_S\chi_S$, so that $\norm g^2:=\sum_\Lambda g^2=|\Lambda|\sum_Sc_S^2$. An edge of direction $i$ changes the sign of $\chi_S$ if and only if $i\in S$. Summing over \emph{all} edges of $\Lambda$, free or not, gives
\begin{equation}\label{eq:fourier}
  \sum_{uv}(g_u-g_v)^2=|\Lambda|\sum_S2|S|c_S^2 .
\end{equation}
Matching edges contribute at most $2\norm g^2$ to this sum, because $(x-y)^2\le2x^2+2y^2$. Write $\En(g)$ for the sum over the free edges of $\Lambda$ only. Then
\[
  \En(g)\ge|\Lambda|\sum_S(2|S|-2)c_S^2 .
\]
Let $g'$ be the part of $g$ with $|S|=1$ and let $g''=g-g'$. For $|S|\ge2$ we have $2|S|-2\ge2$ and $2|S|\le2(2|S|-2)$, and hence $\norm{g''}^2\le\frac12\En(g)$ and, by~\eqref{eq:fourier}, $\En(g'')\le2\En(g)$.

It remains to bound $g'$, which on an edge of direction $i$ changes by exactly $2|c_{\{i\}}|$. By Lemma~\ref{lem:directions} there are at least $|\Lambda|/100$ free edges of each direction, so $\En(g')\ge\frac4{100}\norm{g'}^2$. Since $\En^{1/2}$ is a seminorm,
\[
  \norm{g'}^2\le25\,\En(g')\le25(1+\sqrt2)^2\En(g)\le150\,\En(g).
\]
Adding $\norm{g''}^2\le\frac12\En(g)$ proves~\eqref{eq:poincare}.

(ii) In a region $\Lambda$, let $j'$ be the number of free edges of $\Lambda$ where $g$ changes, and let $p$ be the proportion of vertices with $g=1$. The left-hand side of~\eqref{eq:poincare} is $|\Lambda|p(1-p)$, and $p(1-p)\ge\frac12\min(p,1-p)$. The less frequent value is therefore taken at most $302j'$ times. Let $g_0$ be the more frequent value in each region.

If the two values of $g_0$ are different, consider the $m$ free crossing edges. On each of them $g$ changes, or one of its ends is a vertex where $g\ne g_0$. A vertex lies on one crossing edge only. Hence $m$ is at most the number of crossing edges where $g$ changes, plus $302$ times the number of horizontal ones.
\end{proof}

We need the same information for graphs whose vertices are only partly available, or carry two ends. The following lemma reduces it to the existence of short detours. The word \emph{site} stands for what will later be an available vertex or an end of a path.

\begin{lemma}[Poincar\'e inequality with relays]\label{lem:relay}
Let $\Lambda$ be a region. Above every vertex of $\Lambda$ there are zero, one or two sites. Let $H$ be a graph on the sites, each edge of which lies above an edge of $\Lambda$, and let $\Omega\ge n^{-C}$ be a weight on the edges of $H$, where $C\ge0$. Let $s_0,\rho_0\ge1$ be integers. Suppose that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item for \emph{every} $x\in\Lambda$, whether or not there is a site above it, there is a nonempty set $A_x$ of sites above neighbors of $x$. Every site above $x$ is adjacent in $H$ to every member of $A_x$. Any two members of $A_x$ are joined in $H$ by a path with at most $s_0$ edges that stays above vertices at distance at most $\rho_0$ from $x$;
\item for every \emph{good} pair $\{x,x^i\}$, some edge of $H$ joins a member of $A_x$ to a member of $A_{x^i}$;
\item for every direction $i$ of $\Lambda$, at least $n^{-C}|\Lambda|$ edges of direction $i$ lie below an edge of $H$.
\end{enumerate}
Then, for $n\ge n(s_0,\rho_0)$ and every function $g$ on the sites, with unweighted mean $\bar g$,
\begin{equation}\label{eq:relay}
  \sum_s(g_s-\bar g)^2\le n^{C'}\En_\Omega(g),\qquad C'=2C+\rho_0+5 .
\end{equation}
\end{lemma}

The proof is in Appendix~\ref{app:relay}. In all applications some vertices are \emph{protected}, each carries a preferred site, and $A_x$ consists of the preferred sites above protected vertices of $\Nb_{\Dt}(x)$. Then (i) follows from the lists (L1) and (L3) of Definition~\ref{def:lists}: the first gives $A_x\ne\emptyset$, and the second joins $a,b\in A_x$ by the path $a,a^j,x^j,b^j,b$, even if $x$ itself is unavailable. We can thus take $s_0=4$, $\rho_0=2$, and
\begin{equation}\label{eq:Cprime}
  C'=2C+7 .
\end{equation}
Condition (ii) comes from (L2), and (iii) from (L4).

\begin{remark}\label{rem:goodpairs}
In (ii) it is not sufficient to consider the edges of $\Dt$ only. Suppose that $n\ge6$ is even, and that $M$ consists, on every $4$-cycle with directions $1,2$, of its two edges of direction $1$ or of its two edges of direction $2$, according to the parity of $x_3+\dots+x_{n/2+1}$. Then no edge of direction $1$ or $2$ is in $\Dt$. The graph formed by all edges of the other directions, by the free edges of direction $1$ with $x_2=0$ and by the free edges of direction $2$ with $x_1=0$ satisfies (i) and (iii), and it satisfies (ii) for all edges of $\Dt$. However, it has no edge between $\{x_1=x_2=1\}$ and the rest of the cube. What is missing are the good pairs of directions $1$ and $2$, half of which are matching edges.
\end{remark}

\begin{lemma}[Lower bounds for the spectral gap]\label{lem:gap}
Let $\Lambda$ be a region.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $Y$ be a weight on $R_\Lambda$, with degrees $r_v$, such that $Y_e\ge n^{-B}$ for every edge $e$ of $R_\Lambda$. Then $\lambda(Y)\ge n^{-B}/(151\max_vr_v)$.
\item Let $H,\Omega$ be as in Lemma~\ref{lem:relay}, and let $Y$ be a weight on a graph containing $H$, with the same sites and with $Y\ge\Omega$ on $H$. Let $r_v$ be its degrees. Then $\lambda(Y)\ge n^{-C'}/\max_vr_v$ for $n\ge n(s_0,\rho_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For every function $f$ with unweighted mean $\bar f$ we have
\[
  \min_{a}\sum_vr_v(f_v-a)^2\le(\max_vr_v)\sum_v(f_v-\bar f)^2 .
\]
In (i) use~\eqref{eq:poincare} and $\sum_{uv\in R_\Lambda}(f_u-f_v)^2\le n^B\En_Y(f)$. In (ii) use~\eqref{eq:relay} and $\En_\Omega(f)\le\En_Y(f)$.
\end{proof}

\begin{corollary}\label{cor:preparedgap}
Let $n$ be large, and let a linear forest satisfy \textup{(P1)--(P3)} of Definition~\ref{def:prepared} with exponents $a,B$. Then the weight in \textup{(P1)} has spectral gap at least $n^{-2\max(B,3)-7}$ in every region.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:relay} with the ends as sites, the available links as $H$, their weight as $\Omega$, and the preferred ends at the vertices of the sets $A_x$. Condition (i) follows from (P2) and the second item of (P3), with $s_0=4$ and $\rho_0=2$. Conditions (ii) and (iii) are the first and the third item of (P3). Hence Lemma~\ref{lem:relay} applies with $C=\max(B,3)$. All degrees are one, and Lemma~\ref{lem:gap}(ii) with~\eqref{eq:Cprime} gives the claim.
\end{proof}

A lower bound $n^{-B}$ on the values of a weight, which we call a \emph{floor}, thus gives a polynomial lower bound on the gap as soon as the degrees are polynomially bounded.

\subsection{Avoiding many events at once}\label{subsec:tests}
We will have to avoid exponentially many unwanted events simultaneously. Most of them are local, and then the Lov\'asz local lemma applies. A few involve the whole cube, but these are extremely unlikely. We fix once and for all a definition that covers both kinds. An event that we want to avoid is called a \emph{test}, and it is \emph{passed} if it does not occur.

\begin{definition}[Admissible family of tests]\label{def:tests}
Let $(X_i)_{i\in I}$ be a finite family of independent random variables with finite ranges. Let $(A_t)$ be a finite family of tests, where $A_t$ depends only on the variables $X_i$ with $i\in I_t$. The family is \emph{admissible with exponent} $C\ge1$ if each of its tests is local or global in the following sense.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A \emph{local} test satisfies $|I_t|\le n^C$ and $\Prob(A_t)\le\exp(-(\log n)^2)$. Every $i\in I$ belongs to $I_t$ for at most $n^C$ local tests $t$.
\item There are at most $n^C$ \emph{global} tests. A global test $t$ has a scale $M_t\ge2^{n/1000}n^{-C}$ such that $|I_t|\le M_tn^C$ and $\Prob(A_t)\le\exp(-M_tn^{-C})$.
\end{enumerate}
\end{definition}

\begin{lemma}[All tests are passed]\label{lem:tests}
For every $C\ge1$ there is an $n(C)$ such that, for $n\ge n(C)$ and every admissible family with exponent $C$, some state of the variables passes all tests. Moreover, for $n\ge2$ the union of two admissible families with exponent $C$ on the same variables is admissible with exponent $C+1$.
\end{lemma}

\begin{proof}
We use a form of the local lemma that also controls conditional probabilities, Lemma~\ref{lem:lll}. Let $\pi=\exp(-(\log n)^2)$. For $n$ large, $8n^{3C}\pi\le1$. A local test shares a variable with at most $n^{2C}$ local tests. We assign the parameter $2\pi$ to every local test. This is permitted, since
\[
  2\pi(1-2\pi)^{n^{2C}}\ge2\pi(1-2\pi n^{2C})\ge\pi .
\]
Therefore the event $\cG$ that all local tests are passed has positive probability. A global test $t$ shares a variable with at most $M_tn^{2C}$ local tests, and $(1-2\pi)^{-1}\le e^{4\pi}$. By~\eqref{eq:lllcond},
\[
  \Prob(A_t\mid\cG)\le\exp\bigl(-M_tn^{-C}+4\pi M_tn^{2C}\bigr)\le\exp(-M_tn^{-C}/2).
\]
The sum over the global tests is at most $n^C\exp(-2^{n/1000}n^{-2C}/2)<1$ for $n$ large. The last assertion follows from $2n^C\le n^{C+1}$.
\end{proof}

From now on, \emph{local test} and \emph{global test} refer to this definition, with some fixed exponent. We also say that an \emph{inequality} is a local or global test, if the event that it fails is one. The variables of a local test may lie far apart in the cube. Failure probabilities such as $2e^{-n^2}$ or $\exp(-n^c)$ with fixed $c>0$ are small enough for local tests. A typical global test concerns a centered sum of $M_t$ independent, polynomially bounded terms, with tolerance $M_tn^{-p}$ for a fixed $p$. The scales $M_t$ will be $N$, $|\Lambda|$ or the number $m$ of free crossing edges. This is the main reason for the lower bound $m\ge2^{n/1000}$ in case (b).

For the probabilities themselves we use two standard bounds. McDiarmid's inequality~\cite{McD89} says that a function $F$ of independent variables which changes by at most $c_i$ when the $i$th variable changes satisfies
\begin{equation}\label{eq:mcdiarmid}
  \Prob(|F-\E F|>u)\le2\exp\Bigl(-\frac{2u^2}{\sum_ic_i^2}\Bigr).
\end{equation}
For a sum of many small nonnegative terms the following variant is better. It is proved in Appendix~\ref{app:concentration}.

\begin{lemma}[Small positive terms]\label{lem:smallsums}
Let $S$ be a sum of independent random variables with values in $[0,h]$, and let $\E S\le1$. Then $\Prob(|S-\E S|>u)\le2e^{-u^2/(4h)}$ for $0<u\le1$.
\end{lemma}

\subsection{Short walks disperse}\label{subsec:walks}
A \emph{walk on the cube} is a matrix $P$ with nonnegative entries and row sums at most one, whose rows and columns are indexed by \emph{states}. Every state sits at a vertex of $Q_n$, several states may sit at the same vertex, and $P(u,w)\ne0$ only if $u$ and $w$ sit at adjacent vertices. A row sum smaller than one means that mass may be lost.

Suppose that no neighbor is chosen with probability more than $c_0n^{-a}$. After $j$ steps, how likely is it to be at a given state? The walk may return to the vicinity of its starting point, but each step back uses one of few neighbors. This gives a bound as small as we like, after a number of steps that depends only on $a$ and on the required exponent. For $a,p>0$ let
\begin{equation}\label{eq:jap}
  j(a,p)=\Bigl\lfloor\frac{2(p+1)}a\Bigr\rfloor+1 .
\end{equation}

\begin{lemma}[Dispersion]\label{lem:dispersion}
Let $a,p>0$, $c_0\ge1$ and $j=j(a,p)$. Let $P$ be a walk on the cube such that, from every state, the probability of moving to the set of all states at a given neighboring vertex is at most $c_0n^{-a}$. If $n\ge(8jc_0)^{j/2}$, then all entries of $P^{j'}$ are at most $n^{-p}$, for all $j'\ge j$.
\end{lemma}

\begin{proof}
Fix a target state $w$, let $d(u)$ be the distance from $u$ to $w$ in the cube, and let $s=(jc_0n^{-a})^{1/2}$. The assumption on $n$ implies $s\le1$, because $aj/2>1$. We claim that for $0\le i\le j$
\[
  P^i(u,w)\le2^i\,s^{\,i+d(u)} .
\]
This holds for $i=0$; suppose that it holds for some $i<j$. The probability $P^{i+1}(u,w)$ is zero if $d(u)>i+1$, and we may assume $d(u)\le i+1\le j$. The first step changes the distance to $w$ by one. Only $d(u)$ neighbors are closer to $w$, so the distance decreases with probability at most $d(u)c_0n^{-a}\le s^2$. Hence
\[
  P^{i+1}(u,w)\le s^2\cdot2^is^{\,i+d(u)-1}+2^is^{\,i+d(u)+1}=2^{i+1}s^{\,(i+1)+d(u)} .
\]
This proves the claim. For $i=j$ it gives $P^j(u,w)\le2^js^j=(4jc_0)^{j/2}n^{-aj/2}\le n\cdot n^{-(p+1)}=n^{-p}$. Further steps cannot increase the largest entry.
\end{proof}

The condition of the lemma is satisfied by the walk $P_{vu}=Y_{vu}/r_v$ of a weight $Y$ on free edges with $\eta(Y)\le n^{-a}$ and bounded degrees, since $Y_{vu}/r_v\le n^{-a}r_u$. No spectral gap is needed.

Dispersion turns local errors into tiny averages. In the next lemma, think of $\xi_v$ as the error at $v$ and of $K_v$ as the probability of reaching $v$ from a given state in $j$ steps.

\begin{lemma}[Averages of local errors]\label{lem:average}
Let $C,p>0$ and $n\ge2$, and put $K_0=n^C$. Let $(\xi_v)$ be a finite family of random variables with $|\xi_v|\le K_0$, each a function of at most $K_0$ variables from a family of independent random variables. Each of these variables enters at most $K_0$ of the $\xi_v$, and $\E\xi_v=0$ for all but at most $K_0$ indices $v$. Let $K_v$ be real numbers with $\sum_v|K_v|\le K_0$ and $\max_v|K_v|\le n^{-5C-2p-5}$. Then
\[
  \Prob\Bigl(\Bigl|\sum_vK_v\xi_v\Bigr|>n^{-p}\Bigr)\le2e^{-n^2} .
\]
\end{lemma}

\begin{proof}
The mean of $\sum K_v\xi_v$ has absolute value at most $K_0^2\max|K_v|\le\frac12n^{-p}$. Changing one variable changes the sum by at most $2K_0$ times the sum of the $|K_v|$ concerned. These oscillations add up to at most $2K_0^3$, and each of them is at most $2K_0^2\max|K_v|$, so that the sum of their squares is at most $4K_0^5\max|K_v|\le4n^{-2p-5}$. Now apply~\eqref{eq:mcdiarmid} with $u=\frac12n^{-p}$, where the exponent is at least $n^5/8\ge n^2$.
\end{proof}

We often apply this lemma after conditioning on other variables. This is allowed as long as the hypotheses hold for the variables that remain independent.

\subsection{Correcting the degrees}\label{subsec:correcting}
Suppose that a weight $Y$ on a bipartite graph has degrees $r$, and that we want degrees $r+z$, where $z$ is small and has balance zero. We look for a signed correction $\Delta$ with $\deg_\Delta=z$ that changes every edge weight by a small \emph{relative} amount. The walk of $Y$ tells us how: we send the error along the walk for $j$ steps. What remains then is an average over many vertices. A second, much longer walk removes this remainder, at a price that involves the spectral gap.

\begin{lemma}[Correction by diffusion]\label{lem:diffusion}
Let $n\ge1$, $B\ge0$ and $C_2\ge1$. Let $Y$ be a weight on a finite bipartite graph, with signs $\sigma_v=\pm1$ on its two classes, degrees $r_v>0$ and walk $P$, such that
\[
  \lambda(Y)\ge n^{-B}\qquad\text{and}\qquad\sum_vr_v\le e^{C_2n}\min_vr_v .
\]
Let $z$ be a function on the vertices with $\sum_v\sigma_vz_v=0$, and put $f_v=\sigma_vz_v/r_v$. For every integer $j\ge0$ there is a signed weight $\Delta$ on the support of $Y$ with $\deg_\Delta=z$ and
\begin{equation}\label{eq:diffusion}
  |\Delta_e|\le C\,Y_e\bigl(j\norm f_\infty+n^{B+1}\norm{P^jf}_\infty\bigr)\quad\text{for all edges }e,\qquad C=2(C_2+3).
\end{equation}
\end{lemma}

\begin{proof}
If there is at most one vertex, then $z=0$ and $\Delta=0$. Otherwise note that $\sum_vr_vf_v=0$; we call such functions centered. Let $D=(I+P)/2$. On centered functions, the spectrum of $D$ lies in $[0,1-\frac12n^{-B}]$. Put $s=\lceil(C_2+2)n^{B+1}\rceil$. For centered $h$ we get
\[
  \norm{D^sh}_\infty\le\Bigl(\frac{\sum_vr_v}{\min_vr_v}\Bigr)^{1/2}\bigl(1-\tfrac12n^{-B}\bigr)^s\norm h_\infty\le e^{C_2n/2-(C_2+2)n/2}\norm h_\infty\le\tfrac12\norm h_\infty .
\]
Therefore the function
\[
  g=\sum_{i=0}^{j-1}P^if+\tfrac12\sum_{l\ge0}D^lP^jf
\]
is well defined. Since $\frac12(I-P)=I-D$, it satisfies $(I-P)g=f$. Summing the second series in blocks of $s$ terms gives $\norm g_\infty\le j\norm f_\infty+s\norm{P^jf}_\infty$, and $s\le(C_2+3)n^{B+1}$.

Put $\Delta_{uv}=\sigma_uY_{uv}(g_u-g_v)$. This expression does not change if we exchange $u$ and $v$. Its sum over $v$ is $\sigma_ur_u(g-Pg)_u=\sigma_ur_uf_u=z_u$. Finally $|\Delta_{uv}|\le2\norm g_\infty Y_{uv}$.
\end{proof}

In our applications there are at most $2^nn^{O(1)}$ vertices, and the degrees and their inverses are polynomially bounded. We may then take $C_2=1$ for $n$ large, so $C$ is an absolute constant.

\emph{Two regions.} In case (b) we apply Lemma~\ref{lem:diffusion} in each region separately, because the few crossing edges give no useful gap for the whole cube. This requires that $z$ has balance zero in each region. The following simple step achieves this.
\begin{lemma}[Moving the balance]\label{lem:balance}
Let $Y$ be a weight on free edges, in case \textup{(b)}, whose crossing edges have total weight $y_\times>0$. Let $z$ be a function on $V$ with $\bal_V(z)=0$ and put $\beta=\bal_{V_0}(z)$. For a crossing edge $uv$ with $u\in V_0$ let
\begin{equation}\label{eq:balance}
  \Delta_{uv}=\sigma_uY_{uv}\,\beta/y_\times ,
\end{equation}
and let $\Delta=0$ on horizontal edges. Then $z-\deg_\Delta$ has balance zero in $V_0$ and in $V_1$, and $|\Delta_e|\le(|\beta|/y_\times)Y_e$.
\end{lemma}

\begin{proof}
The balance of $\deg_\Delta$ on $V_0$ is $\sum_{uv}\sigma_u^2Y_{uv}\beta/y_\times=\beta$. On $V_1$ it is $-\beta$, because the ends of an edge have opposite signs.
\end{proof}

Typically $y_\times\ge mn^{-C}$ and $|\beta|\le mn^{-p}$, where $p$ can be chosen as large as we like. Then this step changes all weights by a tiny relative amount. The lemma also holds, with the same proof, if vertices are replaced by several copies.

\subsection{The general theorem}\label{subsec:choice}
In our applications several multipliers depend on the same random choice, for instance all multipliers in one short path. We also need several copies of a vertex, two regions, and a way to include further tests. If two adjacent vertices depend on the same variable, then $Y_{uv}\ell_u\ell_v$ no longer has mean $Y_{uv}$, and we have to divide by the number $c_{uv}=\E(\ell_u\ell_v)$. For instance, if two multipliers are always equal, with values $0$ and $2$ equally likely, then the mean of their product is $2$.

Fix constants $a,A,B>0$ and $C\ge1$. The setting is a finite bipartite graph with maximum degree at most $n^C$. Each vertex of this graph sits at a vertex of $Q_n$ of the same parity, with at most $n^C$ vertices at the same place, and every edge follows an edge of the cube. We are in case (a) or (b), with its regions. Consider the following hypotheses.
\begin{enumerate}[label=\textup{(C\arabic*)},leftmargin=3em]
\item \emph{The initial weight.} The weight $Y$ has degrees $r_v\ge n^{-A}$ and ratio $\eta(Y)\le n^{-a}$.
\item \emph{The random choices.} There are independent variables $X_i$ with finite ranges, all values having positive probability. Every vertex $v$ has one \emph{own} variable $i(v)$ and a multiplier $\ell_v=\ell_v(X_{i(v)})\ge0$ with mean one. We write $D_v=r_v\ell_v$. In every state, $D_v$ is zero or at least $n^{-A}$; the sum of $D_v$ over the vertices at one place is at most $C$; the sum of $D_v$ over the vertices with the same own variable is at most $C(1+\log n)^C$. At most $n^C$ vertices have the same own variable.
\item \emph{Correlations.} For every edge $uv$ with $Y_{uv}>0$ the number $c_{uv}=\E(\ell_u\ell_v)$ is at least one. For all other pairs put $c_{uv}=1$. Note that $c_{uv}=1$ unless $u$ and $v$ have the same own variable.
\item \emph{Balance.} In every state $\sum_v\sigma_vD_v=0$.
\item \emph{Tests and gap.} An admissible family of tests with exponent $C$ on the variables $X_i$ is given; it may be empty. Let
\begin{equation}\label{eq:Z}
  Z_{uv}=\frac{Y_{uv}\ell_u\ell_v}{c_{uv}} .
\end{equation}
Call a state \emph{good} if it passes all tests of the family and if
\begin{equation}\label{eq:good}
  \deg_Z(v)\le2D_v\qquad\text{for all }v.
\end{equation}
In every good state and in every region, the horizontal part of $Z$, restricted to the vertices with $D_v>0$, has spectral gap at least $n^{-B}$.
\item \emph{Two regions.} In case (b), one of the following holds. Either the graph has no crossing edges, and in every state $D$ has balance zero on every region. Or there are at most $mn^C$ crossing edges, their total weight in $Z$ is at least $mn^{-C}$ in every good state, and the balance $\sum_{v\in V_0}\sigma_v(D_v-r_v)$ depends on at most $mn^C$ of the variables.
\end{enumerate}
The bounds on sums in (C2) hold for the initial degrees $r_v$ as well, by taking means. The proof below ensures~\eqref{eq:good} by itself, so~\eqref{eq:good} may be used when (C5) and (C6) are verified. The division by $c_{uv}$ in~\eqref{eq:Z} keeps the mean of $Z_{uv}$ equal to $Y_{uv}$.

\begin{theorem}[Choosing degrees and correcting them]\label{thm:choice}
There are constants $K$ and $n_1$, depending only on $a,A,B,C$, such that for $n\ge n_1$ and all data satisfying \textup{(C1)--(C6)} there are a good state and a weight $W$ with
\begin{equation}\label{eq:choice}
  \deg_W=D\qquad\text{and}\qquad|W_{uv}-Z_{uv}|\le Kn^{-a/4}Z_{uv}\quad\text{for all edges }uv .
\end{equation}
In particular, since $c_{uv}\ge1$, on all edges with $W_{uv}>0$ we have
\begin{equation}\label{eq:choiceratio}
  \frac{W_{uv}}{D_uD_v}\le(1+Kn^{-a/4})\,\frac{Y_{uv}}{r_ur_v} .
\end{equation}
A fixed number of weights, on different graphs, can be treated simultaneously with the same variables; the constants then depend on this number as well.
\end{theorem}

\begin{proof}[Proof of Proposition~\ref{prop:model}, given Theorem~\ref{thm:choice}]
Take the graph $R$, one variable for every pair, and a constant variable for every vertex that belongs to no pair. The hypotheses hold with $B+2A+1$ in place of $B$ and with $2C$ in place of $C$. Indeed (C1) and (C2) are contained in the assumptions, since $r_v=\E D_v\in[n^{-A},C]$. The ends of a free edge do not form a pair, so $c_{uv}=1$, as required in (C3). The two vertices of a pair have opposite signs and change by the same amount, which gives (C4). For (C5), no further tests are needed. We have $Z_{uv}\ge C^{-2}n^{-B-2A}$ on all free edges, and in a good state the degrees of $Z$ are at most $2C$. Lemma~\ref{lem:gap}(i) therefore gives the required gap for $n$ large. Condition (C6) is void in case (a), and the assertion is~\eqref{eq:choiceratio}.
\end{proof}

The theorem will be used four times (Table~\ref{tab:uses}), and these applications explain the form of the hypotheses. Correlated multipliers at adjacent vertices, and hence the numbers $c_{uv}$, occur in Sections~\ref{sec:grid}, \ref{sec:crossing} and~\ref{sec:levels}. Many degrees that depend on one variable occur in Section~\ref{sec:paths}. The two alternatives in (C6) are both needed.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}L{3.6cm}L{4.5cm}L{5.9cm}@{}}
\toprule
Where & One variable for each & Weight, and alternative in (C6)\\
\midrule
\S\ref{sec:grid}, doubling the grid width & path along which the forest is rounded & the reserve on $R$; second alternative, at most $m$ variables matter for the balance\\
\S\ref{sec:paths}, deciding inside blocks & block & the reserve between different blocks; second alternative, at most $m$ blocks matter\\
\S\ref{sec:crossing}, last step & group of crossing edges & the reserve inside the two regions; first alternative\\
\S\ref{sec:levels}, choice of the levels & group of paths & the links in a sector, which lies in one region; first alternative\\
\bottomrule
\end{tabular}
\par\medskip
\caption{The four applications of Theorem~\ref{thm:choice}.}
\label{tab:uses}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:choice}]
We fix a precision $n^{-p}$, where $p$ depends only on $a,A,B,C$ and is chosen at the end. The constants are chosen in the order $p$, then an exponent $p'$, then a number of steps $t$, then the threshold $n_1$. The exponents called $C_1$ and $C_4$ below do not depend on $p$, $p'$ or $t$. The proof has four steps.

\step{Step 1: two colors}
Give every variable a color, $0$ or $1$, with probability $\frac12$ each, independently of everything else. We write $u\in g$ if the own variable of $u$ has color $g$. For $g\in\{0,1\}$ let
\[
  \mathrm{av}_v^g=\sum_{\substack{u\notin g,\ i(u)\ne i(v)\\vu\text{ horizontal}}}Y_{vu}\ell_u .
\]
This is the weight, up to the factor $\ell_v$, that is available at $v$ for a walk avoiding color $g$. We require that, for all $v$ and $g$,
\begin{equation}\label{eq:pretests}
  \mathrm{av}_v^g\ge\tfrac14r_v,\qquad\Bigl|\sum_{u\in g}Y_{vu}\bigl(1-\ell_u/c_{vu}\bigr)\Bigr|\le2n^{-a/4}r_v .
\end{equation}
These are local tests. To see this, fix a variable $i$. Since $Y_{vu}\le n^{-a}r_vr_u$,
\begin{equation}\label{eq:onevariable}
  \sum_{u:\,i(u)=i}Y_{vu}(1+\ell_u)\le n^{-a}r_v\sum_{u:\,i(u)=i}(r_u+D_u)=O\bigl(n^{-a}(1+\log n)^C\bigr)r_v .
\end{equation}
In the same way, crossing edges carry only $O(n^{-a})r_v$ at $v$, as all their other ends sit at one place. Hence $\E \mathrm{av}_v^g=(\frac12-o(1))r_v$. If we group the terms of $\mathrm{av}_v^g/r_v$ by variables, they are independent, nonnegative and, by~\eqref{eq:onevariable}, at most $O(n^{-a}(1+\log n)^C)$. Lemma~\ref{lem:smallsums} then gives the first bound in~\eqref{eq:pretests}. For the second, fix the colors. The terms with $i(u)=i(v)$ are negligible by~\eqref{eq:onevariable}, and in the other terms $c_{vu}=1$, and we have to bound the deviation of $\sum Y_{vu}\ell_u/r_v$ from its mean. Lemma~\ref{lem:smallsums} with $u=n^{-a/4}$ gives a failure probability of at most $2\exp(-n^{a/3})$ for $n$ large.

\step{Step 2: moving the errors}
Let
\[
  e_v^g=\sigma_v\ell_v\sum_{u\in g}Y_{vu}\bigl(1-\ell_u/c_{vu}\bigr)
\]
be the signed error at $v$ caused by color $g$. Then $e_v^0+e_v^1=\sigma_v(D_v-\deg_Z(v))$, and $|e_v^g|\le2n^{-a/4}D_v$ by~\eqref{eq:pretests}. In particular $\deg_Z(v)\le(1+4n^{-a/4})D_v\le2D_v$, which is~\eqref{eq:good}. We move $e^g$ with the matrix
\begin{equation}\label{eq:T}
  T_{vu}=\frac{Y_{vu}\ell_u}{\max(\mathrm{av}_v^g,\frac14r_v)}\quad\text{if }u\notin g,\ i(u)\ne i(v),\ vu\text{ horizontal},\qquad T_{vu}=0\text{ otherwise}.
\end{equation}
Its row sums are at most one, and equal to one if~\eqref{eq:pretests} holds. The maximum in the denominator makes $T$ well defined before we know whether the tests are passed. \emph{Given the colors, $T$ depends only on the variables of the other color.}

Assume~\eqref{eq:pretests}. On the edges used by $T$ we have $c_{uv}=1$, so
\[
  D_vT_{vu}\le4Z_{vu},\qquad\sum_vD_vT_{vu}\le4\deg_Z(u)\le8D_u .
\]
View $e=e^g$ as a row vector. In step $i$, send $(eT^i)_vT_{vu}$ from $v$ to $u$. By induction, $|(eT^i)_v|\le2\cdot8^in^{-a/4}D_v$. Hence the net flow $\Phi^g$ of the first $t$ steps satisfies $|\Phi^g_{vu}|=O_t(n^{-a/4})Z_{vu}$. It is antisymmetric, it uses horizontal edges only, and its net outflow at $v$ is $(e-eT^t)_v$.

\step{Step 3: what remains is tiny}
We claim that the inequalities
\begin{equation}\label{eq:remainder}
  |(e^gT^t)_z|\le\tfrac12n^{-p}\qquad\text{for all }z\text{ and }g
\end{equation}
are local tests, if $t$ is large enough. Fix $z$ and $g$, and condition on the colors and on all variables of the color other than $g$. Then the numbers $K_v=(T^t)_{vz}$ are fixed.

First, they are small: for any fixed $p'$ and for $t$ large in terms of $a$ and $p'$,
\begin{equation}\label{eq:kernel}
  \max_vK_v\le n^{-p'},\qquad\sum_vK_v\le n^{C_1},
\end{equation}
where $C_1$ does not depend on $t$. Indeed $T_{vu}\le4n^{-a}D_u$, and the sum over all $u$ at one place is $O(n^{-a})$, so Lemma~\ref{lem:dispersion} gives the first bound. For the second, note that after its first step the walk stays in the set of vertices $u\notin g$ with $\ell_u>0$. On this set, $T$ is reversible with respect to the measure $\ell_u\max(\mathrm{av}_u^g,\frac14r_u)$. The ratios of this measure are polynomially bounded, uniformly in the conditioning. Reversing the last $t-1$ steps therefore bounds their column sums polynomially, independently of $t$. The first step contributes at most the maximum degree.

Second, the errors $e_v^g$ still have mean zero under this conditioning. Consider a term $\ell_v(1-\ell_u/c_{vu})$ with $u\in g$. If $v$ has another own variable than $u$, then $c_{vu}=1$, and averaging over the variable of $u$ gives zero. If $u$ and $v$ have the same own variable, the mean is $\E\ell_v-\E(\ell_u\ell_v)/c_{vu}=0$. This is the reason for the denominator $c_{vu}$.

Finally, the $e_v^g$ are polynomially bounded, each depends on polynomially many variables, and each variable enters polynomially many of them, all this independently of $t$. Hence Lemma~\ref{lem:average} applies once $p'$ is large in terms of $p$ and $C_1$. It bounds the failure probability of~\eqref{eq:remainder} by $2e^{-n^2}$, conditionally and hence also without conditioning. A test depends only on variables within distance $t+2$ in the graph, and every variable enters polynomially many tests. This proves the claim.

\step{Step 4: the final correction}
If there are no crossing edges, then all balances below vanish on every region, and the statements about them are void. Otherwise, in case (b), we also require
\begin{equation}\label{eq:balancetests}
  |\bal_{V_0}(D-r)|\le mn^{-p},\qquad|\bal_{V_0}(\deg_Z-r)|\le mn^{-p}.
\end{equation}
These are global tests of scale $m$. Indeed, the first balance is centered and depends on at most $mn^C$ variables, by (C6). Only the at most $mn^C$ crossing edges contribute to the second one, and it is centered because $\E Z_{uv}=Y_{uv}$. All oscillations are polynomially bounded, so~\eqref{eq:mcdiarmid} applies.

The tests~\eqref{eq:pretests}, \eqref{eq:remainder}, \eqref{eq:balancetests} and those of (C5) together form an admissible family, on the variables $X_i$ and the colors. By Lemma~\ref{lem:tests} some state passes all of them. As we saw in Step~2, it is a good state.

Let $\Phi=\Phi^0+\Phi^1$ and $\widetilde W_{vu}=Z_{vu}+\sigma_v\Phi_{vu}$. This is symmetric in $u$ and $v$, because both $\Phi$ and the sign change when we exchange them. Moreover $|\widetilde W_{uv}-Z_{uv}|=O(n^{-a/4})Z_{uv}$, and the degree of $\widetilde W$ at $v$ is $D_v-\sigma_v(e^0T^t+e^1T^t)_v$. The defect $D-\deg_{\widetilde W}$ is therefore at most $n^{-p}$ in absolute value. It vanishes where $D_v=0$. Its balance on $V$ is zero, and in case (b) its balance on $V_0$ is at most $2mn^{-p}$ by~\eqref{eq:balancetests}, since $\Phi$ is horizontal.

It remains to remove this defect. If the graph has crossing edges, we first apply Lemma~\ref{lem:balance} to $Z$. This changes the crossing weights by a relative amount of at most $2mn^{-p}/(mn^{-C})=2n^{C-p}$, and the defect increases by at most a polynomial factor. If the graph has no crossing edges, then the balance of $D$ on every region is zero by (C6), and so is that of $\deg_{\widetilde W}$, since all edges are horizontal. In all cases the defect now has balance zero in every region. On the vertices with $D_v>0$, the horizontal degree of $Z$ is at least $\ell_v\mathrm{av}_v^g\ge\frac14D_v$, by~\eqref{eq:pretests}. We apply Lemma~\ref{lem:diffusion} with $j=0$ to the horizontal part of $Z$ in every region; its gap is bounded by (C5). Altogether the two corrections change each weight by at most $n^{C_4-p}Z_{uv}$, where $C_4$ depends only on $a,A,B,C$. We choose $p=C_4+a$. Adding the corrections to $\widetilde W$ gives the weight $W$ in~\eqref{eq:choice}.
\end{proof}

\begin{remark}\label{rem:precision}
The proof shows what precision is sufficient: if the last two corrections cost at most $n^{C_4-p}$, any $p\ge C_4+a$ works. Appendix~\ref{app:constants} gives explicit values for each application.
\end{remark}

\part*{Part I. From the matching to disjoint paths}
\section{A spread reserve}\label{sec:reserve}

We call a weight on $R$ \emph{exact} if its degree at every vertex $v$ is the demand $b_v$. In this section we construct an exact weight that contains a well-spread part. This part is the first version of the reserve.

\begin{theorem}[Reserve]\label{thm:reserve}
Let $c_0=10^{-4}/6$ and $C_0=2\cdot10^9$. For every $n\ge3$ and every real $\rho$ with $n^{-1/3}\le\rho\le\frac12$ there are weights $0\le\Yres\le\Yfull$ on $R$ such that $\deg_{\Yfull}=b$ and, with $s_v=\deg_{\Yres}(v)$,
\begin{equation}\label{eq:reserve}
  s_v\ge c_0\rho^2\quad(v\in V),\qquad \Yres_{uv}\le C_0\,\rho\,s_us_v\quad(uv\in R).
\end{equation}
\end{theorem}

\emph{Why this is not immediate.} It is tempting to take a small multiple of the weight $1/n$ on every free edge and to complete it to an exact weight. This may be impossible. Let $I\subseteq V$ be independent in $R$. Every exact weight has total weight $\frac12b(V)$, where we write $b(I)=\sum_{v\in I}b_v$, and the edges at $I$ carry exactly $b(I)$. Consequently the edges that avoid $I$ carry
\begin{equation}\label{eq:slack}
   \gamma(I):=\tfrac12b(V)-b(I)
\end{equation}
together. We call $\gamma(I)$ the \emph{slack} of $I$. It is nonnegative, since an exact weight exists, as we will see. If it is zero, no edge outside $I$ may receive any weight, however small. There may be many such sets, and we do not know them.

\emph{The idea.} There is one explicit exact weight, obtained by translating the matching in all directions. We split it into a small background and a main part. Where the main part is spread out, we use it as reserve. It may also be concentrated on few edges. We show that this happens only where there is slack: for every independent set $I$, the total concentration on edges between $I$ and its complement is at most a constant times $\gamma(I)$. The proof compares the ranks of three signed submatrices of the cube. Where the main part is concentrated there is therefore some slack, and a flow argument places a different reserve there.

\subsection{Translating the matching}\label{subsec:translates}
We will use the normalization
\[
   A_n=\frac{n(n-1)}{n-2}
\]
in this and in the next section. For each direction $i$, translate all matching edges \emph{not} of direction $i$ by flipping bit $i$, and keep the translates that are free edges. They are pairwise disjoint, so they form a matching $M_i\subseteq R$. Let $V(M_i)$ be the set of its ends.

On $V(M_i)$ consider the graph of all free edges that are not of direction $i$. We call these edges \emph{allowed for $i$}. The matching $M_i$ is a perfect matching of this graph. We replace it by a fractional perfect matching that is as symmetric as possible. The following form of matrix scaling, close to a theorem of Sinkhorn and Knopp~\cite{SK67}, provides it.

\begin{lemma}[Scaling]\label{lem:scaling}
Let $H$ be a finite graph with a perfect matching. There are a weight $p$ on $H$ with all degrees equal to one and functions $g^{1},g^{2},\dots$ on the vertices such that
\begin{equation}\label{eq:scaling}
   p_{uv}=\lim_{\nu\to\infty}\exp(g^\nu_u+g^\nu_v)\qquad\text{for every edge }uv\text{ of }H .
\end{equation}
\end{lemma}

\begin{proof}
For $\eps>0$ minimize, over real functions $g$ on the vertices,
\[
  \Phi_\eps(g)=\sum_{uv\in H}\exp(g_u+g_v)-\sum_ug_u+\eps\sum_ug_u^2 .
\]
The first two sums together are nonnegative: along the perfect matching, $\sum_ug_u$ is a sum of terms $g_u+g_v$, and $e^x-x\ge1$. Because of the last sum, the minimum exists. It is at most $\Phi_\eps(0)$, the number of edges, and hence the minimizer $g$ satisfies $\sum_ug_u^2=O(1/\eps)$ for fixed $H$. Setting the derivative to zero shows that $\sum_v\exp(g_u+g_v)=1-2\eps g_u$, which tends to $1$ as $\eps\to0$. The numbers $\exp(g_u+g_v)$ are bounded, so they converge along a sequence $\eps_\nu\to0$.
\end{proof}

Let $\mathsf p^i$ be the weight obtained from Lemma~\ref{lem:scaling} for the graph of edges allowed for $i$. We extend it by zero to all other edges, and put $\mathsf p^i=0$ if $V(M_i)=\emptyset$. We now combine these weights with a small background. For a free edge $e$, let $\mathrm{un}_e$ be the number of its ends in $U$. Let $\mathrm{sq}_e=1$ if both ends of $e$ are covered and their matching edges are the two sides of a square adjacent to $e$, that is, if $e=vv^i$ and $M(v^i)=M(v)^i$. Otherwise let $\mathrm{sq}_e=0$. Define
\begin{equation}\label{eq:reference}
  \Ybg_e=\frac1{A_n}\Bigl(\mathrm{un}_e+\mathrm{sq}_e+\frac2{n-2}\Bigr),\qquad \Ytr_e=\frac1{A_n}\#\{i:e\in M_i\},\qquad \Ysc_e=\frac1{A_n}\sum_i\mathsf p^i_e .
\end{equation}

\begin{lemma}\label{lem:reference}
For $n\ge3$, the weights $\Ybg+\Ytr$ and $\Ybg+\Ysc$ are exact.
\end{lemma}

\begin{proof}
The weights $M_i$ (as indicator) and $\mathsf p^i$ have the same degrees, namely one on $V(M_i)$ and zero elsewhere. It therefore suffices to consider $\Ybg+\Ytr$.

Let $v$ be covered. For each of the $n-1$ directions $i$ other than that of $vM(v)$, exactly one of the following holds.
\begin{itemize}[leftmargin=2em]
\item The translate $v^iM(v)^i$ belongs to $M$. Then $\mathrm{sq}_e=1$ for $e=vv^i$.
\item The vertex $v^i$ is uncovered. Then $\mathrm{un}_e=1$ for $e=vv^i$.
\item The vertex $v^i$ is matched to a vertex other than $M(v)^i$. Its matching edge is not of direction $i$, since $v$ is matched in another direction. The translate of this matching edge is an edge at $v$ other than $vM(v)$, so it is free, and $M_i$ covers $v$.
\end{itemize}
Each of these directions thus contributes $1$ to $A_n\deg_{\Ybg+\Ytr}(v)$. The constant term contributes $2/(n-2)$ for each of the $n-1$ free edges at $v$. The sum is $(n-1)\bigl(1+\frac2{n-2}\bigr)=A_n$.

Let $v$ be uncovered. Then all its neighbors are covered, and for every direction $i$, the edge $vv^i$ contributes $\mathrm{un}_{vv^i}=1$, and the matching edge at $v^i$ is not of direction $i$ and has a free translate at $v$, so $M_i$ covers $v$. The sum is $2n+\frac{2n}{n-2}=2A_n$.
\end{proof}

\begin{remark}\label{rem:twofactor}
Every free edge has a covered end, whose demand is one, so that all values of the exact weight $\Ybg+\Ytr$ are at most one. Since $Q_n$ is bipartite, $\Ybg+\Ytr$ can be rounded to a weight with the same degrees and with values $0$ and $1$ (Lemma~\ref{lem:rounding} with step $1$). The edges of value $1$, together with $M$, form a union of disjoint cycles covering all vertices. An arbitrary matching can first be extended to a maximal one. In this way we recover, for $n\ge3$, the theorem of Fink~\cite{Fin19} that every matching of $Q_n$ is contained in a $2$-factor.
\end{remark}

In this section we use the weight $\Ysc$, which is as spread as possible. Section~\ref{sec:ordering} will use $\Ytr$, whose structure is explicit. The main part $\Ysc$ is our candidate for the reserve. Its degrees are at most $n/A_n\le1$, but a single edge may carry a large part of the weight $\Ysc$ at one of its ends. The next two subsections bound this effect.

\subsection{Counting along one direction}\label{subsec:columns}
Fix a set $I$ that is independent in $R$. An edge of $Q_n$ inside $I$ is thus a matching edge. Let
\[
  \Min=\{\text{edges of }M\text{ inside }I\},\qquad \Mout=\{\text{edges of }M\text{ inside }V\setminus I\},\qquad I^{\circ}=I\setminus V(\Min).
\]
The vertices of $I^{\circ}$ have no neighbor in $I$ at all. Counting ends of matching edges and using $\frac12b(V)=N-|M|$, we find
\begin{equation}\label{eq:slackcount}
  \gamma:=\gamma(I)=N-2|I|+|\Min|-|\Mout| .
\end{equation}

Fix a direction $i$, and call the pairs $\{v,v^i\}$ the \emph{$i$-pairs}. We call an $i$-pair \emph{inner} if both its vertices are in $I$, \emph{outer} if both are outside $I$, and \emph{mixed} otherwise. An inner $i$-pair is an edge of $\Min$. Let $o_i$ be the number of outer $i$-pairs, and let $a_i$ and $t_i$ be the numbers of edges of direction $i$ in $\Min$ and in $\Mout$. Then $a_i$ is also the number of inner $i$-pairs.

The regular situation is shown in the upper row of Figure~\ref{fig:columns}. There, translation in direction $i$ exchanges the edges of $\Min$ and $\Mout$ that run between mixed $i$-pairs. Moreover $\Mout$ covers all vertices on outer $i$-pairs, each of them by an edge that leads to a mixed $i$-pair or by the $i$-pair itself. The lower row shows the possible exceptions, which we count as follows.
\begin{itemize}[leftmargin=2em]
\item $\dfo$ is the number of edges of $\Mout$, not of direction $i$, with both ends on outer $i$-pairs;
\item $\dfi$ is the number of edges of $\Min$, not of direction $i$, whose translate in direction $i$ is not in $\Mout$;
\item $\dfu$ is the number of vertices on outer $i$-pairs that are not covered by $\Mout$.
\end{itemize}
Let $\dft=\dfo+\dfi+\dfu$ be the \emph{defect} of direction $i$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.92,every node/.style={font=\footnotesize}]
\begin{scope}
\node[anchor=west] at (-1.2,2.55) {\emph{Regular situation}};
\foreach \x in {0,2.6,3.8,6.4,7.6,10.2}{\draw[gray!60,densely dotted] (\x,0)--(\x,1.4);}
\foreach \x/\y in {0/0,0/1.4,2.6/1.4,3.8/1.4,7.6/1.4}{\fill[blue!18] (\x,\y) circle (6.5pt);}
\draw[mat] (0,0)--(0,1.4);
\draw[mat] (2.6,1.4)--(3.8,1.4); \draw[mat] (2.6,0)--(3.8,0);
\draw[mat] (6.4,0)--(7.6,0); \draw[mat] (6.4,1.4)--(6.1,1.9); \draw[mat] (7.6,1.4)--(7.9,1.9);
\draw[mat] (10.2,0)--(10.2,1.4);
\foreach \x in {0,2.6,3.8,6.4,7.6,10.2}{\foreach \y in {0,1.4}{\node[any] at (\x,\y) {};}}
\node at (0,-.5) {inner}; \node at (3.2,-.5) {mixed\quad mixed}; \node at (7.0,-.5) {outer\quad mixed}; \node at (10.2,-.5) {outer};
\end{scope}
\begin{scope}[yshift=-4.1cm]
\node[anchor=west] at (-1.2,2.55) {\emph{Exceptions}};
\foreach \x in {0.4,1.6,4.8,6.0,9.6}{\draw[gray!60,densely dotted] (\x,0)--(\x,1.4);}
\foreach \x/\y in {4.8/1.4,6.0/1.4}{\fill[blue!18] (\x,\y) circle (6.5pt);}
\draw[mat] (.4,1.4)--(1.6,1.4); \draw[mat] (.4,0)--(.1,-.45); \draw[mat] (1.6,0)--(1.9,-.45);
\draw[mat] (4.8,1.4)--(6.0,1.4); \draw[mat] (4.8,0)--(4.5,-.45); \draw[mat] (6.0,0)--(6.3,-.45);
\draw[mat] (9.6,1.4)--(9.9,1.9);
\foreach \x in {0.4,1.6,4.8,6.0,9.6}{\foreach \y in {0,1.4}{\node[any] at (\x,\y) {};}}
\node at (1.0,-.85) {counted by $\dfo$}; \node at (5.4,-.85) {counted by $\dfi$}; \node at (9.6,-.85) {counted by $\dfu$};
\end{scope}
\end{tikzpicture}
\caption{The $i$-pairs are drawn vertically (dotted). Vertices of $I$ have a blue background, matching edges are red. The exceptions are, from left to right: an edge of $\Mout$ between two outer $i$-pairs, an edge of $\Min$ whose translate is not in $\Mout$, and a vertex on an outer $i$-pair that is not covered by $\Mout$ (below).}
\label{fig:columns}
\end{figure}

\begin{lemma}[Slack and defects]\label{lem:defects}
For every direction $i$ we have $\gamma=t_i-a_i+\dft$. If $n\ge3$, then $\sum_i\dft\le2n\gamma$.
\end{lemma}

\begin{proof}
Consider an edge of $\Mout$ between two mixed $i$-pairs. Its translate in direction $i$ lies inside $I$, so it belongs to $\Min$. Conversely, an edge of $\Min$ not of direction $i$ with a translate in $\Mout$ yields such an edge. There are thus $|\Min|-a_i-\dfi$ edges of $\Mout$ between mixed $i$-pairs. Let $e_i$ be the number of edges of $\Mout$ between an outer and a mixed $i$-pair. Counting the edges of $\Mout$, and the vertices on outer $i$-pairs, we obtain
\[
  |\Mout|=t_i+\dfo+(|\Min|-a_i-\dfi)+e_i,\qquad2o_i=2t_i+2\dfo+e_i+\dfu .
\]
Since $N-2|I|=2(o_i-a_i)$, equation~\eqref{eq:slackcount} gives $\gamma=2o_i-2a_i+|\Min|-|\Mout|=t_i-a_i+\dft$.

Summing over $i$ yields $\sum_i\dft=n\gamma+|\Min|-|\Mout|$. The number of pairs formed by an edge of $\Min$ and a direction in which its translate is in $\Mout$ is $\sum_i(|\Min|-a_i-\dfi)=(n-1)|\Min|-\sum_i\dfi$. It is at most $(n-1)|\Mout|$. Hence $|\Min|-|\Mout|\le\frac1{n-1}\sum_i\dft$, and therefore $\sum_i\dft\le\frac{n-1}{n-2}\,n\gamma\le2n\gamma$.
\end{proof}

\subsection{Concentration costs slack}\label{subsec:trace}
Let $O_i$ be the set of vertices on those outer $i$-pairs that are free edges, so $|O_i|=2(o_i-t_i)$. We study the weight that $\mathsf p^i$ sends from $O_i\cap V(\Mout)$ to $I^{\circ}$. For $w\in I^{\circ}$ let
\[
  c_w^i=\sum_{v\in O_i\cap V(\Mout)}\mathsf p^i_{vw},\qquad \mathrm{tot}_i=\sum_{w\in I^{\circ}}c_w^i .
\]

Why should this weight be spread out if the slack is small? The idea is to compare ranks. Consider matrices with entries $\pm\sqrt{\mathsf p^i_{vw}}$. Their rows and columns have length at most one, and the sum of the squares of all entries is $\mathrm{tot}_i$. If all entries were $0$ or $\pm1$, this sum would be equal to the rank. But the cube has a signing for which it is almost \emph{twice} the rank. Then the nonzero eigenvalues of the Gram matrix must be close to $2$, although its diagonal entries are at most $1$. This is only possible if the entries are spread out.

To make this quantitative, we measure the concentration by
\[
  \mathrm{conc}_i=\sum_{\substack{v\in O_i\cap V(\Mout)\\w\in I^{\circ}}}(\mathsf p^i_{vw})^2+\sum_{w\in I^{\circ}}c_w^i(1-c_w^i).
\]
The numbers $c_w^i$ are at most one, so all terms are nonnegative. The quantity $\mathrm{conc}_i$ is large if many values of $\mathsf p^i$ are close to one, or if many $c_w^i$ are neither close to zero nor to one. The following lemma says that $\mathrm{tot}_i$ is nearly as large as possible and that $\mathrm{conc}_i$ is small.

\begin{lemma}[Deficit and concentration]\label{lem:trace}
Let $I$ be independent in $R$, with slack $\gamma$ and defects $\dft$. For every direction $i$ we have $0\le|O_i|-\mathrm{tot}_i\le4\dft$. Moreover $\sum_i\mathrm{conc}_i\le12n\gamma$.
\end{lemma}

The first part of the proof follows the weight of $\mathsf p^i$ and counts what does not arrive in $I^{\circ}$. The second part compares ranks as described above.

\begin{proof}
\step{Missing weight}
Since the degrees of $\mathsf p^i$ are at most one, $\mathrm{tot}_i\le|O_i|$. For the lower bound on $\mathrm{tot}_i$, we first determine which vertices $v\in O_i$ have degree one in $\mathsf p^i$ and are covered by $\Mout$. Discard the outer $i$-pairs that have a vertex not covered by $\Mout$. This removes at most $2\dfu$ vertices. For the other $v\in O_i$, let $u=M(v^i)$. This vertex is outside $I$, and $u\ne v$ because $vv^i$ is free. If $u^i\notin I$, then $u$ and $v^i$ both lie on outer $i$-pairs, so the edge $v^iu$ is counted by $\dfo$; this happens for at most $2\dfo$ vertices $v$. Otherwise $u^i\in I$. Then $vu^i$ is not in $M$, as the partner of $v$ is outside $I$. So $vu^i$ is a free translate of $v^iu$, and $v\in V(M_i)$. In conclusion, all but $2\dfo+2\dfu$ vertices of $O_i$ lie in $V(M_i)\cap V(\Mout)$, and there the degree of $\mathsf p^i$ is one.

Next, we bound the weight that these vertices send to other places than $I^{\circ}$. The weight of $\mathsf p^i$ inside $V\setminus I$ equals $\frac12|V(M_i)|-|V(M_i)\cap I|$, because $I$ is independent and all degrees on $V(M_i)$ are one. The same holds for $M_i$, so we may count the edges $xy$ of $M_i$ inside $V\setminus I$ instead. Such an edge is the translate of the matching edge $x^iy^i$. If $x^i,y^i\notin I$, then $x^iy^i$ is counted by $\dfo$. If $x^i,y^i\in I$, it is counted by $\dfi$, since its translate $xy$ is free. If only one of them, say $x^i$, is outside $I$, then $x^i$ lies on an outer $i$-pair and is not covered by $\Mout$, so it is counted by $\dfu$. Hence at most $\dft$ edges of $M_i$ lie outside $I$. The weight $\mathsf p^i$ inside $V\setminus I$ is therefore at most $\dft$, and it is felt at two ends.

Finally, consider the weight arriving in $V(\Min)$. A vertex $y\in V(\Min)$ lies in $V(M_i)$ only if the matching edge at $y^i$ is not of direction $i$ and has a free translate. If the edge $e\in \Min$ at $y$ has direction $i$, or if $e$ has a translate in $\Mout$, this fails. Hence $y$ belongs to one of the $\dfi$ remaining edges of $\Min$, and the weight arriving in $V(\Min)$ is at most $2\dfi$. Altogether
\[
  |O_i|-\mathrm{tot}_i\le(2\dfo+2\dfu)+2\dft+2\dfi=4\dft .
\]

\step{A signed matrix}
The $i$-pairs are the vertices of a cube of dimension $n-1$, in which two of them are adjacent if they contain adjacent vertices. Let $\mathsf G$ be the adjacency matrix of this cube with the following signs: the entry for a step in the $j$th coordinate, from a vertex $x$, has sign $(-1)^{\sum_{k<j}x_k}$. This matrix is symmetric. On every square, the product of the four signs is $-1$. Two distinct vertices have zero or two common neighbors, and in the second case the two contributions to the scalar product of the corresponding rows cancel. Hence $\mathsf G^2=(n-1)\,\mathrm{Id}$. (Such a signing also appears in Huang's proof of the sensitivity conjecture~\cite{Hua19}.)

Let $\mathcal I_0$ and $\mathcal I_1$ be the sets of mixed $i$-pairs that contain an even, respectively an odd, vertex of $I^{\circ}$. Write $\mathsf G[\mathrm{out},\cdot\,]$ for the submatrix with rows indexed by outer $i$-pairs. We claim that the three matrices
\[
  \mathsf G[\mathrm{out},\mathrm{inn}],\qquad\mathsf G[\mathrm{out},\mathcal I_0],\qquad\mathsf G[\mathrm{out},\mathcal I_1]
\]
have pairwise orthogonal column spaces, where $\mathrm{inn}$ is the set of inner $i$-pairs. First, all neighbors of an inner $i$-pair are outer. Otherwise a vertex of the inner $i$-pair would have a second neighbor in $I$, while its only neighbor in $I$ is its partner. Passing to the outer rows therefore does not change scalar products with the column of an inner $i$-pair. In particular, the first matrix has orthogonal nonzero columns and rank $a_i$. Second, consider an $i$-pair in $\mathcal I_0$ and one in $\mathcal I_1$ that have a common neighbor $\{y,y^i\}$. They are at distance two, and their vertices $w,w'$ in $I^{\circ}$ have opposite parities, so $w$ and $w'$ differ in bit $i$. The vertices $y$ and $y^i$ are adjacent to $w$ and to $w'$, in some order, hence outside $I$. Thus $\{y,y^i\}$ is outer, and again no scalar product changes. This proves the claim. It follows that
\begin{equation}\label{eq:ranks}
  \rk\mathsf G[\mathrm{out},\mathcal I_0]+\rk\mathsf G[\mathrm{out},\mathcal I_1]\le o_i-a_i .
\end{equation}

\step{Inserting the weights}
For $\alpha\in\{0,1\}$ let $\mathsf C_\alpha$ be the matrix obtained from $\mathsf G[\mathrm{out},\mathcal I_\alpha]$ as follows. An outer $i$-pair and a vertex $w\in I^{\circ}$ determine a vertex $v$ on the outer $i$-pair, the one whose parity is opposite to that of $w$. If the outer $i$-pair is adjacent to the $i$-pair of $w$, then $v$ and $w$ are adjacent in $Q_n$. We multiply the entry by $\sqrt{\mathsf p^i_{vw}}$, and we replace the entire row by zero if $v\notin V(\Mout)$. Consider an entry with $v\in V(\Mout)$ and $v,w\in V(M_i)$. The edge $vw$ is free, because the partner of $v$ is outside $I$. It is therefore allowed for $i$, and by~\eqref{eq:scaling} the entry is, up to the sign in $\mathsf G$, a limit of $\exp(g_v^\nu/2)\exp(g_w^\nu/2)$. All other entries are zero. Hence $\mathsf C_\alpha$ is a limit of matrices obtained from $\mathsf G[\mathrm{out},\mathcal I_\alpha]$ by multiplying rows and columns by nonnegative numbers. Such matrices have at most the rank of $\mathsf G[\mathrm{out},\mathcal I_\alpha]$.

For a real matrix $\mathsf C$ with $\mathsf S=\mathsf C\mathsf C^{\mathsf T}$ we have
\begin{equation}\label{eq:ranktrace}
  \tr\mathsf S-\tfrac14\tr(\mathsf S^2)\le\rk\mathsf C ,
\end{equation}
since $x-\frac14x^2\le1$ for every nonzero eigenvalue $x$ of $\mathsf S$. We apply this to the approximating matrices and pass to the limit on the left-hand side, which is a polynomial in the entries. With~\eqref{eq:ranks}, the sum over $\alpha$ of the left-hand sides for $\mathsf C_\alpha$ is at most $o_i-a_i$.

It remains to evaluate the traces. In $\mathsf C=\mathsf C_\alpha$, the squares of the entries are values $\mathsf p^i_{vw}$, so they add up to at most one in every row and to $c^i_w$ in the column of $w$. The diagonal entries of $\mathsf S$ are at most one, so their squares contribute at most $\tr\mathsf S$ to $\tr(\mathsf S^2)$. For two distinct rows, expand the square of their scalar product. The mixed terms are nonpositive by the sign rule on squares. Hence
\[
  \tr(\mathsf S^2)\le\tr\mathsf S+\sum_w(c_w^i)^2-\sum_{v,w}(\mathsf p^i_{vw})^2 .
\]
Rows with $v\in O_i$ are the only ones that matter, since the ends of matching edges of direction $i$ are not in $V(M_i)$. Summing over $\alpha$, the traces $\tr\mathsf S$ add up to $\mathrm{tot}_i$, and we obtain
\[
  \tfrac34\mathrm{tot}_i-\tfrac14\sum_w(c_w^i)^2+\tfrac14\sum_{v,w}(\mathsf p^i_{vw})^2=\tfrac12\mathrm{tot}_i+\tfrac14\mathrm{conc}_i\le o_i-a_i .
\]
Now $2(o_i-a_i)=|O_i|+2(t_i-a_i)=|O_i|+2\gamma-2\dft$ by Lemma~\ref{lem:defects}, and hence
\[
  \tfrac12\mathrm{conc}_i\le(|O_i|-\mathrm{tot}_i)+2\gamma-2\dft\le2\gamma+2\dft .
\]
Summing over $i$ and using $\sum_i\dft\le2n\gamma$, we get $\sum_i\mathrm{conc}_i\le4n\gamma+8n\gamma=12n\gamma$.
\end{proof}

\subsection{A cap that respects both ends}\label{subsec:cap}
The set $I$ was only needed for the analysis. We now define, without reference to $I$, a part $\Ycap$ of $\Ysc$ that satisfies the ratio condition. We look for numbers $\capn_v$ that are comparable with the degrees of $\Ycap$, and cap $\Ysc_{vw}$ at $\rho \capn_v\capn_w$.

Start with $\capn_v=1$ for all $v$, and always let
\begin{equation}\label{eq:cap}
   \Ycap_{vw}=\min(\Ysc_{vw},\rho \capn_v\capn_w).
\end{equation}
As long as some vertex satisfies
\begin{equation}\label{eq:halving}
   \capn_v>2\max\{\rho^2,\deg_{\Ycap}(v)\},
\end{equation}
choose such a vertex, divide $\capn_v$ by two, and update $\Ycap$. Since $\deg_{\Ysc}\le1$, the inequalities
\begin{equation}\label{eq:capinvariant}
   \rho^2\le \capn_v\le1,\qquad\deg_{\Ycap}(v)\le \capn_v
\end{equation}
hold at the beginning, and they are preserved, because degrees can only decrease. The procedure therefore stops. Let $V_{\mathrm{red}}$ be the set of vertices whose value $\capn_v$ was \emph{reduced} at least once. At the other vertices the final degree of $\Ycap$ is at least $\frac12$. We have to understand how much weight is lost at the vertices of $V_{\mathrm{red}}$. The next lemma considers this from the point of view of a fixed neighbor $w$.

\begin{lemma}[Weight above the cap]\label{lem:cap}
Fix $w\in V$ and numbers $0\le m_v\le \Ysc_{vw}$, and let $\Sigma_1=\sum_vm_v>0$ and $\Sigma_2=\sum_vm_v^2$. Let $E$ be the set of all $v\in V_{\mathrm{red}}$ such that $m_v>\rho \capn_w$ immediately before the first reduction of $\capn_v$. Then
\[
   \sum_{v\in E}m_v\le\frac{3\Sigma_2}{\rho^2\Sigma_1} .
\]
\end{lemma}

\begin{proof}
\emph{First case: $\Sigma_2\le\frac14\rho^3\Sigma_1^2$.} We claim that $\capn_w\ge\frac12\Sigma_1$ at all times. This is true initially, as $\Sigma_1\le\deg_{\Ysc}(w)\le1$. As long as it is true, we have $\rho \capn_v\capn_w\ge\frac12\rho^3\Sigma_1$ for all $v$. Using $\min(m,\eps)\ge m-m^2/\eps$ we get
\[
  \deg_{\Ycap}(w)\ge\sum_v\min\bigl(m_v,\tfrac12\rho^3\Sigma_1\bigr)\ge\Sigma_1-\frac{2\Sigma_2}{\rho^3\Sigma_1}\ge\tfrac12\Sigma_1 .
\]
By~\eqref{eq:halving}, $\capn_w$ is reduced only if it is larger than $\Sigma_1$, and it then stays above $\frac12\Sigma_1$. This proves the claim. Every $m_v$ with $v\in E$ is thus larger than $\frac12\rho\Sigma_1$, and the sum of these $m_v$ is at most $2\Sigma_2/(\rho\Sigma_1)$.

\emph{Second case: $\Sigma_2>\frac14\rho^3\Sigma_1^2$.} For $x>0$ let $E_x=\{v\in E:m_v\le x\}$. Suppose that $E_x\ne\emptyset$, and consider the moment just before the first reduction of some $\capn_v$ with $v\in E_x$. Then $\rho \capn_w<m_v\le x$, and all vertices of $E_x$ still have the value $1$. By~\eqref{eq:capinvariant},
\[
  \capn_w\ge\deg_{\Ycap}(w)\ge\sum_{v\in E_x}\min(m_v,\rho \capn_w)\ge\frac{\rho \capn_w}x\sum_{v\in E_x}m_v ,
\]
so $\sum_{v\in E_x}m_v\le x/\rho$. Expanding the square and ordering each product by its larger factor,
\[
  \Bigl(\sum_{v\in E}m_v\Bigr)^2\le2\sum_{v\in E}m_v\sum_{u\in E:\,m_u\le m_v}m_u\le\frac2\rho\sum_{v\in E}m_v^2\le\frac{2\Sigma_2}\rho .
\]
Hence $\sum_{v\in E}m_v\le\sqrt{2\Sigma_2/\rho}=\Sigma_2\sqrt{2/(\rho\Sigma_2)}<\sqrt8\,\Sigma_2/(\rho^2\Sigma_1)$.
\end{proof}

\begin{proposition}[Reduced vertices and slack]\label{prop:margin}
Let $I$ be independent in $R$, and let $E$ be a set of vertices of $V_{\mathrm{red}}\setminus I$, each of which has at most $n/32$ free neighbors in $I$. Then $\gamma(I)\ge10^{-4}\rho^2|E|$.
\end{proposition}

\begin{proof}
We follow the weight $\Ybg+\Ysc$ from $E$ to $I$ and split it into parts. We use the notation of Sections~\ref{subsec:columns} and~\ref{subsec:trace}, with $\gamma=\gamma(I)$.

\step{Lower bound}
The weight $\Ybg+\Ysc$ is exact, so it has degree at least one at each vertex of $E$ and total weight $\gamma$ outside $I$. Hence it sends at least $|E|-2\gamma$ from $E$ to $I$. We now remove some contributions.
\begin{itemize}[leftmargin=2em]
\item The background $\Ybg$. Since $U$ is independent, $\mathrm{un}_e+\mathrm{sq}_e\le1$, so $\Ybg_e\le\frac1{n-1}\le\frac4n$. As every vertex of $E$ has at most $n/32$ free neighbors in $I$, we lose at most $\frac18|E|$.
\item The weight $\Ysc$ arriving in $V(\Min)$. By the proof of Lemma~\ref{lem:trace} it is at most $\frac2{A_n}\sum_i\dfi\le\frac{4n\gamma}{A_n}\le4\gamma$.
\item In the weight $\Ysc_{vw}=\frac1{A_n}\sum_i\mathsf p^i_{vw}$ we keep only the directions $i$ with $v\in O_i\cap V(\Mout)$. Let $v\in E$ and $\mathsf p^i_{vw}>0$. If $v\notin O_i$, then $vv^i$ is free and $v^i\in I$, because $\mathsf p^i$ vanishes at $v$ if $vv^i\in M$. This holds for at most $n/32$ directions, and we lose at most $\frac{n}{32A_n}|E|\le\frac1{32}|E|$. If $v\in O_i\setminus V(\Mout)$, then $v$ is counted by $\dfu$, and we lose at most $\frac1{A_n}\sum_i\dfu\le2\gamma$.
\end{itemize}
Let $\mathsf p^{i,*}_{vw}=\mathsf p^i_{vw}$ if $v\in O_i\cap V(\Mout)$, and $\mathsf p^{i,*}_{vw}=0$ otherwise, and let $m_{vw}=\frac1{A_n}\sum_i\mathsf p^{i,*}_{vw}$ for $w\in I^{\circ}$. We have shown that
\begin{equation}\label{eq:lowerB}
  \sum_{v\in E,\,w\in I^{\circ}}m_{vw}\ge\bigl(1-\tfrac18-\tfrac1{32}\bigr)|E|-8\gamma .
\end{equation}

\step{Upper bound}
Let $v\in E$, and look at the moment just before the first reduction of $\capn_v$. At this moment $\capn_v=1$ and $\deg_{\Ycap}(v)<\frac12$. The terms with $m_{vw}\le\rho \capn_w$ satisfy $m_{vw}\le \Ycap_{vw}$, so they add up to less than $\frac12$. We sum the other terms by their end $w$. For $w\in I^{\circ}$ let $\Sigma_1(w)=\sum_vm_{vw}$ and $\Sigma_2(w)=\sum_vm_{vw}^2$, where $v$ runs over all vertices. By Lemma~\ref{lem:cap} the remaining terms add up to at most
\[
  \sum_{w\in I^{\circ}}\frac{3\Sigma_2(w)}{\rho^2\Sigma_1(w)} .
\]
This is where Lemma~\ref{lem:trace} enters. By the Cauchy--Schwarz inequality with weights $c_w^i=\sum_v\mathsf p^{i,*}_{vw}$, whose sum over $i$ is $A_n\Sigma_1(w)$,
\[
  \frac{\Sigma_2(w)}{\Sigma_1(w)}\le\frac1{A_n}\sum_i\frac{\sum_v(\mathsf p^{i,*}_{vw})^2}{c_w^i}\le\frac1{A_n}\sum_i\Bigl(\sum_v(\mathsf p^{i,*}_{vw})^2+c_w^i(1-c_w^i)\Bigr),
\]
where terms with $c_w^i=0$ are omitted, and where the second inequality holds since $\sum_v(\mathsf p^{i,*}_{vw})^2\le(c_w^i)^2$. Summing over $w\in I^{\circ}$ we get at most $\frac1{A_n}\sum_i\mathrm{conc}_i\le12\gamma$. Altogether
\[
   \sum_{v\in E,\,w\in I^{\circ}}m_{vw}\le\tfrac12|E|+\frac{36\gamma}{\rho^2}.
\]

\step{Conclusion}
Comparing with~\eqref{eq:lowerB}, and using $8\le2/\rho^2$, we get $\frac{11}{32}|E|\le8\gamma+36\gamma/\rho^2\le38\gamma/\rho^2$, which implies the assertion.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:reserve}}\label{subsec:reserveproof}
At vertices that were never reduced, $\Ycap$ has degree at least $\frac12$. At the reduced vertices we add another small and well-spread weight. Proposition~\ref{prop:margin} guarantees that this does not violate exactness.

Let $t=10^{-4}\rho^2$. We first treat the reduced vertices of one parity.

\begin{lemma}[An additional emission]\label{lem:emission}
For each parity there is an exact weight $y$ that contains a weight $z\le y$ with the following properties: $z_e\le32t/n$ for every edge $e$, and $z$ has degree $t$ at every vertex of $V_{\mathrm{red}}$ of this parity.
\end{lemma}

\begin{proof}
Call the vertices of the given parity \emph{sources} and the others \emph{targets}. Split every source $v\in V_{\mathrm{red}}$ into two copies with the same neighbors as $v$ in $R$. The first copy has demand $b_v-t$ and no capacity bounds. The second copy has demand $t$, and every edge at it has capacity $32t/n$. We look for a weight that respects these capacities and meets the demands of all copies and all targets. Merging the copies then gives $y$, and the edges at the second copies give $z$.

By the cut criterion (Lemma~\ref{lem:cut}) we have to check the following for every set $E$ of targets: the demand $b(E)$ is at most the amount that the sources can send to $E$. For $v$ a source let $k_v$ be the number of its free neighbors in $E$. A source with $k_v=0$ sends nothing. A source with $k_v>0$ can send everything, except that a second copy may be restricted to $\min(t,32tk_v/n)$. The condition is therefore
\begin{equation}\label{eq:emissioncondition}
  \sum_{v:\,k_v>0}b_v-\sum_{\substack{v\in V_{\mathrm{red}}\\k_v>0}}t\Bigl(1-\frac{32k_v}n\Bigr)_{\!+}\ge b(E),
\end{equation}
where the sums run over sources. Let $I$ consist of $E$ and of all sources with $k_v=0$. This set is independent in $R$, and $\gamma(I)=\sum_{v:\,k_v>0}b_v-b(E)$. The sources that contribute to the second sum in~\eqref{eq:emissioncondition} belong to $V_{\mathrm{red}}\setminus I$ and have fewer than $n/32$ free neighbors in $I$. By Proposition~\ref{prop:margin} there are at most $\gamma(I)/t$ of them, and~\eqref{eq:emissioncondition} follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reserve}]
Let $y^0,z^0$ and $y^1,z^1$ be the weights of Lemma~\ref{lem:emission} for the two parities, and let $\capn_v$ and $\Ycap$ be the final values of the procedure in Section~\ref{subsec:cap}. Put
\[
  \Yfull=\tfrac13\bigl((\Ybg+\Ysc)+y^0+y^1\bigr),\qquad\Yres=\tfrac13\bigl(\Ycap+z^0+z^1\bigr).
\]
Then $\Yfull$ is exact, and $\Yres\le\Yfull$ since $\Ycap\le\Ysc$. Let $s_v=\deg_{\Yres}(v)$.

We claim that $s_v\ge c_0\capn_v$. At the end of the procedure, $\capn_v\le2\max\{\rho^2,\deg_{\Ycap}(v)\}$. If $\capn_v>2\rho^2$, then $\deg_{\Ycap}(v)\ge\frac12\capn_v$, and hence $s_v\ge\frac16\capn_v$. If $\capn_v\le2\rho^2$, then $\capn_v\le\frac12$, which means that $v\in V_{\mathrm{red}}$, and $v$ receives degree $t$ from the emission for its parity. In this case $s_v\ge\frac t3=\frac{10^{-4}}3\rho^2\ge\frac{10^{-4}}6\capn_v$. This proves the claim, and with $\capn_v\ge\rho^2$ the first part of~\eqref{eq:reserve}.

For the ratio, $\Ycap_{vw}\le\rho \capn_v\capn_w\le c_0^{-2}\rho\,s_vs_w$. The two emissions carry together at most $64t/n$ on an edge. Since $n\rho^3\ge1$, this is at most $64\cdot10^{-4}\rho^5\le64\cdot10^{-4}c_0^{-2}\rho\,s_vs_w$. Dividing the sum by three, the ratio of $\Yres$ is at most $\frac{1.01}3c_0^{-2}\rho\le2\cdot10^9\rho$.
\end{proof}

\section{An ordering of the vertices}\label{sec:ordering}

We now split the missing degrees between a forest and a reserve. The forest will be rounded to entire edges later. The way in which we split has a second purpose: it produces an ordering of the vertices that is compatible with all free edges, and this ordering will show us where a cycle can close.

\emph{What we want.} Weights $f$ and $Y$ on $R$ with $\deg_f+\deg_Y=b$, such that $f$ is supported on a forest and $Y$ is spread, and a \emph{rank} $k(v)$ for every vertex, such that $k$ is constant along the edges of $f$ and monotone, from odd to even, along \emph{all} free edges. Along matching edges we would like $k$ to increase from the odd to the even end. Then a cycle cannot stay on one rank.

\emph{Where the ordering comes from.} It is not constructed by hand, but is the dual solution of a linear program that puts as much weight as possible into the reserve at the covered vertices. The rank of $v$ is, up to its sign, the multiplier of the degree condition at $v$, and every inequality between ranks is an optimality condition for one variable of the program.

\emph{The difficulty.} To make the ranks increase along matching edges, the program needs a variable $z_e$ for every matching edge $e$, which measures how much degree is moved from the forest to the reserve at both ends of $e$. Moving degree in this way requires additional weight on free edges, which we obtain by \emph{activating} squares. The amount to be activated must coincide with the solution of the program, which in turn depends on this amount. A fixed point argument resolves this circularity.

We fix
\begin{equation}\label{eq:tau}
  \tau=n^{-1/1000},\qquad\mu=1-\tau,\qquad\rho=\tau^2,
\end{equation}
and let $0\le\Yres\le\Yfull$ be the weights of Theorem~\ref{thm:reserve} for this $\rho$, with $s_v=\deg_{\Yres}(v)$. Throughout this section $n$ is large.

\subsection{Activating squares}\label{subsec:activating}
Let $e=aa'$ be a matching edge. Let $m_e$ be the number of directions $j$, other than that of $e$, such that the translate $e^j=a^ja'^j$ is free. For such a direction, $e$ and $e^j$ are opposite sides of a square whose other two sides are free as well (Figure~\ref{fig:activation}). If we subtract $t$ from the weight of $e^j$ and add $t$ to each of these two sides, then the degrees at $a$ and $a'$ increase by $t$, and all other degrees stay the same. We say that the square is activated by $t$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\draw[mat] (0,1.4)--node[above]{$e\in M$}(2.6,1.4);
\draw[add,dashed] (0,0)--node[below]{$-t$}(2.6,0);
\draw[add] (0,1.4)--node[left]{$+t$}(0,0);
\draw[add] (2.6,1.4)--node[right]{$+t$}(2.6,0);
\node[ev] at (0,1.4) {}; \node[od] at (2.6,1.4) {}; \node[od] at (0,0) {}; \node[ev] at (2.6,0) {};
\node[above left] at (0,1.4) {$a$}; \node[above right] at (2.6,1.4) {$a'$};
\node[below left] at (0,0) {$a^j$}; \node[below right] at (2.6,0) {$a'^j$};
\end{tikzpicture}
\caption{Activating a square. The degree increases by $t$ at $a$ and $a'$ only.}
\label{fig:activation}
\end{figure}

Recall from~\eqref{eq:reference} the weights $\Ybg$ and $\Ytr$, whose sum is exact. The weight $\Ytr$ consists of units $1/A_n$ on the free translates of matching edges, so it contains one unit for each of the $m_e$ squares at $e$. Put $\bar\alpha_e=m_e/A_n$. For a vector $\alpha=(\alpha_e)_{e\in M}$ with $0\le\alpha_e\le \bar\alpha_e$, activate each of the $m_e$ squares at $e$ by $\alpha_e/m_e$, for all $e$: subtract from $\Ytr$ and add to $\Ybg$. Nothing happens if $m_e=0$. Let $\Ytr(\alpha)$ and $\Ybg(\alpha)$ be the resulting weights; thus $\Ytr(0)=\Ytr$ and $\Ybg(0)=\Ybg$. We read a vector indexed by $M$ also as a function on vertices: $\alpha_v=\alpha_e$ if $v\in e$, and $\alpha_v=0$ if $v\in U$.

\begin{lemma}\label{lem:activation}
For all $\alpha$ as above and $n\ge4$,
\begin{align}
 &\Ytr(\alpha)\ge0,\qquad \frac2{n^2}\le \Ybg_g(\alpha)\le\frac4n\ \ (g\in R),\qquad\deg_{\Ytr(\alpha)}+\deg_{\Ybg(\alpha)}=b+\alpha,\label{eq:act1}\\
 &\deg_{\Ybg(\alpha)}\ge\deg_{\Ybg(0)}+\alpha,\qquad\deg_{\Ybg(0)}(v)\ge1-\bar\alpha_v\ (v\in V).\label{eq:act2}
\end{align}
\end{lemma}

\begin{proof}
The amount subtracted for each square is $\alpha_e/m_e\le1/A_n$, so $\Ytr(\alpha)\ge0$. An edge $g$ is a side of at most one activated square for each of its two ends, so $\Ybg_g(\alpha)\le \Ybg_g(0)+2/A_n$. As $\mathrm{un}_g+\mathrm{sq}_g\le1$, we have $\frac2{n(n-1)}\le \Ybg_g(0)\le\frac1{n-1}$, and the bounds on $\Ybg_g(\alpha)$ follow. The statements on the degrees are clear from the description of an activation, except the last one. For $v\in U$ we have $\bar\alpha_v=0$ and $\deg_{\Ytr}(v)=n/A_n\le1$, so $\deg_{\Ybg}(v)\ge1$. Let $v$ be covered by $e\in M$. By the proof of Lemma~\ref{lem:reference}, $v$ is covered by $M_i$ only if the translate of $e$ in direction $i$ is free. So $\deg_{\Ytr}(v)\le m_e/A_n=\bar\alpha_v$ and $\deg_{\Ybg}(v)\ge1-\bar\alpha_v$.
\end{proof}

\subsection{The linear program}\label{subsec:program}
Given $\alpha$, consider the following program. The variables are a number $z_e$ for every $e\in M$ and two weights $f$, $\Yhold$ on $R$.
\begin{equation}\label{eq:program}
\begin{aligned}
 \text{maximize}\quad&\sum_{e\in M}z_e\\
 \text{subject to}\quad&0\le z\le\mu\bar\alpha,\qquad f\ge0,\qquad0\le \Yhold\le\tau \Yres,\\
 &\deg_f+\deg_{\Yhold}+z=\deg_{\mu \Ytr(\alpha)+\tau \Yfull},\\
 &\deg_{\Yhold}+z+\mu\deg_{\Ybg(0)}\ge\tau s .
\end{aligned}
\end{equation}
The conditions on degrees are required at every vertex. Here $f$ is the future forest, and $\Yhold$ is the part of $\tau \Yres$ that is held back for the reserve. \emph{There is no upper bound on the individual values of $f$}; this will be essential. The last condition ensures that the reserve does not become too small. The program is feasible: take $z=0$, $\Yhold=\tau \Yres$ and $f=\mu \Ytr(\alpha)+\tau(\Yfull-\Yres)$. All variables are bounded, so there is an optimal solution.

What do we want to do with a solution? The reserve is going to be $Y=\mu \Ybg(\alpha)+\Yhold$. Using~\eqref{eq:act1} and $\deg_{\Yfull}=b$, we compute
\begin{equation}\label{eq:sumdegrees}
  \deg_f+\deg_Y=\deg_{\mu \Ytr(\alpha)+\tau \Yfull}-z+\mu\deg_{\Ybg(\alpha)}=\mu(b+\alpha)+\tau b-z=b+\mu\alpha-z .
\end{equation}
This equals $b$ if and only if $z=\mu\alpha$. In words, the degree created by activating squares must be exactly the degree that the program takes away from $f$ and $\Yhold$. We show that such an $\alpha$ exists.

\begin{lemma}[A consistent optimum]\label{lem:optimum}
There are a vector $\alpha$ with $0\le\alpha\le\bar\alpha$ and an optimal solution $(z,f,\Yhold)$ of the program~\eqref{eq:program} for this $\alpha$ such that $z=\mu\alpha$ and the support of $f$ is a forest.
\end{lemma}

\begin{proof}
Let $\mathcal K(\alpha)$ be the set of feasible points. It is convex and compact, and it contains the point $u_0(\alpha)=(0,\,\mu \Ytr(\alpha)+\tau(\Yfull-\Yres),\,\tau \Yres)$.

\step{Feasible points can be followed}
Let $\alpha_\nu\to\alpha$ and $u=(z,f,\Yhold)\in\mathcal K(\alpha)$. We construct $u_\nu\in\mathcal K(\alpha_\nu)$ with $u_\nu\to u$. As $\Ytr(\cdot)$ is continuous and nonnegative, there are $t_\nu\in[0,1]$ with $t_\nu\to1$ and $\Ytr(\alpha_\nu)\ge t_\nu \Ytr(\alpha)$. Let
\[
  u_\nu=t_\nu u+(1-t_\nu)u_0(\alpha)+\bigl(0,\ \mu(\Ytr(\alpha_\nu)-\Ytr(\alpha)),\ 0\bigr).
\]
All conditions are clearly satisfied, except possibly the sign of the second component. The latter equals
\[
 t_\nu f+(1-t_\nu)\tau(\Yfull-\Yres)+\mu\bigl(\Ytr(\alpha_\nu)-t_\nu \Ytr(\alpha)\bigr)\ge0 .
\]

\step{A strictly concave objective}
For $0\le\eps\le1$ let $\Phi_\eps=\sum_ez_e-\eps\sum_ez_e^2$. Suppose that $\eps_\nu\to\eps$ and $\alpha_\nu\to\alpha$, and that points $w_\nu$ maximizing $\Phi_{\eps_\nu}$ on $\mathcal K(\alpha_\nu)$ converge to $w$. Then $w$ maximizes $\Phi_\eps$ on $\mathcal K(\alpha)$. Indeed, for every $u\in\mathcal K(\alpha)$ the points $u_\nu$ just constructed satisfy $\Phi_{\eps_\nu}(w_\nu)\ge\Phi_{\eps_\nu}(u_\nu)$, and we can pass to the limit.

Let $\eps>0$. Since $\Phi_\eps$ is strictly concave in $z$, all its maximizers on $\mathcal K(\alpha)$ have the same first component $z_\eps(\alpha)$. By the preceding paragraph and compactness, $z_\eps$ is a continuous function of $\alpha$.

\step{The fixed point}
The map $\alpha\mapsto z_\eps(\alpha)/\mu$ is a continuous map from the box $\prod_e[0,\bar\alpha_e]$ to itself. By Brouwer's theorem it has a fixed point $\alpha_\eps$, so $z_\eps(\alpha_\eps)=\mu\alpha_\eps$. Let $\eps\to0$ along a sequence for which $\alpha_\eps$ and an associated maximizer converge. By the second step the limit $(z,f,\Yhold)$ is optimal for the program with the limit $\alpha$, and $z=\mu\alpha$.

\step{The forest}
Keep $z$ and $\Yhold$. If the support of $f$ contains a cycle, then this cycle has even length. Add and subtract alternately along it the smallest of the values from which we subtract. This changes neither the degrees of $f$ nor its sign, and at least one edge leaves the support. The solution therefore stays optimal, and after finitely many repetitions the support is a forest.
\end{proof}

From now on $\alpha$ and $(z,f,\Yhold)$ are as in Lemma~\ref{lem:optimum}. We put
\[
   Y^{(0)}=\mu \Ybg(\alpha)+\Yhold,\qquad r^{(0)}=\deg_{Y^{(0)}} .
\]
By~\eqref{eq:sumdegrees}, $\deg_f+r^{(0)}=b$. Moreover $z=\mu\alpha$, the last condition in~\eqref{eq:program} and~\eqref{eq:act2} give
\begin{equation}\label{eq:rzero}
  r^{(0)}\ge\deg_{\Yhold}+z+\mu\deg_{\Ybg(0)}\ge\tau s\ge c_0\tau^5,\qquad r^{(0)}\ge\mu(1-\bar\alpha+\alpha).
\end{equation}

A matching edge $e$ is \emph{saturated} if $\alpha_e=\bar\alpha_e$, that is, if $z_e$ has its maximal value $\mu \bar\alpha_e$. This includes the case $\bar\alpha_e=0$. Saturation has two consequences.

\begin{lemma}\label{lem:saturated}
The following holds for every vertex $v$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $v$ is an end of a saturated edge, then $\deg_f(v)\le\tau$. If $v\in U$, then $\deg_f(v)\le1+\tau$. In both cases $r^{(0)}_v\ge\mu$.
\item At these vertices the last condition in~\eqref{eq:program} holds with strict inequality.
\end{enumerate}
\end{lemma}

\begin{proof}
In both cases $\alpha_v=\bar\alpha_v$, so $r^{(0)}_v\ge\mu$ by~\eqref{eq:rzero}, and $\deg_f(v)=b_v-r^{(0)}_v\le b_v-1+\tau$. This is (i). For (ii), $z_v=\mu \bar\alpha_v$ and~\eqref{eq:act2} give $z_v+\mu\deg_{\Ybg(0)}(v)\ge\mu$. On the other hand $s_v\le\deg_{\Yfull}(v)=b_v\le2$, so $\tau s_v\le2\tau<\mu$ for $\tau<\frac13$.
\end{proof}

\subsection{Reading the ranks from the multipliers}\label{subsec:ranks}
At an optimum, no shift of weight increases the objective. This is certified by multipliers, one for each constraint. We use the following standard fact, which is proved in Appendix~\ref{app:multipliers}.

\begin{lemma}[Multipliers]\label{lem:multipliers}
Let $x_*$ maximize $\ip cx$ over all $x\in\R^{D}$ with $\ip{a_j}x=\beta_j$ for $j\in I_0$ and $\ip{a_j}x\le\beta_j$ for $j\in I_1$, where $I_0$ and $I_1$ are finite. Then there are real numbers $y_j$ with
\[
  c=\sum_{j\in I_0\cup I_1}y_ja_j,\qquad y_j\ge0\ (j\in I_1),\qquad y_j=0\ \text{ if }j\in I_1\text{ and }\ip{a_j}{x_*}<\beta_j .
\]
\end{lemma}

For a matching edge $e$ we denote its even end by $e^+$ and its odd end by $e^-$. For a vertex $v$ let $v^*=M(v)$ if $v$ is an end of an unsaturated matching edge, and $v^*=v$ if $v$ is uncovered or an end of a saturated edge.

\begin{proposition}[Ranks]\label{prop:ranks}
There is a function $k:V\to\R$ with the following properties, for every free edge $uv$ with $u$ even and $v$ odd, and every matching edge $e$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $k(v)\le k(u)$, with equality if $f_{uv}>0$. In particular $k$ is constant on the components of the support of $f$.
\item If $e$ is not saturated, then $k(e^-)+1\le k(e^+)$.
\item If $\Yhold_{uv}>0$, then $k(u^*)+\nu\le k(v^*)$, where $\nu\in\{0,1,2\}$ is the number of ends of $uv$ that lie on unsaturated matching edges.
\end{enumerate}
\end{proposition}

Property (iii) says that along an edge which is actually used by $\Yhold$, the inequality of (i) is reversed after replacing unsaturated ends by their partners. It will tell us what happens when an edge of the reserve closes a path (Lemma~\ref{lem:extremes}).

\begin{proof}
Apply Lemma~\ref{lem:multipliers} to the program~\eqref{eq:program}, with $\alpha$ fixed, at the optimum of Lemma~\ref{lem:optimum}. Denote the multiplier of the degree equation at $v$ by $\sigma_vk(v)$. Denote by $\upsilon_v\ge0$ the multiplier of the last condition at $v$, written as $-\deg_{\Yhold}(v)-z_v\le\mu\deg_{\Ybg(0)}(v)-\tau s_v$. By Lemma~\ref{lem:saturated}(ii),
\begin{equation}\label{eq:upsilon}
  \upsilon_v=0\quad\text{if $v$ is uncovered or an end of a saturated edge.}
\end{equation}
The simple bounds on $z$, $f$, $\Yhold$ also have nonnegative multipliers, which vanish if the bound is not attained. We now compare the coefficients of each variable, as summarized in the following table. Recall that $\sigma_u=1$ and $\sigma_v=-1$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Variable & Bounds in the program & Result\\
\midrule
$f_{uv}$ & $f_{uv}\ge0$ only & (i)\\
$z_e$, $e$ not saturated & $0\le z_e$; upper bound not attained & (ii)\\
$\Yhold_{uv}>0$ & $\Yhold_{uv}\le\tau\Yres_{uv}$; lower bound not attained & (iii)\\
\bottomrule
\end{tabular}
\end{center}

\emph{The variable $f_{uv}$.} Its only bound is $f_{uv}\ge0$. If $\varphi\ge0$ is the multiplier of this bound, then $0=k(u)-k(v)-\varphi$, which is (i), as $\varphi=0$ if $f_{uv}>0$. If we had imposed an upper bound on $f_{uv}$, we would obtain the opposite inequality wherever this bound is attained.

\emph{The variable $z_e$.} Let $e$ be unsaturated. Then the upper bound of $z_e=\mu\alpha_e$ is not attained, and only the bound $z_e\ge0$ may have a positive multiplier. Hence
\begin{equation}\label{eq:unsaturated}
  k(e^+)\ge k(e^-)+1+\upsilon_{e^+}+\upsilon_{e^-},
\end{equation}
which contains (ii). The $1$ is the coefficient of $z_e$ in the objective.

\emph{The variable $\Yhold_{uv}$, if $\Yhold_{uv}>0$.} Only the upper bound may have a positive multiplier, so $k(u)-k(v)\le\upsilon_u+\upsilon_v$. If $v$ lies on an unsaturated edge, then~\eqref{eq:unsaturated} gives $k(v^*)\ge k(v)+1+\upsilon_v$. Otherwise $v^*=v$ and $\upsilon_v=0$ by~\eqref{eq:upsilon}. In the same way, $k(u^*)\le k(u)-1-\upsilon_u$, or $u^*=u$ and $\upsilon_u=0$. Adding up,
\[
  k(v^*)-k(u^*)\ge k(v)-k(u)+\upsilon_u+\upsilon_v+\nu\ge\nu .\qedhere
\]
\end{proof}

Only the order of the ranks will be used, not their values. We also use the word \emph{rank} for the set of vertices on which $k$ takes a given value.

\subsection{Flat and descending matching edges}\label{subsec:level}
By Proposition~\ref{prop:ranks}(ii) the rank increases from $e^-$ to $e^+$ along unsaturated matching edges. For saturated ones this may fail in two ways. A matching edge $e$ is \emph{flat} if $k(e^-)=k(e^+)$, and \emph{descending} if $k(e^-)>k(e^+)$. We write
\[
  \Mlev=\{\text{flat matching edges}\},\qquad S=\{\text{ends of descending matching edges}\}.
\]
All these edges are saturated, so $\deg_f\le\tau$ at their ends, by Lemma~\ref{lem:saturated}.

We make one last change. Move from $f$ to the reserve all edges of the support of $f$ that join two vertices of $V(\Mlev)$, or a vertex of $V(\Mlev)$ and a vertex of $U$. Let $\Ymov$ be the weight formed by these edges, with their values in $f$. We keep the ranks, and denote the remaining part of $f$ again by $f$. The \emph{reserve} is now
\begin{equation}\label{eq:reserveY}
  Y=\mu \Ybg(\alpha)+\Yhold+\Ymov,\qquad r=\deg_Y,\qquad\cB=\supp(\Yhold)\cup\supp(\Ymov).
\end{equation}
The set $\cB$ consists of the edges on which $Y$ may be larger than $4/n$. The next proposition collects what we need from this section.

\begin{proposition}[Forest, reserve and ranks]\label{prop:ordering}
For $n$ large, the weights $f$ and $Y$ and the function $k$ have the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\deg_f+r=b$, $r\ge c_0\tau^5$, and $Y_e\ge n^{-3}$ for every free edge $e$.
\item $\eta(Y)=O(\tau)$. For $uv\in R\setminus\cB$ we even have $Y_{uv}\le O\bigl(\frac1{n\tau^{10}}\bigr)r_ur_v$.
\item The support of $f$ is a forest, and $k$ is constant on its components. No edge of $f$ joins two vertices of $V(\Mlev)$, or a vertex of $V(\Mlev)$ and a vertex of $U$.
\item $\deg_f\le1+\tau$ on $U$, and $\deg_f\le\tau$ on $S\cup V(\Mlev)$.
\item For every free edge $uv$ with $u$ even and $v$ odd, $k(v)\le k(u)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Moving $\Ymov$ increases $r$ and decreases $\deg_f$ by the same amount, so that (i) follows from~\eqref{eq:rzero} and~\eqref{eq:act1}, as $\mu\cdot2/n^2\ge n^{-3}$. Parts (iii), (iv) and (v) follow from Lemma~\ref{lem:saturated}, Proposition~\ref{prop:ranks} and the definition of $\Ymov$.

For (ii) we consider the three parts of $Y$ separately. By~\eqref{eq:act1} and (i), $\mu \Ybg_{uv}(\alpha)\le\frac4n\le\frac{4}{c_0^2n\tau^{10}}r_ur_v$. By~\eqref{eq:reserve} and~\eqref{eq:rzero},
\[
  \Yhold_{uv}\le\tau \Yres_{uv}\le C_0\tau\rho\,s_us_v\le C_0\frac\rho\tau\,r_ur_v=C_0\tau\,r_ur_v .
\]
Finally, let $uv$ be an edge of $\Ymov$. One of its ends lies on a flat edge, so $\Ymov_{uv}\le\tau$. Both ends are uncovered or on saturated edges, so $r_u,r_v\ge\mu$ by Lemma~\ref{lem:saturated}. Hence $\Ymov_{uv}\le\tau\mu^{-2}r_ur_v$. The assertion follows, as $\frac1{n\tau^{10}}=n^{-99/100}=O(\tau)$.
\end{proof}

At an end $v$ of a descending edge we have $\deg_f(v)\le\tau$. After the next section, $v$ will be isolated in the forest or have a single edge of the smallest possible weight, which makes it easy to control.

\section{Rounding to a grid, and where cycles close}\label{sec:grid}

The values of the forest $f$ are arbitrary real numbers. For the random selection it is convenient that they are multiples of a small number $q$, and that the degrees are as well. Then a covered vertex whose degree is smaller than $1$ misses $1$ by at least $q$; an uncovered vertex whose degree exceeds $1$ does so by exactly $q$; and an end of a descending edge has at most one forest edge, of weight $q$. The first part of this section achieves this. In the second part we study the cycles that can arise when edges of the forest are selected, and find the vertices where they can be detected.

\subsection{Rounding with a reserve}\label{subsec:rounding}
If we rounded the values of $f$ to multiples of $q$ in one step, many degrees would change by a constant fraction of $q$, all at once, and the reserve would have to follow. We proceed in many small steps instead. We start from a very fine grid and double its width repeatedly. In every step the reserve is updated by Theorem~\ref{thm:choice}, which multiplies its ratio by at most $1+o(1)$. We have to make sure that the product over all steps is still $1+o(1)$.

The precise statement concerns a set $S$ of covered vertices with small degree in $f$. We will apply it to the ends of descending edges.

\begin{theorem}[Rounding to a grid]\label{thm:grid}
Let $0<a<1$, $A,B>0$ and $B'=6B+4A+11$. There are a threshold and a sequence $\eta_n\to0$, depending only on $a,A,B$, such that the following holds for all $n$ above the threshold, in cases \textup{(a)} and \textup{(b)}.

Let $n^{-A}\le\eps<\frac1{10}$ and $w=1-\eps$, and let $1/q$ be a power of two with $4\le1/q\le n^A$. Let $f$ and $Y$ be weights on $R$ such that the support of $f$ is a forest and
\[
  \deg_f+r=b,\qquad r=\deg_Y\ge2\eps,\qquad Y_e\ge n^{-B}\ (e\in R),\qquad\eta(Y)\le n^{-a}.
\]
Let $S$ be a set of covered vertices, and suppose that $\deg_f\le w(1+q)$ on $U$ and $\deg_f\le wq$ on $S$. Then there are a weight $x$ on the support of $f$, whose values are multiples of $q$, and a weight $W$ on $R$ with the following properties:
\begin{equation}\label{eq:gridcaps}
  \deg_x(v)\le\begin{cases}q&v\in S,\\1+q&v\in U,\\1&\text{otherwise;}\end{cases}
\end{equation}
and, with $d=\deg_W$,
\begin{equation}\label{eq:grid}
  d=b-w\deg_x\ge\eps,\qquad W_e\ge n^{-B'}\ (e\in R),\qquad\frac{W_{uv}}{d_ud_v}\le(1+\eta_n)\frac{Y_{uv}}{r_ur_v}\ (uv\in R).
\end{equation}
\end{theorem}

\begin{proof}
We start with $x=f/w$. It satisfies~\eqref{eq:gridcaps}, because $r\ge2\eps$ gives $\deg_f\le1-2\eps\le w$ at covered vertices. As long as~\eqref{eq:gridcaps} holds, the degrees $d=b-w\deg_x$ required from the reserve satisfy $\eps\le d\le2$. Their balance on $V$ is zero.

\step{Step 1: a fine grid}
Let $h_0$ be the largest power of two that is at most $n^{-(3B+A+6)}$. Then $h_0\le q$. By Lemma~\ref{lem:rounding} we can round $x$ to multiples of $h_0$ in such a way that every value and every degree moves to one of the two neighboring multiples. The bounds in~\eqref{eq:gridcaps} are multiples of $h_0$, so they remain true. Every $d_v$ changes by at most $h_0$. In case (b), the balance of $d$ on $V_0$ changes by at most $mh_0$, because only the $m$ free crossing edges contribute to it.

We correct $Y$ accordingly. If there are two regions, we first apply Lemma~\ref{lem:balance}. The crossing edges have total weight at least $mn^{-B}$, so the weights change by a factor $1+O(h_0n^B)$, and the degrees by at most $2h_0n^B$. Then we apply Lemma~\ref{lem:diffusion} with $j=0$ in every region. The horizontal degrees of $Y$ are at least $n^{-B}$, and by Lemma~\ref{lem:gap}(i) the horizontal gaps are at least $n^{-B-1}$. The relative change of the weights is therefore
\[
  O\bigl(n^{B+2}\cdot3h_0n^B\cdot n^B\bigr)=O(n^{-A-4}).
\]
Since also $h_0\le n^{-2}\eps$, the values of $Y$ and all $d_v$ change by factors $1+O(n^{-2})$. We are left with
\begin{equation}\label{eq:gridsteps}
  i_*=\log_2(q/h_0)\le(3B+A+6)\log_2n+1
\end{equation}
doublings.

\step{Step 2: from $h$ to $2h$}
Consider the edges $e$ for which $x_e/h$ is odd. At every vertex, group them into pairs, leaving out one if their number is odd. Following these pairs we obtain pairwise edge-disjoint trails. Since the support is a forest, all these trails are paths, and every vertex is an end of at most one of them. On each path add alternately $+h,-h,+h,\dots$ to $x$, or the opposite, each with probability $\frac12$, independently for different paths (Figure~\ref{fig:doubling}). All new values are nonnegative multiples of $2h$. Only the ends of the paths change their degree. The degree of such a vertex was an odd multiple of $h$, and it changes by $\pm h$. As the bounds in~\eqref{eq:gridcaps} are multiples of $2h$, they remain true in both cases.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\foreach \i/\s in {0/{+h},1/{-h},2/{+h},3/{-h},4/{+h}}{
  \pgfmathsetmacro{\y}{mod(\i,2)*.7} \pgfmathsetmacro{\z}{mod(\i+1,2)*.7}
  \draw[gray!75!black,line width=1.4pt] (\i*1.5,\y)--node[above,sloped]{$\s$}(\i*1.5+1.5,\z);}
\foreach \i in {0,2,4}{\node[ev] at (\i*1.5,0) {};}
\foreach \i in {1,3,5}{\node[od] at (\i*1.5,.7) {};}
\node[left=2pt] at (0,0) {$u$}; \node[right=2pt] at (7.5,.7) {$v$};
\end{tikzpicture}
\caption{One path of the doubling step. If its ends $u$ and $v$ have opposite parities, then both gain $h$ or both lose $h$, and the new degrees at the two ends of a free edge $uv$ are positively correlated.}
\label{fig:doubling}
\end{figure}

Let $W,d$ be the reserve and its degrees before this step, and let $d'$ be the new degrees. The multipliers $\ell_v=d'_v/d_v$ have mean one. Since $d'_v>0$ in both cases, they are less than $2$. If the two ends $u,v$ of a path are joined by a free edge, then they have opposite parities, and their degrees change in the same direction. Therefore $1\le\E(\ell_u\ell_v)\le2$ on all free edges. In case (b), the change of the balance on $V_0$ depends on at most $m$ signs, because a path that contributes to it contains a free crossing edge.

We apply Theorem~\ref{thm:choice}, with $\frac a2$ in place of $a$ and with one variable for each path. It gives a new reserve $W'$ with degrees $d'$ and
\begin{equation}\label{eq:gridstep}
  \frac{W'_{uv}}{d'_ud'_v}=\frac{1+O(n^{-a/8})}{c_{uv}}\cdot\frac{W_{uv}}{d_ud_v},\qquad c_{uv}=\E(\ell_u\ell_v)\in[1,2].
\end{equation}

\step{Step 3: the hypotheses hold in all doublings, with the same constants}
The factor in~\eqref{eq:gridstep} lies between $\frac13$ and $1+O(n^{-a/8})$. In each of the $i_*=O(\log n)$ doublings, all quotients $W_{uv}/(d_ud_v)$ are therefore at most $(1+o(1))n^{-a}\le n^{-a/2}$, which is (C1). After $i$ steps they are at least $3^{-i}n^{-B}/5$. For the provisional weight $Z$ of the next step the factor is exactly $1/c_{uv}\ge\frac12$; we use $\frac13$ in both cases, which leaves room for the error term. Since $d'\ge\eps\ge n^{-A}$ and $3^{i_*}\le3n^{1.6(3B+A+6)}$ by~\eqref{eq:gridsteps}, we get
\begin{equation}\label{eq:gridfloor}
  Z_{uv}\ge n^{-2A}\cdot\frac{3^{-i_*}n^{-B}}5\ge\tfrac1{15}\,n^{-B-2A-1.6(3B+A+6)}\ge n^{-B'} ,
\end{equation}
and, in the same way, $W'_{uv}\ge n^{-B'}$. These bounds do not depend on the step. In a good state the degrees of $Z$ are at most $4$, by~\eqref{eq:good}, and Lemma~\ref{lem:gap}(i) gives the horizontal gaps required in (C5), with the bound $n^{-B'-1}$. In case (b) the crossing weight of $Z$ is at least $mn^{-B'}$, as needed in (C6). The conditions (C2)--(C4) are clear: every variable determines two degrees, which are at most $2$. Hence the constants $K$ and $n_1$ of Theorem~\ref{thm:choice} are the same in all steps.

After the last step, the values of $x$ are multiples of $q$. The product of all upper factors is at most $(1+O(n^{-a/8}))^{i_*}=1+o(1)$. This gives the last part of~\eqref{eq:grid}, and~\eqref{eq:gridfloor} gives the floor.
\end{proof}

\subsection{The parameters}\label{subsec:parameters}
We now fix the parameters for the rest of Part~I. With $\tau=n^{-1/1000}$ as in~\eqref{eq:tau}, let
\begin{equation}\label{eq:parameters}
  \delta=\tau^6,\qquad w=1-10\delta,\qquad\kappa=10^{-5},\qquad\frac1q\text{ the power of two with }n^\kappa\le\frac1q<2n^\kappa .
\end{equation}
Thus $\frac12n^{-\kappa}<q\le n^{-\kappa}$. The number $q$ is much larger than $\tau$, which in turn is much larger than $\delta=n^{-6/1000}$. No attempt was made to optimize these exponents. They only have to separate the errors of different steps.

We apply Theorem~\ref{thm:grid} to the weights $f$ and $Y$ of Proposition~\ref{prop:ordering}, with $S$ the set of ends of descending edges, and with
\[
  \eps=10\delta,\qquad a=\tfrac1{2000},\qquad A=1,\qquad B=3 .
\]
The hypotheses hold for $n$ large: we have $r\ge c_0\tau^5\ge20\delta$, then $1+\tau\le w(1+q)$ and $\tau\le wq$, because $\tau$ and $\delta$ are $o(q)$, and finally $\eta(Y)=O(\tau)\le n^{-1/2000}$. We get a weight $x$ and a new reserve. \emph{From now on the letters $Y$ and $r$ denote this new reserve and its degrees.} By~\eqref{eq:grid},
\begin{equation}\label{eq:newreserve}
\begin{gathered}
  r=b-w\deg_x,\qquad10\delta\le r_v\le2,\qquad Y_e\ge n^{-33}\ (e\in R),\\
  \eta(Y)\le q^{50},\qquad Y_{uv}\le n^{-1/2}r_ur_v\ (uv\in R\setminus\cB).
\end{gathered}
\end{equation}
Indeed $6\cdot3+4\cdot1+11=33$, and the last two bounds follow from $\tau=o(q^{50})$ and $1/(n\tau^{10})=n^{-99/100}$. The ranks and the set $\cB$ are still those of Section~\ref{sec:ordering}.

\subsection{Where cycles close}\label{subsec:extremes}
We are going to select edges of the forest. A \emph{selection} is a set $G\subseteq\supp(x)$ with $\deg_G\le b$. All degrees in $M\cup G$ are then at most two, so its components are isolated vertices, paths and cycles. We look for a way to recognize a cycle from few of its vertices.

By~\eqref{eq:gridcaps}, there are three kinds of vertices of degree two in $M\cup G$: uncovered vertices with two edges of $G$; ends of descending edges that have received their only possible edge of $G$; and all other covered vertices with one edge of $G$. The vertices of the first two kinds are called \emph{doubled}. In our selection they will be rare. Note that an end of a descending edge may be doubled although only one selected edge touches it.

There is a second way in which a cycle can be created. A \emph{chord} is a free edge $uv$ whose ends are the two ends of a component of $M\cup G$ that is a path and contains at least one edge of $G$. If the reserve later uses the edge $uv$, it closes this path. In the end a chord will be chosen with probability equal to its weight, and then some selected edge has to be removed (Lemma~\ref{lem:blocklaw}). For this reason the weight of the chords has to be controlled from now on. A chord is never an edge of $G$ itself. Otherwise the component would consist of this edge alone, and would join two uncovered vertices.

Every edge of $G$ has a rank, the common rank of its two ends. Consider the edges of $G$ in one component of $M\cup G$, and among them those of largest and of smallest rank (Figure~\ref{fig:extremes}). The following lemma says that these extremes are attained at doubled uncovered vertices, if the component contains no end of a descending edge.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\foreach \y/\l in {0/{$k_-$},1/{},2/{$k_+$}}{\draw[gray!50,densely dotted] (-.4,\y)--(4.6,\y); \node[left] at (-.5,\y) {\l};}
\coordinate (u0) at (1.2,0); \coordinate (a0) at (.3,0); \coordinate (b0) at (2.1,0);
\coordinate (a1) at (.3,1); \coordinate (a2) at (1.2,1);
\coordinate (t0) at (2.4,2); \coordinate (c1) at (3.6,2); \coordinate (a3) at (1.2,2);
\draw[add] (a0)--(u0)--(b0);
\draw[mat] (a0)--(a1); \draw[add] (a1)--(a2); \draw[mat] (a2)--(a3);
\draw[mat] (b0) to[bend right=15] (c1);
\draw[add] (a3)--(t0)--(c1);
\node[ev,minimum size=8pt] at (u0) {}; \node[od] at (a0) {}; \node[od] at (b0) {};
\node[ev] at (a1) {}; \node[od] at (a2) {}; \node[ev] at (a3) {};
\node[od,minimum size=8pt] at (t0) {}; \node[ev] at (c1) {};
\node[below=4pt] at (u0) {doubled, even}; \node[above=4pt] at (t0) {doubled, odd};
\node at (2.1,-1.1) {a cycle};
\begin{scope}[xshift=6.6cm]
\foreach \y in {0,1,2}{\draw[gray!50,densely dotted] (-.4,\y)--(4.6,\y);}
\coordinate (v) at (0,0); \coordinate (mv) at (0,1); \coordinate (p) at (1,1); \coordinate (mp) at (1,2);
\coordinate (z) at (2.2,2); \coordinate (y) at (3.4,2); \coordinate (my) at (3.4,1); \coordinate (u) at (2.4,1);
\draw[mat] (v)--(mv); \draw[add] (mv)--(p); \draw[mat] (p)--(mp); \draw[add] (mp)--(z)--(y); \draw[mat] (y)--(my); \draw[add] (my)--(u);
\draw[blue!70!black,dashed] (v) to[bend right=25] (u);
\node[od] at (v) {}; \node[ev] at (mv) {}; \node[od] at (p) {}; \node[ev] at (mp) {}; \node[od,minimum size=8pt] at (z) {}; \node[ev] at (y) {}; \node[od] at (my) {}; \node[ev] at (u) {};
\node[below=3pt] at (v) {$v$}; \node[below right=0pt] at (u) {$u$}; \node[above=4pt] at (z) {doubled, odd};
\node at (2.1,-1.1) {a path with a chord $uv$ (dashed), $v$ covered};
\end{scope}
\end{tikzpicture}
\caption{Schematic pictures, with every vertex drawn at the height of its rank. Selected edges (blue) stay at one height. Matching edges (red) go up from their odd (black) to their even (white) end. The highest rank can only be reached at a doubled odd uncovered vertex, the lowest rank only at a doubled even one.}
\label{fig:extremes}
\end{figure}

\begin{lemma}[Extreme ranks]\label{lem:extremes}
Let $G$ be a selection, and let $\Gamma$ be a component of $M\cup G$ that contains an edge of $G$ and no vertex of $S$. Let $k_-$ and $k_+$ be the smallest and the largest rank of an edge of $G$ in $\Gamma$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $\Gamma$ be a cycle. Then $k_-<k_+$. Every edge of $G$ in $\Gamma$ of rank $k_+$ contains a doubled odd vertex of $U$, and every edge of $G$ in $\Gamma$ of rank $k_-$ contains a doubled even vertex of $U$.
\item Let $\Gamma$ be a path whose ends, $u$ even and $v$ odd, form a chord $uv\in\cB$. If $v$ is covered, then $k_+>k(v)$, and every edge of $G$ in $\Gamma$ of rank $k_+$ contains a doubled odd vertex of $U$ in the interior of $\Gamma$. If $u$ is covered, then $k_-<k(u)$, and every edge of $G$ in $\Gamma$ of rank $k_-$ contains a doubled even vertex of $U$ in the interior of $\Gamma$.
\end{enumerate}
\end{lemma}

Suppose that we arrive at a covered odd vertex along a selected edge. We continue along a matching edge, and this leads to a higher rank. The highest rank can therefore only be reached at an odd vertex without a matching edge. The proof has to deal with two exceptions: flat matching edges, along which the rank stays the same, and the place where a chord closes the path.

\begin{proof}
As $\Gamma$ avoids $S$, no matching edge in $\Gamma$ is descending. For every matching edge $e$ in $\Gamma$ we thus have $k(e^-)\le k(e^+)$, with equality only if $e$ is flat. Call a vertex of $\Gamma$ a \emph{carrier} if it lies on an edge of $G$. The largest rank of a carrier is $k_+$.

\step{A criterion}
Suppose that to every covered odd carrier $y$ we can assign an even carrier $y^+$ of $\Gamma$ such that
\begin{equation}\label{eq:successor}
  k(y)\le k(y^+),\quad\text{with equality only if both $y$ and $y^+$ lie on flat edges.}
\end{equation}
We claim that then \emph{every odd carrier of rank $k_+$ is uncovered}. Suppose that $y$ is a covered odd carrier of rank $k_+$. Then equality holds in~\eqref{eq:successor}, so $y^+$ lies on a flat edge and has rank $k_+$. Let $y^+y'$ be an edge of $G$; its odd end $y'$ also has rank $k_+$. By Proposition~\ref{prop:ordering}(iii), $y'$ is covered and does not lie on a flat edge. But~\eqref{eq:successor} for $y'$ is an equality as well, so $y'$ lies on a flat edge, a contradiction.

Exchanging parities and replacing $k$ by $-k$ gives a symmetric criterion. Suppose that to every covered even carrier $y$ we can assign an odd carrier $y^-$ with $k(y^-)\le k(y)$, with equality only if both lie on flat edges. Then every even carrier of rank $k_-$ is uncovered.

\step{Cycles}
Let $\Gamma$ be a cycle. All its vertices have degree two, so a covered vertex and its partner are both carriers. Both criteria apply, with $y^\pm=M(y)$. An edge of $G$ of rank $k_+$ has an odd end, which is a carrier of rank $k_+$ and hence uncovered, so that its two edges in $\Gamma$ belong to $G$. The same argument works for $k_-$. If $k_-=k_+$, then both ends of an edge of $G$ would be uncovered, which is impossible as $U$ is independent. This proves (i).

\step{Passing over a chord}
Let $uv\in\cB$ be as in (ii), and suppose that \emph{both} $u$ and $v$ are covered. We claim that
\begin{equation}\label{eq:overchord}
  k(M(u))\le k(M(v)),\quad\text{with equality only if both lie on flat edges.}
\end{equation}
Suppose first that $\Yhold_{uv}>0$. Then $k(u^*)+\nu\le k(v^*)$ by Proposition~\ref{prop:ranks}(iii). Since $u^*\in\{u,M(u)\}$ and the matching edge at $u$ is not descending, $k(M(u))\le k(u^*)$. Similarly $k(v^*)\le k(M(v))$, and the inequality follows. In case of equality $\nu=0$, hence $u^*=u$ and $v^*=v$, and the ranks are equal along both matching edges, which are therefore flat. Suppose now that $uv$ belongs to the support of $\Ymov$, the weight that was moved from $f$ to the reserve in Section~\ref{subsec:level}. Then $k(u)=k(v)$. As both ends are covered, both lie on flat edges, and all four ranks are equal.

\step{Paths}
Let $\Gamma$ be as in (ii) and let $v$ be covered. All vertices of $\Gamma$ except $u$ and $v$ have degree two; if they are covered, they are carriers. A covered end of $\Gamma$ is not a carrier, because its only edge is its matching edge. Moreover $M(v)\ne u$ because $uv$ is free, and hence $M(v)$ is a carrier.

We check the first criterion. Let $y$ be a covered odd carrier. Then $y\ne v$, and $M(y)$ is an even vertex of $\Gamma$. If $M(y)\ne u$, then $M(y)$ is a carrier, and we take $y^+=M(y)$. If $M(y)=u$, then $u$ is covered, and we take $y^+=M(v)$. In this case~\eqref{eq:successor} is precisely~\eqref{eq:overchord}. By the criterion, every odd carrier of rank $k_+$ is uncovered. Such a vertex is neither $u$, which is even, nor $v$, which is covered. It therefore lies in the interior of $\Gamma$ and is doubled.

It remains to show that $k_+>k(v)$. We know that $k(v)\le k(M(v))\le k_+$, and we suppose that $k_+=k(v)$. Then $vM(v)$ is flat, and an edge $M(v)y'$ of $G$ has rank $k_+$. Its odd end $y'$ is uncovered, as we have just seen. But no edge of $f$ joins a vertex on a flat edge to an uncovered vertex, a contradiction.

The case where $u$ is covered follows in the same way from the symmetric criterion, again with~\eqref{eq:overchord}.
\end{proof}

In summary, a cycle needs two rare events, at two different ranks. Suppose that we go through the ranks in increasing order. Then the last selected edges of the cycle belong to doubled odd vertices, and at that time the rest of the cycle is already known. If we go through the ranks in decreasing order, the same is true for doubled even vertices. The selection will exploit this.

\section{Selecting edges: the statement}\label{sec:selection}

We now select edges of the forest at random. This section states precisely what the selection achieves. The proof takes up Sections~\ref{sec:tree}--\ref{sec:selectionproof}, and the rest of the paper uses only the statement.

\subsection{What the selection starts from}\label{subsec:data}
We collect the results of Sections~\ref{sec:ordering} and~\ref{sec:grid}, with the parameters $\delta,w,q$ of~\eqref{eq:parameters}. We put
\[
  B_0=33,\qquad\zeta=q^{1/3}.
\]

\begin{definition}[Selection data]\label{def:data}
Let $M$ be a maximal matching in case \textup{(a)} or \textup{(b)}. \emph{Selection data} for $M$ consist of a function $k:V\to\R$, two weights $x$ and $Y$ on $R$, and a set $\cB\subseteq R$ with the following properties. A matching edge is \emph{flat} if both its ends have the same value of $k$, and \emph{descending} if its odd end has a larger value than its even end. Let $\Mlev$ be the set of flat edges and $S$ the set of ends of descending edges.
\begin{enumerate}[label=\textup{(D\arabic*)},leftmargin=3em]
\item \emph{Order.} $k(v)\le k(u)$ for every free edge $uv$ with $u$ even and $v$ odd.
\item \emph{Forest.} The values of $x$ are multiples of $q$. Its support is a forest, and $k(u)=k(v)$ for every edge $uv$ of the support. We have $\deg_x\le q$ on $S$, $\deg_x\le1+q$ on $U$, and $\deg_x\le1$ at all other vertices. No edge of the support joins two vertices of $V(\Mlev)$, or a vertex of $V(\Mlev)$ and a vertex of $U$.
\item \emph{Reserve.} The degrees of $Y$ are $r=b-w\deg_x$, and $10\delta\le r\le2$. Moreover $Y_e\ge n^{-B_0}$ for all $e\in R$, $\eta(Y)\le q^{50}$, and $Y_{uv}\le n^{-1/2}r_ur_v$ for $uv\in R\setminus\cB$.
\item \emph{Extreme ranks.} The two assertions of Lemma~\ref{lem:extremes} hold for every $G\subseteq\supp(x)$ with $\deg_G\le b$.
\end{enumerate}
\end{definition}

\begin{proposition}[Existence]\label{prop:data}
For $n$ large, every maximal matching in case \textup{(a)} or \textup{(b)} has selection data.
\end{proposition}

\begin{proof}
Take the ranks $k$ and the set $\cB$ of Section~\ref{sec:ordering}, and the weights $x$ and $Y$ of Section~\ref{subsec:parameters}. Then (D1) is Proposition~\ref{prop:ordering}(v). The support of $x$ is contained in that of $f$, so (D2) follows from~\eqref{eq:gridcaps} and Proposition~\ref{prop:ordering}(iii). Property (D3) is~\eqref{eq:newreserve}, and (D4) is Lemma~\ref{lem:extremes}.
\end{proof}

\subsection{What is random, and what we want}\label{subsec:want}
We are going to choose a random set $G\subseteq\supp(x)$ with $\deg_G\le b$. A selected edge counts with weight $w$, slightly less than one. After the selection the reserve therefore has to supply the degrees
\begin{equation}\label{eq:d}
   d=b-w\deg_G,\qquad\text{and we put}\qquad\ell_v=\frac{d_v}{r_v} .
\end{equation}
If every edge $e$ is selected with probability $x_e$, then $d_v$ has mean $r_v$, and $\ell_v$ has mean one. As in Section~\ref{subsec:model}, the natural candidate for the new reserve is $Y_{uv}\ell_u\ell_v$.

After the selection we have to find a weight with degrees $d$. This is a flow problem, and it can fail for two reasons: a set of vertices demands too much, or too much weight is lost on chords. The properties (S1)--(S6) of the following theorem are made to exclude both.

\emph{Sets that demand too much.} For a set $A\subseteq V$ and a function $z$ on $V$, the \emph{excess} of $z$ on $A$ is
\begin{equation}\label{eq:excess}
  \mathrm{ex}_z(A)=\sum_{v\in A}z_v-\tfrac12\sum_{v\in V}z_v .
\end{equation}
It compares the demand of $A$ with half of the total demand, and Section~\ref{sec:flow} will show that a flow fails because of a set whose excess is too large. To describe the fluctuations of the excess, we use the function
\begin{equation}\label{eq:hat}
  \widehat A_v=\begin{cases}1&\text{if $v$ is even and }v\in A,\text{ or if $v$ is odd and }v\notin A,\\0&\text{otherwise.}\end{cases}
\end{equation}
which exchanges $A$ and its complement on the odd vertices. Every free edge joins vertices of different parity. Therefore $\widehat A$ takes different values at its two ends if and only if both ends are in $A$ or both are outside $A$. We write $\bd(A)$ for the number of these free edges, the \emph{boundary} of $\widehat A$. If $z$ has balance zero, then
\begin{equation}\label{eq:excessbalance}
  \mathrm{ex}_z(A)=\sum_v\sigma_vz_v\widehat A_v .
\end{equation}
Hence the excess of the degrees of a weight only depends on the edges that are counted by $\bd(A)$. The sets that could obstruct the flow may contain half of all vertices, but they have a small boundary. Property (S3) says that the excess of $d$ on such a set hardly fluctuates. The reason is that, within one tree, the total signed degree of a connected piece depends only on the edges that leave it. Properties (S1) and (S2) say that the selection has the right marginals, and that degrees are as concentrated as for independent choices.

\emph{Weight lost on chords.} Recall that a chord is a free edge joining the two ends of a component of $M\cup G$ that is a path and has at least one edge in $G$. After the selection we must not use chords, since they close paths. For a chord outside $\cB$ this is no problem, because its weight is tiny anyway. The chords in $\cB$ may carry noticeable weight, and this weight is lost. Property (S6) says that on every list of edges fixed in advance, almost no weight is lost. This is the most delicate property, because the choices in all ranks together decide which edges are chords. The list must not depend on the selection; Section~\ref{sec:flow} shows how to live with this restriction.

\emph{Cycles.} The two aims of the selection pull in opposite directions. In order to avoid cycles, the choices have to be correlated, whereas for the flow, sums of the $\ell_v$ and of the products $\ell_u\ell_v$ should be concentrated as if the choices were independent. We reach both aims at the price of a few exceptional vertices, the \emph{unresolved} ones. They are doubled vertices at which we cannot exclude a cycle. Properties (S4) and (S5) say that every cycle can be opened at an unresolved vertex, and that these vertices are few and scattered. In Section~\ref{subsec:opening} we remove one selected edge at each of them and repair the damage. The radius $H$ and the exponent $p$ in (S5) will be chosen there.

\begin{theorem}[Selection]\label{thm:selection}
There are absolute constants $c,C>0$ and $n_{\mathrm S}$, and for all integers $H,p\ge1$ a sequence $u_n(H,p)\to0$, such that the following holds for all $n\ge n_{\mathrm S}$ and all selection data in dimension $n$. There is a random pair $(G,\cT)$ with finitely many values, where $G\subseteq R$ and $\cT\subseteq V$, with the following properties. Here $d$ and $\ell$ are defined by~\eqref{eq:d}.
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=3em]
\item \emph{Selected edges.} Always $G\subseteq\supp(x)$, $\deg_G\le b$ and $\cT\subseteq U\cup S$. Every vertex of $\cT$ has degree two in $M\cup G$ and lies on an edge of $G$. For every $e\in R$ we have $\Prob(e\in G)=x_e$.
\item \emph{Concentration of degrees.} For all real numbers $(a_v)_{v\in V}$,
\[
  \log\E\exp\Bigl(\sum_va_v\bigl(\deg_G(v)-\deg_x(v)\bigr)\Bigr)\le2\sum_va_v^2 .
\]
\item \emph{Concentration of the excess.} For every deterministic set $A\subseteq V$ and all real $\lambda$,
\[
  \log\E\exp\bigl(\lambda\,\mathrm{ex}_{d-r}(A)\bigr)\le C\lambda^2\,\bd(A).
\]
\item \emph{Cycles.} Every cycle of $M\cup G$ contains a vertex of $\cT$.
\item \emph{Unresolved vertices are scattered.} For all integers $H,p\ge1$ the following two bounds hold simultaneously with probability at least $1-u_n(H,p)$: every ball of radius $H$ in $Q_n$ contains at most $n^2$ vertices of $\cT$; and in case \textup{(b)}, at most $mn^{-p}$ vertices of $\cT$ lie on free crossing edges.
\item \emph{Lists.} Let $J$ be the set of chords whose component contains no vertex of $\cT$. For every deterministic matching $\cL\subseteq R$ with $l\ge1$ edges, all deterministic numbers $0\le y_e\le1$ and all $z>0$,
\[
  \Prob\Bigl(\sum_{uv\in\cL\setminus(J\cap\cB)}y_{uv}\ell_u\ell_v<(1-C\zeta)\sum_{e\in\cL}y_e-z\Bigr)\le C\exp\Bigl(-\frac{cq^4z^2}l\Bigr).
\]
\end{enumerate}
The random pair depends neither on $H$ nor on $p$.
\end{theorem}

\begin{remark}\label{rem:cap}
The bound $n^{-1/2}r_ur_v$ in (D3) is required only outside $\cB$. For edges in $\cB$ we have only the weaker ratio $q^{50}$. This is why (S6) excludes $J\cap\cB$, and why (D4) is formulated for chords in $\cB$.
\end{remark}

We note some immediate consequences. By (S1), (D2) and (D3), we always have
\begin{equation}\label{eq:immediate}
   10\delta\le d_v\le2,\qquad\ell_v\le\frac3q,\qquad\E\ell_v=1 .
\end{equation}
The first bound holds since $d_v=b_v-w\deg_G(v)$ and $\deg_G(v)\le b_v$. If $v$ is covered and $\deg_x(v)\in\{0,1\}$, then $\deg_G(v)$ is a variable with values in $\{0,1\}$ and mean $0$ or $1$, so $\deg_G(v)=\deg_x(v)$ and $\ell_v=1$. Any other covered vertex has $\deg_x(v)\le1-q$ by (D2), so $r_v\ge q$, and $d_v\le1$. An uncovered vertex has $r_v\ge1-q$ and $d_v\le2$. In particular,
\begin{equation}\label{eq:rlarge}
   r_v\ge q\quad\text{for every vertex $v$ whose degree $\deg_G(v)$ is not constant.}
\end{equation}
Finally, every vertex is an end of at most one path, so $J$ is a matching.

\subsection{Plan of the proof}\label{subsec:selectionplan}
Every edge of the forest has a rank, so the forest splits into one forest for each rank.
\begin{itemize}[leftmargin=2em]
\item Section~\ref{sec:tree} deals with a single tree. It defines the law of the selection inside a tree and proves concentration. Then it describes an order in which the choices are revealed, such that the doubled vertices are announced one at a time, each with a small conditional probability.
\item Section~\ref{sec:ranks} combines the ranks. Its main result, Theorem~\ref{thm:intervals}, is a general statement about sequences of random variables. We may forbid pairs of unlikely events in different ranks without changing the law of any single rank, and without losing concentration.
\item Section~\ref{sec:selectionproof} chooses the forbidden pairs. By Lemma~\ref{lem:extremes}, a cycle is visible at its two extreme ranks, so forbidding pairs of announcements is sufficient. The section then proves (S1)--(S6).
\end{itemize}

\section{Selecting edges in one tree}\label{sec:tree}

The next three sections prove Theorem~\ref{thm:selection}. In this section we consider a single rank, whose forest edges form trees, and describe how edges of a tree are selected at random.

\emph{What we need.} A cycle can be closed by a doubled odd vertex at its highest rank together with a doubled even vertex at its lowest rank. In Section~\ref{sec:ranks} we will correlate different ranks in such a way that two dangerous events of this kind do not occur together. This is only possible if each of them is unlikely \emph{at the moment when it is announced}. We therefore have to reveal the selection step by step, in such a way that doubled vertices come as small surprises.

\emph{Why this is not automatic.} Suppose that an uncovered vertex $h$ has two forest edges, of weights $1$ and $q$. Then $h$ is doubled with probability $q$ only. But as soon as we know that the edge of weight $q$ was selected, $h$ is doubled for sure. The right moment for the announcement is therefore the moment when the edge of weight $q$ is decided, and this may happen far away in the tree. The solution is to reveal at once an entire chain of decisions that depend on each other.

This requires some vocabulary, which is used in this section and the next two. Table~\ref{tab:glossary} collects it for reference; every word is explained where it first occurs.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}L{3.2cm}L{10.6cm}@{}}
\toprule
Word & Meaning\\
\midrule
critical vertex & a vertex of $U\cup S$ of degree $1+q$, artificial edges included; only critical vertices can be doubled. All others are \emph{ordinary}\\
watched vertex & a vertex of the parity whose doubled vertices are being announced\\
certificate & partial information on an unwatched vertex: if it is $1$, the degree of the vertex is minimal\\
to decide a vertex & to reveal which edge to a child is selected\\
designated child & the child that a critical vertex selects whenever the edge to its parent is not selected\\
signal & the news that the edge to a child is in its unlikely state\\
step & one decision or designation, and all decisions that it triggers\\
announcement & the event that a step reveals a doubled watched vertex\\
early, late & the time at which an announcement is read; vertices with a late announcement are left unresolved\\
\bottomrule
\end{tabular}
\par\medskip
\caption{Vocabulary for the selection in one rank.}
\label{tab:glossary}
\end{table}

\subsection{The law}\label{subsec:treelaw}
Fix a rank. All trees in this section are components of the graph of forest edges of this rank, that is, of the edges $e$ with $x_e>0$. Since $U$ is independent, every edge has a covered end, and hence $x_e\le1$ by (D2).

To treat the ends of descending edges in the same way as uncovered vertices, we add for each $v\in S$ an artificial leaf of opposite parity, joined to $v$ by an edge of weight one. This edge is always selected, and it is not part of $G$. The two ends of a descending edge have different ranks, and we do not connect them.

In this section, $x$ includes the artificial edges. A vertex of $U\cup S$ is called \emph{critical} if $\deg_x(v)=1+q$. These are the vertices that may be doubled. All other vertices, artificial leaves included, are \emph{ordinary}; they satisfy $\deg_x(v)\le1$. Root every tree at a leaf, or at its only vertex. The root is ordinary, since all weights are at most one, and therefore every critical vertex $v$ has a parent. We denote by $y_\uparrow$ the weight of the edge from $v$ to its parent, with $y_\uparrow=0$ at the root, and by $y_\downarrow$ the total weight of the edges from $v$ to its children. At a critical vertex $y_\uparrow+y_\downarrow=1+q$, and $y_\uparrow\ge q$, because it is a positive multiple of $q$.

\medskip
\noindent\fbox{\parbox{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}{\textbf{Selection rule.} Go from the root downwards. At every vertex, at most one edge to a child is selected.
\begin{itemize}[leftmargin=1.6em]
\item \emph{Ordinary vertex.} If the edge to the parent is selected, select no child. Otherwise select a child joined by weight $y$ with probability $y/(1-y_\uparrow)$, and no child with the remaining probability.
\item \emph{Critical vertex.} Designate one child, where a child joined by weight $y$ is designated with probability $y/y_\downarrow$. If the edge to the parent is not selected, select the designated child. If it is selected, select the designated child as well with probability $q/y_\uparrow$.
\end{itemize}
Choices at different vertices are independent.}}
\medskip

At a critical vertex, some child is selected with probability $(1-y_\uparrow)+y_\uparrow\cdot\frac q{y_\uparrow}=y_\downarrow$. By induction from the root, every edge is selected with probability equal to its weight. A critical vertex is \emph{doubled}, that is, has two selected edges, with probability $q$. An ordinary vertex has at most one selected edge. Let $\mathsf g_v$ be the number of selected edges at $v$, artificial ones included.

We first show that sums over a tree are concentrated. If an edge is selected, this makes the degrees at both its ends larger, and it makes the selection of the other edges at these ends less likely. The influence of an edge thus changes its sign at every step along the tree, and this is why the next lemma distinguishes parities. Its second part says that sums are as concentrated as if their terms were independent.

\begin{lemma}[Concentration in one rank]\label{lem:treeconcentration}
The degrees $\mathsf g_u,\mathsf g_v$ of two distinct vertices have nonnegative covariance if $u,v$ have opposite parities, and nonpositive covariance otherwise. This remains true if the law is multiplied by nonnegative factors, each depending on a single degree or on the state of a single edge, and normalized.

Moreover, let $\Sigma=\sum_ja_jH_j$ with real $a_j$, where each $H_j$ is a degree $\mathsf g_v$ or a product of two decreasing functions, with values in $[0,1]$, of the degrees of two vertices of opposite parities. If the vertices occurring in different terms are distinct, then
\[
  \log\E e^{\Sigma-\E\Sigma}\le\sum_ja_j^2 .
\]
\end{lemma}

\begin{proof}
\step{Structure of the law}
We consider the modified law from the start, with the additional factors. The state of an edge separates the tree into two branches, which are independent given this state. This is clear for the selection rule, and factors that depend on one degree or on one edge do not destroy it. Hence the law of the edges at a single vertex $v$ is the one in the selection rule, multiplied by one factor for each edge at $v$, depending on its state, and by one factor depending on $\mathsf g_v$, and normalized. We omit states of probability zero.

\step{Two edges at a vertex}
We claim that the indicators of two distinct edges at $v$ have covariance at most zero. At an ordinary vertex at most one edge is selected. At a critical vertex the same is true for two edges to children. Let $\1_\uparrow$ be the indicator of the edge to the parent of a critical vertex, and $\1_\downarrow$ the indicator that some child is selected. They are never both zero, so their covariance is at most zero. Given $\1_\downarrow=1$, the identity of the selected child is independent of $\1_\uparrow$: this is so in the selection rule, and on this event the factor of $\mathsf g_v$ depends on $\1_\uparrow$ only, while the factors of the edges to the children depend on the identity only. The covariance of $\1_\uparrow$ with the indicator of a particular child is therefore a nonnegative multiple of that of $\1_\uparrow$ and $\1_\downarrow$.

Next, the indicator of every edge at $v$ has nonnegative covariance with $\mathsf g_v$. At an ordinary vertex $\mathsf g_v\in\{0,1\}$ is the sum of the indicators, at most one of which is nonzero. At a critical vertex $\mathsf g_v=1+\1_\uparrow\1_\downarrow$. The covariance of $\1_\uparrow\1_\downarrow$ with $\1_\uparrow$ and with $\1_\downarrow$ is nonnegative, and for a particular child we use again the independence of its identity.

\step{Along a path}
If $X$ and $Y$ are independent given a nonconstant random variable $I$ with two values, then their conditional means are affine functions of $I$, and
\[
  \Cov(X,Y)=\frac{\Cov(X,I)\,\Cov(I,Y)}{\Var(I)} .
\]
Let $u,v$ be two vertices of a tree at distance $s\ge1$, and apply this formula to the states of all $s$ edges on the path between them. If one of these edges has a constant state, then $\mathsf g_u$ and $\mathsf g_v$ are independent. Otherwise $\Cov(\mathsf g_u,\mathsf g_v)$ is a product of two nonnegative numbers, for the two ends, of $s-1$ nonpositive numbers, for the vertices in between, and of a positive number. Its sign is thus $(-1)^{s-1}$, or it is zero. Since degrees in different trees are independent, this proves the first part of the lemma.

\step{Bits with a constant sum}
Every degree $\mathsf g_v$ takes at most two values, and we encode it by a bit $\mathsf t_v$. For even $v$ let $\mathsf t_v=1$ if $\mathsf g_v$ takes the larger of its two possible values, and for odd $v$ let $\mathsf t_v=1$ if it takes the smaller one; here the possible values are $1,2$ for a critical vertex and $0,1$ for an ordinary one. By the first part, two distinct bits have covariance at most zero, and this remains true after fixing the values of some others. As every edge has one even and one odd end, $\sum_v\sigma_v\mathsf g_v=0$. So \emph{the sum of all bits $\mathsf t_v$ is constant}.

Suppose that some of the bits have been revealed, and that we reveal another nonconstant bit $\mathsf t_u$. Let $\Prob_0$ and $\Prob_1$ be the two conditional laws. For every other vertex $v$, the probability of $\mathsf t_v=1$ is not larger under $\Prob_1$ than under $\Prob_0$. As the sum is constant,
\begin{equation}\label{eq:unitvariation}
  \sum_{v\ne u}\bigl(\Prob_0(\mathsf t_v=1)-\Prob_1(\mathsf t_v=1)\bigr)=1 .
\end{equation}

\step{Variation of a term}
We bound the change of the conditional mean of a term $H_j$ whose vertices are still unknown, when we pass from $\Prob_0$ to $\Prob_1$. We claim that it is at most the sum of the summands in~\eqref{eq:unitvariation} belonging to its vertices. This is clear if $H_j$ is a degree. A decreasing function of a degree with values in $[0,1]$ is a convex combination of $0$, of $1$ and of the indicator that the degree is minimal. It therefore remains to consider the event that $\mathsf g_v$ and $\mathsf g_{v'}$ are both minimal, where $v$ is odd and $v'$ is even. This event is $\mathcal X\cap\mathcal Y$ with $\mathcal X=\{\mathsf t_v=1\}$ and $\mathcal Y=\{\mathsf t_{v'}=0\}$. After fixing $\mathsf t_v$, the sign of the covariances gives $\Prob_1(\mathcal Y\mid\mathcal X)\ge\Prob_0(\mathcal Y\mid\mathcal X)$. Hence
\[
  \Prob_1(\mathcal X\cap\mathcal Y)\ge\Prob_1(\mathcal X)\,\Prob_0(\mathcal Y\mid\mathcal X)\ge\Prob_0(\mathcal X\cap\mathcal Y)-\bigl(\Prob_0(\mathcal X)-\Prob_1(\mathcal X)\bigr).
\]
In the same way, $\Prob_1(\mathcal X\mid\mathcal Y)\le\Prob_0(\mathcal X\mid\mathcal Y)$ gives $\Prob_1(\mathcal X\cap\mathcal Y)\le\Prob_0(\mathcal X\cap\mathcal Y)+(\Prob_1(\mathcal Y)-\Prob_0(\mathcal Y))$. If a condition has probability zero, the corresponding bound is trivial. This proves the claim.

\step{Conclusion}
Reveal the bits term by term, in the order of decreasing $|a_j|$. When we reveal a bit of the $j$th term, the two possible values of the conditional mean of $\Sigma$ differ by at most $2|a_j|$: at most $|a_j|$ from this term, and at most $|a_j|$ from all later terms together, by~\eqref{eq:unitvariation} and since their coefficients are not larger. A centered random variable $X$ with values in an interval of length $s$ satisfies $\E e^X\le e^{s^2/8}$ (Hoeffding~\cite{Hoe63}). As there are at most two bits in each term, $\log\E e^{\Sigma-\E\Sigma}\le\sum_j2\cdot\frac{(2a_j)^2}8=\sum_ja_j^2$.
\end{proof}

\subsection{Certificates}\label{subsec:certificates}
From now on we fix one of the two parities. We will announce the doubled vertices of this parity, and we call its vertices \emph{watched}. The other vertices are \emph{unwatched}. In Section~\ref{sec:selectionproof} we use this once for the odd and once for the even vertices.

Before we begin with the announcements, we give away some information about the unwatched vertices. The reason will become clear in Section~\ref{subsec:lists}: there we need lower bounds for the multipliers $\ell_v$ at many unwatched vertices, and we need them \emph{before} any announcement is made. The multiplier $\ell_v$ is large if the degree $\mathsf g_v$ is minimal, so we would like to reveal for which unwatched $v$ this is the case.

This is dangerous. Consider again a watched vertex $h$ with two edges, of weights $1$ and $q$, and let $s$ be the end of the second edge. If $s$ has no other edge, then ``the degree of $s$ is not minimal'' means that $hs$ is selected, and hence that $h$ is doubled. The announcement would come with this information, without any warning. Therefore we blur it. For an unwatched vertex $v$ let $\mathsf i_v$ be the indicator of the event that $\mathsf g_v$ takes its minimal value. Let $\mathsf f_v$ be independent random bits, with $\Prob(\mathsf f_v=1)=1-\zeta$, where $\zeta=q^{1/3}$ as in Section~\ref{subsec:data}. The \emph{certificate} of $v$ is
\[
   \mathsf c_v=\mathsf i_v\,\mathsf f_v .
\]
If $\mathsf c_v=1$, the degree of $v$ is certainly minimal, whereas for $\mathsf c_v=0$ both values are still possible. We reveal all certificates, and nothing else. In the example, $h$ is doubled with conditional probability $q/(q+(1-q)\zeta)$ if $\mathsf c_s=0$. This is about $q/\zeta=\zeta^2$, which is still small, and the next lemma says that this is the worst case.

\begin{lemma}[Price of the certificates]\label{lem:certificates}
Conditionally on any possible value of all certificates, every critical watched vertex is doubled with probability at most $q/\zeta=\zeta^2$.
\end{lemma}

\begin{proof}
We use the bits $\mathsf t_v$ of the last proof. If necessary we replace all of them by $1-\mathsf t_v$, so that $\mathsf t_h=1$ means that $h$ is doubled, for critical watched $h$. Then $\mathsf t_v=\mathsf i_v$ for the unwatched vertices $v$ whose degree is not constant. Vertices with constant degree give no information, since then $\mathsf c_v=\mathsf f_v$.

If $\mathsf c_v=1$, then $\mathsf t_v=1$, whereas if $\mathsf c_v=0$, then the law is multiplied by the factor $\zeta^{\mathsf t_v}$, up to normalization. Let $\mathcal Z$ be the set of unwatched vertices $v$, with nonconstant degree, for which $\mathsf c_v=0$. Since the sum of all bits is constant,
\[
  \prod_{v\in\mathcal Z}\zeta^{\mathsf t_v}\quad\text{is proportional to}\quad\prod_{v\notin\mathcal Z}\zeta^{-\mathsf t_v}.
\]
We impose first the conditions $\mathsf t_v=1$ for $\mathsf c_v=1$, and the factors $\zeta^{-\mathsf t_v}$ for $v\ne h$. All of these are increasing functions of a bit different from $\mathsf t_h$. Since distinct bits have nonpositive covariance, also after the previous modifications, none of them increases the mean of $\mathsf t_h$. This mean is now some $p\le q$. The last factor $\zeta^{-\mathsf t_h}$ changes it to $p/(p+\zeta(1-p))\le p/\zeta\le q/\zeta$.
\end{proof}

After the certificates have been revealed, the selection still follows a rule of the same kind, with new weights. Indeed, let the \emph{new weight} of an edge be its conditional probability of being selected, given the certificates. At an ordinary vertex these numbers determine the law of the edges. At a critical vertex $h$, let $q_h$ be the conditional probability that $h$ is doubled, and let $y_\uparrow,y_\downarrow$ now refer to the new weights. Then
\begin{equation}\label{eq:newweights}
   q_h\le y_\uparrow,\qquad y_\downarrow=1+q_h-y_\uparrow\le1 .
\end{equation}
If the edge to the parent is not selected, then some child is selected. If it is selected, then a child is selected as well with probability $q_h/y_\uparrow$. By the proof of Lemma~\ref{lem:treeconcentration}, the identity of the selected child is independent of the edge to the parent. Hence the selection rule applies with the new weights and with $q_h$ in place of $q$. (If $y_\uparrow=1$ at an ordinary vertex, the edge to the parent is always selected, and the quotient $y/(1-y_\uparrow)$ is not needed.) If $q_h=0$, we treat $h$ as an ordinary vertex. The new weights need not be multiples of $q$, and some may vanish. By Lemma~\ref{lem:certificates}, $q_h\le\zeta^2$ if $h$ is watched.

\subsection{Steps and signals}\label{subsec:order}
In the rest of this section the certificates are given, all weights are new weights, and all probabilities are conditional on the certificates. We reveal the selection in a certain order, which has no influence on its law.

To \emph{decide} a vertex means to reveal which of the edges to its children is selected, if any. We assume that the state of the edge to its parent is known at this moment, and we use the selection rule. If a watched critical vertex is decided and turns out to be doubled, then this is an \emph{announcement}. The simplest procedure would be to decide one vertex after the other, from the root to the leaves. We have seen that this does not work: an unlikely event at some vertex may have the consequence that a doubled vertex further down becomes likely. We therefore do not stop at an unlikely event, but decide the next vertex at once, \emph{in the same step}, and go on until nothing unlikely is pending. The following example shows how this works, before we state the rules.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\coordinate (r) at (0,0); \coordinate (w) at (2.5,0); \coordinate (h) at (5.0,0); \coordinate (z1) at (7.4,.75); \coordinate (z2) at (7.4,-.75);
\draw[line width=1.4pt,gray!75!black] (r)--node[above]{$1-2q$}(w)--node[above]{$2q$}(h)--node[above,sloped]{$1-2q$}(z1) (h)--node[below,sloped]{$q$}(z2);
\node[ev] at (r) {}; \node[ev,minimum size=8pt] at (h) {};
\foreach \p in {w,z1,z2}{\node[od] at (\p) {};}
\node[above=4pt] at (r) {$o$}; \node[above=4pt] at (w) {$w$}; \node[above=5pt] at (h) {$h$}; \node[right=3pt] at (z1) {$z_1$ (heavy child)}; \node[right=3pt] at (z2) {$z_2$};
\draw[add,densely dashed,-{Latex[length=1.8mm]}] (.15,-.35) to[bend right=18] node[below]{``not selected''} (2.35,-.35);
\draw[add,densely dashed,-{Latex[length=1.8mm]}] (2.65,-.35) to[bend right=18] node[below]{``selected''} (4.85,-.35);
\end{tikzpicture}
\caption{The example. The watched vertices are white, and $h$ is the only critical one. The arrows show the signals in the step of the root $o$, if the edge $ow$ is not selected. The child $z_1$ is called heavy because its edge has a weight larger than $\frac23$.}
\label{fig:fivetree}
\end{figure}

\medskip
\noindent\fbox{\parbox{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}{\textbf{An example from beginning to end.} Consider the tree in Figure~\ref{fig:fivetree} with the root $o$ and the weights given there; we ignore certificates. The vertex $h$ has $y_\uparrow=2q$ and $y_\downarrow=1-q$, and it is doubled with probability $q$.

\emph{Preparation of $h$.} The child $z_1$ is designated with probability $\frac{1-2q}{1-q}$, and $z_2$ with probability $\frac q{1-q}$. In the second case the edge $hz_1$ will not be selected, although its weight is close to $1$. Since this is unlikely, a signal is sent to $z_1$.

\emph{Step of $o$.} With probability $1-2q$ the edge $ow$ is selected. This is the likely case, and the step ends. In the later step of $w$ no child is selected, and in the step of $h$ the edge to the parent is absent, so $h$ takes its designated child and is not doubled.

With probability $2q$ the edge $ow$ is \emph{not} selected. This is a signal to $w$, which is decided immediately and selects $h$ with probability $\frac{2q}{1-(1-2q)}=1$. The edge $wh$ has weight $2q<\frac12$, so this is a signal to $h$, which is now decided as well. The edge to its parent is selected, and with probability $\frac q{y_\uparrow}=\frac12$ it also takes its designated child. In this case $h$ is announced; otherwise, if $z_1$ was designated, there is a last signal to $z_1$.

\emph{Conclusion.} The vertex $h$ can only be announced in the step of $o$, and there with probability $2q\cdot\frac12=q$. If we had decided $o$, $w$ and $h$ in three separate steps, then after an unlucky decision at $o$ the announcement of $h$ would have come with conditional probability $\frac12$.}}
\medskip

\emph{Signals.} When a vertex is decided, it may send a \emph{signal} to one of its children, which reports that the edge to this child is in an unlikely state. There are two cases. A watched vertex sends a signal to a child joined by weight $y>\frac23$ if this edge is \emph{not} selected; the signal has probability $1-y$. An unwatched vertex sends a signal to a child joined by weight $y<\frac12$ if this edge is selected; the signal has probability $y$. The two rules fit together: a watched vertex can only be doubled if the edge to its parent is selected, and an unwatched vertex is most likely to select a child when the edge to its own parent is absent. Signals of probability zero are ignored. A vertex that receives a signal is decided immediately, and it may send a signal in turn.

A vertex sends at most one signal when it is decided. For an unwatched vertex this is clear, since at most one child is selected. By~\eqref{eq:newweights} a watched vertex has at most one child joined by weight larger than $\frac23$, which we call the \emph{heavy} child.

\emph{Steps.} A \emph{step} consists of one decision, or one designation, together with all decisions that it triggers through signals. Its \emph{result} is the list of everything that is revealed in this step. The steps are carried out in two rounds.

The first round is the \emph{preparation}. For every critical watched vertex, we reveal which child is designated; this does not depend on the edge to the parent. If there is a heavy child and another child is designated, then the edge to the heavy child will certainly not be selected, and we send the signal to the heavy child at once. We go from the leaves towards the root, with one step for each watched vertex of $U\cup S$; the step is empty if this vertex is not critical for the new weights.

The second round consists of the \emph{decisions}. We go through all vertices from the root towards the leaves, with one step for each vertex. If the vertex has already been decided, nothing happens. Otherwise we decide it, taking the designation into account, and we send the signal, if there is one and if it was not sent during the preparation.

In the second round the edge to the parent is known, because parents come before their children. In the first round we prepare the lower vertices first, so when a chain of signals reaches a critical watched vertex, this vertex has already been prepared.

\emph{Announcements.} When a watched vertex $h$ is announced, its designated child is selected. If $h$ has a heavy child, then either this child is the designated one, or the signal to it was sent during the preparation. In both cases no signal is sent after the announcement. In particular, \emph{a step contains at most one announcement}. Moreover, the designated child of $h$ is known before every step that may announce $h$. In every possible continuation, $h$ will therefore be joined to its parent only, to its designated child only, or to both, a fact that will be important in Section~\ref{sec:selectionproof}.

\subsection{A bound that does not depend on the depth}\label{subsec:depth}
A critical vertex $h$ may be announced in many different steps, because a chain of signals may start at each of its ancestors. It is therefore not enough that every single step announces $h$ with a small probability. We need that these probabilities, along every possible course of events, add up to $O(q_h)$, no matter how deep the tree is.

Before we prove this for announcements, we prove it for signals. The idea is as follows. A vertex passes a signal on with a certain probability, and it also sends signals of its own. A vertex that rarely forwards an incoming signal can afford to send more signals spontaneously, and conversely. The sum of both remains bounded by a constant times the probability of the outgoing signal, with the \emph{same} constant at every vertex.

\begin{lemma}[Signals]\label{lem:signals}
Consider an edge that may carry a signal, and let $\mathrm{out}$ be the probability of this signal. Along every possible course of events, the conditional probabilities that the signal is sent in a given step, each taken just before the step, add up to at most $3\cdot\mathrm{out}$.
\end{lemma}

\begin{proof}
We use induction from the root. Let $z$ be the vertex that sends the signal in question. Let $\mathrm{in}$ be the probability of the signal that $z$ may receive from its parent; $\mathrm{in}=0$ if there is none. Let $\mathrm{pass}$ be an upper bound for the conditional probability that $z$ sends its signal when it receives one, whatever is known from the preparations. Let $\mathrm{own}$ be an upper bound for the sum of the probabilities that $z$ sends its signal without receiving one, where the preparation of $z$ is included. By induction the probabilities that $z$ receives a signal add up to at most $3\cdot\mathrm{in}$, and it suffices to show that
\begin{equation}\label{eq:signalinduction}
   3\cdot\mathrm{in}\cdot\mathrm{pass}+\mathrm{own}\le3\cdot\mathrm{out}.
\end{equation}
Let $y_\uparrow$ and $y_\downarrow$ refer to the vertex $z$.

\emph{Case 1: $z$ is watched.} The signal says that the edge to the heavy child, of weight $1-\mathrm{out}>\frac23$, is not selected. Since the weights at $z$ add up to at most $1+\zeta^2$, we have $y_\uparrow\le\mathrm{out}+\zeta^2<\frac12$. The parent of $z$ therefore sends a signal whenever the edge between them is selected, and $\mathrm{in}=y_\uparrow$.
\begin{itemize}[leftmargin=2em]
\item Let $z$ be ordinary, so that $y_\uparrow\le\mathrm{out}$. If $z$ receives a signal, no child is selected, so $\mathrm{pass}=1$. If the edge to the parent is absent, then the heavy child is not selected with probability
\[
  1-\frac{1-\mathrm{out}}{1-y_\uparrow}=\frac{\mathrm{out}-\mathrm{in}}{1-\mathrm{in}}\le2(\mathrm{out}-\mathrm{in})=:\mathrm{own}.
\]
The left-hand side of~\eqref{eq:signalinduction} is then $\mathrm{in}+2\cdot\mathrm{out}\le3\cdot\mathrm{out}$.
\item Let $z$ be critical. If another child than the heavy one is designated, the signal is sent during the preparation, which has probability $\frac{y_\downarrow-(1-\mathrm{out})}{y_\downarrow}=\frac{\mathrm{out}-y_\uparrow+q_z}{y_\downarrow}\le2(\mathrm{out}-y_\uparrow+q_z)$, since $y_\downarrow\ge1-\mathrm{out}>\frac23$. If the heavy child is designated and the edge to the parent is absent, then the heavy child is selected. If $z$ receives a signal, the heavy child is not selected with probability $1-\frac{q_z}{y_\uparrow}$, and we can take $\mathrm{pass}=1-\frac{q_z}{y_\uparrow}$. Then $\mathrm{in}\cdot\mathrm{pass}=y_\uparrow-q_z$, and $\mathrm{own}=2(\mathrm{out}-\mathrm{in}\cdot\mathrm{pass})$. Moreover $\mathrm{in}\cdot\mathrm{pass}\le\mathrm{out}$, because $y_\downarrow\ge1-\mathrm{out}$. The left-hand side of~\eqref{eq:signalinduction} is thus $2\cdot\mathrm{out}+\mathrm{in}\cdot\mathrm{pass}\le3\cdot\mathrm{out}$.
\end{itemize}

\emph{Case 2: $z$ is unwatched.} The signal says that a child joined by weight $\mathrm{out}<\frac12$ is selected. If the edge to the parent is absent, this has probability $\frac{\mathrm{out}}{1-y_\uparrow}$ for ordinary $z$ and $\frac{\mathrm{out}}{y_\downarrow}$ for critical $z$. If it is selected, the probability is $0$ for ordinary $z$ and $\frac{q_z\,\mathrm{out}}{y_\uparrow y_\downarrow}$ for critical $z$. We have $y_\uparrow y_\downarrow\ge q_z$, because $y_\uparrow y_\downarrow-q_z=(1-y_\uparrow)(y_\uparrow-q_z)\ge0$ by~\eqref{eq:newweights}.
\begin{itemize}[leftmargin=2em]
\item If $y_\uparrow\le\frac23$, then $z$ receives no signals. There is one step in which $z$ is decided, and all four probabilities are at most $3\cdot\mathrm{out}$. The same is true if $y_\uparrow=1$, when the edge to the parent is always selected.
\item If $\frac23<y_\uparrow<1$, then $z$ receives a signal exactly if the edge to the parent is absent, and $\mathrm{in}=1-y_\uparrow$. For ordinary $z$ we have $\mathrm{pass}=\frac{\mathrm{out}}{\mathrm{in}}$ and $\mathrm{own}=0$. For critical $z$ we have $y_\downarrow=\mathrm{in}+q_z$, $\mathrm{pass}=\frac{\mathrm{out}}{y_\downarrow}$, and
\[
  \mathrm{own}=\frac{q_z\,\mathrm{out}}{y_\uparrow y_\downarrow}=\frac1{y_\uparrow}(\mathrm{out}-\mathrm{in}\cdot\mathrm{pass})\le2(\mathrm{out}-\mathrm{in}\cdot\mathrm{pass}).
\]
In both cases~\eqref{eq:signalinduction} holds, since $\mathrm{in}\cdot\mathrm{pass}\le\mathrm{out}$.\qedhere
\end{itemize}
\end{proof}

\begin{corollary}[Announcements]\label{cor:announcements}
Let $h$ be a watched vertex. Along every possible course of events, the conditional probabilities that $h$ is announced in a given step add up to at most $3\zeta^2$.
\end{corollary}

\begin{proof}
Ordinary vertices are never doubled, so let $h$ be critical. If $y_\uparrow<\frac12$, then $h$ can only be announced when it receives a signal, and then with probability $q_h/y_\uparrow$. By Lemma~\ref{lem:signals} the probabilities add up to at most $3y_\uparrow\cdot\frac{q_h}{y_\uparrow}=3q_h$. If $y_\uparrow\ge\frac12$, then $h$ receives no signals, and there is one step in which it can be announced, with probability at most $\frac{q_h}{y_\uparrow}\le2q_h$. In both cases the claim follows from $q_h\le\zeta^2$.
\end{proof}

\subsection{Readings}\label{subsec:treereading}
In Section~\ref{sec:ranks} we will correlate the ranks by modifying the conditional laws of single random variables. For this we need a sequence of variables, each of which takes a certain neutral value with probability close to one. The steps do not have this property: the probability that a step announces a given vertex is small, but the step may also reveal other things, which are likely. We therefore spread every step over many positions, such that at most positions nothing happens.

A \emph{reading} of the rank is a finite sequence of random variables with finite ranges that determines the selection. Its first variable consists of all certificates. After this, every step is represented by a block of consecutive positions. Let
\[
  L_0=\frac1\zeta,\qquad\epsilon_0=10^{-3},\qquad\Delta=\tfrac12\epsilon_0,\qquad m_0=\lceil L_0/\Delta\rceil .
\]
A block consists of $m_0$ \emph{early} positions and one \emph{late} position. At each early position we flip a coin that shows success with probability $\Delta$, until the first success. At the first success, the value of this position is the entire result of the step. All other early positions have the value $0$, which means that nothing is revealed. If there is no success, the result is the value of the late position. A value that is the result of a step is called a \emph{letter}.

An announcement is called \emph{early} or \emph{late} according to the position at which it is revealed. There is one preparation step for every watched vertex of $U\cup S$ and one decision step for every vertex. The number of steps therefore does not depend on the certificates; steps in which nothing happens give zeros only. The next proposition summarizes this section.

\begin{proposition}[Reading one parity]\label{prop:reading}
In every rank and for each choice of the watched parity, the reading has the following properties. Every doubled watched vertex is announced exactly once, by a letter that announces no other vertex. Its two selected edges are determined by the reading up to this letter. Conditionally on everything read before:
\begin{enumerate}[label=\textup{(\roman*)}]
\item at an early position, the probability of a letter is at most $\epsilon_0/2$;
\item if some possible letter announces $h$ at an early position, with the neighbors $s_1,s_2$, then in every continuation, even with a different value at this position, $h$ is joined to $s_1$ only, to $s_2$ only, or to both, and to no other vertex;
\item for a fixed watched vertex $h$, and along every possible reading, the conditional probabilities of an early announcement of $h$, each taken just before its position, add up to at most $C\zeta$.
\end{enumerate}
For $l$ fixed distinct watched vertices, the probability that all of them are doubled and announced late is at most $e^{-L_0l}$. All this holds conditionally on every possible value of the certificates.
\end{proposition}

\begin{proof}
The first assertions and (i) are clear from the construction. Property (ii) was shown in Section~\ref{subsec:order}: the two neighbors are the parent and the designated child of $h$, and both are known before the step.

Before the first success, the zeros give no information about the result of the step. The probabilities of an early announcement of $h$ in a given step therefore add up to at most $m_0\Delta$ times the probability that the step announces $h$. By Corollary~\ref{cor:announcements} the sum over all steps is at most $3\zeta^2\cdot m_0\Delta\le3\zeta^2(L_0+1)=O(\zeta)$. This is (iii).

Finally, different vertices are announced in different steps, and given the results of all steps, their coins are independent. Each announcement is late with probability $(1-\Delta)^{m_0}\le e^{-L_0}$, which proves the last assertion.
\end{proof}

\section{Combining the ranks}\label{sec:ranks}

This section is independent of the cube. We are given finitely many finite sequences of random variables, one for each rank. We want to correlate them so that certain pairs of unlikely values never occur together. There are two conditions. The law of every single sequence must not change, and sums over many ranks should remain concentrated, as if the ranks were independent.

\subsection{Two variables}\label{subsec:twovariables}
We begin with the simplest case. Let $X$ and $Y$ be two variables that take the values $0$ and $1$, with $\Prob(X=1)=\alpha_1$ and $\Prob(Y=1)=\beta_1$. The pair $(1,1)$ is forbidden. If $\alpha_1+\beta_1\le1$, the following joint law respects this and has the right marginals:
\[
\begin{array}{c|cc}&Y=0&Y=1\\\hline X=0&1-\alpha_1-\beta_1&\beta_1\\X=1&\alpha_1&0\end{array}
\]
Compared with the product law, the mass $\alpha_1\beta_1$ has been moved away from the forbidden pair: it is put on $(1,0)$ and on $(0,1)$, and it is taken away from $(0,0)$ to restore the total.

In general let $X$ and $Y$ have laws $\alpha$ and $\beta$. Both can take the value $0$; all other values are called \emph{letters}. Suppose that some pairs of letters are forbidden. Start with the product law, and move the mass $\alpha_h\beta_g$ in the same way for every forbidden pair $(h,g)$. In terms of matrices, with unit vectors $\mathsf e_h$, the new law is
\begin{equation}\label{eq:coupling}
  \alpha\beta^{\mathsf T}-\sum_{(h,g)\text{ forbidden}}\alpha_h\beta_g\,(\mathsf e_h-\mathsf e_0)(\mathsf e_g-\mathsf e_0)^{\mathsf T}.
\end{equation}
The marginals are unchanged, and the forbidden pairs have probability zero. If letters are unlikely, then the entry at $(0,0)$ remains positive.

Something does change. In the example, if we learn that $Y=0$, the conditional probability of $X=1$ increases from $\alpha_1$ to $\alpha_1/(1-\beta_1)$. With many ranks there are many increases of this kind, and we have to control their product.

\subsection{The statement}\label{subsec:intervalstatement}
Every rank $\varrho$ comes with a probability law $\mu_\varrho$ on a finite sequence of variables with finite ranges, written from left to right as
\[
  O_1,\dots,O_l,\quad C,\quad E_{l'},\dots,E_1 .
\]
In the application, $O$ is the reading for the odd vertices, $C$ is the selection, and $E$ is the reading for the even vertices, written backwards. In this section, $O$, $C$ and $E$ are just names for the three parts. Lengths and laws may depend on the rank. We write the sequences of all ranks one after the other, in the order of the ranks, and let $X_i$ be the variable at position $i$ of the long sequence (Figure~\ref{fig:positions}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\foreach \x/\n in {0/{lower rank},8.4/{higher rank}}{
  \draw[fill=white] (\x,0) rectangle (\x+1.7,.6); \draw[fill=gray!15] (\x+1.7,0) rectangle (\x+2.4,.6); \draw[fill=white] (\x+2.4,0) rectangle (\x+4.1,.6);
  \node at (\x+1.2,.3) {$O$}; \node at (\x+2.05,.3) {$C$};
  \node at (\x+2.05,-.95) {\n};}
\node at (2.75,.3) {$E$}; \node at (11.65,.3) {$E$};
\draw[gray,densely dotted] (4.1,.3)--(8.4,.3); \node[fill=white] at (6.25,.3) {ranks in between};
\fill[blue!12] (3.55,.02) rectangle (4.08,.58); \fill[blue!12] (8.42,.02) rectangle (8.95,.58);
\fill[blue!70!black] (3.45,.3) circle (2pt); \node[below] at (3.45,0) {$i$};
\fill[blue!70!black] (9.05,.3) circle (2pt); \node[below] at (9.05,0) {$j$};
\draw[decorate,decoration={brace,amplitude=5pt}] (3.55,.75)--(8.95,.75) node[midway,above=5pt]{the variables strictly between $i$ and $j$};
\draw[arr] (0,1.35)--(1.7,1.35) node[midway,above]{read $O$}; \draw[arr] (12.5,1.35)--(10.8,1.35) node[midway,above]{read $E$};
\end{tikzpicture}
\caption{Two ranks in the long sequence. The part $O$ is read from the left, the part $E$ from the right. For the position $i$, the variables between $i$ and $j$ in the same rank are exactly those that were read before $i$. The same is true for $j$.}
\label{fig:positions}
\end{figure}

We read the part $O$ from the left and the part $E$ from the right. Some positions of these two parts are called \emph{early}. At an early position $i$ the value $0$ is distinguished, and the other values are called letters. Let $p_{ig}$ be the probability of the letter $g$ under the law $\mu_\varrho$ of its rank, given the variables of the same rank that are read before $i$, that is, those to the left of $i$ if $i$ is in the part $O$, and those to the right of $i$ if $i$ is in the part $E$. We assume $\sum_{g\ne0}p_{ig}\le\epsilon_0=10^{-3}$.

Let $i<j$ be early positions, $i$ in the part $E$ of a rank and $j$ in the part $O$ of a higher rank. For such pairs we may \emph{forbid} some pairs $(h,g)$ of letters. The set $\mathrm{Forb}_{ij}$ of forbidden pairs may depend on the variables strictly between $i$ and $j$, and on nothing else. The forbidden pairs must be unlikely in the following sense: along every sequence obtained by concatenating possible sequences of the ranks,
\begin{equation}\label{eq:danger}
  \sum_{j>i}\ \sum_{g:\,(h,g)\in\mathrm{Forb}_{ij}}p_{jg}\le\epsilon_0,\qquad\sum_{i<j}\ \sum_{h:\,(h,g)\in\mathrm{Forb}_{ij}}p_{ih}\le\epsilon_0
\end{equation}
for every position $i$ and letter $h$ in the first sum, and every position $j$ and letter $g$ in the second. In other words, a letter that occurs at $i$ would have only a small probability of meeting a forbidden partner, even if we add up over the entire rest of the sequence.

\begin{theorem}[Interval law]\label{thm:intervals}
There is a law $\mu$ of the entire sequence with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item No forbidden pair occurs, and the law of every rank $\varrho$ is $\mu_\varrho$.
\item At an early position $i$, condition on the variables that are read before $i$ in the same rank, and on all ranks already passed in this direction. The conditional probability of a letter $g$ is at most $2p_{ig}$.
\item At all other positions of the parts $O$ and $E$, the same conditional law is that of the rank alone. In particular, if the first position of a rank is not early, its variable is independent of all ranks already passed.
\item For all nonnegative functions $F_\varrho$ of the variables of rank $\varrho$,
\begin{equation}\label{eq:intervalproduct}
  \E_\mu\prod_\varrho F_\varrho\le\prod_\varrho\bigl(\E_{\mu_\varrho}F_\varrho^2\bigr)^{1/2}.
\end{equation}
\end{enumerate}
\end{theorem}

The last property replaces independence: exponential moments of a sum over ranks are bounded as if the ranks were independent, up to doubling the parameter.

\subsection{Construction of the law}\label{subsec:intervalconstruction}
We define the law of the variables $X_i,\dots,X_j$ for all intervals $[i,j]$ of positions, by induction on the length. For intervals inside one rank we take the given law. Let $i$ and $j$ lie in different ranks. The laws on $[i,j)$ and on $(i,j]$ are already defined, and they induce the same law on the interior $(i,j)$. Choose the variables of the interior first. Given them, let $\alpha$ and $\beta$ be the conditional laws of $X_i$ and of $X_j$. Combine $\alpha$ and $\beta$ by~\eqref{eq:coupling}, with the pairs in $\mathrm{Forb}_{ij}$ as forbidden pairs. This is possible because $\mathrm{Forb}_{ij}$ depends only on the interior. If no pair is forbidden, this is the product law.

The next lemma says that the conditional probabilities of letters never become much larger than they were in their own rank. By~\eqref{eq:danger} the increases that we saw in the example have a bounded product.

\begin{lemma}\label{lem:intervallaw}
The construction is well defined, and the resulting law $\mu$ has the properties \textup{(i)}, \textup{(ii)} and \textup{(iii)} of Theorem~\ref{thm:intervals}. Moreover, in every step the laws $\alpha,\beta$ of two early positions satisfy $\alpha_h\le2p_{ih}$ and $\beta_g\le2p_{jg}$ for all letters, and $\alpha_0,\beta_0\ge1-2\epsilon_0$.
\end{lemma}

\begin{proof}
All assertions are proved together, by induction on the length of the interval $[i,j]$, where the bounds on $\alpha$ and on $\beta$ are part of the induction hypothesis for shorter intervals.

The law on $[i,j]$ induces the given laws on $[i,j)$ and $(i,j]$, so the laws of all intervals are consistent. An interval inside a rank has the law of this rank. No forbidden pair occurs, since the law~\eqref{eq:coupling} gives it mass zero when the interval $[i,j]$ is constructed, and later steps do not change the law on this interval. This is property (i).

Let $i$ be a position in the part $E$ of a rank. Its past in its own rank consists of the positions to the right of $i$ in this rank. We extend this past to the right, one position $j$ at a time. The conditional law of $X_i$ changes from $\alpha$, given the interior $(i,j)$, to the conditional law given $(i,j]$. If no pair is forbidden, nothing changes. This is always the case if $i$ is not early. Otherwise, by~\eqref{eq:coupling}, the probability of a letter $h$ does not increase if $X_j\ne0$, and if $X_j=0$ it is multiplied by
\[
  1+\sum_{g:\,(h,g)\in\mathrm{Forb}_{ij}}\frac{\beta_g}{\beta_0}\le1+3\sum_{g:\,(h,g)\in\mathrm{Forb}_{ij}}p_{jg}.
\]
Here we used the bounds on $\beta$ for the shorter interval $(i,j]$, which hold by induction. By~\eqref{eq:danger}, the product of these factors over all $j$ is at most $e^{3\epsilon_0}<2$. Hence $\alpha_h\le2p_{ih}$ always, and $\alpha_0\ge1-2\epsilon_0$. (In~\eqref{eq:danger} we consider sequences composed of possible sequences of all ranks. Every partial sequence that occurs here can be completed to one, because the laws of the ranks are preserved.) The same argument applies to the part $O$, extending to the left. With these bounds, the entry of~\eqref{eq:coupling} at $(0,0)$ is at least $(1-2\epsilon_0)^2-4\epsilon_0^2>0$, and all other entries are nonnegative. The law on $[i,j]$ is therefore well defined, and the induction can continue. Extending the past by entire ranks gives (ii) and (iii).
\end{proof}

\subsection{Reduction to an entropy inequality}\label{subsec:entropyreduction}
It remains to prove~\eqref{eq:intervalproduct}. By duality it is equivalent to an inequality between relative entropies, which is easier to prove step by step. For a law $\nu$ on sequences that is supported on the support of $\mu$, let $\nu_\varrho$ be its marginal on the rank $\varrho$. Let
\[
  \varphi(x)=x\log x-x+1\quad(x\ge0),\qquad\mathsf e(a|\alpha)=\alpha\,\varphi(a/\alpha),\qquad\mathsf D(\nu|\mu)=\sum_x\mathsf e(\nu(x)|\mu(x)),
\]
with $0\log0=0$ and $\mathsf e(0|0)=0$. Then $\mathsf D(\nu|\mu)=\E_\nu\log(\nu/\mu)$ is the relative entropy, written as a sum of nonnegative \emph{entropy terms}. The function $\mathsf e$ is jointly convex.

\begin{lemma}[Entropy of the marginals]\label{lem:entropy}
For every law $\nu$ supported on the support of $\mu$, $\ \sum_\varrho\mathsf D(\nu_\varrho|\mu_\varrho)\le2\,\mathsf D(\nu|\mu)$.
\end{lemma}

If the ranks were independent under $\mu$, this would hold with the factor $1$ in place of $2$. We first show how the lemma implies~\eqref{eq:intervalproduct}.

\begin{proof}[Proof of~\eqref{eq:intervalproduct}, given Lemma~\ref{lem:entropy}]
By continuity we may assume $F_\varrho>0$. Let $\nu$ be proportional to $\mu\prod_\varrho F_\varrho$. By Jensen's inequality for the logarithm,
\[
  2\E_\nu\log F_\varrho-\mathsf D(\nu_\varrho|\mu_\varrho)=\E_{\nu_\varrho}\log\frac{F_\varrho^2\mu_\varrho}{\nu_\varrho}\le\log\E_{\mu_\varrho}F_\varrho^2 .
\]
We sum over $\varrho$. Since $\sum_\varrho\E_\nu\log F_\varrho-\mathsf D(\nu|\mu)=\log\E_\mu\prod_\varrho F_\varrho$, Lemma~\ref{lem:entropy} shows that the left-hand sides add up to at least $2\log\E_\mu\prod_\varrho F_\varrho$.
\end{proof}

\subsection{Proof of the entropy inequality}\label{subsec:entropyproof}
We pass from $\sum_\varrho\mathsf D(\nu_\varrho|\mu_\varrho)$ to $\mathsf D(\nu|\mu)$ in small steps, by extending the past of every position as in the proof of Lemma~\ref{lem:intervallaw}. Without forbidden pairs the entropy can only increase in such a step. A forbidden pair may cause a small loss. We compensate for these losses by giving the entropy terms coefficients that increase slowly, from $\frac12$ to at most $1$. The factor $2$ in the lemma is the quotient of the two.

\step{Two decompositions}
The relative entropy of a sequence is the sum of the expected relative entropies of its variables, each conditional on its past. We may take the past on the left or on the right. For every position $i$, every value $h$ of $X_i$, and each of the two directions, we consider the entropy term $\mathsf e(a|\alpha)$, where $a$ and $\alpha$ are the conditional probabilities of $X_i=h$ under $\nu$ and $\mu$, given the past in this direction. At the beginning the past is restricted to the rank of $i$. We extend it, one position at a time, to the entire past. The expected entropy terms add up to
\[
  2\sum_\varrho\mathsf D(\nu_\varrho|\mu_\varrho)\ \text{ at the beginning},\qquad2\,\mathsf D(\nu|\mu)\ \text{ at the end}.
\]

\step{One extension}
Let $i<j$ be in different ranks. In the \emph{extension for $(i,j)$}, the past of $i$ on the right is extended from $(i,j)$ to $(i,j]$, and the past of $j$ on the left from $(i,j)$ to $[i,j)$. We carry out all extensions in the order of increasing length $j-i$. When the extension for $(i,j)$ is made, the past of $i$ on the right and the past of $j$ on the left are then both equal to $(i,j)$.

For given variables in the interior $(i,j)$, let $\alpha,\beta$ be the laws of $X_i$ and $X_j$ under $\mu$, and let $a,b$ be those under $\nu$. After the extension, let $\alpha'_h$ and $a_h'$ be the conditional probabilities of $X_i=h$, and put $\bar\alpha_h=\E_\nu\alpha_h'$, where the mean is taken for the given interior. Since $\E_\nu a_h'=a_h$, convexity and $\log x\le x-1$ give
\begin{equation}\label{eq:drop}
  \mathsf e(a_h|\alpha_h)-\E_\nu\mathsf e(a_h'|\alpha_h')\le\mathsf e(a_h|\alpha_h)-\mathsf e(a_h|\bar\alpha_h)\le\Bigl(\frac{a_h}{\alpha_h}-1\Bigr)(\bar\alpha_h-\alpha_h)
\end{equation}
for $\alpha_h>0$. If $\alpha_h=0$, all terms vanish; if $\bar\alpha_h=0$, then $a_h=0$ and~\eqref{eq:drop} remains true. If no pair is forbidden, then $\bar\alpha=\alpha$, and the expected entropy term does not decrease.

\step{The effect of a forbidden pair}
Put $x_h=a_h/\alpha_h$ and $y_g=b_g/\beta_g$. For a forbidden pair $(h,g)$ let $\mathsf m=\alpha_h\beta_g$ be the mass that is moved in~\eqref{eq:coupling}. Divide each column of~\eqref{eq:coupling} by its sum and take the mean with respect to $b$. We see that this pair contributes $\mathsf m(y_0-y_g)$ to $\bar\alpha_h-\alpha_h$, and $-\mathsf m(y_0-y_g)$ to $\bar\alpha_0-\alpha_0$. The contributions for $X_j$ are analogous. In the bounds~\eqref{eq:drop} for the four values $h,0$ of $X_i$ and $g,0$ of $X_j$, the pair thus contributes $\mathsf m$ times
\begin{equation}\label{eq:fourterms}
  (x_h-1)(y_0-y_g),\quad(x_0-1)(y_g-y_0),\quad(y_g-1)(x_0-x_h),\quad(y_0-1)(x_h-x_0).
\end{equation}
We claim that the positive parts of these four numbers add up to at most
\begin{equation}\label{eq:thirtytwo}
  32\bigl(\varphi(x_h)+\varphi(x_0)+\varphi(y_g)+\varphi(y_0)\bigr).
\end{equation}
Note that $x_0,y_0\le2$, because $\alpha_0,\beta_0\ge\frac12$. If $u,v\ge0$ and at least one of them is at most $2$, then
\[
  |u-1||v-1|\le4(\varphi(u)+\varphi(v)).
\]
Indeed $\varphi(u)\ge\frac14(u-1)^2$ on $[0,2]$, since $\varphi''(u)=\frac1u\ge\frac12$ there, and $\varphi(u)\ge\frac14(u-1)$ for $u\ge2$, by convexity and $\varphi(2)\ge\frac14$. Now write each difference in~\eqref{eq:fourterms} as a difference of two deviations from $1$, and expand. All resulting products have a factor with $x_0$ or $y_0$, except for $-(x_h-1)(y_g-1)$, which occurs twice. If $x_h$ and $y_g$ are both larger than $2$, this product is negative; otherwise the bound applies. Hence the positive part of each of the four numbers is at most $8$ times the sum of the four values of $\varphi$.

\step{Coefficients}
We give each entropy term a coefficient, separately for each position, value and direction. All coefficients are $\frac12$ at the beginning. In the extension for $(i,j)$, every forbidden pair $(h,g)$ with $\mathsf m>0$ increases the four corresponding coefficients, for the values $h,0$ of $X_i$ and $g,0$ of $X_j$, by
\[
   \frac{32\mathsf m}{\alpha_h},\qquad\frac{32\mathsf m}{\alpha_0},\qquad\frac{32\mathsf m}{\beta_g},\qquad\frac{32\mathsf m}{\beta_0}.
\]
These numbers depend on the variables in the interior $(i,j)$ only. The same is true for the coefficients that were collected before for these two positions and directions, because they come from shorter intervals $(i,j')$ and $(i',j)$ contained in $(i,j)$. This is why the order of the extensions matters.

\emph{The coefficients never exceed one.} For a letter $h$ at position $i$, the total increase is $32\sum\beta_g\le64\sum p_{jg}\le64\epsilon_0$ by Lemma~\ref{lem:intervallaw} and~\eqref{eq:danger}, where the sums run over all $j$ and $g$ with $(h,g)\in\mathrm{Forb}_{ij}$. For the value $0$ the increase caused by $(h,g)$ is that for $h$ times $\alpha_h/\alpha_0\le4p_{ih}$. Summing first over $j$ and $g$, and then over $h$, gives at most $256\epsilon_0^2$. The same holds for the other direction. As $\epsilon_0=10^{-3}$, all coefficients stay below $\frac12+\frac1{10}$.

\emph{The weighted sum does not decrease in the mean.} In the extension for $(i,j)$, let $\mathsf e_s$ and $\mathsf e_s'$ be the entropy terms before and after, and $\mathsf w_s,\mathsf w'_s$ their coefficients, where $s$ runs over the values of $X_i$ and of $X_j$. By~\eqref{eq:drop} the difference $\mathsf e_s-\E_\nu\mathsf e_s'$ is at most the sum of the contributions of the forbidden pairs. We replace each contribution by its positive part. Then we can multiply by $\mathsf w'_s\in[0,1]$, and~\eqref{eq:thirtytwo} gives
\[
  \sum_s\mathsf w_s'\bigl(\mathsf e_s-\E_\nu\mathsf e_s'\bigr)\le\sum_{(h,g)}32\mathsf m\bigl(\varphi(x_h)+\varphi(x_0)+\varphi(y_g)+\varphi(y_0)\bigr)=\sum_s(\mathsf w'_s-\mathsf w_s)\mathsf e_s .
\]
The equality holds because $\mathsf e(a_h|\alpha_h)=\alpha_h\varphi(x_h)$, and similarly for the other values. Hence $\E_\nu\sum_s\mathsf w'_s\mathsf e'_s\ge\sum_s\mathsf w_s\mathsf e_s$.

\step{Conclusion}
Every extension of a past occurs exactly once. Therefore the weighted sum of the expected entropy terms is at least as large at the end as at the beginning. At the beginning it is $\frac12\cdot2\sum_\varrho\mathsf D(\nu_\varrho|\mu_\varrho)$, and at the end at most $1\cdot2\,\mathsf D(\nu|\mu)$. This proves Lemma~\ref{lem:entropy}, and with it Theorem~\ref{thm:intervals}.\qed

\section{Proof of the selection theorem}\label{sec:selectionproof}

We return to the cube and combine the last two sections. Let selection data be given. In every rank we take the selection rule of Section~\ref{sec:tree}. Given the selection in this rank, we draw a reading for the odd vertices and a reading for the even vertices from their conditional laws, independently of each other. (A reading contains more than the selection, namely designations, certificates and coins.) We write the odd reading on the left, the selection in the center, and the even reading on the right, in reverse order, as in Figure~\ref{fig:positions}. When we go through the ranks in increasing order, we thus meet the announcements of doubled odd vertices, and in decreasing order those of doubled even vertices. The early positions are those of Section~\ref{subsec:treereading}. In particular, the first variable of a reading, which consists of the certificates, is not early.

Recall that a vertex of $U\cup S$ can be announced. For $v\in S$ the announcement says that the only possible edge of $G$ at $v$ has been selected; the artificial edge is not part of $G$.

\subsection{Forbidden pairs}\label{subsec:forbidden}
We forbid some pairs of early announcements, one of an even vertex $h$ in a lower rank and one of an odd vertex $g$ in a higher rank.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{Descending edges.} We forbid the pair if $h$ and $g$ are the two ends of the same descending edge. Note that the odd end of a descending edge has the higher rank.
\item \emph{Cycles.} Let $h,g\in U$. The \emph{test graph} of the two announcements is the union of $M$, of the edges proposed by the two announcements, of the edges of all vertices of $U$ that were announced before in the two readings concerned, and of the entire selection in all ranks strictly between those of $h$ and $g$. We forbid the pair if $h$ and $g$ lie on a common cycle of the test graph.
\end{enumerate}
The test graph depends only on the two announcements and on what lies strictly between them. This is what Theorem~\ref{thm:intervals} requires. We only forbid pairs of letters that are possible given the variables read before them; these variables lie in the interior. All degrees in the test graph are therefore at most two.

Many announcements could complete a cycle, and we have to show that they are unlikely \emph{together}. The following lemma is the heart of the matter. It says that along any given course of events, only one vertex is dangerous.

\begin{lemma}[Only one vertex to watch]\label{lem:watch}
Fix one of the two announcements in \textup{(2)}. Along every possible sequence, all possible early announcements at the other end that would complete a cycle in the test graph concern the same vertex.
\end{lemma}

The reason is as follows (Figure~\ref{fig:watch}). Suppose that an announcement of $g_0$ would close a cycle. Then the rest of this cycle is a path between two neighbors $s_1$ and $s_2$ of $g_0$, and this path is already there. Now suppose that the announcement does not come. By Proposition~\ref{prop:reading}(ii), $g_0$ will still be joined to $s_1$ or to $s_2$, and to nothing else. Every later cycle through the same path therefore has to pass through $g_0$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\foreach \x/\k in {0/0,6.4/1}{
 \begin{scope}[xshift=\x cm]
 \coordinate (s) at (0,1.2); \coordinate (t) at (4.2,1.2); \coordinate (g) at (2.1,2.2);
 \draw[gray!70!black,line width=1pt] (s) .. controls (-.6,-.4) and (4.8,-.4) .. (t);
 \ifnum\k=0 \draw[add] (s)--(g)--(t);\else \draw[add] (s)--(g); \draw[gray,densely dotted] (g)--(t);\fi
 \node[od,minimum size=8pt] at (g) {}; \node[ev] at (s) {}; \node[ev] at (t) {};
 \node[ev,minimum size=8pt] (h) at (2.1,0) {}; \node[below=4pt] at (h) {$h$};
 \node[left=2pt] at (s) {$s_1$}; \node[right=2pt] at (t) {$s_2$}; \node[above=4pt] at (g) {$g_0$};
 \end{scope}}
\node at (2.1,-1.0) {(a) the announcement of $g_0$ closes a cycle};
\node at (8.5,-1.0) {(b) $g_0$ is joined to $s_1$ only};
\end{tikzpicture}
\caption{Lemma~\ref{lem:watch}. In case (b) the component of $h$ is a path with end $g_0$. It cannot be closed by another vertex.}
\label{fig:watch}
\end{figure}

\begin{proof}
Let $h$ be the vertex of the fixed announcement. Fix a possible sequence of events and two announcements at the other end that would complete a cycle, the second one at the same position as the first or later. For $i=0,1$ let the $i$th announcement concern the vertex $g_i$, in the rank $k_i$, and let $\mathcal K_i$ be its test graph. Let $s_1,s_2$ be the neighbors of $g_0$ proposed by the first announcement. We have to show that $g_1=g_0$.

\step{Three facts}
The second announcement is possible. Hence there is a complete reading of the rank $k_1$ that begins as in the given sequence and continues with this announcement. Complete also the reading of the fixed announcement, and keep the given sequence in all other ranks. Let $\mathcal H$ be the union of $M$ and of all edges selected in this way. All degrees in $\mathcal H$ are at most two, and $\mathcal K_1\subseteq\mathcal H$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item In $\mathcal H$ the vertex $g_0$ is joined to $s_1$, or to $s_2$, or to both, and to no other vertex. This is Proposition~\ref{prop:reading}(ii), since the reading of the rank $k_0$ in $\mathcal H$ begins as it did before the first announcement.
\item Every edge of $\mathcal K_0$ that does not contain $g_0$ belongs to $\mathcal K_1$. This is clear for the edges of $M$, for those that belong to the fixed announcement or were announced before it, and for the ranks that had already been passed at the first test. The remaining edges are those of vertices announced in the rank $k_0$ before the first announcement. If $k_1=k_0$, they were also announced before the second one. Otherwise the rank $k_0$ has been passed at the second test, and its entire selection belongs to $\mathcal K_1$.
\item If $g_1\ne g_0$, then no edge of $\mathcal K_0$ contains $g_1$. Such an edge would be free, because $g_1\in U$, and it would have the rank $k_1$. This is only possible if $k_1=k_0$, and then it would be an edge of a vertex of $U$ announced not later than the first announcement. As $U$ is independent, this vertex would be $g_1$ itself, and $g_1$ would be announced twice, which is impossible.
\end{enumerate}

\step{Cycles}
A cycle of $\mathcal K_0$ passes through the fixed vertex $h$ and through $g_0$. Without $g_0$ it is a path $p$ from $s_1$ to $s_2$ through $h$, and $p\subseteq\mathcal K_1$ by (b). A cycle $\mathcal Z$ of $\mathcal K_1$ passes through $h$ and $g_1$. As the degrees in $\mathcal H$ are at most two, $\mathcal Z$ is the entire component of $h$ in $\mathcal H$. It therefore contains $p$, and it contains $g_0$ by (a). Since $g_0$ has two neighbors on $\mathcal Z$, these are $s_1$ and $s_2$, and $\mathcal Z$ consists of $p$ and $g_0$. Every vertex of $p$ lies on an edge of $\mathcal K_0$. Hence $g_1=g_0$ by (c).
\end{proof}

By Proposition~\ref{prop:reading}(iii), the probabilities of the dangerous announcements in (1) and (2) add up to $O(\zeta)$, along every possible sequence. Thus~\eqref{eq:danger} holds for $n$ large, and Theorem~\ref{thm:intervals} provides a joint law of the readings and selections in all ranks, in which no forbidden pair occurs. Let $G$ be the set of all selected edges. A doubled vertex is \emph{unresolved} if its announcement in the reading of its parity is late, and $\cT$ is the set of all unresolved vertices. We may omit states of probability zero. It remains to verify the properties (S1)--(S6) of Theorem~\ref{thm:selection}.

\subsection{Cycles and unresolved vertices}\label{subsec:proofS15}
We begin with the properties that follow directly from the construction. The main point is (S4). A cycle without unresolved vertices would show both its extreme ranks to the test (2), and the corresponding pair of announcements was forbidden.

\begin{proposition}[Properties (S1), (S2), (S4)]\label{prop:sel}
The pair $(G,\cT)$ satisfies \textup{(S1)}, \textup{(S2)} and \textup{(S4)}.
\end{proposition}

\begin{proof}
(S1) By Theorem~\ref{thm:intervals}(i) every rank has its own law, so it suffices to consider one tree. Only edges of positive weight are selected. An ordinary vertex has at most one selected edge, and a critical one at most two. A covered vertex outside $S$ is ordinary, so $\deg_G\le1$ there. On $U$ we have $\deg_G\le2$. At a vertex of $S$ one of the at most two selected edges is artificial, so $\deg_G\le1$. Altogether $\deg_G\le b$. Every edge is selected with probability equal to its weight. The assertions on $\cT$ are part of the definition.

(S2) By Lemma~\ref{lem:treeconcentration}, applied to $2\sum_va_v\mathsf g_v$ in each rank, and by~\eqref{eq:intervalproduct}, the left-hand side of (S2) is at most $\frac12\sum_v(2a_v)^2$.

(S4) Suppose that a cycle $\Gamma$ of $M\cup G$ contains no unresolved vertex. If it contained a vertex of $S$, it would contain a descending edge. Both ends of this edge have degree two, so they are doubled and were announced early, but this pair is forbidden. Hence $\Gamma$ avoids $S$. By (D4), $k_-<k_+$, every edge of $\Gamma$ of rank $k_+$ in $G$ contains a doubled odd vertex of $U$, and every edge of rank $k_-$ contains a doubled even vertex of $U$. Consider the last of these odd vertices that is announced in the odd reading of the rank $k_+$, and the last of these even vertices in the even reading of the rank $k_-$. Both announcements are early. The test graph of these two announcements contains all edges of $\Gamma$: those of $M$, those of the ranks between $k_-$ and $k_+$, and those of the two extreme ranks, since they belong to vertices that were announced not later than the two in question. This pair is therefore forbidden, a contradiction.
\end{proof}

\begin{proposition}[Property (S5)]\label{prop:unresolved}
Every vertex of $U\cup S$ is unresolved with probability at most $e^{-L_0}$, where $L_0=1/\zeta$. There is an absolute constant $C$ such that $\E e^{|\cT\cap X|}\le\exp(C|X|e^{-L_0})$ for every set $X\subseteq U\cup S$. The pair $(G,\cT)$ satisfies \textup{(S5)}, with
\[
  u_n(H,p)=2^{n+1}e^{-n^2}+2n^pe^{-L_0}\quad\text{for $n$ large in terms of $H$}.
\]
\end{proposition}

\begin{proof}
The first assertion is contained in Proposition~\ref{prop:reading}; recall $L_0=1/\zeta$. Let $X'$ be the set of vertices of $X$ of one rank and one parity. Expanding a product, and using the last assertion of Proposition~\ref{prop:reading}, we get
\[
  \E e^{4|\cT\cap X'|}=\E\prod_{v\in X'}\bigl(1+(e^4-1)\1_{\{v\in\cT\}}\bigr)\le\bigl(1+(e^4-1)e^{-L_0}\bigr)^{|X'|}\le\exp\bigl((e^4-1)|X'|e^{-L_0}\bigr).
\]
By~\eqref{eq:intervalproduct} for the different ranks, and by the Cauchy--Schwarz inequality for the two parities in one rank, the second assertion follows with $C=\frac14(e^4-1)$.

A ball of radius $H$ contains at most $(n+1)^H$ vertices. Since $L_0\ge n^{\kappa/3}$, the second assertion bounds $\E e^{|\cT\cap X|}$ by $2$ for such a ball $X$ and $n$ large. By Markov's inequality the ball contains more than $n^2$ unresolved vertices with probability at most $2e^{-n^2}$. Sum over the $2^n$ centers. In case (b), the free crossing edges have $2m$ ends. The expected number of unresolved vertices among them is at most $2me^{-L_0}$, and hence it exceeds $mn^{-p}$ with probability at most $2n^pe^{-L_0}$. Both bounds hold simultaneously with probability at least $1-u_n(H,p)$, and $u_n(H,p)\to0$.
\end{proof}

\subsection{The excess of a set}\label{subsec:excess}
Property (S3) says that the excess of $d$ on a set $A$ hardly fluctuates if $\bd(A)$ is small, no matter how large $A$ is. The signed degrees in a tree add up to zero, and the signed degrees on one side of an edge $e$ add up to $\pm1$ or $0$, depending on whether $e$ is selected. The sum over a set of vertices therefore only depends on the edges that leave this set. By the sign of the covariances, the variance of the sum is at most the sum of the variances of these edges.

\begin{lemma}[Property (S3)]\label{lem:excess}
The pair $(G,\cT)$ satisfies \textup{(S3)}, with $C=\frac14$.
\end{lemma}

\begin{proof}
Let $A\subseteq V$, and recall from~\eqref{eq:hat} the function $\widehat A$, which exchanges $A$ and its complement on the odd vertices. Consider one rank $\varrho$. Let $X$ be the set of its vertices with $\widehat A=1$, and $X^c$ the set of its other vertices. Put $\mathsf z_v=\sigma_v\deg_G(v)$ and $\mathsf z(X)=\sum_{v\in X}\mathsf z_v$. The sum of all $\mathsf z_v$ in a tree is zero. For real $s$, multiply the law of this rank by $e^{s\,\mathsf z(X)}$ and normalize; we write $\Var_s$ and $\Cov_s$ for this law. By Lemma~\ref{lem:treeconcentration}, $\Cov_s(\mathsf z_v,\mathsf z_{v'})\le0$ for $v\ne v'$, because the signs $\sigma$ compensate the sign for opposite parities. Artificial edges only add constants to degrees and do not matter here. Since the $\mathsf z_v$ add up to zero in every tree,
\[
  \Var_s\mathsf z(X)=-\Cov_s(\mathsf z(X),\mathsf z(X^c))=\sum_{v\in X,\,v'\in X^c}-\Cov_s(\mathsf z_v,\mathsf z_{v'}).
\]
All terms are nonnegative, and pairs in different trees do not contribute. For all other pairs, the path from $v$ to $v'$ in the tree contains an edge $e$ at whose ends $\widehat A$ is different. We bound the sum by adding, for each such edge $e$, all terms $-\Cov_s(\mathsf z_v,\mathsf z_{v'})$ for pairs separated by $e$. For a fixed $e$ this gives the variance of the sum of $\mathsf z$ on one side of $e$. This sum is $\pm\1_{\{e\in G\}}$, since all other edges on this side cancel, and its variance is at most $\frac14$. Hence $\Var_s\mathsf z(X)\le\frac14\mathsf n_\varrho$, where $\mathsf n_\varrho$ is the number of forest edges of this rank on which $\widehat A$ changes.

This variance is the second derivative of $\log\E e^{s\,\mathsf z(X)}$. Integrating twice, $\log\E e^{s(\mathsf z(X)-\E\mathsf z(X))}\le\frac{s^2}8\mathsf n_\varrho$. Now $d-r=-w(\deg_G-\deg_x)$ has balance zero. By~\eqref{eq:excessbalance}, $\mathrm{ex}_{d-r}(A)=\sum_v\sigma_v(d_v-r_v)\widehat A_v$ is the sum over all ranks of $-w(\mathsf z(X)-\E\mathsf z(X))$. The numbers $\mathsf n_\varrho$ add up to at most $\bd(A)$. By~\eqref{eq:intervalproduct}, with $s=2w\lambda$ in each rank, $\log\E\exp(\lambda\,\mathrm{ex}_{d-r}(A))\le\frac12\cdot\frac{(2\lambda)^2}8\bd(A)=\frac14\lambda^2\bd(A)$.
\end{proof}

\subsection{Lists fixed in advance: the idea}\label{subsec:lists}
We turn to (S6). A matching $\cL\subseteq R$ with $l$ edges and numbers $0\le y_e\le1$ are given. If no edge had to be excluded, then we would only need concentration for $\sum y_{uv}\ell_u\ell_v$. But we have to exclude the chords in $\cB$ whose path contains no unresolved vertex. They depend on the entire selection, and we must show that they carry only a small part of the weight.

We go through the ranks. An edge $uv$ of the list can become a chord only when a certain vertex is announced, and we will show that the probabilities of these announcements add up to $O(\zeta)$. In this sense each edge pays a fraction $O(\zeta)$ of its weight $y_{uv}\ell_u\ell_v$. There is one problem: we can only add up such payments if the weight is known, at least approximately, \emph{before} the announcement is made. Suppose that $k(v)<k(u)$ and that we go upwards. After the rank of $v$ has been passed, $\ell_v$ is known, but $\ell_u$ is not. When the rank of $u$ is reached, its certificates are read first, and they give a lower bound $\ell'_u$ for $\ell_u$. We therefore proceed in two periods (Figure~\ref{fig:periods}). In the first period, between the two ranks, we replace $\ell_u$ by the mean of $\ell'_u$. In the second period we use $\ell'_u$ itself.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\draw[-{Latex[length=2mm]}] (0,0)--(13.2,0) node[below]{rank};
\foreach \x/\n in {3.0/{$k(v)$},8.2/{$k(u)$}}{\draw[line width=1pt] (\x,-.12)--(\x,.12); \node[below=3pt] at (\x,-.05) {\n};}
\fill[blue!12] (3.15,.12) rectangle (8.05,.55); \fill[blue!25] (8.35,.12) rectangle (12.6,.55);
\node at (1.5,.35) {nothing to pay}; \node at (5.6,.33) {first period}; \node at (10.5,.33) {second period};
\node[align=center] at (5.6,1.05) {weight $y_{uv}\,\ell_v\,\E\ell'_u$\\($\ell_v$ is known)};
\node[align=center] at (10.6,1.05) {weight $y_{uv}\,\ell_v\,\ell'_u$\\($\ell'_u$ is known)};
\draw[arr] (8.2,1.75)--(8.2,.2); \node at (8.2,1.95) {certificates of the rank of $u$ are read};
\end{tikzpicture}
\caption{How an edge $uv$ of the list pays for possibly becoming a chord, for $v$ odd and $k(v)<k(u)$. The payments in each period are a fraction $O(\zeta)$ of the weight indicated.}
\label{fig:periods}
\end{figure}

\emph{Conventions.} Write $L_1=\frac3q$, so that $\ell_v\le L_1$ by~\eqref{eq:immediate}. We may assume $z\le l$, since otherwise the probability in (S6) is zero. In the rest of this section, an \emph{error} $O(z)$ is a quantity that is at most a constant times $z$, except with probability at most $C\exp(-cq^4z^2/l)$. We will add only a fixed number of errors. At the end we replace $z$ by a constant multiple.

\emph{Four parts of the list.} For each edge $e\in\cL$ we choose names for its ends. If $e$ meets $S$, let $u$ be an end in $S$ and $v$ the other end. Otherwise let $v$ be a covered end, which exists because $U$ is independent, and let $u$ be the other end. We divide $\cL$ into two parts according to the parity of $v$. If $v$ is odd, we go through the ranks in increasing order and use the odd reading; then $k(v)\le k(u)$ by (D1). If $v$ is even, we go through the ranks in decreasing order and use the even reading. By symmetry it suffices to treat the first part. We divide it once more, into the edges with $k(v)=k(u)$ and those with $k(v)<k(u)$.

\subsection{Lists fixed in advance: when does an edge become a chord?}\label{subsec:listlemmas}
We need a test that detects announcements which would turn a given free edge into a chord. It is similar to the test in Section~\ref{subsec:forbidden}, but it forbids nothing.

\emph{The chord test.} Let $uv\in\cB$ with $u$ even, $v$ odd, and $u,v\notin S$. There are two tests, one for each direction. The \emph{increasing} test is defined if $v$ is covered. We go through the ranks in increasing order and consider announcements of odd vertices $g\in U$ in ranks above $k(v)$. The test graph is the union of $M$, of the edges proposed by the announcement, of the edges of all vertices of $U$ announced before in the reading of this rank, and of the entire selection in all lower ranks. The test \emph{succeeds for} $uv$ if the \emph{component} of $g$ in the test graph is a path whose two ends are $u$ and $v$. The \emph{decreasing} test is defined if $u$ is covered. It is symmetric: we go through the ranks in decreasing order and consider announcements of even vertices in ranks below $k(u)$.

Again only one vertex has to be watched.

\begin{lemma}[Chord tests]\label{lem:watchchord}
The chord tests have the following two properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Fix an edge $uv$ and one of the two chord tests. Along every possible sequence, all possible early announcements for which the test succeeds for $uv$ concern the same vertex.
\item A given announcement at a given position succeeds, for a given direction of the test, for at most one edge.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We proceed as in the proof of Lemma~\ref{lem:watch}. Fix a possible sequence and two announcements for which the test succeeds for $uv$, the second one at the same position as the first or later. Define $g_i$, $k_i$, $\mathcal K_i$, $s_1$, $s_2$ and $\mathcal H$ as there, except that there is no fixed announcement now. The facts (a), (b) and (c) hold again, with the same proofs.

In $\mathcal K_0$, the component of $g_0$ is a path with ends $u$ and $v$. Without $g_0$ it consists of two paths $p_1$, from $u$ to $s_1$, and $p_2$, from $s_2$ to $v$, if we name $s_1,s_2$ appropriately. The vertices $s_1$ and $s_2$ are covered, because $U$ is independent. They therefore have degree two in $\mathcal K_0$ and are different from $u$ and $v$. By (b), $p_1$ and $p_2$ belong to $\mathcal K_1$. In $\mathcal K_1$ the component $\mathcal Z$ of $g_1$ is a path with ends $u$ and $v$. It begins with $p_1$ and ends with $p_2$. By (a), $g_0$ is joined to $s_1$ or to $s_2$ in $\mathcal H$, say to $s_1$. As $s_1$ is not an end of $\mathcal Z$, this path continues after $p_1$ along an edge at $s_1$, and this can only be $s_1g_0$. Thus $g_0$ is on $\mathcal Z$. It is not an end of $\mathcal Z$: in the increasing test, for instance, $g_0$ is odd and uncovered, while $u$ is even and $v$ is covered. Therefore $g_0$ has two neighbors on $\mathcal Z$, these are $s_1$ and $s_2$, and $\mathcal Z$ consists of $p_1$, $g_0$ and $p_2$. Every vertex of $p_1$ and $p_2$ lies on an edge of $\mathcal K_0$, and again $g_1=g_0$ by (c).

(ii) The test graph does not depend on $uv$, and the component of $g$ in it determines its two ends.
\end{proof}

In the rest of this subsection $e=uv$ is an edge of the list with $v$ odd. The next lemma says that a chord in $J\cap\cB$ is always indicated by an early announcement in a rank above $k(v)$.

\begin{lemma}[Early witness]\label{lem:witness}
Let $uv\in J\cap\cB$. If $u\notin S$, then the increasing chord test succeeds for $uv$ at some early announcement in a rank above $k(v)$. If $u\in S$, then the odd vertex $M(u)$ is announced early, and $k(M(u))>k(v)$.
\end{lemma}

\begin{proof}
Let $\Gamma$ be the component of $M\cup G$ with ends $u$ and $v$. It contains no unresolved vertex, by the definition of $J$ in (S6).

Let $u\notin S$; then $v\notin S$ as well, and $v$ is covered. If $\Gamma$ contained a vertex of $S$, it would contain a descending edge whose ends are both interior vertices of $\Gamma$. They would be doubled and announced early, which is forbidden. Hence $\Gamma$ avoids $S$. By (D4), $k_+>k(v)$, and every edge of $G$ in $\Gamma$ of rank $k_+$ contains a doubled odd vertex of $U$ in the interior of $\Gamma$. All of these vertices are announced early. The test graph of the last of these announcements contains $\Gamma$: the edges of $M$, the edges of lower ranks, and those of rank $k_+$. It is contained in $M\cup G$. Therefore $\Gamma$ is a component of the test graph, and the test succeeds.

Let $u\in S$. Since $u$ is a covered end of $\Gamma$, its edge in $\Gamma$ is $uM(u)$. Since $uv$ is free, we have $M(u)\ne v$, and $M(u)$ is an interior vertex of $\Gamma$. It is therefore doubled, and it is announced early. The edge $uM(u)$ is descending and $M(u)$ is its odd end, so $k(M(u))>k(u)\ge k(v)$.
\end{proof}

We say that an edge $uv\in\cB$ of the list is \emph{hit} by an early announcement if one of the two events in Lemma~\ref{lem:witness} takes place: the increasing chord test succeeds for $uv$ in a rank above $k(v)$, or $M(u)$ is announced, where $u\in S$. All edges of $J\cap\cB$ are hit. We exclude \emph{all} edges that are hit; then we do not have to know $J$.

The following lemma computes the price. Every edge pays a fraction $O(\zeta)$ of an upper bound for its weight.

\begin{lemma}[Price of the hits]\label{lem:hits}
Suppose that, whenever an early announcement is about to be read, a \emph{price} $\mathsf{pr}_e\in[0,L_1^2]$ is attached to every edge $e$ of the list, depending only on what has been read before. Suppose that there are numbers $\overline{\mathsf{pr}}_e$, which may depend on the entire sequence, such that $\mathsf{pr}_e\le\overline{\mathsf{pr}}_e$ at all times. Whenever $e$ is hit, its current price has to be paid. Then the total payment is at most $C\zeta\sum_e\overline{\mathsf{pr}}_e+O(z)$.
\end{lemma}

In the applications we put $\mathsf{pr}_e=0$ outside the period in which the hits of $e$ are counted. No knowledge about the future is needed.

\begin{proof}
Let $\mathsf Z$ be the total payment, and let $\mathsf V$ be the sum of the conditional means of the payments, each taken just before the announcement is read. The conditional probabilities of a hit of a given edge $e$ add up to $O(\zeta)$ along every sequence. This follows from Proposition~\ref{prop:reading}(iii) and Theorem~\ref{thm:intervals}(ii), together with Lemma~\ref{lem:watchchord}(i) if $u\notin S$, and applied to the single vertex $M(u)$ if $u\in S$. Hence $\mathsf V\le C\zeta\sum_e\overline{\mathsf{pr}}_e$. A single announcement hits at most one edge: in the first case by Lemma~\ref{lem:watchchord}(ii), and in the second case because $\cL$ is a matching. Every payment is therefore in $[0,L_1^2]$. Since $e^x\le1+(e-1)x$ on $[0,1]$, successive conditioning gives $\E\exp\bigl((\mathsf Z-(e-1)\mathsf V)/L_1^2\bigr)\le1$. Consequently $\mathsf Z>(e-1)\mathsf V+z$ has probability at most $e^{-z/L_1^2}$, and this is small enough because $z\le l$.
\end{proof}

The last lemma allows us to replace the lower bound $\ell'_u$ by its mean, even with coefficients that depend on lower ranks.

\begin{lemma}[Use of the certificates]\label{lem:usecertificates}
For even $u$, let $\ell_u'=\min\ell_u+(\max\ell_u-\min\ell_u)\,\mathsf c_u$, where $\mathsf c_u$ is the certificate of $u$ in the odd reading. Then $\ell'_u\le\ell_u$, and $\bar\ell'_u:=\E\ell_u'\in[1-\zeta,1]$. Suppose that for at most $l$ distinct even vertices $u$ coefficients $\mathsf a_u\in[0,L_1]$ are given, where $\mathsf a_u$ depends only on what was read in the ranks below $k(u)$. Then $\sum_u\mathsf a_u\ell_u'=\sum_u\mathsf a_u\bar\ell'_u+O(z)$.
\end{lemma}

\begin{proof}
The multiplier $\ell_u$ decreases with the degree of $u$. Therefore $\ell_u=\min\ell_u+\mathrm{osc}_u\,\mathsf i_u$, where $\mathrm{osc}_u=\max\ell_u-\min\ell_u$ is the oscillation of $\ell_u$ and $\mathsf i_u$ indicates that the degree is minimal. By definition $\mathsf c_u=\mathsf i_u\mathsf f_u\le\mathsf i_u$, and $\E\mathsf c_u=(1-\zeta)\E\mathsf i_u$. As $\E\ell_u=1$, we get $\bar\ell'_u=1-\zeta+\zeta\min\ell_u$.

The certificates are the first variable of a rank in the odd reading, and this position is not early. By Theorem~\ref{thm:intervals}(iii) they are independent of all lower ranks. The selection of the rank, on the other hand, is \emph{not} independent of the lower ranks, because some pairs are forbidden. But $\ell'_u$ depends on the certificate of $u$ only. For fixed values of the coefficients $\mathsf a_u$ we may therefore compute with the law $\mu_\varrho$ of the rank alone. Under this law we have the following identity, in which $\mathsf i_u$ and $\ell_u$ come from the selection of the rank:
\[
  \sum_u\mathsf a_u(\ell_u'-\bar\ell'_u)=\sum_u\mathsf a_u\,\mathrm{osc}_u\,\mathsf i_u(\mathsf f_u-1+\zeta)+(1-\zeta)\sum_u\mathsf a_u(\ell_u-1).
\]
We bound the exponential moment of $s$ times this sum. For a fixed selection, the $\mathsf f_u$ are independent, and the first sum contributes at most $\exp(\frac{s^2}8L_1^4l')$, where $l'$ is the number of vertices $u$ in this rank. In the second sum, $\ell_u-1=-\frac w{r_u}(\deg_G(u)-\deg_x(u))$, and $r_u\ge q$ unless this is always zero, by~\eqref{eq:rlarge}. Lemma~\ref{lem:treeconcentration} therefore bounds its contribution by $\exp(s^2L_1^4l')$. These bounds hold for all choices of the $\mathsf a_u$. Multiplying over the ranks and choosing $s$ optimally gives the claim.
\end{proof}

\subsection{Lists fixed in advance: conclusion}\label{subsec:listproof}

\begin{proposition}[Property (S6)]\label{prop:lists}
The pair $(G,\cT)$ satisfies \textup{(S6)}.
\end{proposition}

\begin{proof}
We consider the edges of the list with odd $v$. It suffices to show, for the two sublists with $k(v)=k(u)$ and with $k(v)<k(u)$, that the edges that are not hit satisfy
\begin{equation}\label{eq:listgoal}
  \sum_{\text{not hit}}y_{uv}\ell_u\ell_v\ge(1-C\zeta)\sum y_{uv}-O(z).
\end{equation}

\step{Equal ranks}
Let $\mathsf S=\sum y_{uv}\ell_u\ell_v$. As $\ell$ is a decreasing affine function of the degree, and as degrees at vertices of opposite parities have nonnegative covariance, $\E(\ell_u\ell_v)\ge1$. The functions $\ell_u/L_1$ and $\ell_v/L_1$ are decreasing with values in $[0,1]$, so Lemma~\ref{lem:treeconcentration} applies to the sum of the products in each rank. With~\eqref{eq:intervalproduct} we get $\log\E e^{s(\mathsf S-\E\mathsf S)}\le2s^2L_1^4l$, and hence $\mathsf S\ge\sum y_{uv}-O(z)$. An edge can only be hit in a rank above $k(v)=k(u)$, when $\ell_u$ and $\ell_v$ are already known; we may therefore charge it the price $y_{uv}\ell_u\ell_v$. By Lemma~\ref{lem:hits} the total payment is at most $O(\zeta)\mathsf S+O(z)$.

\step{Different ranks: first period}
Let $k(v)<k(u)$ on the entire sublist. Let
\[
  \mathsf S_1=\sum y_{uv}\ell_v\bar\ell'_u .
\]
By~\eqref{eq:rlarge}, $\ell_v-1$ is either always zero or equal to $-\frac w{r_v}(\deg_G(v)-\deg_x(v))$ with $r_v\ge q$. Property (S2) therefore gives $\mathsf S_1=\sum y_{uv}\bar\ell'_u+O(z)\ge(1-\zeta)\sum y_{uv}-O(z)$. We exclude the edges that are hit in ranks strictly between $k(v)$ and $k(u)$. During this period $\ell_v$ is known, and we attach the price $y_{uv}\ell_v\bar\ell'_u$ to $uv$. By Lemma~\ref{lem:hits} the total payment is at most $O(\zeta)\mathsf S_1+O(z)$.

\step{Different ranks: second period}
When we reach the rank of $u$, we know whether $uv$ has survived. We apply Lemma~\ref{lem:usecertificates} with $\mathsf a_u=y_{uv}\ell_v$ for the surviving edges and $\mathsf a_u=0$ for the others. It shows that
\[
  \mathsf S_2:=\sum_{\text{survived}}y_{uv}\ell_v\ell_u'\ge(1-O(\zeta))\mathsf S_1-O(z).
\]
In each rank, the certificates are read before all announcements. The summands of $\mathsf S_2$ are therefore known before any hit in the rank of $u$ or later. In this period we attach the price $y_{uv}\ell_v\ell'_u$ to each surviving edge. By Lemma~\ref{lem:hits} the total payment is at most $O(\zeta)\mathsf S_2+O(z)$. Since $\ell'_u\le\ell_u$, the remaining edges satisfy~\eqref{eq:listgoal}.
\end{proof}

This completes the proof of Theorem~\ref{thm:selection}.

\section{Restoring the degrees}\label{sec:flow}

After the selection, the reserve has to supply the degrees $d=b-w\deg_G$ instead of $r$. We look for a weight $W$ with these degrees that is still spread, and that puts almost no weight on chords. The numbers $B_0=33$, $\zeta=q^{1/3}$ and the set $J$ of chords are those of Section~\ref{sec:selection}. Let $B_1=B_0+20=53$.

\begin{theorem}[Flow after the selection]\label{thm:flow}
There is a sequence $v_n\to0$ such that the following holds for $n$ large. Let selection data and a random pair $(G,\cT)$ with the properties \textup{(S1)}, \textup{(S2)}, \textup{(S3)} and \textup{(S6)} be given. With probability at least $1-v_n$ there is a weight $W$ on $R$ with
\begin{equation}\label{eq:flow}
\begin{gathered}
  \deg_W=d=b-w\deg_G,\qquad W_e\ge n^{-B_1}\ (e\in R),\\
  W_{uv}\le2q\,d_ud_v\ (uv\in R),\qquad W_{uv}\le\tfrac\delta{1000}\,d_ud_v\ (uv\in J).
\end{gathered}
\end{equation}
\end{theorem}

Why can we not apply Theorem~\ref{thm:choice}, which was made for this purpose? That theorem needs independent choices, and the error at a vertex must depend on few of them. Here the choices are correlated along entire trees, and a tree may be huge. The only information that we have are the concentration properties (S2), (S3) and (S6). They are statements about sets and lists \emph{fixed in advance}.

\subsection{The idea}\label{subsec:flowidea}
We treat the problem as a flow problem with capacities. Roughly, an edge $uv$ gets capacity $q\,d_ud_v$, and much less if it is a chord. If there is no solution, the cut criterion (Lemma~\ref{lem:cut}) gives a set $I$ whose excess of demand is larger than the total capacity $c[I]$ of the edges inside $I$:
\[
  \mathrm{ex}_d(I)>c[I].
\]

\emph{Suppose for a moment that $I$ was fixed before the selection.} Then we get a contradiction at once. By (S3), $\mathrm{ex}_d(I)$ is close to $\mathrm{ex}_r(I)$. Since $Y$ has degrees $r$, counting the ends of edges gives
\[
  \mathrm{ex}_r(I)=Y[I]-Y[V\setminus I],
\]
where $Y[A]$ is the weight of the edges with both ends in $A$. By (S6), applied to the edges inside $I$, $Y[I]$ is at most about $\sum Y_{uv}\ell_u\ell_v$, summed over the edges inside $I$ that are not in $J\cap\cB$. But $Y_{uv}\ell_u\ell_v=\frac{Y_{uv}}{r_ur_v}d_ud_v$ is much smaller than the capacity of $uv$, because the ratio of $Y$ is at most $q^{50}$. Hence $\mathrm{ex}_d(I)$ is at most a small multiple of $c[I]$, plus a small error, and $I$ is no obstruction.

\emph{In reality $I$ depends on the selection.} We cannot apply (S3) and (S6) to all sets at once, since there are far too many of them. We show that $I$ is close to a member $A$ of a small family fixed in advance. ``Small'' means that the family has at most $\exp(n^{-300}\Theta)$ members, where the \emph{scale} $\Theta$ measures the size of the sets in question, whereas each of our tests fails with probability at most $\exp(-n^{-64}\Theta)$. The whole family can therefore be tested simultaneously.

\emph{Where the contradiction comes from.} Replacing $I$ by $A$ causes errors. The dangerous vertices are those in $A\setminus I$, which carry a total demand $a_+=\sum_{v\in A\setminus I}d_v$. They reduce the excess of $I$ by $a_+$ compared to that of $A$. They also contribute edges to $A$, and the weight of these edges has to be paid for. We charge it to the vertices of $A\setminus I$ as in Figure~\ref{fig:half}. An edge between two such vertices is shared by its ends, each paying one half, while an edge from $A\setminus I$ to $A\cap I$ is charged entirely to its end in $A\setminus I$. We will see that the edges of the second kind have negligible weight. A vertex $v\in A\setminus I$ then pays only about $\frac12d_v$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\footnotesize}]
 \fill[blue!7,rounded corners=3pt] (-.7,-.5) rectangle (5.6,1.35);
 \fill[gray!12,rounded corners=3pt] (5.8,-.5) rectangle (12.1,1.35);
 \node at (2.45,1.05) {$A\setminus I$}; \node at (8.95,1.05) {$A\cap I$};
 \draw[line width=1.1pt] (.8,0)--(4.0,0) (4.0,0)--(7.6,0);
 \draw[gray,line width=.8pt] (7.6,0)--(10.8,0);
 \foreach \x in {.8,7.6}{\node[ev] at (\x,0) {};} \foreach \x in {4.0,10.8}{\node[od] at (\x,0) {};}
 \foreach \x/\t in {1.3/{1/2},3.5/{1/2},4.5/1,7.1/0,8.1/0,10.3/0}{\node at (\x,.32) {$\t$};}
\end{tikzpicture}
\caption{The fraction of the weight of an edge that is charged to each end. Only edges between $A\setminus I$ and $A\cap I$ are charged entirely to one end, and we will show that their total weight is small.}
\label{fig:half}
\end{figure}

In short: passing from $A$ to $I$ lowers the excess by $a_+$, whereas the edges that are lost weigh only about $\frac12a_+$. It follows that $a_+$, the capacity inside $I$ and the weight outside $A$ are all at most a small fraction of $\Theta$. But the scale $\Theta$ will be defined so that their sum is comparable with $\Theta$. The factor $\frac12$, or any constant less than one, is what makes the argument work.

\subsection{Notation}\label{subsec:flownotation}
We write $\1_A$ for the indicator function of a set $A\subseteq V$. Recall from~\eqref{eq:hat} the function $\widehat A$, which exchanges $A$ and its complement on the odd vertices, and the number $\bd(A)$ of free edges on which $\widehat A$ changes. These are the free edges with both ends in $A$ or both ends outside $A$. Let $\partial^*A$ be the set of ends of these edges. Put
\[
  \En(A)=\En_Y(\widehat A)=Y[A]+Y[V\setminus A].
\]
Since $n^{-B_0}\le Y_e\le2$ we have $n^{-B_0}\bd(A)\le\En(A)\le2\bd(A)$. For a function $z$ with balance zero, the excess~\eqref{eq:excess} is $\mathrm{ex}_z(A)=\sum_v\sigma_vz_v\widehat A_v$.

Let $P_{vu}=Y_{vu}/r_v$ be the walk of $Y$, and let $\mathring\ell_v=\ell_v-1$; this function has mean zero. Products of functions on $V$ are taken pointwise. For a set $\psi$, the value of $P\1_\psi$ at $v$ is thus the probability that a step from $v$ leads to $\psi$. We have
\begin{equation}\label{eq:flowbasic}
  10\delta\le d_v\le2,\qquad\ell_v\le\frac3q,\qquad P_{vu}\le q^{50}r_u\le2q^{50},\qquad
  \log\E\exp\Bigl(\sum_va_v\mathring\ell_v\Bigr)\le\frac C{q^2}\sum_va_v^2
\end{equation}
for all real $a_v$. The first two bounds are part of~\eqref{eq:immediate}. For the last one, note that $\mathring\ell_v=-\frac w{r_v}(\deg_G(v)-\deg_x(v))$. By~\eqref{eq:rlarge} either $\mathring\ell_v=0$ always or $r_v\ge q$, and the bound follows from (S2).

\subsection{What an obstruction looks like}\label{subsec:obstruction}
To guarantee a floor for $W$, we set aside a small part $\alpha Y$ of the old reserve, where $\alpha=n^{-20}$. The remaining demands $\tilde d=d-\alpha r$ are to be satisfied with the capacities
\begin{equation}\label{eq:capacities}
  c_{uv}=\begin{cases}q\,d_ud_v&uv\in R\setminus J,\\\frac\delta{2000}\,d_ud_v&uv\in J.\end{cases}
\end{equation}
Since $\alpha r\le2n^{-20}$ and $d\ge10\delta$, we have $(1-o(1))d\le\tilde d\le d$. Suppose that this is impossible. By Lemma~\ref{lem:cut} there is a set $I$ with $\mathrm{ex}_{\tilde d}(I)>c[I]$, where $c[I]$ is the total capacity inside $I$. \emph{We choose $I$ such that $\mathrm{ex}_{\tilde d}(I)-c[I]$ is maximal.} We call $I$ an \emph{obstruction} and look for a contradiction.

The first consequence is that a vertex of $I$ has very few neighbors in $I$, if they are weighted by their demand.

\begin{lemma}[Local structure]\label{lem:local}
Let $I$ be an obstruction. For every $v\in I$,
\begin{equation}\label{eq:local}
  \sum_{y\in I,\,vy\in R}d_y\le\frac1q+2,\qquad\text{and hence}\qquad P(\ell\1_I)_v\le q^{50}\Bigl(\frac1q+2\Bigr)=o(q).
\end{equation}
\end{lemma}

\begin{proof}
Removing $v$ from $I$ does not increase $\mathrm{ex}_{\tilde d}(I)-c[I]$. Therefore the capacity between $v$ and $I$ is at most $\tilde d_v\le d_v$. Since $J$ is a matching, all but at most one of these edges have capacity $q\,d_vd_y$. This gives the first bound; the exceptional neighbor has demand at most $2$. For the second bound, $P_{vy}\ell_y=\frac{Y_{vy}}{r_vr_y}d_y\le q^{50}d_y$.
\end{proof}

Let $A$ be any set. A vertex outside $A\cup\partial^*A$ has all its free neighbors in $A$. If it belongs to $I$, then almost all these neighbors are in $A\setminus I$, by Lemma~\ref{lem:local}. If there are not too many such vertices close to each other, then $A\setminus I$ must be much larger than their number. To prove this, we use the following fact about the cube: if centers are dispersed, then no vertex has to serve many of them. It will be used again in Section~\ref{sec:paths}.

\begin{lemma}[Neighbors of dispersed centers]\label{lem:stars}
Let $c>0$, $C\ge0$ and $H_C=\lceil8(C+2)\rceil+2$. For $n\ge n(c,C)$ the following holds. Let $E$ be a set of vertices with at most $n^C$ elements in every ball of radius $H_C$, and let every element of $E$ have at least $cn$ neighbors that are declared allowed. Then we can assign to every element of $E$ at least $cn/2$ of its allowed neighbors such that every vertex is assigned to fewer than $n^{1/8}$ elements of $E$. In particular, at least $\frac c2n^{7/8}|E|$ vertices are allowed neighbors of elements of $E$.
\end{lemma}

The proof is in Appendix~\ref{app:stars}. In our situation the lemma gives the following estimate, which will be used twice.

\begin{lemma}[Scattered vertices]\label{lem:scattered}
Let $C\ge0$ and let $n$ be large. Let $I$ be an obstruction, let $A\subseteq V$, and let $E\subseteq I\setminus(A\cup\partial^*A)$ have at most $n^C$ vertices in every ball of radius $\lceil8(C+2)\rceil+2$. Then
\[
  |E|\le4n^{-7/8}|A\setminus I|\le4n^{-7/8}\delta^{-1}\sum_{v\in A\setminus I}d_v .
\]
\end{lemma}

\begin{proof}
Every vertex of $E$ has at least $n-1$ free neighbors, all in $A$. By~\eqref{eq:local} and $d\ge10\delta$, at most $(\frac1q+2)/(10\delta)$ of them are in $I$. Hence at least $n/2$ are in $A\setminus I$. Lemma~\ref{lem:stars} with $c=\frac12$ gives the first inequality, and the second one follows from $d\ge10\delta$.
\end{proof}

\subsection{The scale of an obstruction}\label{subsec:scale}
We need a measure for the size of an obstruction. Its energy $\En(I)$ is not suitable: vertices with tiny demand can be added to $I$ or removed from it without much effect on the excess, but this may change $\En(I)$ a lot. So we allow for changing $I$, and pay for it according to the demand:
\begin{equation}\label{eq:cost}
  \mathrm{cost}(I)=\min_{X\subseteq V}\Bigl(\En(X)+\sum_{v\in I\triangle X}d_v\Bigr),
\end{equation}
where $\triangle$ denotes the symmetric difference. Let $X_*$ be a set that attains the minimum.

\begin{lemma}[Obstructions are large]\label{lem:largecost}
For $n$ large, every obstruction satisfies $\mathrm{cost}(I)>n^{300}$.
\end{lemma}

\begin{proof}
Suppose that $\mathrm{cost}(I)\le n^{300}$. Then $\bd(X_*)\le n^{B_0}\En(X_*)$ is polynomially bounded. By Proposition~\ref{prop:poincare}(ii), applied to $\widehat X_*$, there is a function with values in $\{0,1\}$ that is constant on every region and differs from $\widehat X_*$ in at most $302\,\bd(X_*)$ vertices. In case (b) its two values are equal, since otherwise $m\le302\,\bd(X_*)$, contrary to $m\ge2^{n/1000}$. Consequently there is a set $A$ with $\widehat A$ constant that differs from $X_*$ in polynomially many vertices. The set $A$ is one of the two parity classes. As $d\ge10\delta$, the number of vertices in $I\triangle X_*$ is polynomially bounded as well, and so is $|I\triangle A|$.

Since $\widehat A$ is constant, $\partial^*A=\emptyset$. Lemma~\ref{lem:scattered} with $E=I\setminus A$ gives $|I\setminus A|\le4n^{-7/8}|A\setminus I|$. As demands lie between $5\delta$ and $2$, the total demand $\tilde d$ of $I\setminus A$ is at most $o(1)$ times that of $A\setminus I$. But $\mathrm{ex}_{\tilde d}(A)=0$ for a parity class, so $\mathrm{ex}_{\tilde d}(I)\le0$, contrary to $\mathrm{ex}_{\tilde d}(I)>c[I]\ge0$.
\end{proof}

Let $\Theta$ be the smallest power of two with $\Theta\ge\mathrm{cost}(I)$. Then $n^{300}<\Theta\le2N$, since $\mathrm{cost}(I)\le\En(I)\le N$, and there are only $O(n)$ possible \emph{scales} $\Theta$.

The next lemma is pure computation. It says what we have to know about a set $A$ that replaces $I$. We write
\[
  a_+=\sum_{v\in A\setminus I}d_v,\qquad a_-=\sum_{v\in I\setminus A}d_v .
\]

\begin{lemma}[Three estimates are sufficient]\label{lem:three}
Suppose that $\tilde d\ge0.99\,d$. Let $I$ be an obstruction of scale $\Theta$. Then there is no set $A$ with
\begin{align}
  \mathrm{ex}_{\tilde d}(A)&\le Y[A]-Y[V\setminus A]+0.01\,\Theta,\label{eq:three1}\\
  a_-&\le0.01(\Theta+a_+),\label{eq:three2}\\
  Y[A]&\le\tfrac12a_++0.01(\Theta+a_++c[I]).\label{eq:three3}
\end{align}
\end{lemma}

\begin{proof}
Suppose there is such a set. Passing from $A$ to $I$ we lose the demand $\tilde d$ of $A\setminus I$ and gain that of $I\setminus A$. Hence
\begin{align*}
  c[I]<\mathrm{ex}_{\tilde d}(I)&\le\mathrm{ex}_{\tilde d}(A)-0.99\,a_++a_-\\
  &\le-Y[V\setminus A]-0.47\,a_++0.03\,\Theta+0.01\,c[I].
\end{align*}
Here $-a_+$ from the change of the excess has met only $+\frac12a_+$ from~\eqref{eq:three3}. We obtain
\[
  0.99\,c[I]+Y[V\setminus A]+0.47\,a_+\le0.03\,\Theta .
\]
On the other hand, $A$ is a candidate for the minimum in~\eqref{eq:cost}, and with~\eqref{eq:three2} and~\eqref{eq:three3}
\[
  \mathrm{cost}(I)\le\En(A)+a_++a_-\le Y[V\setminus A]+1.52\,a_++0.01\,c[I]+0.02\,\Theta .
\]
By the previous inequality the first three terms are at most $\frac{1.52}{0.47}\cdot0.03\,\Theta<0.1\,\Theta$. So $\mathrm{cost}(I)\le0.12\,\Theta$, while $\mathrm{cost}(I)>\frac12\Theta$ by the choice of $\Theta$.
\end{proof}

\subsection{A small family of representatives}\label{subsec:representatives}
We now construct the family from which $A$ will be taken, without using the selection. By Lemma~\ref{lem:local}, $P(\ell\1_I)_v$ is tiny for $v\in I$. This suggests recovering $I$ from the function $P(\ell\1_I)$: put $v$ into $A$ if this function is small at $v$. We therefore need approximations of $P(\ell\1_I)$ that can be chosen from a short list.

Here the regularizing effect of the walk helps. Let $\Pi$ be the orthogonal projection, for $\ip\cdot\cdot_r$, onto the span of the eigenvectors of $P$ whose eigenvalues have absolute value at least $q^4$. Since $P$ is self-adjoint with norm at most one,
\begin{equation}\label{eq:projection}
  \norm{(1-\Pi)f}_r^2\le2\En_Y(f),\qquad\norm{P(1-\Pi)g}_r\le q^4\norm g_r .
\end{equation}
Indeed, on the removed part the eigenvalues $\lambda$ satisfy $1-\lambda\ge\frac12$. Thus a function of small energy is well approximated by its image under $\Pi$, and the images under $\Pi$ are easy to describe approximately, because $P$ disperses quickly.

We apply this idea twice: a single approximation is not precise enough. The first approximation is a set $\psi$ close to $X_*$, and hence to $I$. It differs from $I$ by a set of demand $O(\Theta/q)$, which is larger than $\Theta$, so that the errors are too large for Lemma~\ref{lem:three}. But we have the exact identity
\begin{equation}\label{eq:identity}
  P(\ell\1_I)=P\1_\psi+P(\mathring\ell\1_\psi)+P\bigl(\ell(\1_I-\1_\psi)\bigr).
\end{equation}
The first term is known once $\psi$ is known, and the second one is small by concentration, since $\psi$ comes from a fixed family. The third term still depends on $I$, but the function $g=\ell(\1_I-\1_\psi)$ is bounded in $\ip\cdot\cdot_r$, and we approximate $P\Pi g$ by a function $w_0$ from a second list. Then $P\1_\psi+w_0$ is a good approximation of $P(\ell\1_I)$.

\begin{lemma}[Representatives]\label{lem:representatives}
For $n$ large and every $\Theta\ge1$ there are families $\cF_\Theta$ of subsets of $V$ and $\cW_\Theta$ of functions on $V$, which do not depend on the selection, with at most $4\exp(n^{-300}\Theta)$ members each, such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item every $\psi\in\cF_\Theta$ satisfies $\En(\psi)\le21\Theta$. For every $X\subseteq V$ with $\En(X)\le \Theta$ there is a $\psi\in\cF_\Theta$ with $\sum_{v\in X\triangle\psi}r_v\le20\,\En(X)$;
\item every $w_0\in\cW_\Theta$ satisfies $\norm{w_0}_r\le2n^2\sqrt \Theta$. For every function $g$ with $\norm g_r\le n^2\sqrt \Theta$ there is a $w_0\in\cW_\Theta$ with $\norm{P\Pi g-w_0}_\infty\le\frac q8$.
\end{enumerate}
\end{lemma}

\begin{proof}
\step{Point values of $\Pi f$}
We show that for every fixed $p_1\ge10$ and all $f$, $v$,
\begin{equation}\label{eq:pointvalues}
  |(\Pi f)_v|\le n^{-p_1/4}\norm f_r .
\end{equation}
On the image of $\Pi$ we can divide by the eigenvalues, so $\Pi f=P^jg$ with $\norm g_r\le q^{-4j}\norm f_r$. By the Cauchy--Schwarz inequality,
\[
  |(P^jg)_v|^2\le\norm g_r^2\sum_y\frac{((P^j)_{vy})^2}{r_y}\le q^{-8j}\,\frac{\max_y(P^j)_{vy}}{10\delta}\,\norm f_r^2 .
\]
Recall $q>\frac12n^{-\kappa}$, $\kappa=10^{-5}$, and the number $j(a,p)$ of~\eqref{eq:jap}. Since $P_{vu}\le2n^{-50\kappa}$, Lemma~\ref{lem:dispersion} with $j=j(50\kappa,p_1)$ gives $\max_y(P^j)_{vy}\le n^{-p_1}$. From $8\kappa j\le\frac{16(p_1+1)}{50}+8\kappa\le\frac{p_1+1}3+1$ we get $q^{-8j}=O(n^{(p_1+1)/3+1})$. As $\delta^{-1}=n^{6/1000}$, the product is at most $n^{-p_1/2}$ for $n$ large. This proves~\eqref{eq:pointvalues}. The same bound holds for $P\Pi$, since $P$ takes averages.

\step{A greedy approximation}
Let $\mathsf L$ be a linear operator with $|(\mathsf Lf)_v|\le\lambda_1\norm f_r$ for all $f$ and $v$. We claim that there is a list of at most $\exp((n+2)R_0^2\lambda_1^2/\eps_1^2)$ functions $f_0$, with $\norm{f_0}_r\le2R_0$, such that for every $f$ with $\norm f_r\le R_0$ some $f_0$ from the list satisfies $\norm{\mathsf Lf-\mathsf Lf_0}_\infty\le\eps_1$. Write $(\mathsf Lf)_v=\ip{t_v}f_r$, so that $\norm{t_v}_r\le\lambda_1$. Start with $f_0=0$ and, as long as $|\ip{t_v}{f-f_0}_r|>\eps_1$ for some $v$, add $\pm(\eps_1/\lambda_1^2)t_v$ to $f_0$, with the sign of the error. This reduces $\norm{f-f_0}_r^2$ by at least $\eps_1^2/\lambda_1^2$, so there are at most $R_0^2\lambda_1^2/\eps_1^2$ corrections. Each of them is described by a sign and a vertex, which gives $2^{n+1}$ possibilities, and the claim follows. In both applications below the exponent $(n+2)R_0^2\lambda_1^2/\eps_1^2$ is at most $n^{-300}\Theta$, if the constant $p_1$ in $\lambda_1=n^{-p_1/4}$ is large enough.

\step{The second family}
Apply the claim to $\mathsf L=P\Pi$ with $R_0=n^2\sqrt \Theta$ and $\eps_1=\frac q8$, and take $w_0=P\Pi f_0$.

\step{The first family}
Let $\En(X)\le \Theta$. By Proposition~\ref{prop:poincare}(ii), $\widehat X$ differs from a function $g_0$ with values in $\{0,1\}$, constant on every region, in at most $302\,\bd(X)\le n^{B_0+2}\Theta$ vertices. Apply the claim to $\mathsf L=\Pi$ and the function $\widehat X-g_0$, with $R_0=n^{B_0+5}\sqrt \Theta$ and $\eps_1=\frac18$, and add the exact function $\Pi g_0$, for which there are at most four possibilities. This gives an approximation of $\Pi\widehat X$ up to $\frac18$, whose values we round to $0$ or $1$ at the threshold $\frac12$. Let $\psi$ be the set for which $\widehat\psi$ is the result. If $\widehat\psi$ and $\widehat X$ differ at $v$, then $|((1-\Pi)\widehat X)_v|\ge\frac38$, and hence by~\eqref{eq:projection}
\[
  \sum_{v\in X\triangle\psi}r_v\le\frac{64}9\cdot2\,\En(X)\le20\,\En(X).
\]
Changing an indicator function on a set of vertices changes its energy by at most the sum of $r$ over this set. Therefore $\En(\psi)\le21\Theta$, and we can remove from the list all sets that violate this bound.
\end{proof}

For $\psi\in\cF_\Theta$ and $w_0\in\cW_\Theta$ define the \emph{representative}
\begin{equation}\label{eq:representative}
  A=A(\psi,w_0)=\{v\in V:(P\1_\psi)_v+(w_0)_v\le q\}.
\end{equation}

\begin{lemma}\label{lem:Aenergy}
For $n$ large, $\En(A)\le n^8\Theta$ and $\bd(A),\bd(\psi)\le n^{B_0+8}\Theta$.
\end{lemma}

\begin{proof}
On $\psi\setminus A$ we have $P\1_\psi>\frac q2$ or $|w_0|>\frac q2$. On $A\setminus\psi$ the sum $P\1_\psi+w_0$ is at most $q\le\frac14$, and hence $1-P\1_\psi\ge\frac12$ or $|w_0|\ge\frac14$. Moreover $\sum_{v\in\psi}r_v(P\1_\psi)_v=2Y[\psi]$ and $\sum_{v\notin\psi}r_v(P(1-\1_\psi))_v=2Y[V\setminus\psi]$. By Markov's inequality,
\[
  \sum_{v\in A\triangle\psi}r_v\le C\Bigl(\frac{\En(\psi)}q+\frac{\norm{w_0}_r^2}{q^2}\Bigr)\le n^7\Theta .
\]
As before, $\En(A)$ and $\En(\psi)$ differ by at most this amount. The last assertion follows from $\bd(\cdot)\le n^{B_0}\En(\cdot)$.
\end{proof}

\subsection{Testing the family}\label{subsec:cuttests}
We can now test all representatives at once. Put $e_\Theta=n^{-10}\Theta$, and let
\[
  \Xi=\{v\in V:|(P\mathring\ell)_v|>\tfrac q8\}.
\]
These are the vertices for which the average of $\ell$ over the neighbors is not close to one.

\begin{lemma}[Tests]\label{lem:cuttests}
With probability $1-o(1)$, every ball of radius $50$ contains at most $n^4$ vertices of $\Xi$, and the following holds for all scales $\Theta>n^{300}$, all $\psi\in\cF_\Theta$, $w_0\in\cW_\Theta$, and $A=A(\psi,w_0)$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $|\mathrm{ex}_{\tilde d}(A)-\mathrm{ex}_r(A)|\le2e_\Theta$;
\item in all but at most $e_\Theta$ vertices of $\partial^*A\cup\partial^*\psi$ we have $|P(\mathring\ell\1_\psi)|\le\tfrac q8$ and $|P\mathring\ell|\le\tfrac q8$;
\item if $\widetilde Y$ denotes the weight with $\widetilde Y_{uv}=Y_{uv}\ell_u\ell_v$ for $uv\in R\setminus(J\cap\cB)$ and $\widetilde Y_{uv}=0$ for $uv\in J\cap\cB$, then
\begin{equation}\label{eq:Tlower}
  \widetilde Y[A]\ge(1-C\zeta)Y[A]-e_\Theta .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
There are at most $16\exp(2n^{-300}\Theta)$ pairs $(\psi,w_0)$ for a given $\Theta$. We show that for fixed $\Theta,\psi,w_0$ each of the assertions (i)--(iii) fails with probability at most $\exp(-n^{-64}\Theta)$, up to a factor $O(n)$. Since $\Theta>n^{300}$, the sum over all pairs and all scales then tends to zero.

\step{Averages over neighbors}
Let $\phi$ be a deterministic function with values in $[-1,1]$, and consider $l$ given vertices with pairwise distances at least three. The probability that $|P(\mathring\ell\phi)|>\tfrac q8$ at all these vertices is at most
\begin{equation}\label{eq:rowtail}
  \exp(-c\,l\,q^{-46}).
\end{equation}
Indeed, the neighborhoods of these vertices are disjoint. For any choice of signs, the signed sum of the $l$ values $P(\mathring\ell\phi)$ is a linear combination of the $\mathring\ell_u$ whose squared coefficients add up to at most $2lq^{50}$. By~\eqref{eq:flowbasic}, it exceeds $\frac18lq$ with probability at most $\exp(-c'lq^{-46})$. The number $2^l$ of signs is absorbed, because $q^{-46}$ is a positive power of $n$.

Suppose now that $|P(\mathring\ell\phi)|>\tfrac q8$ at $M_0\ge n^3$ vertices of a set with at most $M_0n^{C}$ elements. Among these $M_0$ vertices we find $l=\lceil M_0/(n^2+1)\rceil$ with pairwise distances at least three, which can be chosen in at most $\exp(O(l\log n))$ ways. By~\eqref{eq:rowtail} such an event therefore has probability at most $\exp(-M_0/n^2)$ for $n$ large.

With $\phi=1$ and $M_0=n^4$ this gives the claim on balls. With $\phi=\1_\psi$ and $\phi=1$, with $M_0=\frac12e_\Theta$ and the at most $4n^{B_0+8}\Theta$ vertices of $\partial^*A\cup\partial^*\psi$, it gives (ii), with failure probability at most $\exp(-n^{-13}\Theta)$.

\step{The excess}
By (S3) and Lemma~\ref{lem:Aenergy}, the event $|\mathrm{ex}_d(A)-\mathrm{ex}_r(A)|>e_\Theta$ has probability at most
\[
  2\exp\bigl(-c\,e_\Theta^2/\bd(A)\bigr)\le2\exp\bigl(-c\,n^{-20-B_0-8}\Theta\bigr),
\]
and $20+B_0+8=61$. Moreover $\mathrm{ex}_{\tilde d}=\mathrm{ex}_d-\alpha\,\mathrm{ex}_r$, and $\alpha|\mathrm{ex}_r(A)|\le n^{-20}\En(A)\le n^{-12}\Theta\le e_\Theta$, which proves (i).

\step{The lists}
The free edges inside $A$ of a fixed direction form a matching with at most $\bd(A)$ edges, which does not depend on the selection. Apply (S6) to it with $y_e=\frac12Y_e\le1$ and $z=e_\Theta/(2n)$. It fails with probability at most $C\exp(-cq^4e_\Theta^2/(4n^2\bd(A)))$, and the exponent is at least $n^{-64}\Theta$. Summing over the $n$ directions and multiplying by two gives (iii).
\end{proof}

\subsection{Comparing an obstruction with its representative}\label{subsec:compare}
From now on we fix a state of the selection for which all assertions of Lemma~\ref{lem:cuttests} hold. We suppose that there is an obstruction $I$, let $\Theta$ be its scale, and choose its representative as follows.

By~\eqref{eq:cost}, $\En(X_*)\le \Theta$. Let $\psi\in\cF_\Theta$ be the set that Lemma~\ref{lem:representatives}(i) provides for $X_*$. Since $d\le\frac3qr$,
\[
  \sum_{v\in I\triangle\psi}d_v\le\sum_{v\in I\triangle X_*}d_v+\frac{60}q\En(X_*)\le\frac{60}q\Theta .
\]
Let $g=\ell(\1_I-\1_\psi)$. Then $\norm g_r^2=\sum_{v\in I\triangle\psi}\ell_vd_v\le\frac3q\cdot\frac{60}q\Theta=\frac{180}{q^2}\Theta\le n^4\Theta$. Let $w_0\in\cW_\Theta$ be the function that Lemma~\ref{lem:representatives}(ii) provides for $g$, and let $A=A(\psi,w_0)$. It remains to verify the three estimates of Lemma~\ref{lem:three}. The first one,~\eqref{eq:three1}, is Lemma~\ref{lem:cuttests}(i), because $\mathrm{ex}_r(A)=Y[A]-Y[V\setminus A]$.

In the next lemma two kinds of vertices are excluded: a small set $E_1$, which collects all errors that we can bound, and those vertices of $\Xi$ that do not lie in $\partial^*A$. The latter are scattered and will be treated by Lemma~\ref{lem:scattered}.

\begin{lemma}[The approximation works]\label{lem:approximation}
There is a set $E_1$ of vertices with $\sum_{v\in E_1}r_v=O(q^4\Theta)$ such that, for all $v\notin E_1\cup(\Xi\setminus\partial^*A)$,
\begin{equation}\label{eq:approximation}
  \bigl|P(\ell\1_I)_v-(P\1_\psi+w_0)_v\bigr|\le\frac q2 .
\end{equation}
For such a vertex, $v\in I$ implies $v\in A$, and $v\in A$ implies $P(\ell\1_I)_v\le2q$.
\end{lemma}

\begin{proof}
By~\eqref{eq:identity}, the difference in~\eqref{eq:approximation} is the sum of $P(\mathring\ell\1_\psi)$, of $P\Pi g-w_0$ and of $P(1-\Pi)g$. The second term is at most $\frac q8$ in absolute value. By~\eqref{eq:projection} the third one exceeds $\frac q4$ only on a set $E_0$ with
\[
  \sum_{v\in E_0}r_v\le\frac{16}{q^2}\cdot q^8\norm g_r^2\le\frac{16}{q^2}\cdot q^8\cdot\frac{180}{q^2}\Theta=O(q^4\Theta).
\]
Let $E_1$ be the union of $E_0$ and of the set of all exceptions in Lemma~\ref{lem:cuttests}(ii). There are at most $e_\Theta$ exceptions, so $E_1$ has the required size. It remains to consider the vertices $v$ with $|P(\mathring\ell\1_\psi)_v|>\frac q8$ that are not in $\Xi\setminus\partial^*A$. We claim that each of them is an exception, and hence in $E_1$. If $v\in\partial^*\psi$, this is clear. If $v\notin\partial^*\psi$, then the free neighbors of $v$ are all in $\psi$ or all outside $\psi$, so $P(\mathring\ell\1_\psi)_v$ is either $(P\mathring\ell)_v$ or zero. Hence $|(P\mathring\ell)_v|>\frac q8$, that is, $v\in\Xi$. By assumption $v\in\partial^*A$, and again $v$ is an exception. This proves~\eqref{eq:approximation}.

If $v\in I$, then $P(\ell\1_I)_v=o(q)$ by~\eqref{eq:local}, so $(P\1_\psi+w_0)_v\le q$ and $v\in A$. If $v\in A$, then $P(\ell\1_I)_v\le q+\frac q2$.
\end{proof}

\begin{lemma}[$I$ is almost contained in $A$]\label{lem:almostincluded}
We have $a_-=o(\Theta+a_+)$. In particular~\eqref{eq:three2} holds for $n$ large.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:approximation}, $I\setminus A$ is contained in $E_1\cup(\Xi\setminus\partial^*A)$. As $d\le\frac3qr$, the vertices of $E_1$ have total demand $O(q^3\Theta)=o(\Theta)$. The set $E=(I\setminus A)\cap(\Xi\setminus\partial^*A)$ has at most $n^4$ vertices in every ball of radius $50=\lceil8(4+2)\rceil+2$. By Lemma~\ref{lem:scattered}, $|E|\le4n^{-7/8}\delta^{-1}a_+$, and its demand is at most $2|E|=o(1)a_+$.
\end{proof}

\begin{lemma}[Half of the demand]\label{lem:half}
We have $Y[A]\le\bigl(\frac12+o(1)\bigr)a_++o(\Theta+c[I])$. In particular~\eqref{eq:three3} holds for $n$ large.
\end{lemma}

\begin{proof}
Remove the vertices of $A\setminus I$ from $A$, and compute how much of the weight $\widetilde Y$ is lost. An edge between two vertices of $A\setminus I$ is charged to each end with one half, and an edge between $A\setminus I$ and $A\cap I$ is charged entirely to its end in $A\setminus I$ (Figure~\ref{fig:half}). Since $\widetilde Y_{uv}\le Y_{uv}\ell_u\ell_v$, and $\sum_{u\in F}Y_{vu}\ell_v\ell_u=d_vP(\ell\1_F)_v$ for every set $F$, we get
\begin{equation}\label{eq:half}
  \widetilde Y[A]-\widetilde Y[A\cap I]\le\frac12\sum_{v\in A\setminus I}d_v\bigl(P(\ell\1_A)_v+P(\ell\1_{A\cap I})_v\bigr).
\end{equation}
Only vertices of $\partial^*A$ contribute to this sum, because a vertex of $A$ with a free neighbor in $A$ lies in $\partial^*A$. For $v\in(A\cap\partial^*A)\setminus E_1$ we have
\[
  P(\ell\1_A)_v\le(P\ell)_v\le1+\tfrac q8,\qquad P(\ell\1_{A\cap I})_v\le P(\ell\1_I)_v\le2q .
\]
The first bound holds because the vertices of $\partial^*A$ with $|P\mathring\ell|>\tfrac q8$ are exceptions, all of which belong to $E_1$, and the second one is Lemma~\ref{lem:approximation}. These vertices therefore contribute at most $(\frac12+o(1))a_+$. The vertices of $E_1$ contribute at most $\frac12\cdot\frac6q\sum_{v\in E_1}d_v\le\frac3q\cdot\frac3q\cdot O(q^4\Theta)=o(\Theta)$. Hence
\[
  \widetilde Y[A]-\widetilde Y[A\cap I]\le\bigl(\tfrac12+o(1)\bigr)a_++o(\Theta).
\]

It remains to bound $\widetilde Y[A\cap I]$. On an edge outside $J$ we have $\widetilde Y_{uv}\le q^{50}d_ud_v=q^{49}c_{uv}$. On an edge of $J$ either $\widetilde Y_{uv}=0$, or $uv\notin\cB$, and then $\widetilde Y_{uv}\le n^{-1/2}d_ud_v=2000\,n^{-1/2}\delta^{-1}c_{uv}$ by (D3). Thus $\widetilde Y[A\cap I]=o(1)c[I]$. The lemma follows, because $(1-C\zeta)Y[A]-e_\Theta\le \widetilde Y[A]$ by~\eqref{eq:Tlower}, and $\zeta\to0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:flow}]
Consider a state for which the assertions of Lemma~\ref{lem:cuttests} hold; this has probability $1-o(1)$. If there were an obstruction, then the set $A$ would satisfy the three estimates of Lemma~\ref{lem:three}, which is impossible. Hence there is a weight with degrees $\tilde d$ that respects the capacities~\eqref{eq:capacities}. We add $\alpha Y$ and obtain $W$ with degrees $d$. It satisfies $W_e\ge n^{-20}n^{-B_0}=n^{-B_1}$. Finally $\alpha Y_{uv}\le2n^{-20}\le n^{-20}\delta^{-2}d_ud_v$, which is at most $\frac\delta{2000}d_ud_v$ and at most $q\,d_ud_v$. Together with~\eqref{eq:capacities} this gives the upper bounds in~\eqref{eq:flow}.
\end{proof}

\section{From the selection to disjoint paths}\label{sec:paths}

At this point we have a selection $G$, whose edges count with weight $w=1-10\delta$, and a reserve $W$ that supplies the remaining degrees. The graph $M\cup G$ may still contain cycles, its paths may be very long, and every selected edge lacks the weight $10\delta$. In this section we pass from this mixture of edges and weights to a linear forest $\cP\supseteq M$ and a reserve that runs only between different paths of $\cP$. There are three steps.
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=2em]
\item \emph{Opening.} We remove a selected edge at every unresolved vertex. This destroys all cycles.
\item \emph{Cutting and marking.} We remove a small random part of the selected edges. This cuts all paths into short pieces, and it leaves many matching edges and uncovered vertices without any selected edge. We call these \emph{marked}; they will be the protected paths of Definition~\ref{def:prepared}.
\item \emph{Deciding inside the blocks.} We treat each piece, called a block, as a whole. By a random choice inside the block we replace all fractional weights inside it by entire edges.
\end{enumerate}
In every step the reserve has to follow the degrees, and we have to keep the weight of chords small. For the chords we need a bound that is relative to the missing weight $10\delta$ of a selected edge: in the third step a chord is chosen with probability equal to its weight, and then some selected edge has to be removed. This must not happen more often than the selected edge is allowed to be absent.

\emph{Exponents.} Each weight in this section has a bound $n^{-a}$ for its ratio and a floor $n^{-B}$ for its positive values. In every step we lose constant factors only. For $n$ large, these are absorbed if we halve $a$ and increase $B$ by one. We start with the weight $W$ of Theorem~\ref{thm:flow}, for which $a=\frac\kappa2$ and $B=B_1=53$, since $2q\le2n^{-\kappa}$. The weights obtained in the three steps therefore have the exponents
\begin{equation}\label{eq:exponents}
   (a,B)=\bigl(\tfrac\kappa4,\,B_1+1\bigr),\qquad\bigl(\tfrac\kappa8,\,B_1+2\bigr),\qquad\bigl(\tfrac\kappa{16},\,B_1+3\bigr).
\end{equation}

\subsection{Opening the cycles}\label{subsec:opening}
When we remove a selected edge at every unresolved vertex, the reserve has to supply an additional degree at a few vertices, which we call centers. If the centers are spread out, this is possible with almost no change elsewhere.

\begin{proposition}[Adding degree at dispersed centers]\label{prop:stars}
Let $a,c>0$, $B,B',C\ge0$ and $K_0\ge1$. Put
\begin{equation}\label{eq:starparameters}
\begin{gathered}
  p=B+B'+2,\qquad j=\Bigl\lfloor\frac{2(B+C+4)}a\Bigr\rfloor+1,\\
  H_C=\lceil8(C+2)\rceil+2,\qquad H=\max(H_C,j+1).
\end{gathered}
\end{equation}
There are a threshold and a sequence $\eps_n\to0$, depending only on $a,c,B,B',C,K_0$, such that the following holds for all $n$ above the threshold.

Let $Y$ be a weight on $R$ with degrees $d_v\in[n^{-1/20},3]$ and $Y_{uv}\le K_0n^{-a}d_ud_v$. Suppose that its horizontal degrees are at least $d_v/K_0$, and that its horizontal part has spectral gap at least $n^{-B}$ in every region. Let $E$ be a set of vertices, called centers, with at most $n^C$ centers in every ball of radius $H$. Every center has at least $cn$ horizontal free edges that are declared allowed. Let $t:V\to[0,2]$ vanish outside $E$ and have balance zero on $V$. If there are two regions, suppose moreover that $|\bal_{V_0}(t)|\le mn^{-p}$ and that the crossing edges have total weight at least $mn^{-B'}$ in $Y$.

Then there is a weight on $R$ with degrees $d+t$ of the form $Y''+Y^\star$, where $|Y''_e-Y_e|\le\eps_nY_e$ for all $e$, and $Y^\star$ is supported on allowed edges and satisfies $0\le Y^\star_e\le4/(cn)$.
\end{proposition}

The idea is to distribute $t_v$ evenly over about $cn/2$ allowed neighbors of $v$. By Lemma~\ref{lem:stars} no vertex has to serve many centers. Hence these neighbors receive too much, but each of them only a little, and Lemma~\ref{lem:diffusion} removes the excess. The details are in Appendix~\ref{app:stars}.

We now fix a state $(G,\cT)$ for which the conclusion of Theorem~\ref{thm:flow} and the two bounds in (S5) hold, the latter with $p=2B_1+3$ and with the radius $j+2$, where $j=\lfloor4(B_1+8)/\kappa\rfloor+1$. (These are the values that Proposition~\ref{prop:stars} requires below; see Appendix~\ref{app:constants}.) Such a state exists for $n$ large, since the corresponding probabilities tend to one.

Let $\eps=10\delta$, so $w=1-\eps$. At every unresolved vertex choose an incident edge of $G$ and remove it. By (S1) there is one. If the two ends of an edge both choose it, it is removed once. Let $F\subseteq G$ be the set of remaining edges, and let
\[
  d^F=b-w\deg_F .
\]

\begin{lemma}[Opening]\label{lem:open}
The graph $M\cup F$ is a linear forest. There is a weight $W^F$ on $R$ with degrees $d^F$, with ratio at most $n^{-\kappa/4}$ and values at least $n^{-B_1-1}$, such that
\begin{equation}\label{eq:chordopen}
  W^F_{uv}\le\frac\eps{1000}\,d^F_ud^F_v
\end{equation}
for every free edge $uv$ whose ends are the two ends of a path of $M\cup F$ that contains an edge of $F$.
\end{lemma}

\begin{proof}
By (S4) every cycle of $M\cup G$ contains an unresolved vertex, and it loses an edge there. Hence $M\cup F$ is a linear forest.

\step{The new reserve}
We apply Proposition~\ref{prop:stars} to $W$, with the exponents $\frac\kappa2$ for the ratio, $B_1+1$ for the gap, $B'=B_1$, and $C=3$. The function $t=d^F-d=w(\deg_G-\deg_F)$ has values in $[0,2]$. It vanishes except at the ends of removed edges, which are the centers. All horizontal free edges are allowed, so every center has at least $n-2$ allowed edges. The hypotheses are satisfied:
\begin{itemize}[leftmargin=2em]
\item We have $d\ge10\delta\ge n^{-1/20}$. The horizontal degrees of $W$ are at least $\frac12d_v$, since a crossing edge at $v$ carries at most $2q\,d_v\cdot2$. By Lemma~\ref{lem:gap}(i) the horizontal gaps are at least $n^{-B_1-1}$.
\item The balance of $t$ on $V$ is zero, as $t$ consists of degrees. In case (b), the crossing edges carry at least $mn^{-B_1}$. The balance of $t$ on $V_0$ comes from removed crossing edges only. Each of these contains an unresolved vertex, so by (S5) there are at most $mn^{-p}$ of them.
\item Every center is an unresolved vertex or a neighbor of one. An unresolved vertex accounts for at most two centers. Property (S5) therefore gives at most $2n^2\le n^3$ centers in every ball of radius $j+1$, which is the radius required in Proposition~\ref{prop:stars}.
\end{itemize}
Proposition~\ref{prop:stars} yields the weight $W^F=W''+Y^\star$ with $W''=(1+o(1))W$ and $0\le Y^\star_e\le\frac8n$. Since $d\le d^F$ and $d^F\ge\eps$, we get
\[
  \frac{W''_{uv}}{d^F_ud^F_v}\le(1+o(1))\frac{W_{uv}}{d_ud_v},\qquad\frac{Y^\star_{uv}}{d^F_ud^F_v}\le\frac8{n\eps^2}=o(\delta).
\]
This gives the bounds on ratio and values.

\step{Chords}
Let $u,v$ be the two ends of a path $\Gamma$ of $M\cup F$ with an edge of $F$, and let $uv$ be free. Suppose first that $\Gamma$ is also a component of $M\cup G$. Then $\Gamma$ contains no unresolved vertex, since such a vertex loses an edge. Hence $uv\in J$, and~\eqref{eq:flow} gives $W_{uv}\le\frac\delta{1000}d_ud_v$. By the last display, $W^F_{uv}\le(1+o(1))\frac\delta{1000}d^F_ud^F_v+o(\delta)d^F_ud^F_v$. As $\eps=10\delta$, this implies~\eqref{eq:chordopen}.

Suppose now that $\Gamma$ is not a component of $M\cup G$. An interior vertex of $\Gamma$ still has degree two, so it has not lost an edge. Therefore one of the ends, say $u$, has lost one. Then $u$ had degree two in $M\cup G$, so $\deg_G(u)=b_u$ and $d_u=b_u(1-w)\le2\eps$. On the other hand $u$ and $v$ have degree at most one in $M\cup F$, so $d_u^F,d_v^F\ge1$. Now $W_{uv}\le n^{-\kappa/2}d_ud_v\le4\eps n^{-\kappa/2}$, and therefore
\[
  W^F_{uv}\le(1+o(1))W_{uv}+\frac8n\le5\eps n^{-\kappa/2}+\frac8n=o(\delta)\,d_u^Fd_v^F .
\]
This proves~\eqref{eq:chordopen}.
\end{proof}

\subsection{Cutting and marking}\label{subsec:cutting}
Remove every edge of $F$ independently with probability
\begin{equation}\label{eq:cutparameters}
  \pi=\frac\eps{\log n},\qquad\text{and put}\qquad \Lcut=\lceil\eps^{-1}(\log n)^3\rceil,\qquad\theta=n^{-1/10}.
\end{equation}
Let $F'$ be the set of remaining edges. A \emph{unit} is a matching edge or an uncovered vertex. Thus $V$ is the disjoint union of the units, and at most two edges of $F$ are incident with a unit. A unit is \emph{marked} if no edge of $F'$ is incident with it. Let $V_*$ be the set of all vertices in marked units, which we call marked vertices (Figure~\ref{fig:cutting}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\fill[blue!10,rounded corners=4pt] (3.6,-.3) rectangle (5.0,.3);
\fill[blue!10,rounded corners=4pt] (9.15,-.3) rectangle (9.85,.3);
\foreach \i in {0,2,4,6,8}{\pgfmathsetmacro{\x}{\i*.95}\draw[mat] (\x,0)--(\x+.95,0);}
\foreach \i in {1,5}{\pgfmathsetmacro{\x}{\i*.95}\draw[add] (\x,0)--(\x+.95,0);}
\foreach \i in {3,5,9,10}{}
\draw[add] (6.65,0)--(7.6,0);
\foreach \x in {2.85,4.75}{\draw[add,densely dashed] (\x,0)--(\x+.95,0); \draw[thick] (\x+.38,-.13)--(\x+.57,.13) (\x+.38,.13)--(\x+.57,-.13);}
\draw[add,densely dashed] (8.55,0)--(9.5,0); \draw[thick] (8.93,-.13)--(9.12,.13) (8.93,.13)--(9.12,-.13);
\draw[add,densely dashed] (9.5,0)--(10.45,0); \draw[thick] (9.88,-.13)--(10.07,.13) (9.88,.13)--(10.07,-.13);
\draw[mat] (10.45,0)--(11.4,0);
\foreach \i in {0,2,4,6,8,10,12}{\node[ev] at (\i*.95,0) {};}
\foreach \i in {1,3,5,7,9,11}{\node[od] at (\i*.95,0) {};}
\node at (4.3,-.6) {marked edge}; \node at (9.5,-.6) {marked vertex};
\end{tikzpicture}
\caption{A path of $M\cup F$ after the random removal. Edges of $F$ are blue, removed ones are dashed and crossed. The path is cut into five blocks. A matching edge and an uncovered vertex have lost all their edges of $F$; they are marked.}
\label{fig:cutting}
\end{figure}

\begin{lemma}[Short paths and many marks]\label{lem:marks}
There is an absolute constant $c>0$ such that, for $n$ large, the following requirements form an admissible family of tests on the random removals.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every path of $M\cup F'$ has fewer than $\Lcut$ edges of $F'$.
\item Each of the lists \textup{(L1)}, \textup{(L2)}, \textup{(L3)} of Definition~\ref{def:lists} has at least $cn\theta^3$ rows all of whose vertices are marked. Each list \textup{(L4)}, in a region $\Lambda$, has at least $c|\Lambda|\theta^2$ such rows.
\item In case \textup{(a)} at least $cN\theta$ matching edges are marked. In case \textup{(b)} at least $cm\theta^2$ free crossing edges have two marked ends, and there are at least $cN\theta^2$ disjoint pairs of marked crossing matching edges such that the two edges of a pair are parallel sides of a square.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Consider $\Lcut$ consecutive edges of $F$ on a path of $M\cup F$. The probability that none of them is removed is $(1-\pi)^{\Lcut}\le\exp(-\pi\Lcut)\le\exp(-(\log n)^2)$. An edge of $F$ belongs to at most $\Lcut$ such intervals, so these are local tests.

(ii) Consider a list of $h$ disjoint rows with $l\le3$ vertices each, and let $X$ be the number of rows all of whose vertices are marked. A vertex is marked if at most two particular edges are removed. A row is therefore entirely marked with probability at least $\pi^{2l}\ge\theta^l$; here we use that $\pi^2$ is larger than $n^{-1/10}$. Hence $\E X\ge h\theta^l$. The number $X$ depends on at most $2lh\le6h$ removals. A single removal influences at most four vertices, those of the units at its two ends, and hence at most four rows. By~\eqref{eq:mcdiarmid},
\begin{equation}\label{eq:marktest}
  \Prob\bigl(X<\tfrac12h\theta^l\bigr)\le2\exp\bigl(-\tfrac1{192}h\theta^{2l}\bigr).
\end{equation}
By Lemma~\ref{lem:lists}, $h\ge\frac n4$ for the first three lists, so $h\theta^{2l}\ge\frac14n^{2/5}$. A vertex occurs in polynomially many of these lists, and we obtain local tests. For (L4), $h\ge|\Lambda|/100$ and $l=2$. These are at most $2n$ global tests of scale $|\Lambda|$.

(iii) In case (a) we have $|M|\ge\frac N4$, and a matching edge is marked with probability at least $\theta$. In case (b) choose a direction other than that of the crossing edges. Its edges in $V_0$ form $\frac N4$ pairs of vertices, and hence $\frac N4$ disjoint squares with two crossing edges each. All but at most $m<\frac N{100}$ of these squares have both crossing edges in $M$. Now the argument of (ii) applies to these pairs of matching edges, to the matching edges in case (a), and to the $m$ free crossing edges. The resulting tests are global, of scale $N$ or $m$.
\end{proof}

The edges of $F'$ receive a slightly larger weight than before, so that the mean weight of every edge of $F$ does not change: let
\begin{equation}\label{eq:epsprime}
  1-\eps'=\frac{1-\eps}{1-\pi},\qquad d'=b-(1-\eps')\deg_{F'} .
\end{equation}
Then $\eps'=(1-o(1))\eps$, and $\E d'=d^F$.

\begin{proposition}[Cutting and marking]\label{prop:marks}
For $n$ large, the random removals can be chosen such that all requirements of Lemma~\ref{lem:marks} hold and such that there is a weight $W'$ on $R$ with degrees $d'$, with ratio at most $n^{-\kappa/8}$ and values at least $n^{-B_1-2}$, and with
\begin{equation}\label{eq:chordmarks}
   W'_{uv}\le\frac{\eps'}{500}\,d'_ud'_v
\end{equation}
for every free edge $uv$ whose ends are the two ends of a path of $M\cup F'$ that contains an edge of $F'$.
\end{proposition}

\begin{proof}
In this proof we write $W=W^F$ and $d=d^F$, and $a=\frac\kappa4$, $B=B_1+1$ for the exponents of $W$. Let $\Delta=d'-d$. (In Section~\ref{subsec:correcting} the letter $\Delta$ denoted a correction of edge weights; here it is a function on the vertices.) For every vertex $u$,
\begin{equation}\label{eq:Delta}
  \Delta_u=(1-\eps')\sum_{e\in F,\,u\in e}(\1_{\{e\text{ removed}\}}-\pi).
\end{equation}
In particular $\Delta_u\ge-2\pi\ge-\frac2{\log n}d_u$, since $d\ge\eps$.

\step{Where to put the new weight}
Theorem~\ref{thm:choice} is not suitable here, because it has no control over chords. We construct the new weight by hand: each vertex $u$ distributes its additional degree $\Delta_u$ along the walk of $W$, but avoids the vertices with which it could form a chord. Let $h_v$ be the horizontal degree of $W$ at $v$. Since crossing edges carry little weight, $h_v=(1-o(1))d_v$. Let $P_{uv}=W_{uv}/h_u$ be the horizontal walk. Suppose that $u$ is an interior vertex of a path of $M\cup F$. Replace the entries of row $u$ of $P$ at the two ends of this path by zero, and rescale the row to have sum one. Leave all other rows unchanged, and let $Q$ be the resulting matrix. As every entry of $P$ is $O(n^{-a})$, we have $Q_{uv}\le(1+O(n^{-a}))P_{uv}$. Consider
\begin{equation}\label{eq:addition}
   W_{uv}+\Delta_uQ_{uv}+\Delta_vQ_{vu},
\end{equation}
where the last two terms are present on horizontal edges only. By the lower bound on $\Delta$, this is at least $(1-o(1))W_{uv}$. Its degree at $v$ is
\[
   d_v+\Delta_v+\sum_uQ_{uv}\Delta_u=d'_v+h_ve_v,\qquad\text{where}\quad e_v=\frac1{h_v}\sum_uQ_{uv}\Delta_u ,
\]
and it remains to remove the error $h_ve_v$.

\step{The error is small and averages out}
Let $p$ be a fixed exponent, and let $j=j(a,p')$ for a large $p'$ depending on $p$. We require, for all vertices $v$,
\begin{equation}\label{eq:errortests}
  |e_v|\le n^{-a/4},\qquad|(P^j(\sigma e))_v|\le n^{-p}.
\end{equation}
Both are local tests. For the first one, insert~\eqref{eq:Delta} into the definition of $e_v$. The result is a centered linear combination of independent indicators, with nonnegative coefficients. Each coefficient is $O(n^{-a})$, because $Q_{uv}/h_v=O(W_{uv}/(h_uh_v))=O(n^{-a})$. The coefficients add up to $O(1/\eps)$, because $\sum_uh_uP_{uv}=h_v$ and $h\ge\frac\eps2$. Before centering, the mean is therefore $O(\pi/\eps)=o(1)$, and Lemma~\ref{lem:smallsums} applies. For the second test, the variables $\sigma_ve_v$ are centered and polynomially bounded. Each depends on at most $2n$ removals, and each removal enters at most $2n$ of them. Lemma~\ref{lem:average} applies to every row of $P^j$, which is small by Lemma~\ref{lem:dispersion}.

In case (b) we also require $|\bal_{V_0}(\Delta)|\le mn^{-p}$. Only the at most $m$ crossing edges in $F$ contribute to this balance, and we obtain a global test of scale $m$. By Lemma~\ref{lem:tests} some state passes all these tests and those of Lemma~\ref{lem:marks}.

\step{The correction}
The additions in~\eqref{eq:addition} are horizontal, so the balance of $he$ on $V_0$ equals $-\bal_{V_0}(\Delta)$. In case (b) we first apply Lemma~\ref{lem:balance} to $W$, whose crossing edges carry at least $mn^{-B}$. Then we apply Lemma~\ref{lem:diffusion} to the horizontal part of $W$ in every region, with the above $j$. By Lemma~\ref{lem:gap}(i) its gap is at least $n^{-B-1}$. For $p$ sufficiently large in terms of $B$ (explicit values are in Appendix~\ref{app:constants}), the total relative change of $W$ is $o(1)$. We obtain a weight with degrees $d'$ of the form
\begin{equation}\label{eq:newweight}
  W'_{uv}=(1+o(1))W_{uv}+\Delta_uQ_{uv}+\Delta_vQ_{vu}.
\end{equation}
It is at least $(1-o(1))W_{uv}$, which gives the floor. For the ratio, put $z_v=\Delta_v/d_v\ge-o(1)$, so that $d'_v=(1+z_v)d_v$. Since $\Delta_uQ_{uv}\le(1+o(1))(z_u)_+W_{uv}$,
\begin{equation}\label{eq:ratiomarks}
  \frac{W'_{uv}}{d'_ud'_v}\le\frac{1+o(1)+(1+o(1))\bigl((z_u)_++(z_v)_+\bigr)}{(1+z_u)(1+z_v)}\cdot\frac{W_{uv}}{d_ud_v}\le(1+o(1))\frac{W_{uv}}{d_ud_v}.
\end{equation}

\step{Chords}
Let $u,v$ be the ends of a path $\Gamma'$ of $M\cup F'$ with an edge of $F'$, and let $uv$ be free. Let $\Gamma$ be the path of $M\cup F$ that contains $\Gamma'$. As $u$ and $v$ have degree at most one in $M\cup F'$, we have $d'_u,d'_v\ge1$.

If $u$ and $v$ are both ends of $\Gamma$, then $\Gamma'=\Gamma$, and~\eqref{eq:chordopen} and~\eqref{eq:ratiomarks} give~\eqref{eq:chordmarks}, because $\eps=(1+o(1))\eps'$.

If neither $u$ nor $v$ is an end of $\Gamma$, both had degree two in $M\cup F$, so $d_u,d_v\le2\eps$. Then $W_{uv}\le4\eps^2n^{-a}$, and the other two terms in~\eqref{eq:newweight} are $O(n^{-a}\max(d_u,d_v))=O(\eps n^{-a})$.

Finally let $v$ be an end of $\Gamma$ and let $u$ be an interior vertex of $\Gamma$. Then $d_u\le2\eps$ and $W_{uv}=O(\eps n^{-a})$. The term $\Delta_vQ_{vu}$ is at most $O(1)\cdot W_{uv}/h_v=O(n^{-a}d_u)=O(\eps n^{-a})$. The remaining term $\Delta_uQ_{uv}$ would be too large, but it is zero by the choice of $Q$. In the last two cases we thus have $W'_{uv}=O(\eps n^{-a})\le\frac{\eps'}{500}d'_ud'_v$ for $n$ large.
\end{proof}

\subsection{Deciding inside a block}\label{subsec:blocks}
A \emph{block} is a component of $M\cup F'$, including trivial ones. The reserve $W'$ still has weight on edges inside blocks, and the edges of $F'$ still lack the weight $\eps'$. We settle both for each block separately. In this subsection we write $a=\frac\kappa8$ and $B=B_1+2$ for the exponents of $W'$. For a block $\mathcal K$ let $F'[\mathcal K]$ and $R[\mathcal K]$ be the sets of edges of $F'$ and of $R$ with both ends in $\mathcal K$. Since $\mathcal K$ is a path, and since $\mathcal K$ has fewer than $\Lcut$ edges in $F'$,
\begin{equation}\label{eq:blockmass}
  \sum_{v\in\mathcal K}d'_v=\sum_{v\in\mathcal K}\bigl(2-\deg_{M\cup F'}(v)\bigr)+\eps'\sum_{v\in\mathcal K}\deg_{F'}(v)=2+2\eps'|F'[\mathcal K]|=O((\log n)^3).
\end{equation}

\begin{lemma}[Law of a block]\label{lem:blocklaw}
For $n$ large and for every block $\mathcal K$ there is a random linear forest on $\mathcal K$, with finitely many values, that contains all matching edges inside $\mathcal K$, and such that every free edge inside $\mathcal K$ belongs to it with probability
\begin{equation}\label{eq:blocklaw}
   1-\eps'+W'_e\quad(e\in F'[\mathcal K]),\qquad W'_e\quad(e\in R[\mathcal K]\setminus F').
\end{equation}
In every state, the numbers $2-\deg(v)$ add up to $O((\log n)^3)$ over $v\in\mathcal K$.
\end{lemma}

\begin{proof}
If $\mathcal K$ is a single unit, there is no free edge inside $\mathcal K$, and nothing has to be chosen. Otherwise, we call the edges in $R[\mathcal K]\setminus F'$ the \emph{chords} of $\mathcal K$. An edge $e\in F'[\mathcal K]$ has at least one end that is an interior vertex of the path $\mathcal K$, because otherwise $e$ would join two uncovered vertices. At an interior vertex $v$ we have $d'_v\le2\eps'$, and hence $W'_e=O(\eps'n^{-a})$. We have to arrange that $e$ is absent with probability
\[
  \alpha_e=\eps'-W'_e\in\bigl[\tfrac12\eps',\eps'\bigr].
\]
By~\eqref{eq:blockmass}, the total weight $s$ of all chords is $O(n^{-a}(\log n)^6)=o(1)$. We choose at most one chord, each with probability $W'_e$.

\step{If a chord is chosen}
We have to separate its two ends in the path (Figure~\ref{fig:block}). For every end $u$ of the chord that is an interior vertex of $\mathcal K$, remove the edges of $F'$ that are incident with the unit of $u$. Then the component of $u$ is this unit, and it does not contain the other end of the chord, since a chord is not a matching edge. If both ends of the chord are ends of $\mathcal K$, then remove one fixed edge of $F'[\mathcal K]$. In all cases the two ends of the chord now lie in different components and have degree at most one. Adding the chord gives a linear forest. At most four edges of $F'$ have been removed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\foreach \i in {0,2,4,6}{\draw[mat] (\i*.95,0)--(\i*.95+.95,0);}
\draw[add] (4.75,0)--(5.7,0);
\foreach \x in {.95,2.85}{\draw[add,densely dashed] (\x,0)--(\x+.95,0); \draw[thick] (\x+.38,-.13)--(\x+.57,.13) (\x+.38,.13)--(\x+.57,-.13);}
\draw[add] (1.9,0) to[bend left=38] node[above]{chosen chord} (6.65,0);
\foreach \i in {0,2,4,6}{\node[ev] at (\i*.95,0) {};}
\foreach \i in {1,3,5,7}{\node[od] at (\i*.95,0) {};}
\node[below=3pt] at (1.9,0) {$u$}; \node[below=3pt] at (6.65,0) {$v$};
\end{tikzpicture}
\caption{A chord $uv$ is chosen, where $u$ is an interior vertex of the block and $v$ is an end. The two edges at the unit of $u$ are removed.}
\label{fig:block}
\end{figure}

Fix $e\in F'[\mathcal K]$. We claim that the probability $s_e$ that $e$ is removed in this way is at most $\frac1{10}\eps'$. If the removal was caused by an interior vertex $v$, then $v$ belongs to one of the units at the two ends of $e$. There are at most four such $v$, and the total weight of the chords at $v$ is at most $n^{-a}d'_v\sum_{u\in\mathcal K}d'_u=O(\eps'n^{-a}(\log n)^3)=o(\eps')$. There remains the chord that joins the two ends of $\mathcal K$. At an end we have $d'_v\le1+\eps'$, and~\eqref{eq:chordmarks} bounds the weight of this chord by $(1+\eps')^2\frac{\eps'}{500}\le\frac{\eps'}{100}$. This proves the claim. It is the reason why chords had to be controlled throughout.

\step{If no chord is chosen}
This happens with probability $1-s$. Remove every $e\in F'[\mathcal K]$ with conditional probability $(\alpha_e-s_e)/(1-s)$, which lies between $0$ and $2\eps'$. In total, $e$ is then absent with probability exactly $\alpha_e$. To avoid that too many edges are removed at the same time, we correlate these decisions. Place intervals of these lengths one after the other on the real line, and remove the edges whose interval contains a point of $\Z+\vartheta$, where $\vartheta$ is uniform in $[0,1)$. The number of removed edges is then at most one plus the total length of the intervals, which is $O(\eps'\Lcut)=O((\log n)^3)$. This rule has only finitely many outcomes.

A block without removals has two missing degrees, and every removal of an edge adds two. Hence the last assertion holds in both cases.
\end{proof}

\begin{proposition}[Paths and their ends]\label{prop:ends}
For $n$ large there are a linear forest $\cP\supseteq M$ and a weight $W^{\cP}$ on $R$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every path of $\cP$ is contained in a block of $M\cup F'$. Every marked unit is a path of $\cP$.
\item The degree of $W^{\cP}$ at every vertex $v$ is $\beta_v=2-\deg_{\cP}(v)\in\{0,1,2\}$, the number of ends of $\cP$ at $v$.
\item $W^{\cP}$ vanishes on edges inside blocks. Its ratio is at most $n^{-\kappa/16}$, and $W^{\cP}_e\ge n^{-B_1-3}$ for all free edges $e$ that join two different blocks and have $\beta>0$ at both ends.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose the linear forests of Lemma~\ref{lem:blocklaw} independently for all blocks. Let $W^-$ be the restriction of $W'$ to edges between different blocks, with degrees $r^-$. By~\eqref{eq:blocklaw},
\[
  \E\beta_v=b_v-(1-\eps')\deg_{F'}(v)-\sum_{u\in\mathcal K}W'_{vu}=r^-_v\qquad(v\in\mathcal K).
\]
Thus the reserve $W^-$ has exactly the degrees that are needed on average. By~\eqref{eq:blockmass}, the weight removed at $v$ is at most $n^{-a}d'_v\sum_{u\in\mathcal K}d'_u=o(d'_v)$, so $r_v^-=(1-o(1))d'_v$. We apply Theorem~\ref{thm:choice} to $W^-$. There is one variable for each block, and $\ell_v=\beta_v/r_v^-$. Let us check the hypotheses.

(C1) and (C2): the degrees of a block add up to $O((\log n)^3)$ in every state, and all other bounds are clear. (C3): the edges of $W^-$ join different blocks, so $c_{uv}=1$. (C4): the sum $\sum_{v\in\mathcal K}\sigma_v\beta_v$ is the same in all states, because adding or removing an edge does not change it. As the total balance is zero on average, it is always zero. (C6): the balance on $V_0$ depends only on blocks that contain a free crossing edge, and there are at most $m$ of them. The remaining conditions concern the provisional weight
\[
   Z_{uv}=W^-_{uv}\,\ell_u\ell_v .
\]
A positive multiplier is at least $\frac13$, so $Z_{uv}\ge\frac19n^{-B}$ on every edge between different blocks with $\beta>0$ at both ends.

\step{Marked vertices keep all their links}
A marked unit is an entire block, so $\beta_v=b_v>0$ for marked $v$, in every state. Since a free edge at $v$ leads to another block, \emph{every free edge between a marked vertex and a vertex with $\beta>0$ has positive weight in $Z$.}

\step{The spectral gap \textup{(C5)}}
We apply Lemma~\ref{lem:relay} to a region $\Lambda$. The sites are the vertices of $\Lambda$ with $\beta>0$, one site per vertex. The graph $H$ consists of the horizontal free edges between such vertices that have at least one marked end. Let $A_x=\Nb_{\Dt}(x)\cap V_*$. By Lemma~\ref{lem:marks}(ii), entirely marked rows of the lists (L1) and (L3) give condition (i), for \emph{every} $x\in\Lambda$, with $s_0=4$ and $\rho_0=2$. Marked rows of (L2) give condition (ii) for every good pair, whether it is free or matched. Marked rows of (L4) give (iii), since $c|\Lambda|\theta^2\ge|\Lambda|n^{-1}$. In a good state the degrees of $Z$ are at most $2\beta_v\le4$, and Lemma~\ref{lem:gap}(ii) bounds the gap by a fixed power of $n$. In case (b), the free crossing edges with two marked ends carry weight at least $cm\theta^2\cdot\frac19n^{-B}$ in $Z$, which completes (C6).

\step{Conclusion}
Theorem~\ref{thm:choice} yields a good state, which defines $\cP$, and a weight $W^{\cP}$ with degrees $\beta$ that differs from $Z$ by a factor $1+o(1)$ on every edge. Its ratio is at most $1+o(1)$ times that of $W^-$, by~\eqref{eq:choiceratio}. All assertions follow.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:paths} in case (a)}\label{subsec:oneregion}
If there is only one region, we are done.

\begin{proposition}[One region]\label{prop:oneregion}
In case \textup{(a)}, and for $n$ large, the linear forest $\cP$ of Proposition~\ref{prop:ends} is $(a,B,1)$-prepared, where $a,B>0$ are absolute constants.
\end{proposition}

\begin{proof}
At a vertex $v$ there are $\beta_v$ ends. Distribute the weight of $W^{\cP}$ evenly: if $e$ is an end at $u$ and $e'$ an end at $v$, give the link $\{e,e'\}$ the weight $W^{\cP}_{uv}/(\beta_u\beta_v)$. The available links are those with positive weight, and the total weight at every end is one. The weight of a link is at most the ratio of $W^{\cP}$ and at least a quarter of its floor. No available link joins two ends of the same path, because $W^{\cP}$ vanishes inside blocks. This is (P1).

The protected paths are the marked units. The two ends of a marked unit are at the same uncovered vertex, or they form a matching edge. Choose a preferred end at every marked vertex, and let $A_x=\Nb_{\Dt}(x)\cap V_*$. By Lemma~\ref{lem:marks}(ii) this set has at least $cn\theta^3=cn^{7/10}\ge n^{3/5}$ elements. By Proposition~\ref{prop:ends}(iii) there are available links from every end at $x$ to all ends at $A_x$. This is (P2). Property (P3) follows in the same way from the marked rows of the lists (L2), (L3) and (L4), since $cn\theta^3\ge n^{3/5}$ and $c|\Lambda|\theta^2\ge|\Lambda|n^{-3}$. Finally, the marked matching edges are paths whose ends have opposite parities, and there are at least $cN\theta\ge N/n$ of them. This is (P4).
\end{proof}

\section{Crossing between two half-cubes}\label{sec:crossing}

It remains to prove Theorem~\ref{thm:paths} in case (b). Proposition~\ref{prop:ends} gives a linear forest $\cP$ and a reserve $W^{\cP}$ whose degree at $v$ is the number $\beta_v$ of ends at $v$. But this reserve still has weight on crossing edges, while a prepared linear forest has links inside the regions only. We now have to decide which free crossing edges will be used. The chosen edges are added to $\cP$, and afterwards the reserve must live inside the two half-cubes.

\emph{How many crossing edges do we need?} This is determined by parity. If a half-cube contains more even than odd ends, no weight inside this half-cube can serve all of them, and the surplus has to leave through crossing edges.

\emph{Which ones?} We round the crossing weights to $0$ and $1$. The difficulty is the same as in Section~\ref{sec:grid}: the rounding changes degrees, and the reserve must follow without losing its spread. In addition, the chosen edges must not create a cycle together with $\cP$, and no link may join the two ends of a new path. We achieve this in seven rounding steps, each with a different purpose.

\subsection{The statement}\label{subsec:crossingstatement}
Recall from Section~\ref{subsec:cutting} the set $V_*$ of marked vertices, and recall that every marked unit, a matching edge or an uncovered vertex, is a path of $\cP$. By Lemma~\ref{lem:marks}(iii) there are at least $cN\theta^2=cNn^{-1/5}$ disjoint pairs of marked crossing matching edges that are parallel sides of a square. We call them \emph{marked pairs}. The other two sides of the square are horizontal, one in each half-cube, and they are free.

\begin{proposition}[Crossing]\label{prop:crossing}
In case \textup{(b)}, and for $n$ large, there is a set of free crossing edges whose addition to $\cP$ gives a linear forest $\cP^+$ with the properties \textup{(P1)}, \textup{(P2)}, \textup{(P3)}, for absolute constants $a,B>0$. Moreover, for an absolute constant $c>0$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item in \textup{(P2)} and in the first two items of \textup{(P3)} there are at least $cn^{7/10}$ vertices or rows, and in the third item at least $c|\Lambda|n^{-1/5}$ rows;
\item for every marked pair, both edges are protected paths of $\cP^+$, and the two horizontal sides of its square carry available links.
\end{enumerate}
\end{proposition}

\subsection{Small changes}\label{subsec:smallchange}
In the first six steps, the degrees change by $O(1/\log n)$ only. The following lemma describes how the reserve follows such a change. It is a variant of Theorem~\ref{thm:choice} for small changes. It is simpler, because the walk of the old weight can be used throughout, and this walk does not depend on the random choices.

A set of vertices of $Q_n$ is given, called \emph{active}. In the lemma, all sums run over active vertices.

\begin{lemma}[Small change]\label{lem:small}
Let $a,B,C,C_0>0$. There are a constant $K\ge1$ and a threshold, depending only on $a,B,C,C_0$, such that the following holds for all $n$ above the threshold and all $0<h\le1/(2K)$.

Let $W$ be a weight on horizontal free edges between active vertices. Suppose that its degrees $\omega_v$ lie in $[\frac13,2]$ for all active $v$, that $W_{uv}\le n^{-a}\omega_u$, and that $W$ has spectral gap at least $n^{-B}$ in every region. Let a finite family of independent random variables with finite ranges be given, all values having positive probability. For every active $v$ let $z_v$ be a real function of these variables such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item in every state, $|z_v|\le C_0h$ for all $v$, and $\sum_{v\in\Lambda}\sigma_vz_v=0$ for every region $\Lambda$;
\item every $z_v$ depends on at most $n^C$ variables, and every variable enters at most $n^C$ of the $z_v$;
\item $\E z_v=0$ for all but at most $n^C$ vertices $v$.
\end{enumerate}
Then there are a state and a weight $W'$ with
\begin{equation}\label{eq:small}
  \deg_{W'}=\omega+z,\qquad|W'_e-W_e|\le Kh\,W_e\quad\text{for all edges }e .
\end{equation}
Moreover $W'_{uv}\le3n^{-a}\deg_{W'}(u)$, and in every region the gap of $W'$ is at least one third of that of $W$.
\end{lemma}

\begin{proof}
Let $P$ be the walk of $W$. It is fixed before the random choices, and it does not leave a region. Put $\xi_v=\sigma_vz_v/(h\omega_v)$, so $|\xi_v|\le3C_0$, and $\E\xi_v=0$ for all but $n^C$ vertices. By Lemma~\ref{lem:dispersion} there is a number $j$, depending only on $a,B,C$, such that all entries of $P^j$ are as small as Lemma~\ref{lem:average} requires for the exponents $C+1$ and $p=B+1$. So for every active $y$
\begin{equation}\label{eq:smalltest}
  \Prob\bigl(|(P^j\xi)_y|>n^{-B-1}\bigr)\le2e^{-n^2}.
\end{equation}
This event depends only on variables that enter $\xi_v$ for some $v$ within distance $j$ of $y$. These are therefore local tests, and by Lemma~\ref{lem:tests} there is a state that passes all of them.

In this state put $f=h\xi$. By (i) we can apply Lemma~\ref{lem:diffusion} in every region. The number of vertices is at most $2^n$ and all degrees are in $[\frac13,2]$, so the constant in~\eqref{eq:diffusion} is absolute. We obtain a correction $\Delta$ with degrees $z$ and
\[
  |\Delta_e|\le C'W_e\bigl(j\cdot3C_0h+n^{B+1}\cdot hn^{-B-1}\bigr)=C'(3C_0j+1)\,h\,W_e .
\]
This proves~\eqref{eq:small} for $W'=W+\Delta$ and a suitable $K$. As $Kh\le\frac12$, all degrees and all energies change by factors between $1-Kh\ge\frac12$ and $1+Kh\le\frac32$. The last assertions follow.
\end{proof}

\subsection{The seven steps}\label{subsec:sevensteps}
We index the crossing edges by the vertices $y$ of the cube $Q_{n-1}$ obtained by deleting the coordinate of the crossing direction. The crossing edge with index $y$ joins $(0,y)\in V_0$ and $(1,y)\in V_1$. Let $p_y$ be its weight in $W^{\cP}$, with $p_y=0$ if it belongs to $M$ or has no weight. Let $\pi_y=\pm1$ be the parity sign of $y$ in $Q_{n-1}$; the sign $\sigma$ of $(j,y)$ is then $\pi_y$ for $j=0$ and $-\pi_y$ for $j=1$. The horizontal part of $W^{\cP}$ has degrees $\beta_{j,y}-p_y$, and its balance on each region is zero. Hence
\begin{equation}\label{eq:crossingbalance}
  \sum_y\pi_yp_y=\sum_y\pi_y\beta_{0,y}=\sum_y\pi_y\beta_{1,y}\in\Z .
\end{equation}
This integer is the surplus that has to cross. \emph{In every step we change the numbers $p_y$ at random such that the sum in~\eqref{eq:crossingbalance} keeps its value in every state.} Then the horizontal degrees $\beta_{j,y}-p_y$ have balance zero in both regions, in every state.

Let $a_1$ be the exponent of the ratio of $W^{\cP}$; we can take $a_1=\frac\kappa{16}$, and initially $p_y\le4n^{-a_1}$. The steps are listed in Table~\ref{tab:rounding}, where $L=\lceil\log n\rceil$. An index $y$ is called a \emph{candidate} as long as $p_y>0$; an index with $p_y=0$ will never become a candidate again.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}clll@{}}
\toprule
Step & Values of $p_y$ before & Values after & Purpose\\
\midrule
1 & real numbers in $[0,4n^{-a_1}]$ & $0,\frac1{32L},\frac2{32L}$ & put the values on a grid\\
2 & $0,\frac1{32L},\frac2{32L}$ & $0,\frac1{16L}$ & make all positive values equal\\
3, 4, 5 & $0,\frac1{16L}$ & $0,\frac1{2L}$ & no two candidates touch the same path of $\cP$\\
6 & $0,\frac1{2L}$ & $0,\frac1L$ & chords created by candidates lose their weight\\
7 & $0,\frac1L$ & $0,1$ & final decision\\
\bottomrule
\end{tabular}
\par\medskip
\caption{Rounding the crossing weights. In steps 2 to 6 the positive values are doubled, and about half of the candidates disappear.}
\label{tab:rounding}
\end{table}

For Steps 1 to 6 we apply Lemma~\ref{lem:small} to the current horizontal weight. All changes of $p$ will be at most $2h$, where $h\le1/L$ is the current grid width. The active vertices are those with $\beta>0$. At the beginning the hypotheses on $W$ are satisfied, by Proposition~\ref{prop:ends}. Indeed, the degrees $\beta_{j,y}-p_y$ are in $[1-o(1),2]$, and the spectral gap is at least a fixed power of $n$, by the same argument as in the proof of that proposition: every free horizontal edge between a marked and an active vertex has weight at least $n^{-B}$, up to a constant. Initially $W_{uv}\le n^{-a_1}\beta_u\beta_v\le5n^{-a_1}\omega_u$, where $\omega$ are the degrees of $W$. Each of the six applications multiplies this bound by at most $3$ and divides the gap by at most $3$. We can therefore apply Lemma~\ref{lem:small} every time with $a=\frac{a_1}2$ and with an exponent $B$ that is larger by one than the one for the initial gap, and the constant $K$ is the same in all six steps.

\step{Step 1: a grid}
Let $h=\frac1{32L}$, which is larger than all $p_y$. Take two copies of the half line $[0,\infty)$, one for each sign $\pi_y$. On the line of each sign, place intervals of lengths $p_y/h$ one after the other, starting at $0$. By~\eqref{eq:crossingbalance} the total lengths on the two lines differ by an integer multiple of $1/h=32L$. Divide both lines into unit segments and a rest; the two rests then have the same length $\vartheta\in[0,1)$ (Figure~\ref{fig:segments}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.55cm,y=1cm,every node/.style={font=\footnotesize}]
\foreach \y/\n/\cuts in {0/3/{.35,.8,1.25,1.9,2.2,2.75,3.1},.9/5/{.5,.7,1.45,2.15,2.6,3.3,3.75,4.5,5.2}}{
  \draw (0,\y)--(\n+.4,\y);
  \foreach \c in \cuts{\draw (\c,\y-.09)--(\c,\y+.09);}
  \draw[blue!70!black,line width=2.2pt,opacity=.35] (\n,\y)--(\n+.4,\y);
  \draw (\n+.4,\y-.09)--(\n+.4,\y+.09);
  \foreach \i in {0,...,\n}{\draw[gray,densely dotted] (\i,\y-.22)--(\i,\y+.22);}
}
\foreach \x/\y in {.62/0,1.3/0,2.5/0,.2/.9,1.6/.9,2.3/.9,3.6/.9,4.2/.9}{\fill[red!75!black] (\x,\y) circle (1.7pt);}
\node[left] at (-.1,.9) {$\pi_y=+1$}; \node[left] at (-.1,0) {$\pi_y=-1$};
\end{tikzpicture}
\caption{Step 1. Every interval belongs to an index $y$ and has length $p_y/h$. Each unit segment (between dotted lines) receives one random point. The two rests (blue) receive one point each, with probability $\vartheta$, or none. The new value of $p_y$ is $h$ times the number of points in its interval.}
\label{fig:segments}
\end{figure}

Choose a uniformly random point in every unit segment, independently. With probability $\vartheta$ choose in addition a uniformly random point in each of the two rests, otherwise none. The decision about both rests counts as one random variable. Replace $p_y$ by $h$ times the number of chosen points in its interval. (Only the interval that contains a point matters, so each of these choices is a random variable with finitely many values, and values of probability zero are omitted.) The mean of $p_y$ does not change, and neither does the sum in~\eqref{eq:crossingbalance}, because both rests receive the same number of points. An interval has length less than one, so it meets at most two segments, and the new values are $0,h,2h$.

We apply Lemma~\ref{lem:small} with $z_{(j,y)}$ equal to minus the change of $p_y$. Condition (ii) holds because each $z_v$ depends on at most two variables, and because a segment meets polynomially many intervals only, as the positive $p_y$ are at least a fixed negative power of $n$.

\step{How to double}
At the beginning of each of Steps 2 to 6, let $h$ be the smallest positive value on the current grid. Since the number $\frac1{2h}$ is an integer, \eqref{eq:crossingbalance} shows that the number of indices with $p_y=h$ is even. We divide these indices into small groups, and in every group we choose one of two alternatives with probability $\frac12$ each, independently of the other groups. The chosen indices get the value $2h$, the others get $0$. We use three kinds of groups; the signs are those of $\pi_y$:
\begin{equation}\label{eq:groups}
\begin{array}{lll}
\text{two indices of equal sign}&\{y_1,y_2\}:&\text{choose }y_1\text{ or }y_2;\\
\text{two indices of opposite signs}&\{y_1,y_2\}:&\text{choose both or none};\\
\text{two pairs of opposite signs}&\{y_1^+,y_1^-\},\{y_2^+,y_2^-\}:&\text{choose }\{y_1^+,y_2^-\}\text{ or }\{y_1^-,y_2^+\}.
\end{array}
\end{equation}
In each kind, the two alternatives are complementary and have the same sum of signs. Hence the mean of $p_y$ and the sum in~\eqref{eq:crossingbalance} are preserved.

\step{Step 2: equal values}
Pair the indices with value $h=\frac1{32L}$ arbitrarily, and use groups of the first two kinds. Indices with the value $2h$ keep their value, so that all positive values are now equal.

\step{Steps 3, 4, 5: candidates touch different paths}
We say that two candidates are in \emph{conflict} if the corresponding crossing edges have an end on the same path of $\cP$. If both were chosen, a cycle might arise. A path has ends at one or two vertices, so it is touched by at most two candidates. A candidate touches two paths, which are distinct because $W^{\cP}$ vanishes inside blocks. Hence every candidate has degree at most two in the conflict graph, and the edges of this graph can be partitioned greedily into three matchings. We use one doubling for each matching.

In the doubling for a given matching, consider its edges between indices that are still candidates. A conflict between two indices of equal sign forms a group of the first kind, and exactly one of the two survives. Conflicts between indices of opposite signs are combined two by two into groups of the third kind, and again exactly one index of each conflict survives. If one conflict between opposite signs is left over, we set both values to zero, which preserves the sum in~\eqref{eq:crossingbalance}. All other candidates are paired as in Step~2; their number is even.

We apply Lemma~\ref{lem:small} in each step. Every $z_v$ depends on at most one variable, and has mean zero except possibly at the four vertices of the two indices that were set to zero. After Step~5, any two candidates touch different paths.

\step{Step 6: chords}
Consider a candidate $y$, and the two paths of $\cP$ touched by its crossing edge. If this edge is added, the two paths become one, whose ends are the two remaining ends. Suppose that they are at adjacent vertices of the same region and that the free edge $e_y$ between these vertices has positive weight in the current horizontal weight $W$. Then $e_y$ would close the new path, and we call it the \emph{chord of the candidate} $y$ (Figure~\ref{fig:candidate}). The idea is to change $p_y$ and the weight of $e_y$ in opposite directions, so that exactly one of the two survives.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\fill[gray!10,rounded corners=3pt] (-.8,-.45) rectangle (7.6,.45);
\fill[gray!10,rounded corners=3pt] (-.8,1.55) rectangle (7.6,2.45);
\node[left] at (-.9,0) {$V_0$}; \node[left] at (-.9,2) {$V_1$};
\draw[gray!70!black,line width=1pt] (3,0) .. controls (2.2,-.35) and (1.6,.35) .. (1.0,0) -- (1.0,2) .. controls (.6,2.3) and (.3,1.7) .. (0,2);
\draw[gray!70!black,line width=1pt] (3,2) .. controls (4.2,2.4) and (5.2,1.6) .. (6.4,2);
\draw[add] (3,0)--node[right]{$p_y$}(3,2);
\draw[blue!70!black,densely dashed,line width=1pt] (0,2) .. controls (1.6,3.25) and (4.8,3.25) .. node[above]{$e_y$} (6.4,2);
\node[ev] at (3,0) {}; \node[od] at (3,2) {}; \node[ev] at (0,2) {}; \node[od] at (6.4,2) {};
\node[below=3pt] at (3,0) {$(0,y)$}; \node[below right=1pt] at (3,2) {$(1,y)$};
\end{tikzpicture}
\caption{A candidate $y$ and its chord $e_y$. The gray curves are the two paths of $\cP$ touched by the crossing edge. If this edge is added, then $e_y$ joins the two ends of the new path.}
\label{fig:candidate}
\end{figure}

Let $E_*$ be the set of all these chords. Since different candidates touch different paths, and an active vertex carries ends of one path only, $E_*$ is a matching.

\emph{A chord never joins two marked vertices.} Suppose that the crossing edge touches a marked unit. This unit is a horizontal matching edge or an uncovered vertex; it cannot be a crossing matching edge, since the crossing edge at its vertices is not free. All ends of this unit are therefore in one region. If both units touched by a candidate were marked, then the two remaining ends would be in different regions, and there would be no chord.

Let $W_*$ be the weight $W$ without the edges of $E_*$. It satisfies the hypotheses of Lemma~\ref{lem:small}. Indeed, its degrees are smaller than those of $W$ by $o(1)$ only, and to bound the spectral gap we argue as before, with $A_x$ the set of marked vertices in $\Nb_{\Dt}(x)$, except the one that may be joined to $x$ by an edge of $E_*$. We lose at most one row of each list (L1) and at most two rows of each list (L2). All edges between marked vertices are still present, so nothing is lost in (L3) and (L4).

Now double as in Step~2, and let $s_y=1$ if the candidate $y$ survives, and $s_y=-1$ otherwise. At the same time as $p_y$ changes by $s_yh$, change the weight of its chord by $-s_yW_{e_y}$. The chord of a surviving candidate thus gets the weight zero, and the chord of a disappearing candidate gets twice its old weight. We apply Lemma~\ref{lem:small} to $W_*$, where $z$ is the resulting change of the degrees that $W_*$ has to supply. The weight $W_{e_y}=O(n^{-a})$ is smaller than $h$, and $E_*$ is a matching, so $|z_v|\le2h$. The chords are horizontal and do not contribute to the balances. Every $z_v$ depends on at most two variables and has mean zero. Adding the new weights of the chords to the weight obtained from the lemma, we get the new horizontal weight. \emph{The chord of every remaining candidate has weight zero.}

\step{Step 7: the final decision}
All positive values are now equal to $h=\frac1L$. Pair candidates of opposite signs as long as possible. For each pair, choose both with probability $h$, otherwise none. The remaining candidates have the same sign, and by~\eqref{eq:crossingbalance} their number is a multiple of $L$. Divide them into groups of $L$ elements and choose exactly one element of each group, uniformly. All these choices are independent, each candidate is chosen with probability $h=p_y$, and the sum in~\eqref{eq:crossingbalance} is again preserved.

This changes some degrees by a constant factor, so we need Theorem~\ref{thm:choice}. We apply it simultaneously to the horizontal weights $W$ in the two regions, and the graph has no crossing edges. The new demands are $\beta_{j,y}-1$ if $y$ is chosen, and $\beta_{j,y}$ otherwise. There is one random variable for each pair or group, and a vertex whose index is not a candidate gets a constant variable of its own. We check the hypotheses. (C2): the demands belonging to one variable add up to $O(\log n)$. The positive multipliers are at least $\frac12$, and all are at most $2$. (C3): two adjacent vertices in the same region have indices of opposite signs. If they depend on the same variable, they belong to the same pair, and their demands change in the same direction. Hence $1\le c_{uv}\le2$. (C4) and (C6) hold because the sum in~\eqref{eq:crossingbalance} is preserved in every state.

For (C5) we need enough marked vertices that are not touched by chosen crossing edges. We \emph{abandon} all marks of units that are touched by a chosen crossing edge. Consider a list of $l$ disjoint marked rows. A row has at most three vertices, hence it meets at most three marked units, and each unit is touched by at most one candidate. The expected number of rows with an abandoned vertex is therefore at most $3hl$, and this number depends on at most $3l$ variables. A single variable decides on at most two chosen edges, which touch at most four units and eight vertices, so it changes the number by at most $8$. For $h\le\frac1{12}$ the mean is at most $\frac l4$, and by~\eqref{eq:mcdiarmid} more than half of the rows are lost with probability at most
\[
  2\exp\Bigl(-\frac{2(l/4)^2}{3l\cdot64}\Bigr)=2e^{-l/1536} .
\]
For the lists (L1)--(L3) we have $l\ge\frac c2n^{7/10}$, and we obtain local tests. For the lists (L4) we have $l\ge c|\Lambda|n^{-1/5}$, and we obtain at most $2n$ global tests. We include all of them in the family of (C5). In a good state, let $A_x$ be the set of marked vertices in $\Nb_{\Dt}(x)$ that are not abandoned and not joined to $x$ by an edge of $E_*$. The provisional weight $Z$ is positive, with a polynomial floor, on every edge between $x$ and $A_x$ if $x$ has positive demand, and on every free horizontal edge between marked vertices that are not abandoned. Hence Lemma~\ref{lem:relay} applies as in the proof of Proposition~\ref{prop:ends}, and Lemma~\ref{lem:gap}(ii) gives (C5).

\subsection{Proof of Proposition~\ref{prop:crossing}}\label{subsec:crossingproof}
Let $\cP^+$ be $\cP$ together with the chosen crossing edges, and let $W^+$ be the horizontal weight obtained in Step~7. Different chosen edges touch different paths, and each of them joins two distinct paths. It follows that $\cP^+$ is a linear forest, and the degree of $W^+$ at $v$ is the number of ends of $\cP^+$ at $v$. Distribute $W^+$ evenly over the ends, as in the proof of Proposition~\ref{prop:oneregion}. The upper bound in (P1) follows from~\eqref{eq:choiceratio}. For the lower bound, recall that every positive weight in $W^{\cP}$ is at least a fixed negative power of $n$. In each of the seven steps, a weight that remains positive is divided by at most a constant. No link joins the two ends of a path: for paths of $\cP$ this follows from Proposition~\ref{prop:ends}(iii), and for the new paths from Step~6.

The protected paths are the marked units that were not abandoned. With the sets $A_x$ of Step~7, properties (P2) and (P3) and the numbers in (i) follow from the tests of this step.

Finally consider a marked pair, consisting of the crossing matching edges with indices $y$ and $y'$. These edges are not free, so $p_y=p_{y'}=0$ from the beginning, and no candidate touches these two units. They therefore remain paths and are not abandoned. The horizontal edges $(j,y)(j,y')$ are free, since their ends are matched in the crossing direction. They join marked vertices in different blocks, so they have positive weight in $W^{\cP}$. They are not in $E_*$, since no chord joins two marked vertices. Lemma~\ref{lem:small} never removes an edge from the support, and in Step~7 the multipliers at their ends are equal to one. Consequently these edges have positive weight in $W^+$. This proves (ii) and completes the proof of Proposition~\ref{prop:crossing}.\qed

\subsection{Creating all types of paths}\label{subsec:types}
Property (P4) requires many paths of four different types, and we obtain them from the marked pairs. Let $\cP^+$ be as in Proposition~\ref{prop:crossing}.

\begin{lemma}[Imposing links]\label{lem:contraction}
Suppose that $\cP^+$ satisfies \textup{(P1)}. Let $u,v$ be ends of two different paths that are joined by an available link. Adding this free edge to $\cP^+$ gives a linear forest with one path less. Its new path has as ends the other ends of the two paths.
\end{lemma}

This follows from the definitions, and we call the operation \emph{imposing a link}. If the two ends of the new path are joined by an available link, this link is no longer allowed, and we remove it.

After imposing links at some places, we have to repair the weight in (P1). Here and in Part~II we use Proposition~\ref{prop:removal} in the appendix for this purpose. It says the following about a bistochastic weight that is spread and has a polynomial spectral gap. If we remove equally many ends of both parities and possibly some links, and if only a bounded number of removed ends and links lie in any ball of a certain radius $H_0$, then the remaining links carry a bistochastic weight that differs from the old one by a factor $1+o(1)$ on every link. The radius $H_0$ depends only on the exponents of the weight.

\begin{proof}[Proof of Theorem~\ref{thm:paths}]
In case (a), the theorem is Proposition~\ref{prop:oneregion}. In case (b), start from $\cP^+$. Consider a marked pair, with indices $y$ and $y'$ (Figure~\ref{fig:types}). The two crossing edges are paths of $\cP^+$. Their ends have the types $\{V_0^s,V_1^{-s}\}$ and $\{V_0^{-s},V_1^{s}\}$, where $s$ is the parity of $(0,y)$. A marked pair thus supplies one path of each of the two types that connect the regions. If we impose the link between $(0,y)$ and $(0,y')$, then we get a path with ends $(1,y)$ and $(1,y')$, of type $\{V_1^+,V_1^-\}$. If we impose the link between $(1,y)$ and $(1,y')$ instead, we get a path of type $\{V_0^+,V_0^-\}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\foreach \x/\k in {0/0,4.2/1,8.4/2}{
 \begin{scope}[xshift=\x cm]
 \fill[gray!10,rounded corners=3pt] (-.6,-.3) rectangle (2.1,.3); \fill[gray!10,rounded corners=3pt] (-.6,1.0) rectangle (2.1,1.6);
 \draw[mat] (0,0)--(0,1.3); \draw[mat] (1.5,0)--(1.5,1.3);
 \ifnum\k=0 \draw[blue!70!black,dashed] (0,0)--(1.5,0) (0,1.3)--(1.5,1.3);\fi
 \ifnum\k=1 \draw[add] (0,0)--(1.5,0);\fi
 \ifnum\k=2 \draw[add] (0,1.3)--(1.5,1.3);\fi
 \node[ev] at (0,0) {}; \node[od] at (0,1.3) {}; \node[od] at (1.5,0) {}; \node[ev] at (1.5,1.3) {};
 \end{scope}}
\node at (.75,-.75) {two paths between}; \node at (.75,-1.15) {$V_0$ and $V_1$};
\node at (4.95,-.75) {one path with both}; \node at (4.95,-1.15) {ends in $V_1$};
\node at (9.15,-.75) {one path with both}; \node at (9.15,-1.15) {ends in $V_0$};
\node[left] at (-.7,0) {$V_0$}; \node[left] at (-.7,1.3) {$V_1$};
\end{tikzpicture}
\caption{The four types of paths obtained from marked pairs. Available links are dashed.}
\label{fig:types}
\end{figure}

By Corollary~\ref{cor:preparedgap}, the weight in (P1) has spectral gap at least a fixed negative power of $n$ in each of the two regions. No link joins the two regions, and we will apply Proposition~\ref{prop:removal} to each region separately. Let $H_0$ be the radius of this proposition for the exponents of the weight, and put $C_1=2H_0+21$. Choose an even number of marked pairs, between $\frac12Nn^{-C_1}$ and $Nn^{-C_1}$ of them, whose mutual distances are larger than $2H_0+20$. This is possible by a greedy choice. Indeed the pairs are disjoint and have four vertices each, so a chosen pair excludes at most $4(n+1)^{2H_0+20}$ others, and there are at least $cNn^{-1/5}$ marked pairs. In one half of the chosen pairs impose the link in $V_0$ and remove the link in $V_1$. In the other half, do the opposite.

Imposing a link removes one even and one odd end of the same region, so in every region equally many ends of both parities are removed. Every ball of radius $H_0$ in $Q_n$ contains a bounded number of ends that are removed or incident with a removed link. An available link joins ends at adjacent vertices, and therefore~\eqref{eq:removal} holds. In each region the weight in (P1) is bistochastic. Proposition~\ref{prop:removal}, applied to each region, restores (P1) with slightly changed exponents.

The new paths are not protected, and we remove their vertices from the sets $A_x$. Since the chosen pairs are far apart, and the rows of the lists (L1)--(L3) are disjoint, each of these lists loses a bounded number of rows only. The lists (L4) lose $O(Nn^{-C_1})$ rows, out of at least $c|\Lambda|n^{-1/5}$. Hence (P2) and (P3) remain true for $n$ large. Finally, the chosen pairs supply at least $\frac14Nn^{-C_1}$ paths of each of the types $\{V_0^+,V_0^-\}$ and $\{V_1^+,V_1^-\}$. The marked pairs that were not chosen supply at least $\frac c2Nn^{-1/5}$ paths of each of the other two types. This is (P4) with $C=C_1+1$.
\end{proof}

\part*{Part II. From disjoint paths to one cycle}
\section{Levels}\label{sec:levels}

Part~II proves Theorem~\ref{thm:joining}. We start from an $(a,B,C)$-prepared linear forest $\cP$ and use nothing else from Part~I. We have to join the ends of its paths by available links, one link at each end, so that a single cycle results.

A perfect matching of the ends by available links exists, since the weight in (P1) can be rounded. It produces several cycles. In Section~\ref{sec:merging} we will impose certain links in advance and merge all cycles that contain an imposed link. The main task, solved in Section~\ref{sec:landmarks}, is to choose the other links such that no cycle avoids the imposed ones. This is done by many local changes of the matching, and two changes that take place close to each other on the same cycle might interfere. To separate them, we arrange the paths in \emph{levels}, numbered cyclically, and use only links from one level to the next. Then changes in different levels concern different links.

Part~II has four sections. In this section we construct the levels, and show that a walk along links reaches one of any two suitable targets. Section~\ref{sec:circuits} introduces the local changes, for a single level. Section~\ref{sec:landmarks} uses them to force every cycle through an imposed link. Section~\ref{sec:merging} chooses the imposed links and merges the cycles.

The number $k$ of levels is a constant that has to be large in terms of the exponents describing the spread and the connectivity of the links. Throughout this section we therefore make sure that these exponents do not depend on $k$.

\subsection{Orientations, levels, sectors}\label{subsec:sectors}
We orient every path $x$ of $\cP$. One of its ends becomes its \emph{entry}, the other one its \emph{exit}. We also assign to $x$ a level in $\Z/k\Z$. The \emph{role} of an end consists of the level of its path and of the information whether it is the entry or the exit. Recall that the type of an end is its region together with its parity. There are two or four types. For a type $\ty$ let $\bar \ty$ be the type of the same region and the opposite parity. Every available link joins ends of types $\ty$ and $\bar \ty$ for some $\ty$.

The \emph{sector} $(i,\ty)$ consists of the exits of type $\ty$ in level $i$, of the entries of type $\bar \ty$ in level $i+1$, and of the available links between them. In short: the type of an end is given (region and parity), while its role is chosen (level, and entry or exit). We will use links in sectors only. A cycle then runs through the levels $i,i+1,i+2,\dots$ in cyclic order (Figure~\ref{fig:levels}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\foreach \x/\n in {0/{level $i$},3.2/{level $i+1$},6.4/{level $i+2$}}{
  \fill[gray!10,rounded corners=4pt] (\x-.25,-.45) rectangle (\x+1.65,2.65);
  \node at (\x+.7,-.75) {\n};
  \foreach \y in {0,.75,1.5,2.25}{\draw[gray!70!black,line width=.9pt,-{Latex[length=1.6mm]}] (\x,\y) .. controls (\x+.45,\y+.25) and (\x+.95,\y-.25) .. (\x+1.35,\y);}
}
\foreach \x in {0,3.2}{
  \foreach \a/\b in {0/.75,.75/0,1.5/2.25,2.25/1.5}{\draw[blue!70!black,line width=.6pt] (\x+1.4,\a)--(\x+3.2,\b);}
  \foreach \a/\b in {0/0,.75/.75,1.5/1.5,2.25/2.25}{\draw[blue!70!black,line width=.3pt,opacity=.45] (\x+1.4,\a)--(\x+3.2,\b);}}
\node[align=center] at (2.45,2.95) {two sectors};
\draw[decorate,decoration={brace,amplitude=4pt}] (1.5,2.55)--(3.1,2.55);
\end{tikzpicture}
\caption{Oriented paths (gray arrows) arranged in levels. Links in sectors (blue) lead from the exits of one level to the entries of the next. Every sector uses one type of exits only. The picture shows two types, so there are two sectors between consecutive levels.}
\label{fig:levels}
\end{figure}

A \emph{square of links} consists of four available links between ends of four different paths, whose vertices form a $4$-cycle of $Q_n$.

\begin{theorem}[Levels]\label{thm:levels}
For all $a_0,B_0',C_0'>0$ there are constants $a>0$ and $B,C\ge1$ such that the following holds for every integer $k\ge3$ and all $n\ge n(a_0,B_0',C_0',k)$. Let $\cP$ be an $(a_0,B_0',C_0')$-prepared linear forest in $Q_n$. After imposing a number of links that is bounded in terms of $k$, the paths of the new linear forest can be oriented and distributed over $k$ levels, and available links can be chosen, such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item every level contains $l$ entries and $l$ exits of each parity, where $Nn^{-C}\le l\le N$. For all types $\ty,\ty'$ of opposite parities, every level contains at least $ln^{-C}$ paths with entry of type $\ty$ and exit of type $\ty'$;
\item in every sector there is a bistochastic weight on its available links, with values at most $n^{-a}$ and spectral gap at least $n^{-B}$;
\item for every end $e$ and for every choice of three roles there is a square of links that contains $e$, such that the two neighbors of $e$ in the square and the opposite end have these roles, in this order. The links of the square need not belong to sectors.
\end{enumerate}
The exponents $a,B,C$ do not depend on $k$.
\end{theorem}

The construction is random. If we simply gave every path a random orientation and a random level, then the numbers of entries and exits in a sector would agree only approximately. We therefore permute roles inside small groups of paths of the same kind, so that all numbers are exact in every state.

\begin{proof}[Proof of Theorem~\ref{thm:levels}]
Throughout the proof $n$ is large in terms of $k$ and of the given exponents.

\step{Making the numbers divisible}
In every region, the numbers of even and of odd ends are equal by (P1). We impose fewer than $2k$ links in every region such that this number becomes a multiple of $2k$. As every end has at least $n^{a_0}$ available links, we can choose these links between paths that have not been used before. We remove the link between the two ends of a new path, if there is one. If a trivial path at $v$ is used, one of its two ends disappears, and the other end at $v$ remains, with all its links.

\step{Groups of paths of the same type}
The type of a path is the unordered pair of the types of its ends; there are at most ten possibilities. Divide the paths of each type arbitrarily into \emph{groups} of $6k$ paths. Fewer than $6k$ paths of each type are left over. In a group of paths of type $\{\ty,\ty'\}$, call one end of each path, of type $\ty$, its first end, and the other one its second end.

A group has $6k$ \emph{places}. A place consists of an orientation (the first end is the entry, or the first end is the exit), a level, and a number in $\{1,2,3\}$. There are thus three places for each role, which allows us to prescribe the same role three times within one group. The \emph{state} of the group is a uniformly random bijection from its paths to its places. It determines the roles of all ends. In every state, each level receives three paths of the group in each orientation. We note three probabilities:
\begin{itemize}[leftmargin=2em]
\item an end has a given role with probability $\frac3{6k}=\frac1{2k}$;
\item two ends of different paths of the group have two given roles in different levels with probability $\frac9{6k(6k-1)}$;
\item at most three ends of different paths, in one or several groups, have given roles with probability at least $\frac1{36k^3}$. Indeed, three places are suitable for each role, so for paths of one group there are at least $6$ suitable choices of different places, and $6/(6k)^3=1/(36k^3)$. In all other cases the probability is larger.
\end{itemize}

\step{The remaining paths}
Fewer than $60k$ paths are left over. The number of their ends of each type is still a multiple of $2k$, because a group contains $6k$ or $12k$ ends of each of its types. Divide these ends into lots of $2k$ ends of the same type. Consider the multigraph whose vertices are the lots and whose edges are the remaining paths, where a path is an edge between the lots of its two ends. All its degrees are $2k$, so it decomposes into closed trails, and we orient it along these trails. Every lot now has $k$ entries and $k$ exits. Regard the paths as edges between a copy of the lots for exits and a copy for entries. This bipartite multigraph is $k$-regular, so it decomposes into $k$ perfect matchings, by repeated application of Lemma~\ref{lem:rounding}. Put the paths of the $i$th matching into level $i$. Then every lot has one entry and one exit in every level.

These paths form one additional group. Its state is chosen uniformly among $2k$ possibilities: shift all levels by the same number, and reverse all orientations or none. In this way every end takes each of the $2k$ roles exactly once.

We remove all links between two of the remaining paths. We also remove all paths used so far, those of the additional group and those created by imposed links, from the protected paths, and their vertices from the sets $A_x$. Every list of Definition~\ref{def:lists} thus loses a number of rows that is bounded in terms of $k$.

\step{The weight}
In total we have removed or changed a number of ends and links that is bounded in terms of $k$. Hence~\eqref{eq:removal} holds, and Proposition~\ref{prop:removal} gives, in every region, a bistochastic weight $W$ on the remaining links. Its upper bound, its floor and its gap differ from those in (P1) and Corollary~\ref{cor:preparedgap} by factors $1+o(1)$.

In every state, the number of ends of a given type and a given role is the number of all ends of this type, divided by $2k$. By (P1), a type $\ty$ and the type $\bar \ty$ have the same number of ends, so in every sector there are as many exits as entries. This also shows that every level has equally many entries and exits of each parity, and that their number $l$ is the same for all levels. By (P4) there are at least $Nn^{-C_0'}-O_k(1)$ paths of type $\{\ty,\ty'\}$ if $\ty,\ty'$ have opposite parities, and the groups distribute them evenly over all levels and both orientations. This gives (i), with an exponent $C$ that we fix below.

\step{Rows with prescribed roles}
Consider one of the lists in (P2) and (P3), where $A_x$ is regarded as a list of rows with one vertex. Let $\nu$ be the number of its rows that are left. Prescribe a role for the preferred end at each position in a row. In the list (L4), prescribe one role for the even and one for the odd vertex of a row. The vertices of a row belong to different paths. Indeed, two of them have the same parity or are joined by a free edge, while two ends of the same protected path at different vertices of a region form a matching edge. A row therefore has the prescribed roles with probability at least $\frac1{36k^3}$. The number $X$ of such rows depends on at most $3\nu$ groups. A group has $6k$ paths with at most $12k$ vertices, so it influences at most $12k$ of the disjoint rows. By~\eqref{eq:mcdiarmid},
\begin{equation}\label{eq:roles}
  \Prob\Bigl(X<\frac\nu{72k^3}\Bigr)\le2\exp(-c_k\nu),
\end{equation}
where $c_k>0$ depends only on $k$. For the local lists $\nu\ge\frac12n^{3/5}$, and these are local tests, since the groups have bounded size. For the lists (L4) we have $\nu\ge\frac12|\Lambda|n^{-3}$, and these are global tests of scale $|\Lambda|$, polynomially many in total.

\step{Choosing the roles}
For every sector $(i,\ty)$, consider the weight $\frac1{2k}W$ on the region of $\ty$. The demand of an end is one if it is an exit of type $\ty$ in level $i$ or an entry of type $\bar \ty$ in level $i+1$, and zero otherwise. Its mean is $\frac1{2k}$. We apply Theorem~\ref{thm:choice} simultaneously to all sectors. The variables are the states of the groups, and the tests are those in~\eqref{eq:roles}, for all lists and all prescriptions. Let us check the hypotheses. The ratio of $\frac1{2k}W$ is $2k$ times the maximum of $W$. A variable determines the demands of at most $120k$ ends. The demands of a sector are balanced in every state, and there are no crossing links. For (C3), which asks that $\E(\ell_u\ell_v)\ge1$ on every link, consider a link between an end of type $\ty$ and one of type $\bar \ty$. The two roles for which both demands are positive belong to different levels. If the two ends belong to different paths of the same group, then
\[
  c_{uv}=(2k)^2\cdot\frac9{6k(6k-1)}=\frac{6k}{6k-1}\in[1,2].
\]
Otherwise the two ends depend on different variables, because links inside the additional group were removed, and $c_{uv}=1$.

\step{The gap in a sector}
It remains to verify (C5), the spectral gap of the provisional weight, for the sector $(i,\ty)$. An end is active if its demand is positive. For a vertex $x$ in the region of $\ty$, the parity of $x$ determines the role for which the ends at $x$ are active. In every list prescribe this role for the preferred end at each vertex of its rows. Let $A'_x\subseteq A_x$ be the set of those vertices whose preferred ends are active. In a state that passes the tests~\eqref{eq:roles}, Lemma~\ref{lem:relay} applies to the active ends as sites. The tests for $A_x$ show $A'_x\ne\emptyset$. The list (L3) joins any two members of $A'_x$ by active preferred ends. The list (L2), for all good pairs, gives a link between $A'_x$ and $A'_{x^i}$. The list (L4) gives at least $|\Lambda|n^{-4}$ links in every direction. By (P2) every active end at $x$ is linked to all preferred ends at $A'_x$, even if there are two ends at $x$ with different roles.

The provisional weight in Theorem~\ref{thm:choice} is $2kW/c_{uv}\ge2W$ on links between active ends. It is therefore at least $n^{-B_0'}$, and its degrees in a good state are at most two. Lemma~\ref{lem:gap}(ii) bounds the gap below by $\frac12n^{-2\max(B_0',4)-7}$. \emph{This exponent does not depend on $k$}; only the threshold for $n$ does. Theorem~\ref{thm:choice} yields a state and, in every sector, a bistochastic weight that differs from the provisional one by a factor $1+o(1)$. Its values are at most $(1+o(1))2kn^{-a_0}\le n^{-a_0/2}$. This proves (ii) with $a=\frac{a_0}2$ and $B=2\max(B_0',4)+8$, and (i) with $C=C_0'+1$. The constants that depend on $k$ are absorbed for $n$ large.

\step{Squares}
Let $e$ be an end at $x$, and let three roles be given. By the tests for $A_x$ there is a vertex $y\in A_x$ whose preferred end has the first role. The edge $xy$ belongs to $\Dt$, so $\{x,y\}$ is a good pair. By the tests for (L2) there is a row $\{x^j,y^j\}$ of its list whose preferred ends have the second and the third role. The vertices $x,y,y^j,x^j$ form a $4$-cycle. The neighbors of $x$ are $y$ and $x^j$, and all four sides carry available links by (P2) and (P3). Linked ends belong to different paths. Two opposite vertices of the square are at distance two, and at least one of them is protected. If their ends belonged to the same path, then they would form a matching edge by (P2), which is impossible. Hence the four paths are different, which proves (iii).
\end{proof}

\subsection{The walk on the paths}\label{subsec:pathwalk}
From now on, $\cP'\supseteq\cP$ is the linear forest that includes the links imposed in Theorem~\ref{thm:levels}, and a \emph{path} is a path of $\cP'$. Let $P$ be the matrix indexed by the paths of $\cP'$ whose entry $P(x,y)$ is the weight of the link from the exit of $x$ to the entry of $y$, if these two ends belong to a common sector, and zero otherwise. It is bistochastic, and every step increases the level by one. The reversed walk is given by $P^{\mathsf T}$. To speak of distances, we join two paths if some end of one and some end of the other are at distance at most one in $Q_n$. In this \emph{graph of paths} all degrees are $O(n)$, although the two ends of a path may be very far apart. Steps of $P$ and $P^{\mathsf T}$ follow its edges.

The next lemma describes long walks. We do not need complete mixing, and it may fail, since the parity of the exits may be the same along the entire walk. For example, let $M$ be perfect. Then the two ends of every path have opposite parities, and so have the two ends of a link. A walk that starts at a path with even exit only visits paths with even exit. Of two targets with exits of opposite parities it can reach only one. The lemma says that this is the only obstacle: if we may choose between two targets with exits of opposite parities, then at least one of them is reached with the right probability.

\begin{lemma}[A choice between two targets]\label{lem:mix}
Let $k\ge3$ and let $n$ be large in terms of $k$. In the situation of Theorem~\ref{thm:levels}, put $B_{\mathrm m}=B+C+2$. There is an integer $T_0\le n^{B_{\mathrm m}+24}$ such that all paths except at most $2ln^{-16}$ can be declared \emph{typical}, with the following properties. We have
\begin{equation}\label{eq:mixmax}
   \max_{x,y}P^s(x,y)\le\frac2l\qquad\text{for all }s\ge T_0 .
\end{equation}
Given two levels, let $b\in[2T_0,2T_0+k)$ be the length of a walk from the first to the second. Call a pair $(x,y)$ of paths in these levels \emph{admissible} if $P^b(x,y)\ge\frac1{4l}$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item for every $x$ and for two typical paths $y,y'$ whose exits have opposite parities, $(x,y)$ or $(x,y')$ is admissible;
\item for every $y$ and for two typical paths $x,x'$ whose entries have opposite parities, $(x,y)$ or $(x',y)$ is admissible.
\end{enumerate}
\end{lemma}

\begin{proof}
A level contains $2l$ paths. On the space of functions on a level, let $\mathcal U$ and $\mathcal V$ be the subspaces of functions that depend only on the type of the entry, respectively of the exit, and let $\mathcal U_2$ and $\mathcal V_2$ be the subspaces of functions that depend only on the parity of the entry, respectively of the exit. We measure distances in $\ell^2$.

\step{From types to parities}
We claim that for every function $v$ on a level
\begin{equation}\label{eq:twoclasses}
  \dist(v,\mathcal U_2)^2+\dist(v,\mathcal V_2)^2\le n^{C+1}\bigl(\dist(v,\mathcal U)^2+\dist(v,\mathcal V)^2\bigr).
\end{equation}
Let $\Delta$ be the sum in brackets, and let $u_\ty$ and $w_{\ty'}$ be the means of $v$ over the paths with entry of type $\ty$ and with exit of type $\ty'$. If $\ty$ and $\ty'$ have opposite parities, there are at least $ln^{-C}$ paths with entry $\ty$ and exit $\ty'$. Adding $(u_\ty-w_{\ty'})^2\le2(u_\ty-v_x)^2+2(v_x-w_{\ty'})^2$ over these paths $x$, we get $(u_\ty-w_{\ty'})^2\le2n^C\Delta/l$. Two entry types of the same parity can be compared with a common exit type, and vice versa. The means $u_\ty$ for types of the same parity therefore differ by $O(n^C\Delta/l)^{1/2}$, and the same holds for the $w_{\ty'}$. As there are $2l$ paths, this proves~\eqref{eq:twoclasses}.

\step{Loss of norm}
Let $v$ be a function on a level and $w=P^{\mathsf T}v$ its image on the next level. Since $P$ is bistochastic,
\[
  \norm v_2^2-\norm w_2^2=\sum_{x,y}P(x,y)(v_x-w_y)^2 .
\]
This is a sum of energies, one for each sector. By the spectral gaps it is at least $n^{-B}(\dist(v,\mathcal V)^2+\dist(w,\mathcal U)^2)$, because the rows of a sector are exits of one type and its columns are entries of one type. Now let $v_-,v,v_+$ be consecutive functions of the walk. Adding the inequalities for the step into $v$ and for the step out of $v$, and using~\eqref{eq:twoclasses}, we get
\begin{equation}\label{eq:twosteps}
  \norm{v_-}_2^2-\norm{v_+}_2^2\ge n^{-B_{\mathrm m}}\bigl(\dist(v,\mathcal U_2)^2+\dist(v,\mathcal V_2)^2\bigr).
\end{equation}
The same holds for the reversed walk, where $\mathcal U$ and $\mathcal V$ change their roles.

\step{Long walks are bounded}
Let $v$ be a probability vector on a level. As the two parity classes have $l$ elements each, the projection of $v$ to $\mathcal U_2$ has squared norm at most $\frac1l$. Consequently $\dist(v,\mathcal U_2)^2\ge\norm v_2^2-\frac1l$. By~\eqref{eq:twosteps}, in two steps the positive part of $\norm v_2^2-\frac1l$ decreases by a factor of at least $1+n^{-B_{\mathrm m}}$. Let $s\ge s_0=\lceil n^{B_{\mathrm m}+4}\rceil$, and divide a walk of length $s$ from $x$ to $y$ into two halves. Since $l\le2^n$, the laws of both halves, the second one read from $y$ with $P^{\mathsf T}$, have squared norm at most $\frac2l$. The Cauchy--Schwarz inequality gives $P^s(x,y)\le\frac2l$, which is~\eqref{eq:mixmax} for $s\ge s_0$.

\step{A time without much change}
Let $f_j=\sum_{x,y}P^j(x,y)^2$. This sequence is decreasing, and $f_{s_0}\le2kl\cdot\frac2l=4k$. The differences $f_{j-1}-f_{j+1}$, summed over $s_0<j\le n^{B_{\mathrm m}+24}$, are at most $2f_{s_0}\le8k$. For $n^4\ge16k$ there is therefore a $T_0$ in this range with
\[
   f_{T_0-1}-f_{T_0+1}\le n^{-B_{\mathrm m}-20}.
\]
Apply~\eqref{eq:twosteps} to the walks from every single path, at time $T_0$, and add up. Let $c_y$ be the column of $P^{T_0}$ with index $y$, and let $\bar c_y$ be the mean of the columns of all paths in the level of $y$ whose exits have the same parity as that of $y$. The squared distances of the rows of $P^{T_0}$ to $\mathcal V_2$ add up to $\sum_y\norm{c_y-\bar c_y}_2^2$, and this sum is at most $n^{-20}$. We call $y$ typical for (i) if $\norm{c_y-\bar c_y}_2\le n^{-2}/\sqrt l$. There are at most $ln^{-16}$ exceptions.

\step{Two targets}
Let $x,y,y'$ be as in (i), with $y,y'$ typical for (i). The two parity classes of exits have $l$ elements each, so $\bar c_y+\bar c_{y'}$ equals $\frac1l$ on the level $T_0$ steps before that of $y$. The row $P^{b-T_0}(x,\cdot\,)$ is a probability vector on this level, and its norm is at most $\sqrt{2/l}$, since $b-T_0\ge T_0$. Taking scalar products we obtain
\[
  P^b(x,y)+P^b(x,y')=\frac{1+O(n^{-2})}l .
\]
Hence one of the two terms is at least $\frac1{4l}$.

For (ii), exchange the entry and the exit of every path and reverse the order of the levels. This replaces $P$ by $P^{\mathsf T}$ and does not change the numbers $f_j$, so the same $T_0$ can be used. We call a path typical if it is typical for (i) in both systems.
\end{proof}

\begin{lemma}[Walks with prescribed ends]\label{lem:bridge}
Let $(x,y)$ be admissible, with $b$ as above, and let $b'=\lfloor b/2\rfloor$. Consider the random sequence $(x_0,\dots,x_b)$ of paths with $x_0=x$ and $x_b=y$ whose law is
\begin{equation}\label{eq:bridge}
  \Prob(x_0,\dots,x_b)=\frac1{P^b(x,y)}\prod_{s<b}P(x_s,x_{s+1}).
\end{equation}
Then the law of its first half $(x_0,\dots,x_{b'})$ is at most $8$ times that of the walk $P$ from $x$, and the law of its second half, read backwards from $x_b$ to $x_{b'}$, is at most $8$ times that of the walk $P^{\mathsf T}$ from $y$. Both halves have at least $T_0$ steps.
\end{lemma}

\begin{proof}
The numbers in~\eqref{eq:bridge} add up to one. Summing over the second half, the law of the first half is $\prod_{s<b'}P(x_s,x_{s+1})$ multiplied by $P^{b-b'}(x_{b'},y)/P^b(x,y)$. This quotient is at most $\frac2l\cdot4l=8$ by~\eqref{eq:mixmax}, because $b-b'\ge b'\ge T_0$. For the second half the argument is the same, with $P^{b'}(x,x_{b'})$ in the numerator.
\end{proof}

We do not claim that the two halves are independent.

\section{Reversible local changes of a matching}\label{sec:circuits}

This section can be read on its own. We consider one bistochastic weight $W$ and a perfect matching $h$ of its support, and we look for local changes of $h$. The simplest change exchanges the partners of a few vertices along a closed walk. We need a rule for choosing such changes at random with two properties. A prescribed new edge should appear with about the right probability. And the rule should be \emph{reversible} with respect to a suitable measure on matchings: this will allow us to run the process backwards in time and to count the changes that lead to a given matching.

\subsection{A local lemma for replacements}\label{subsec:replacement}
Suppose that we want to reach a configuration without defects. As long as there is a defect, we choose one and replace the configuration near it by a random one. When does this process stop? In the setting of independent variables, this is the question answered by Moser and Tardos~\cite{MT10}; for more general replacements see~\cite{AI16,HV15}. We need the following version.

\begin{lemma}[Replacements]\label{lem:replacements}
Let $V_*$ be a finite set of \emph{sites}. Let $\Omega$ be a nonempty finite set of functions on $V_*$ with values in finite sets, called \emph{configurations}, let $\mu:\Omega\to(0,\infty)$, and let $s\ge1$. A finite set of \emph{actions} is given. An action $\mathsf a$ consists of a site $i(\mathsf a)$, a set $S_{\mathsf a}\subseteq V_*$ with $i(\mathsf a)\in S_{\mathsf a}$ and $|S_{\mathsf a}|\le s$, two functions on $S_{\mathsf a}$ called \emph{before} and \emph{after}, and a number $p_{\mathsf a}\ge0$. It can be applied to $\omega\in\Omega$ if $\omega$ coincides with \emph{before} on $S_{\mathsf a}$; it then replaces these values by \emph{after}, and we suppose that the result $\mathsf a\omega$ belongs to $\Omega$.

Some configurations are called satisfactory. For every other configuration $\omega$, a site $i(\omega)$ is given together with a probability law $\kappa_\omega$ on the actions $\mathsf a$ that can be applied to $\omega$ and have $i(\mathsf a)=i(\omega)$, such that $\kappa_\omega(\mathsf a)\le p_{\mathsf a}$. Let
\begin{equation}\label{eq:Gamma}
  \Gamma=\max_{v\in V_*,\,y\in\Omega}\ \sum_{\substack{\mathsf a:\ v\in S_{\mathsf a}\\y\in\mathrm{im}(\mathsf a)}}p_{\mathsf a}\,\frac{\mu(\mathsf a^{-1}y)}{\mu(y)} ,
\end{equation}
and $\Gamma=0$ if $V_*=\emptyset$. If $4s\Gamma<1$, then there is a satisfactory configuration.
\end{lemma}

The sum in~\eqref{eq:Gamma} runs over the actions that \emph{lead to} $y$. In order to apply the lemma we therefore have to answer the following question: given the result $y$ of an action, and a site $v$ involved in it, in how many ways, counted with weights, can the action have happened?

\begin{proof}
If $V_*=\emptyset$, then every configuration is satisfactory, because $i(\omega)$ cannot exist. Let $V_*\ne\emptyset$.

Choose the initial configuration with probability proportional to $\mu$. As long as the configuration $\omega$ is not satisfactory, apply an action chosen according to $\kappa_\omega$. Stop when a satisfactory configuration is reached, or after a given number of steps. We bound the expected number of steps independently of this limit.

\step{Trees}
To every step of the process we assign a tree that records the part of the past that was relevant for it. The root is the action applied in this step. Go through the earlier steps in reverse order. If the set $S_{\mathsf a}$ of an earlier action meets the set of an action that is already in the tree, add it to the tree, as a child of an action of largest depth among those that it meets. Ties and the order of children are resolved by fixed conventions.

If the sets of two actions in the tree meet, then the earlier one has the larger depth. In particular all actions in the tree with the same site $i$ have different depths. If the tree contains an action with site $i$, then it contains all earlier ones with site $i$. For each $i$, the tree thus lists the first few actions of the process with site $i$, in their order.

\step{Probability of a tree}
Fix the initial configuration and a labeled tree. If the tree occurs at some step, then for every site $i$ the first actions with site $i$ are the prescribed ones. Whenever an action has to be chosen at a site whose list is not yet complete, the prescribed action $\mathsf a$ is chosen with probability at most $p_{\mathsf a}$, whatever happened before. By induction on the number of prescribed actions, the tree occurs with probability at most $\prod p_{\mathsf a}$, where the product runs over its nodes.

Moreover, the actions of the tree \emph{alone} can be applied to the initial configuration, in the order of decreasing depth. Indeed, an action that was omitted does not meet any later action of the tree. For every action of the tree, the values on its set before it was applied are therefore determined by the earlier actions of the tree.

\step{Summation}
The expected number of steps is at most the sum, over all labeled trees, of the probability that the tree occurs, because different steps have different trees: if the roots of two such trees have the same site, then the later one contains more actions with this site. By the previous paragraph, a tree with actions $\mathsf a_1,\dots,\mathsf a_h$, in the order of their application, contributes at most
\[
  \frac1{\mu(\Omega)}\sum_{\omega}\mu(\omega)\,p_{\mathsf a_1}\cdots p_{\mathsf a_h},
\]
where $\omega$ runs over the configurations to which the sequence can be applied. The map from $\omega$ to the result $y$ is injective. Going back from $y$, and writing $z$ for the current configuration before each inversion, we see that the summand is $\mu(y)$ times the product of the numbers $p_{\mathsf a}\,\mu(\mathsf a^{-1}z)/\mu(z)$.

Now fix $y$ and the shape of the tree. We invert the actions in the order of increasing depth, starting with the root, and sum over their labels in this order. When we come to a node, its parent and the present configuration $z$ are known. By~\eqref{eq:Gamma} the root contributes at most $|V_*|\Gamma$. The set of every other action meets the set of its parent, so it contributes at most $s\Gamma$. There are at most $4^{h-1}$ plane trees with $h$ nodes. The expected number of steps is therefore at most
\[
   |V_*|\,\Gamma\sum_{h\ge1}(4s\Gamma)^{h-1}=\frac{|V_*|\Gamma}{1-4s\Gamma} .
\]
If the limit on the number of steps is larger than this, then the process reaches a satisfactory configuration with positive probability.
\end{proof}

\subsection{Circuits}\label{subsec:circuitstatement}
Let $W$ be a bistochastic weight between a set of rows and a set of columns, both of size $m_*$ with $2\le m_*\le2^{2n}$. Suppose that $W\le n^{-a}$ and that the second largest singular value of $W$ is at most $1-n^{-B}$, where $a>0$ and $B\ge1$. Rows and columns are placed at vertices of $Q_n$, with at most $c_0$ rows and at most $c_0$ columns at each vertex, and nonzero entries follow edges of $Q_n$.

Let $h$ be a perfect matching of the support of $W$, regarded as a bijection from rows to columns. Let
\[
  D_{uv}=W_{u,h(v)},\qquad L=\lceil n^{B+4}\rceil .
\]
Thus $D_{uv}$ is the weight with which row $u$ could take over the present partner of row $v$. A \emph{circuit} $\mathcal C$ is a cyclic sequence of distinct rows. Applying $\mathcal C$ to $h$ gives the matching $h^{\mathcal C}$ in which every row of $\mathcal C$ receives the column of the next one. The reversed circuit $\overleftarrow{\mathcal C}$ leads back to $h$. We also allow circuits with a single row; they do not change $h$ (Figure~\ref{fig:circuit}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\foreach \x/\k in {0/0,6/1}{
 \begin{scope}[xshift=\x cm]
 \foreach \i/\y in {1/1.8,2/.9,3/0}{\coordinate (u\i) at (0,\y); \coordinate (c\i) at (2.6,\y);}
 \ifnum\k=0
  \foreach \i in {1,2,3}{\draw[line width=1.1pt] (u\i)--(c\i);}
 \else
  \foreach \i in {1,2,3}{\draw[gray,dashed] (u\i)--(c\i);}
  \draw[add] (u1)--(c2); \draw[add] (u2)--(c3); \draw[add] (u3)--(c1);
 \fi
 \foreach \i in {1,2,3}{\node[any] at (u\i) {}; \node[any] at (c\i) {}; \node[left=2pt] at (u\i) {$u_\i$}; \node[right=2pt] at (c\i) {$h(u_\i)$};}
 \end{scope}}
\node at (1.3,-.6) {the matching $h$}; \node at (7.3,-.6) {the matching $h^{\mathcal C}$};
\end{tikzpicture}
\caption{The circuit $\mathcal C=(u_1\to u_2\to u_3\to u_1)$. Every row receives the column of the next one.}
\label{fig:circuit}
\end{figure}

\begin{theorem}[Reversible circuits]\label{thm:circuits}
Let $a>0$, $B\ge1$, $c_0\ge1$ and $e\ge1$. There are an exponent $C_1$ depending only on $a,B$, absolute constants $C_2,c>0$, a threshold and a sequence $\eps_n\to0$, both depending only on $a,B,c_0,e$, such that the following holds for all $n$ above the threshold and all $W$ as above.

There are a positive measure $\mu$ on the perfect matchings of the support of $W$ and, for each such matching $h$, weights $K_h(\mathcal C)\ge0$ for circuits $\mathcal C$ with one row or with $L$ to $2L$ rows, vanishing if $D_{uv}=0$ for some step $u\to v$ of $\mathcal C$, such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Reversibility and locality.} We have
\begin{equation}\label{eq:reversible}
  \mu(h)K_h(\mathcal C)=\mu(h^{\mathcal C})K_{h^{\mathcal C}}(\overleftarrow{\mathcal C}).
\end{equation}
The weight $K_h(\mathcal C)$ depends only on the values of $h$ on a set $S(\mathcal C)$ of at most $n^{C_1}$ rows. This set contains the rows of $\mathcal C$, and is determined by them and by the support of $W$. For every row $x$ there is a list of at most $n^{C_1}$ rows, not depending on $h$, that contains a row of every $\mathcal C$ with $x\in S(\mathcal C)$.
\item \emph{Upper bounds.} For every row $u$ and every pair of rows $(u,v)$,
\begin{equation}\label{eq:circuitupper}
  \sum_{\mathcal C\ni u}K_h(\mathcal C)\le C_2,\qquad\sum_{\mathcal C\ni(u\to v)}K_h(\mathcal C)\le C_2D_{uv}.
\end{equation}
\item \emph{Lower bounds with obstacles.} For every set $S$ of at most $n^e$ rows there is a set $E=E_h(S)$ of rows with $|E|\le\eps_n|S|$ such that the following holds. For $u,r\notin E$, the circuits that contain the step $u\to r$ and avoid $S\setminus\{u,r\}$ have total weight at least $cD_{ur}$. For every $u\notin E$ we have $\sum_{v\in S\cup E}D_{uv}\le\frac12$.
\end{enumerate}
\end{theorem}

The numbers $K_h(\mathcal C)$ are weights, not probabilities. By (ii) and (iii), the circuits through a given row have total weight of constant order, apart from few exceptional rows. We normalize the weights when we choose a circuit. The sequence $\eps_n$ is the same for all weights $W$, which is important because the theorem will be applied to many sectors at the same time.

\subsection{How to choose a circuit}\label{subsec:circuitidea}
Here is a natural way to choose a circuit through a row $u$. Walk at random with the transition matrix $D$, starting at $u$, for about $L$ steps, and condition on returning to $u$. This walk is long enough to forget its starting point, so prescribing its first step $u\to r$ costs the factor $D_{ur}$ only. But the closed walk may visit some rows more than once, and then it is not a circuit. We erase the loops. This keeps most of the steps, since repetitions are rare.

Is the resulting rule reversible? The probability of a circuit $\mathcal C$ is the product of $D_{uv}$ over its steps, multiplied by the total weight of all loops that may have been erased. The product behaves well when $\mathcal C$ is reversed: together with $\prod_uW_{u,h(u)}$ it contains the old and the new links symmetrically. The weight of the loops is given by a quotient of determinants, $\det(I-D_{\bar{\mathcal C}})/\det(I-D)$ up to a damping factor, where $D_{\bar{\mathcal C}}$ is the matrix without the rows and columns of $\mathcal C$. The numerator does not change when $\mathcal C$ is applied. The denominator depends on $h$ only, and we absorb it into the measure $\mu$. In this way we get exact reversibility.

One modification is needed. The determinants depend on all rows, but we want $K_h(\mathcal C)$ to be local. By expanding the logarithm of the determinant into closed walks and keeping only short ones, we make a small multiplicative error in the bounds, and none in the reversibility.

\subsection{Erasing loops}\label{subsec:loops}
The two lemmas of this subsection are pure algebra. For a square matrix $A$ and a set $X$ of indices let $A_X$ be the principal submatrix with rows and columns in $X$. The determinant of an empty matrix is one.

\begin{lemma}[Determinants and closed walks]\label{lem:det}
Let $A$ be a square matrix with nonnegative entries and row sums at most one, and let $0\le z<1$. Then $\det(I-zA)>0$ and
\begin{equation}\label{eq:dettrace}
  \det(I-zA)=\exp\Bigl(-\sum_{i\ge1}\frac{z^i}i\tr(A^i)\Bigr).
\end{equation}
For every index $v$, with $X$ the set of all other indices,
\begin{equation}\label{eq:cofactor}
  \sum_{j\ge0}z^j(A^j)_{vv}=\frac{\det(I-zA_X)}{\det(I-zA)} .
\end{equation}
\end{lemma}

\begin{proof}
For $0\le s\le z$ the matrix $I-sA$ is invertible, with inverse $\sum_js^jA^j$, because the row sums of $sA$ are at most $z<1$. So $\varphi(s)=\det(I-sA)$ has no zero in $[0,z]$, and it is positive since $\varphi(0)=1$. Moreover
\[
  -\frac{\varphi'(s)}{\varphi(s)}=\tr\bigl((I-sA)^{-1}A\bigr)=\sum_{i\ge1}s^{i-1}\tr(A^i).
\]
Integration from $0$ to $z$ gives~\eqref{eq:dettrace}. The left-hand side of~\eqref{eq:cofactor} is the diagonal entry of $(I-zA)^{-1}$ at $v$, and~\eqref{eq:cofactor} is Cramer's rule.
\end{proof}

\begin{definition}[Circuit of a closed walk]\label{def:erasure}
Let $(x_0,\dots,x_t)$ with $t\ge1$ and $x_t=x_0$ be a closed walk. Let $s_0$ be the last time $s\le t-1$ with $x_s=x_0$. If $s_{i-1}<t-1$, let $s_i$ be the last time $s\le t-1$ with $x_s=x_{s_{i-1}+1}$. Stop when $s_{l-1}=t-1$. The \emph{circuit of the walk} is $x_{s_0}\to x_{s_1}\to\dots\to x_{s_{l-1}}\to x_0$.
\end{definition}

The rows $x_{s_0},\dots,x_{s_{l-1}}$ are distinct, because $x_{s_i}$ is not visited after time $s_i$ and before time $t$. Erasing loops in this order is a classical operation, introduced by Lawler~\cite{Law80}.

\begin{lemma}[Weight of the erased loops]\label{lem:loops}
Let $A$ and $z$ be as in Lemma~\ref{lem:det}, let $\mathcal C=(v_0\to v_1\to\dots\to v_{l-1}\to v_0)$ be a circuit, and let $\bar{\mathcal C}$ be the set of indices not on $\mathcal C$. Then
\begin{equation}\label{eq:erasure}
  \sum z^t\prod_{s<t}A_{x_sx_{s+1}}=\Bigl(\prod_{(v\to v')\in\mathcal C}zA_{vv'}\Bigr)\frac{\det(I-zA_{\bar{\mathcal C}})}{\det(I-zA)},
\end{equation}
where the sum runs over all closed walks $(x_0,\dots,x_t)$, of any length, with $x_0=v_0$ and with circuit $\mathcal C$.
\end{lemma}

\begin{proof}
Let $X_i$ be the set of all indices except $v_0,\dots,v_{i-1}$. A closed walk with circuit $\mathcal C$ consists of a closed walk $\omega_0$ from $v_0$ to $v_0$, the step $v_0\to v_1$, a closed walk $\omega_1$ from $v_1$ to $v_1$, and so on, up to $\omega_{l-1}$ and the step $v_{l-1}\to v_0$. Here $\omega_i$ may have length zero, and it stays in $X_i$, because $v_0,\dots,v_{i-1}$ are not visited any more. Conversely, given closed walks $\omega_i$ in $X_i$ from $v_i$ to $v_i$, the composed walk visits $v_i$ for the last time at the end of $\omega_i$. Its circuit is therefore $\mathcal C$, and the $\omega_i$ can be recovered.

Hence the sum factorizes. By~\eqref{eq:cofactor} the factor belonging to $\omega_i$ is $\det(I-zA_{X_{i+1}})/\det(I-zA_{X_i})$, where $X_l=\bar{\mathcal C}$. The product of these quotients telescopes.
\end{proof}

\subsection{Walks whose steps vary}\label{subsec:varyingwalks}
The proof of Theorem~\ref{thm:circuits} needs two estimates for walks on the cube. The rows and columns of $W$ sit at different vertices, and in Section~\ref{sec:merging} forward and backward steps will be mixed. We therefore need a version of Lemma~\ref{lem:dispersion} for products of different matrices.

\begin{lemma}[Dispersion for varying steps]\label{lem:dispersionseq}
Let $a,p>0$ and $c_0\ge1$. Let $P_1,P_2,\dots$ be matrices with nonnegative entries and with row and column sums at most one. At each step, the states before and after the step are placed at vertices of the cube, with at most $c_0$ states per vertex, and the placement may change between two steps. A nonzero entry follows an edge of the cube and is at most $c_0n^{-a}$. If $n\ge n(a,p,c_0)$, then all entries of a product of at least $j(a,p)$ consecutive matrices are at most $n^{-p}$, where $j(a,p)$ is the number in~\eqref{eq:jap}.
\end{lemma}

The second estimate measures how a step reduces the $\ell^2$ norm of a vector with small support. It implies the first one, and both are proved in Appendix~\ref{app:onestep}.

\begin{lemma}[Vectors with small support]\label{lem:onestep}
Let $P_1,\dots,P_i$ be as in Lemma~\ref{lem:dispersionseq}, and let $x$ be a row vector supported on at most $n^e$ states. Then
\begin{equation}\label{eq:onestep}
  \norm{xP_1\cdots P_i}_2^2\le\bigl(C\,n^{-a}\log n\bigr)^i\,\norm x_2^2 ,
\end{equation}
where $C$ depends only on $i$, $e$ and $c_0$.
\end{lemma}

\subsection{Proof of Theorem~\ref{thm:circuits}}\label{subsec:circuitproof}

\step{Estimates for walks}
The matrix $D$ arises from $W$ by permuting the columns. It is therefore bistochastic, and it contracts vectors with sum zero by the factor $1-n^{-B}$. Since $m_*\le2^{2n}$ and $L\ge n^{B+4}$, we have, uniformly in $h$,
\begin{equation}\label{eq:mixD}
  (D^i)_{uv}=\frac{1+o(1)}{m_*}\qquad\text{for all }i\ge\tfrac L4 .
\end{equation}
Let $\varrho_i=\max_{u,v}(D^i)_{uv}$. Lemma~\ref{lem:dispersionseq} applies to powers of $D$: before a step, place a row at its own vertex, and after the step, place it at the vertex of its partner under $h$. Hence $\varrho_i\le n^{-a}$ for $i\ge1$, and $\varrho_i\le n^{-p}$ for $i\ge j(a,p)$ and $n$ large. This has two consequences. First, $m_*\ge n^p$ for every fixed $p$ and $n$ large, because each row of $D^i$ has $m_*$ entries with sum one. In particular $m_*\ge2L$. Second, with $p=2B+10$,
\begin{equation}\label{eq:returns}
  \sum_{i=1}^{3L}(i+1)\varrho_i=o(1).
\end{equation}

\step{The measure and the weights}
Let $z=1-\frac1L$. Then $\sum_{t\ge0}z^t=L$, and $z^t$ is bounded below by an absolute constant for $t\le2L$. Fix a constant $J_{\mathrm{loc}}$ such that $\varrho_i\le n^{-10(B+10)}$ for all $i>J_{\mathrm{loc}}$. For a square matrix $A$ let
\[
  \mathsf T(A)=\sum_{i=1}^{J_{\mathrm{loc}}}\frac{z^i}i\tr(A^i).
\]
Define
\begin{equation}\label{eq:muK}
  \mu(h)=e^{-\mathsf T(D)}\prod_uW_{u,h(u)},\qquad
  K_h(\mathcal C)=\frac{m_*}L\,e^{\mathsf T(D)-\mathsf T(D_{\bar{\mathcal C}})}\prod_{(u\to v)\in\mathcal C}zD_{uv}
\end{equation}
for circuits with $L$ to $2L$ rows, and $K_h((u))=D_{uu}$ for circuits with one row.

\step{Property \textup{(i)}}
In the product $\mu(h)K_h(\mathcal C)$ the factor $e^{\mathsf T(D)}$ cancels. What remains is, up to constants depending on the length of $\mathcal C$ only,
\[
  e^{-\mathsf T(D_{\bar{\mathcal C}})}\prod_uW_{u,h(u)}\prod_{(u\to v)\in\mathcal C}W_{u,h(v)} .
\]
When we pass to $h^{\mathcal C}$ and $\overleftarrow{\mathcal C}$, the old and the new links of the rows of $\mathcal C$ change their roles, and $D_{\bar{\mathcal C}}$ stays the same. This proves~\eqref{eq:reversible}. For circuits with one row there is nothing to prove.

The difference $\mathsf T(D)-\mathsf T(D_{\bar{\mathcal C}})$ only involves closed walks of length at most $J_{\mathrm{loc}}$ that meet $\mathcal C$. If $D_{uv}>0$, then the rows $u$ and $v$ both have positive weight at the column $h(v)$. Join two rows if they have a common column in the support of $W$. This graph does not depend on $h$, and its degrees are $O(n^2)$. Let $S(\mathcal C)$ be the union of the balls of radius $J_{\mathrm{loc}}$ around the rows of $\mathcal C$. Then $K_h(\mathcal C)$ depends only on $h$ on $S(\mathcal C)$. If $x\in S(\mathcal C)$, then $\mathcal C$ meets the ball of radius $J_{\mathrm{loc}}$ around $x$. All these sets have polynomially bounded size, with an exponent that depends on $a$ and $B$ only, for $n$ large.

\step{What the exponential counts}
Fix a row $u$. Give every closed walk of $D$ from $u$ of length $t$ its weight multiplied by $z^t$. Let $\mathcal C$ be a circuit through $u$ with $L$ to $2L$ rows. By Lemma~\ref{lem:loops}, the walks from $u$ with circuit $\mathcal C$ have total weight~\eqref{eq:erasure} with $A=D$. By~\eqref{eq:dettrace}, the logarithm of the quotient of determinants is
\[
  \sum_{i\ge1}\frac{z^i}i\bigl(\tr(D^i)-\tr(D^i_{\bar{\mathcal C}})\bigr).
\]
The terms with $i\le J_{\mathrm{loc}}$ give $\mathsf T(D)-\mathsf T(D_{\bar{\mathcal C}})$. The difference of the traces counts closed walks that meet $\mathcal C$. By rotating such a walk so that it starts on $\mathcal C$, we see that the difference is at most $i\sum_{v\in\mathcal C}(D^i)_{vv}$. The terms with $i>J_{\mathrm{loc}}$ therefore add up to at most $2L\cdot L\cdot n^{-10(B+10)}=o(1)$. Hence
\begin{equation}\label{eq:massK}
  \text{the walks from $u$ with circuit $\mathcal C$ have total weight}\quad(1+o(1))\frac L{m_*}K_h(\mathcal C).
\end{equation}
This remains true if we only count walks that do not return to $u$ before their end. Indeed, this omits the first closed walk $\omega_0$ in the proof of Lemma~\ref{lem:loops}, whose factor is $1+O(J_{\mathrm{loc}}n^{-a}+Ln^{-10(B+10)})=1+o(1)$.

\step{Property \textup{(ii)}}
A walk whose circuit has at least $L$ rows has length at least $L$. By~\eqref{eq:massK} and~\eqref{eq:mixD}, the sum of $\frac L{m_*}K_h(\mathcal C)$ over all long circuits through $u$ is at most
\[
  (1+o(1))\sum_{t\ge L}z^t(D^t)_{uu}=O(L/m_*).
\]
For a prescribed step $u\to v$, count the walks from $u$ that do not return to $u$ before their end. Their first step is $u\to v$, and the corresponding sum is at most $(1+o(1))\sum_{t\ge L}z^tD_{uv}(D^{t-1})_{vu}=O(L/m_*)D_{uv}$. The circuits with one row contribute $D_{uu}$, and~\eqref{eq:circuitupper} follows.

\step{Property \textup{(iii)}: the exceptional rows}
Let $Q=\sum_{i=1}^{3L}\bigl(D^i+(D^{\mathsf T})^i\bigr)$ and $\xi=\frac1{100}$. Let $|S|\le n^e$. We start with $E=\emptyset$, and as long as there is a row $v\notin E$ with $(Q\1_{S\cup E})_v>\xi$, we add it to $E$. We show that this stops while $E$ is much smaller than $S$.

Consider a moment at which $|E|\le|S|$, and let $X=S\cup E$, so $|X|\le2|S|$. Let $D'$ be $D$ or $D^{\mathsf T}$. Lemma~\ref{lem:onestep} with one step, applied to the transpose of $D'$ and the vector $\1_X$, gives $\norm{D'\1_X}_2^2\le\theta_n|X|$ with $\theta_n=O(n^{-a}\log n)$. Since $D'$ is bistochastic, the same bound holds for $(D')^i\1_X$ and all $i\ge1$. For $i>j_1=j(a,e+B+10)$ we use the bound $n^{-e-B-10}$ for the entries of $(D')^i$ instead. The sum over these $i$ contributes at most $6L\cdot2n^e\cdot n^{-e-B-10}\le\frac\xi2$ to $(Q\1_X)_v$. Every $v\in E$ satisfies $(Q\1_X)_v>\xi$. Summing over $v\in E$ and using the Cauchy--Schwarz inequality,
\[
  \xi|E|\le\sum_{v\in E}(Q\1_X)_v\le2j_1\sqrt{|E|\,\theta_n|X|}+\tfrac\xi2|E| .
\]
Hence $|E|\le16j_1^2\xi^{-2}\theta_n|X|\le\eps_n|S|$ with $\eps_n=32j_1^2\xi^{-2}\theta_n\to0$. For $n$ large, $E$ never reaches the size of $S$, and the bound holds when the procedure stops. (If $S=\emptyset$, then $E=\emptyset$.) At the end, $\sum_{v\in S\cup E}D_{uv}\le(Q\1_{S\cup E})_u\le\xi\le\frac12$ for $u\notin E$.

\step{Property \textup{(iii)}: prescribing a step}
Let $u,r\notin E$. If $u=r$, the circuit with the single row $u$ has weight $D_{uu}$, and it avoids $S\setminus\{u\}$. We may thus assume $u\ne r$ and $D_{ur}>0$. Consider closed walks from $u$ of length $t$ with $\frac43L\le t\le\frac53L$ whose first step is $u\to r$. They continue from $r$ to $u$ in $b=t-1$ steps, with total weight $(D^b)_{ru}=(1+o(1))/m_*$. We regard this second part as a random walk from $r$ conditioned to be at $u$ at time $b$, and show that with probability at least $\frac12$ it has three properties.

\emph{It avoids $S$ at times $1,\dots,b-1$.} The probability of being at $v$ at time $j$ is
\[
  \frac{(D^j)_{rv}(D^{b-j})_{vu}}{(D^b)_{ru}} .
\]
By~\eqref{eq:mixD}, the factor with the larger exponent and the denominator cancel up to $1+o(1)$. The probability of visiting $S$ is therefore at most $(1+o(1))\bigl((Q\1_S)_r+(Q\1_S)_u\bigr)\le4\xi$, because $u,r\notin E$.

\emph{It does not visit $u$ before time $b$.} By the same argument and~\eqref{eq:returns}, such a visit has probability $o(1)$.

\emph{Less than $\frac L4$ steps are erased.} Every erased closed walk with $j\ge1$ steps gives two times at distance $j$ with the same position, so the number of erased steps is at most the sum of $j$ over all pairs of such times. Its expectation is at most
\[
  \sum_{j=1}^bj(b-j+1)\cdot\frac{\max_v(D^j)_{vv}\,(D^{b-j})_{ru}}{(D^b)_{ru}} .
\]
For $j\le\frac b2$ the last factor in the numerator and the denominator cancel up to $1+o(1)$. For $j>\frac b2$ the first factor and the denominator do, and $(D^{b-j})_{ru}$ is at most $\varrho_{b-j}$, or zero for $j=b$ since $r\ne u$. By~\eqref{eq:returns} both parts of the sum are $o(b)$. Hence more than $\frac L4$ steps are erased with probability $o(1)$.

If the three properties hold, then the circuit of the closed walk has at least $\frac43L-\frac L4\ge L$ and at most $2L$ rows, it contains the step $u\to r$, and it avoids $S\setminus\{u,r\}$. For each $t$ in the given range, walks whose circuit is of the desired kind thus have total weight at least $c'D_{ur}/m_*$, including the factor $z^t$. There are at least $\frac L4$ such $t$. By~\eqref{eq:massK} the corresponding circuits satisfy $\sum K_h(\mathcal C)\ge cD_{ur}$. This completes the proof of Theorem~\ref{thm:circuits}.\qed

\section{Forcing cycles through landmarks}\label{sec:landmarks}

We return to paths arranged in levels. Some links between consecutive levels have been imposed in advance. We call them \emph{landmarks}. The goal of this section is to choose the remaining links such that every cycle contains a landmark.

\emph{The idea.} Start with any choice of links. If a cycle avoids all landmarks, change a few links on it at random, by the circuits of Section~\ref{sec:circuits}, one circuit in each of several consecutive levels. There are two kinds of defects. A \emph{short} cycle without landmarks is broken by changing a constant number of consecutive links. A \emph{long segment} without landmarks is led to a landmark: we replace a link so that the segment continues, after $t$ free steps, at a landmark, and symmetrically backwards. Lemma~\ref{lem:replacements} shows that the process ends, provided that every action can be reconstructed from its result and little additional information. This is possible because every circuit changes one link in its own level, and all other links of the defect are still there.

\subsection{The statement}\label{subsec:landmarkstatement}

\begin{definition}[Level system with landmarks]\label{def:system}
Let $a>0$, $B\ge1$ and let $k\ge3$ be an integer. A \emph{level system with landmarks} in dimension $n$ consists of the following data.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A set of at most four types with a bijection $\ty\mapsto\bar\ty$, and a finite set of \emph{paths}. Every path has a level in $\Z/k\Z$, an entry and an exit. Entries and exits have a type and sit at vertices of $Q_n$, at most two entries and at most two exits at each vertex.
\item The \emph{sectors} $(i,\ty)$, for all levels $i$ and all types $\ty$. The rows of the sector are the exits of type $\ty$ in level $i$. Its columns are the entries of type $\bar\ty$ in level $i+1$.
\item The \emph{landmarks}, which are pairs of a row and a column of the same sector, pairwise disjoint. An entry or exit is \emph{imposed} if it belongs to a landmark, and \emph{free} otherwise.
\item In \emph{every} sector, equally many free rows and free columns, whose number $m_*$ satisfies $2\le m_*\le2^{2n}$, and a bistochastic weight $W$ between them, with values at most $n^{-a}$ and second largest singular value at most $1-n^{-B}$, whose nonzero entries follow edges of $Q_n$.
\end{enumerate}
\end{definition}

Let $P_*$ be the matrix of the free passages: $P_*(u,x)$ is the value of $W$ at the exit of $u$ and the entry of $x$ if both are free and belong to the same sector, and zero otherwise.

\begin{theorem}[Reaching landmarks]\label{thm:landmarks}
Let $a>0$, $B\ge1$, $d>0$, and let $t$ be an even integer with $at/8>d+2$. There is an integer $k_0$ such that for every $k\ge k_0$ and all $c,C>0$ there is a threshold $n_1$ with the following property. Let $n\ge n_1$ and let a level system with landmarks be given, for $a,B,k$. Let $A$ be a set of paths with imposed exit, and $Z$ a set of paths with imposed entry. Suppose that, with $\chi=n^{-d}$,
\begin{align}
 (P_*^t\1_A)(v)&\ge c\chi&&\text{for every path $v$ with free exit},\label{eq:accessA}\\
 ((P_*^{\mathsf T})^t\1_Z)(v)&\ge c\chi&&\text{for every path $v$ with free entry},\label{eq:accessZ}\\
 \norm{P_*^j\1_A}_\infty+\norm{(P_*^{\mathsf T})^j\1_Z}_\infty&\le C\chi&&\text{for }\tfrac t2\le j\le t .\label{eq:accessupper}
\end{align}
Then we can choose, in the support of the weight of every sector, a perfect matching between the free rows and the free columns, such that every cycle formed by the paths, these links and the landmarks contains a landmark.
\end{theorem}

The first two conditions say that landmarks can be reached from everywhere, forwards and backwards, with about the expected probability. The third one says that no path is much closer to them than the others. The order of the quantifiers matters: $k_0$ depends only on $a,B,d,t$, while $c$ and $C$ may depend on $k$.

\subsection{Configurations and defects}\label{subsec:defects}
We apply Lemma~\ref{lem:replacements}. A \emph{configuration} $h$ consists of a perfect matching between free rows and free columns in the support of the weight, for every sector. Such matchings exist by Lemma~\ref{lem:rounding}. The \emph{sites} are the free rows of all sectors, that is, the paths with free exit. The measure $\mu$ is the product of the measures of Theorem~\ref{thm:circuits} for all sectors. We apply this theorem with $c_0=2$ and with an exponent $e$ that is fixed at the end of the section. Its constants are denoted by $C_1$, $C_2$, $c$ and $\eps_n$. To avoid confusion, the constant $c$ in~\eqref{eq:accessA} and~\eqref{eq:accessZ} is denoted by $c'$ from now on. Recall $L=\lceil n^{B+4}\rceil$.

Together with the landmarks, a configuration $h$ defines a permutation $\pi_h$ of the paths: $\pi_h(x)$ is the path whose entry is joined to the exit of $x$. For two rows $u,v$ of a sector, the matrix $D^h_{uv}=W_{u,h(v)}$ of Section~\ref{sec:circuits} is
\begin{equation}\label{eq:DP}
  D^h_{uv}=P_*(u,\pi_h(v)).
\end{equation}

Let $R_*=\lceil n^b\rceil$, where $b$ is a constant to be chosen. A configuration is satisfactory if it has none of the following \emph{defects}:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item a cycle of $\pi_h$ without landmarks that has at most $R_*$ links;
\item a \emph{segment} without landmarks: $R_*+1$ distinct paths $u_0,\dots,u_{R_*}$ with $\pi_h(u_j)=u_{j+1}$, all of whose $R_*$ links are free.
\end{enumerate}
The \emph{rows} of a segment are $u_0,\dots,u_{R_*-1}$. The link that leaves $u_{R_*}$ does not belong to the segment. A longer cycle without landmarks contains such a segment. In a satisfactory configuration every cycle therefore contains a landmark, and Theorem~\ref{thm:landmarks} is proved once we find one.

If a configuration has a defect, choose one by a fixed rule. We remove it by applying circuits in several \emph{different} sectors. Such an action is determined by the defect, by the circuits, and by the values of $h$ on its \emph{scope}: the rows of the defect together with the sets $S(\mathcal C)$ of all its circuits. It can be applied to every configuration that has the same values on the scope. The result is again a configuration, since a circuit of positive weight $K_h$ only uses links in the support of $W$. We do not ask whether the fixed rule would choose the same defect there. The numbers $p_{\mathsf a}$ in~\eqref{eq:cycleprob} and~\eqref{eq:segmentprob} below depend only on the action, because $K_h(\mathcal C)$ depends only on the values of $h$ on $S(\mathcal C)$. Since different circuits act in different sectors, reversibility~\eqref{eq:reversible} gives, for the result $y$ of an action with circuits $\mathcal C_1,\mathcal C_2,\dots$ applied to $h$,
\begin{equation}\label{eq:productreverse}
  \frac{\mu(h)}{\mu(y)}\prod_iK_h(\mathcal C_i)=\prod_iK_y(\mathcal C_i'),\qquad\mathcal C_i'=\overleftarrow{\mathcal C_i}.
\end{equation}
In the sum~\eqref{eq:Gamma} we can thus work entirely in the configuration $y$, with the reversed circuits.

\subsection{Reading the old configuration in the new one}\label{subsec:dictionary}
We collect what the reversed circuits tell us. For a circuit $\mathcal C'$ and a row $u$ on it, let $\mathrm s_{\mathcal C'}(u)$ be the next row on $\mathcal C'$.

\begin{lemma}[Dictionary]\label{lem:dictionary}
Let $y$ be a configuration and $\rho=\pi_y$. Let $\mathcal C'$ be a circuit of a sector in the configuration $y$, and let $h=y^{\mathcal C'}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $\pi_h(u)=\rho(\mathrm s_{\mathcal C'}(u))$ for the rows $u$ of $\mathcal C'$, and $\pi_h=\rho$ for all other paths. In particular, if $\mathcal C'$ and $x'=\pi_h(u)$ are known, then $\rho^{-1}(x')$ is a row of $\mathcal C'$, and $u$ is the row before it.
\item For a given row $u$, $\ \sum_{\mathcal C'\ni u}K_y(\mathcal C')\le C_2$.
\item For given paths $u,x'$, the sum of $K_y(\mathcal C')$ over all circuits $\mathcal C'\ni u$ with $\pi_h(u)=x'$ is at most $C_2P_*(u,x')$.
\item For a given site $x$, $\ \sum_{\mathcal C':\,x\in S(\mathcal C')}K_y(\mathcal C')\le n^{C_1}C_2$.
\end{enumerate}
Moreover, for every $p>0$ and $n$ large, all entries of $P_*^r$ are at most $n^{-p}$ if $r\ge r_0(p):=j(a,p)$.
\end{lemma}

\begin{proof}
(i) is the definition of $y^{\mathcal C'}$: the row $u$ receives the column of the next row. (ii) is the first part of~\eqref{eq:circuitupper}. In (iii) the circuit has to contain the step $u\to\rho^{-1}(x')$. By~\eqref{eq:circuitupper} and~\eqref{eq:DP} the sum is at most $C_2D^y_{u,\rho^{-1}(x')}=C_2P_*(u,x')$. For (iv), sum (ii) over the rows in the list of Theorem~\ref{thm:circuits}(i). The last assertion is Lemma~\ref{lem:dispersionseq}, where a path is placed at its exit before a step and at its entry after a step.
\end{proof}

\subsection{Short cycles}\label{subsec:shortcycles}
Let $x_0\to x_1\to\dots\to x_{\ell-1}\to x_0$ be a cycle of $\pi_h$ without landmarks, with $\ell\le R_*$. Every link goes to the next level, so $\ell\ge k$. For each sector let $S$ be the set of its rows on the cycle, and let $E(S)$ be the set of exceptional rows that Theorem~\ref{thm:circuits}(iii) provides for $S$.

\step{Leaving the cycle}
For $u\in S\setminus E(S)$, the rows $r\notin S\cup E(S)$ satisfy $\sum_rD^h_{ur}\ge\frac12$. For each of them, circuits that contain $u\to r$ and avoid all other rows of the cycle have total weight at least $cD^h_{ur}$. Hence the circuits that pass through $u$ and avoid all other rows of the cycle have total weight at least $c_4:=\frac c2$.

Let $p$ be an exponent, fixed at the end, and put
\begin{equation}\label{eq:run}
  r_1=2r_0(p)+1 .
\end{equation}
We require $k\ge r_1$, so that the cycle has at least $r_1$ rows. The number of exceptional rows on the cycle is at most $\eps_n\ell$, which is less than $\ell/r_1$ for $n$ large. It follows that there are $r_1$ consecutive links on the cycle whose rows are not exceptional. Otherwise each of the $\ell$ runs of $r_1$ consecutive rows would contain an exceptional row, and since a row lies in $r_1$ runs only, there would be at least $\ell/r_1$ exceptional rows. Choose the first run without exceptional rows in a fixed ordering, and number the cycle so that these rows are $x_0,\dots,x_{r_1-1}$. They belong to different levels, hence to different sectors. For each $i<r_1$ choose independently a circuit $\mathcal C_i$ that passes through $x_i$ and avoids all other rows of the cycle, with probability $K_h(\mathcal C_i)$ divided by the total weight of all these circuits. Apply all of them. The site of this action is $x_0$, and its probability is at most
\begin{equation}\label{eq:cycleprob}
  p_{\mathsf a}=c_4^{-r_1}\prod_{i<r_1}K_h(\mathcal C_i).
\end{equation}
An action of this kind is called a \emph{cycle action}: it consists of a cycle of $\pi_h$ without landmarks, with $r_1\le\ell\le R_*$ links, and of circuits $\mathcal C_0,\dots,\mathcal C_{r_1-1}$ with $L$ to $2L$ rows as above.

\begin{lemma}[Cycle actions with a given result]\label{lem:shortcycles}
Let $y$ be a configuration and $x$ a site. Consider all cycle actions with result $y$ whose scope contains $x$. They are determined by $x_0$ and by the reversed circuits $\mathcal C_i'$, and for $n$ large
\[
  \sum\prod_{i<r_1}K_y(\mathcal C_i')\le C_2^{r_1}\bigl(R_*^2+2r_1L\,n^{C_1}R_*\bigr)n^{-p}.
\]
\end{lemma}

The factor $n^{-p}$ is the gain. It has to compensate the $R_*^2$ choices for the length of the cycle and the position of $x$, and the size of the scope. It arises because the $r_1$ changed links lie between two paths that can be determined independently: the unchanged part of the cycle connects the two ends of the changed part (Figure~\ref{fig:cycle}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\draw[gray!70!black,line width=1pt,-{Latex[length=2mm]}] (4.6,0) arc[start angle=0,end angle=-180,x radius=2.3,y radius=.95];
\foreach \i in {0,...,5}{\coordinate (p\i) at (\i*.92,0);}
\foreach \i/\j in {0/1,1/2,2/3,3/4,4/5}{\draw[gray,dashed,-{Latex[length=1.6mm]}] (p\i)--(p\j);
  \draw[add,-{Latex[length=1.6mm]}] (p\i)--+(.45,.95);}
\foreach \i in {0,...,5}{\node[any] at (p\i) {};}
\node[left=2pt] at (p0) {$x_0$}; \node[right=2pt] at (p5) {$x_{r_1}$};
\node at (2.3,-1.25) {unchanged: $x_0=\rho^{\ell-r_1}(x_{r_1})$};
\node at (2.6,1.25) {new links after the action};
\end{tikzpicture}
\caption{A cycle action with $r_1=5$ changed links (dashed). In the new permutation $\rho$, the unchanged part of the cycle still leads from $x_{r_1}$ to $x_0$. The reversed circuits therefore have to reproduce a walk of $r_1$ steps with two known ends.}
\label{fig:cycle}
\end{figure}

\begin{proof}
The circuits are in different sectors, so $h$ is obtained from $y$ by applying all reversed circuits, and the cycle is the orbit of $x_0$ under $\pi_h$. This proves the first assertion.

Write $\rho=\pi_y$ and $x_\ell=x_0$. In the following sums we drop all conditions that are not needed; all terms are nonnegative. We use two facts. First, $\pi_h(x_i)=x_{i+1}$. By Lemma~\ref{lem:dictionary}(iii) the sum over $\mathcal C_i'$ and $x_{i+1}$ for given $x_i$ is therefore at most $C_2$, and the same is true for the sum over $\mathcal C_i'$ and $x_i$ for given $x_{i+1}$. More generally, the sum over $r$ consecutive circuits $\mathcal C'_i,\dots,\mathcal C'_{i+r-1}$ between given paths $x_i$ and $x_{i+r}$ is at most $C_2^rP_*^r(x_i,x_{i+r})$. Second, the circuits avoid the rows $x_{r_1},\dots,x_{\ell-1}$, so
\begin{equation}\label{eq:intact}
  x_0=\rho^{\ell-r_1}(x_{r_1}).
\end{equation}

\emph{Case 1: $x=x_m$ with $r_1\le m<\ell$.} There are at most $R_*^2$ choices for $\ell$ and $m$. They determine $x_{r_1}=\rho^{-(m-r_1)}(x)$ and $x_0=\rho^{\ell-m}(x)$. The $r_1\ge r_0(p)$ circuits lie between two known paths, so their sum is at most $C_2^{r_1}n^{-p}$.

\emph{Case 2: $x\in S(\mathcal C_i)$ with $0\le i<r_1$.} This includes $x=x_i$. There are at most $r_1R_*$ choices for $\ell$ and $i$. The sum over $\mathcal C'_i$ is at most $n^{C_1}C_2$ by Lemma~\ref{lem:dictionary}(iv), and there are at most $2L$ choices for $x_i$ among the rows of $\mathcal C_i'$. Then $x_{i+1}=\rho(\mathrm s_{\mathcal C'_i}(x_i))$ is known as well. There remain $i$ circuits before and $2r_0(p)-i$ circuits after $\mathcal C_i$. One of these numbers is at least $r_0(p)$.

If $i\ge r_0(p)$, sum first over $\mathcal C'_{i+1},\dots,\mathcal C'_{r_1-1}$, starting from $x_{i+1}$. This determines $x_{r_1}$, and $x_0$ by~\eqref{eq:intact}. The other $i$ circuits lie between the known paths $x_0$ and $x_i$. If $i<r_0(p)$, sum first over $\mathcal C'_{i-1},\dots,\mathcal C'_0$, going back from $x_i$. This determines $x_0$, and $x_{r_1}$ by~\eqref{eq:intact}. The other circuits lie between the known paths $x_{i+1}$ and $x_{r_1}$. In both cases the $r_1-1$ circuits other than $\mathcal C'_i$ contribute at most $C_2^{r_1-1}n^{-p}$.
\end{proof}

By~\eqref{eq:productreverse} and~\eqref{eq:cycleprob}, the contribution of the cycle actions to $\Gamma$ in~\eqref{eq:Gamma} is at most
\begin{equation}\label{eq:gammacycle}
  \Gamma_{\mathrm{cyc}}\le C_k\bigl(R_*^2+R_*n^{C_1}L\bigr)n^{-p}.
\end{equation}

\subsection{Long segments}\label{subsec:longsegments}
Let $u_0\to\dots\to u_{R_*}$ be a segment without landmarks. We want to change the configuration such that every part of the segment is followed, or preceded, by a landmark.

\step{A window}
A \emph{window} consists of $2t$ consecutive links of the segment, from $g^-=u_i$ to $g^+=u_{i+2t}$. We change only its first and its last link, and lead the segment away from $g^-$ and back to $g^+$ along free links:
\begin{equation}\label{eq:window}
  g^-=\alpha_0\to\alpha_1\to\dots\to\alpha_t\in A,\qquad Z\ni\beta_0\to\beta_1\to\dots\to\beta_t=g^+
\end{equation}
(Figure~\ref{fig:window}). Since $\alpha_t$ has an imposed exit and $\beta_0$ an imposed entry, landmarks follow $\alpha_t$ and precede $\beta_0$. The paths $\alpha_0,\dots,\alpha_{t-1},\beta_0,\dots,\beta_{t-1}$ are in $2t$ consecutive levels. If $k\ge2t$, the $2t$ steps in~\eqref{eq:window} start in different sectors, and we can impose each of them by one circuit.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\coordinate (u) at (1,1.8); \coordinate (v) at (10.4,1.8); \coordinate (a) at (5.0,1.8); \coordinate (z) at (6.4,1.8); \coordinate (l) at (3.2,0); \coordinate (r) at (8.2,0);
\draw[gray!70!black,-{Latex[length=2mm]},line width=.9pt] (-.2,1.8)--(u);
\draw[gray!70!black,-{Latex[length=2mm]},line width=.9pt] (v)--(11.6,1.8);
\draw[gray,dashed,-{Latex[length=2mm]}] (u)--node[pos=.5,below,sloped]{removed}(l);
\draw[gray,dashed,-{Latex[length=2mm]}] (r)--node[pos=.5,below,sloped]{removed}(v);
\draw[gray!70!black,-{Latex[length=2mm]},line width=.9pt] (l)--node[above]{$2t-2$ unchanged links}(r);
\draw[add,-{Latex[length=2mm]}] (u)--node[above]{$t$ free links}(a);
\draw[add,-{Latex[length=2mm]}] (z)--node[above]{$t$ free links}(v);
\draw[line width=1.8pt,-{Latex[length=2mm]}] (a)--(5.0,2.55);
\draw[line width=1.8pt,-{Latex[length=2mm]}] (6.4,2.55)--(z);
\node at (5.7,2.75) {landmarks};
\foreach \x in {u,v,a,z,l,r}{\node[any] at (\x) {};}
\node[above=3pt] at (u) {$g^-=u_i$}; \node[above=3pt] at (v) {$g^+=u_{i+2t}$};
\node[below=3pt] at (a) {$\alpha_t\in A$}; \node[below=3pt] at (z) {$\beta_0\in Z$};
\node[below=3pt] at (l) {$u_{i+1}$}; \node[below=3pt] at (r) {$u_{i+2t-1}$};
\end{tikzpicture}
\caption{A window before and after an action. The unchanged links in the middle allow us to find one removed link if the other one is known.}
\label{fig:window}
\end{figure}

\step{Most windows are suitable}
For each sector let $S$ be the set of rows of the segment, and $E(S)$ the set of exceptional rows. We discard the $o(R_*)$ windows whose first or last row, $u_i$ or $u_{i+2t-1}$, is exceptional. Let $X$ be the set of all paths of the segment, of all paths with exit in some $E(S)$, and of all paths $\pi_h(r)$ with $r$ in some $E(S)$. Then $|X|=O(R_*)$. We only use walks~\eqref{eq:window} that avoid $X$, except at $\alpha_0=g^-$ and $\beta_t=g^+$.

How much weight do we lose? Let $\mathcal Q$ be any set of $O(R_*)$ paths. The total weight of all walks of $t$ steps from $\mathcal Q$ to $A$ that are in $X$ after $j$ steps, for a given $j$ with $1\le j\le t$, is at most
\[
  \norm{\1_{\mathcal Q}P_*^j}_2\cdot\bigl\|(P_*^{t-j}\1_A)|_X\bigr\|_2 .
\]
By Lemma~\ref{lem:onestep} the first factor is $O((n^{-a}\log n)^{j/2}\sqrt{R_*})$. By~\eqref{eq:accessupper} the second one is $O(\chi\sqrt{R_*})$ for $j\le\frac t2$, and it is always $O(\sqrt{R_*})$. Since $at/8>d+2$ and $\chi=n^{-d}$, the sum over $j$ is $o(\chi R_*)$. On the other hand, by~\eqref{eq:accessA} the walks from each single path $g^-$ to $A$ have weight at least $c'\chi$. We apply the bound $o(\chi R_*)$ to the set $\mathcal Q$ of all starting points $g^-$ of windows for which the walks that avoid $X$ have weight less than $\frac12c'\chi$. Each of them loses at least $\frac12c'\chi$, and hence $|\mathcal Q|=o(R_*)$. In other words, for all but $o(R_*)$ windows, the walks from $g^-$ to $A$ that avoid $X$ have weight at least $\frac12c'\chi$. The same argument for $P_*^{\mathsf T}$, with~\eqref{eq:accessZ}, applies to the walks from $Z$ to $g^+$.

\step{Imposing the steps}
Let the two walks~\eqref{eq:window} be given. To impose a step $u\to x'$, let $r=\pi_h^{-1}(x')$, and apply a circuit that contains $u\to r$; then $x'$ follows $u$ in the new configuration. Neither $u$ nor $r$ is exceptional, because the walk avoids $X$ and we discarded some windows. For the same reason $u$ and $r$ are not rows of the segment, with two exceptions: $u=g^-=u_i$ for the first step of the first walk, and $r=u_{i+2t-1}$ for the last step of the second walk. (The case $r=u_{R_*}$ is possible and harmless, since $u_{R_*}$ is not a row of the segment.) By Theorem~\ref{thm:circuits}(iii), the circuits that contain $u\to r$ and avoid all other rows of the segment have total weight at least $cD^h_{ur}=cP_*(u,x')$. If $r=u$, the link is already there, and we use the circuit with a single row.

The circuits determine the two walks, since the walks can be read in the new configuration, starting at $g^-$ and going back from $g^+$. We can therefore multiply the lower bounds for the $2t$ steps and sum over all pairs of walks. The families of circuits that realize a suitable window have total weight at least $c_1\chi^2$, where the weight of a family is the product of the weights of its circuits.

\step{Why three windows}
A single window is not enough. If we use $w$ windows, the probability of an action contains the factor $R_*^{-w}$, because the position of each window is chosen at random. When we reconstruct an action from its result, we lose one factor $R_*$, since we have to guess the position of the first window. We lose another one in the condition $4s\Gamma<1$ of Lemma~\ref{lem:replacements}, because $s$ is about $R_*$. So we need $w\ge3$. Choose three intervals of the segment, each of at least $R_*/10$ links, at distance at least $R_*/10$ from each other. In each interval we only use windows that begin in a prescribed level, such that the three sets of $2t$ levels are disjoint. This is possible for $k\ge6t$, and in each interval there are at least $c_kR_*$ suitable windows of this kind. Choose one of them uniformly, and then a family of circuits with probability proportional to its weight. All $6t$ circuits are in different sectors, and they do not disturb each other. The site of this action is $u_0$, and its probability is at most
\begin{equation}\label{eq:segmentprob}
  p_{\mathsf a}=C_kR_*^{-3}\chi^{-6}\prod_{\mathcal C}K_h(\mathcal C).
\end{equation}

We describe the possible actions precisely. A \emph{segment action} on $h$ consists of a segment $u_0,\dots,u_{R_*}$ as above, of three positions $i_1,i_2,i_3$ with $0\le i_1$, $i_1+2t\le i_2$, $i_2+2t\le i_3$ and $i_3+2t\le R_*$, and of circuits $\mathcal C_{\nu,s}$ for $\nu\in\{1,2,3\}$ and $0\le s<2t$, in $6t$ different sectors, each with one row or with $L$ to $2L$ rows. Let $y$ be the result, $\rho=\pi_y$, and let $g_\nu^-=u_{i_\nu}$, $g_\nu^+=u_{i_\nu+2t}$ and
\[
   \alpha_{\nu,s}=\rho^s(g_\nu^-),\qquad\beta_{\nu,s}=\rho^{s-t}(g_\nu^+)\qquad(0\le s\le t).
\]
We require that:
\begin{itemize}[leftmargin=2em]
\item $\alpha_{\nu,t}\in A$ and $\beta_{\nu,0}\in Z$, while the exits of $\alpha_{\nu,s}$ and $\beta_{\nu,s}$ for $s<t$ and the entries of $\beta_{\nu,s}$ for $s>0$ are free;
\item for $0\le s<t$, the circuit $\mathcal C_{\nu,s}$ contains $\alpha_{\nu,s}$, and $\mathcal C_{\nu,t+s}$ contains $\beta_{\nu,s}$;
\item the only rows of the segment on the circuits are $u_{i_\nu}\in\mathcal C_{\nu,0}$ and $u_{i_\nu+2t-1}\in\mathcal C_{\nu,2t-1}$.
\end{itemize}
The actions chosen above have these properties. We call the six rows in the last item \emph{changed}. For all other rows $u_m$ of the segment, $\rho(u_m)=\pi_h(u_m)=u_{m+1}$.

\emph{The simplest case.} Let us look at a single window with $t=1$, that is, at two links $g^-\to u\to g^+$. The action replaces them by $g^-\to\alpha\in A$ and $Z\ni\beta\to g^+$. It uses two circuits, $\mathcal C_0$ through $g^-$, and $\mathcal C_1$ through $\beta$ and $u$. Suppose that we know the result $y$ and the path $g^-$. Choose $\mathcal C_0'$ among the circuits through $g^-$; this costs a factor $C_2$. The dictionary gives the old successor $u$ of $g^-$. Choose $\mathcal C_1'$ among the circuits through $u$; this costs another factor $C_2$. The dictionary gives $g^+$. So the entire action is known, at the price of a constant. The only thing that we cannot read is the position of the window in the segment. The proof of the following lemma consists of steps of this kind.

\begin{lemma}[Segment actions with a given result]\label{lem:longsegments}
Let $y$ be a configuration and $x$ a site. Consider all segment actions with result $y$ whose scope contains $x$. They are determined by $u_0,i_1,i_2,i_3$ and the reversed circuits $\mathcal C'_{\nu,s}$, and
\[
  \sum\prod_{\nu,s}K_y(\mathcal C'_{\nu,s})\le C_2^{6t}\,(R_*+1)\bigl(4+6t+12t\,L\,n^{C_1}\bigr).
\]
\end{lemma}

\begin{proof}
Inverting the circuits gives $h$, and $u_m=\pi_h^m(u_0)$, which proves the first assertion. For the second one, we show how to recover the action step by step from $y$ and $x$, and count the choices. We say that an object is \emph{known} if it is determined by $y$, $x$ and the choices made so far. Whenever we choose a circuit, some row of it is known, and by Lemma~\ref{lem:dictionary}(ii) the sum over this circuit is at most $C_2$.

\step{From one end of a window to the entire window}
Let $g_\nu^-$ be known, and write $i=i_\nu$. Then all $\alpha_{\nu,s}$ are known, and we choose $\mathcal C'_{\nu,0},\dots,\mathcal C'_{\nu,t-1}$, which contain them. Now $u_{i+1}=\pi_h(g_\nu^-)$ is known by Lemma~\ref{lem:dictionary}(i). The rows $u_{i+1},\dots,u_{i+2t-2}$ are unchanged, so $u_{i+2t-1}=\rho^{2t-2}(u_{i+1})$ is known. We choose $\mathcal C'_{\nu,2t-1}$, which contains it, and obtain $g_\nu^+=\pi_h(u_{i+2t-1})$ and hence all $\beta_{\nu,s}$. Finally we choose the remaining $t-1$ circuits, which contain $\beta_{\nu,0},\dots,\beta_{\nu,t-2}$.

Conversely, let $g_\nu^+$ be known. Then all $\beta_{\nu,s}$ are known, and we choose $\mathcal C'_{\nu,t},\dots,\mathcal C'_{\nu,2t-1}$, which contain them. We have $\pi_h(u_{i+2t-1})=g_\nu^+$ and $\rho^{-1}(g_\nu^+)=\beta_{\nu,t-1}$. By Lemma~\ref{lem:dictionary}(i), $u_{i+2t-1}$ is therefore the row before $\beta_{\nu,t-1}$ on $\mathcal C'_{\nu,2t-1}$. Then $u_{i+1}=\rho^{-(2t-2)}(u_{i+2t-1})$ is known, and we choose $\mathcal C'_{\nu,0}$, which contains $\rho^{-1}(u_{i+1})$. The row before it is $g_\nu^-$, and this gives all $\alpha_{\nu,s}$. Finally we choose the remaining $t-1$ circuits.

In both cases the $2t$ circuits of the window contribute at most $C_2^{2t}$.

\step{From a window to the next one}
If $g_\nu^+$ is known and $\nu\le2$, then $g_{\nu+1}^-$ is known without any further choice. Indeed, following $\rho$ from $g_\nu^+$, we pass along unchanged rows of the segment to $g_{\nu+1}^-$, and then along $\alpha_{\nu+1,0},\dots,\alpha_{\nu+1,t}$. All these links are free, and $\alpha_{\nu+1,t}\in A$ is the first path with an imposed exit, so that we can find it and obtain $g_{\nu+1}^-=\rho^{-t}(\alpha_{\nu+1,t})$. In the same way, if $g_{\nu+1}^-$ is known, then $\beta_{\nu,0}\in Z$ is the first path with an imposed entry that we meet when we follow $\rho$ backwards from $g_{\nu+1}^-$, and $g_\nu^+=\rho^t(\beta_{\nu,0})$.

\step{The segment}
As soon as one end of one window, and the number $\nu$ of this window, are known, we obtain all three windows, and the $6t$ circuits contribute at most $C_2^{6t}$. There are at most $R_*+1$ choices for $i_1$. Then $u_0=\rho^{-i_1}(g_1^-)$, because the rows $u_0,\dots,u_{i_1-1}$ are unchanged. The positions $i_2$ and $i_3$ are obtained by counting the steps of $\rho$ from $g_\nu^+$ to $g_{\nu+1}^-$.

\step{The beginning}
It remains to find an end of a window from $x$. There are three possibilities for the position of $x$ in the scope.
\begin{itemize}[leftmargin=2em]
\item \emph{$x$ is an unchanged row of the segment outside the three windows.} Choose one of the four parts of the segment in which it lies: before the first window, between two windows, or after the third one. In the first three cases, the first path with imposed exit that follows $x$ is $\alpha_{\nu+1,t}$, where $\nu$ is the number of windows before $x$, and we get $g_{\nu+1}^-$. In the last case, the first path with imposed entry that we meet going backwards from $x$ is $\beta_{3,0}$, and we get $g_3^+$. There are $4$ choices.
\item \emph{$x=u_{i_\nu+m}$ with $1\le m\le2t-2$.} There are at most $6t$ choices for $\nu$ and $m$. Then $u_{i_\nu+1}=\rho^{-(m-1)}(x)$ is known, and we choose $\mathcal C'_{\nu,0}$, which contains $\rho^{-1}(u_{i_\nu+1})$. The row before it is $g_\nu^-$, and we continue as above, without counting $\mathcal C'_{\nu,0}$ again.
\item \emph{$x\in S(\mathcal C_{\nu,s})$.} This includes the changed rows. There are $6t$ choices for $\nu$ and $s$. The sum over $\mathcal C'_{\nu,s}$ is at most $n^{C_1}C_2$, by Lemma~\ref{lem:dictionary}(iv), and there are at most $2L$ choices for the row $\alpha_{\nu,s}$, or $\beta_{\nu,s-t}$ if $s\ge t$, on this circuit. We get $g_\nu^-=\rho^{-s}(\alpha_{\nu,s})$ or $g_\nu^+=\rho^{2t-s}(\beta_{\nu,s-t})$, and continue as above, without counting $\mathcal C'_{\nu,s}$ again.
\end{itemize}
Every circuit has been counted once, and multiplying the numbers of choices gives the assertion.
\end{proof}

By~\eqref{eq:productreverse} and~\eqref{eq:segmentprob}, the contribution of the segment actions to $\Gamma$ is at most
\begin{equation}\label{eq:gammasegment}
  \Gamma_{\mathrm{seg}}\le C_k'\,R_*^{-2}\chi^{-6}\,(1+n^{C_1}L).
\end{equation}
One of the three powers of $R_*$ was lost by guessing $i_1$, and one more will be lost because the scope of an action has about $R_*$ elements. The third one is the gain.

\subsection{End of the proof}\label{subsec:landmarkend}

\begin{proof}[Proof of Theorem~\ref{thm:landmarks}]
The exponent $B+4$ of $L$ and the exponent $C_1$ depend only on $a$ and $B$. Choose
\[
  b>6d+2C_1+2B+30,\qquad\text{then}\qquad p>4b+4C_1+2B+30,\qquad\text{then}\qquad k_0=\max(3,6t,r_1)
\]
with $r_1=2r_0(p)+1$ as in~\eqref{eq:run}. These numbers depend only on $a,B,d,t$. Let $k\ge k_0$, let $c',C>0$, and let $n$ be large. The sets $S$ in this section have at most $R_*\le n^{b+1}$ elements, so we apply Theorem~\ref{thm:circuits} with $e=b+1$. The scope of an action has at most
\[
  s=R_*+(6t+r_1)n^{C_1}=O_k(R_*)
\]
elements. By~\eqref{eq:gammacycle} and~\eqref{eq:gammasegment},
\[
  s\,(\Gamma_{\mathrm{cyc}}+\Gamma_{\mathrm{seg}})\le O_k\bigl(R_*^3+R_*^2n^{C_1}L\bigr)n^{-p}+O_k\bigl(R_*^{-1}\chi^{-6}n^{C_1}L\bigr)\le\frac1n
\]
for $n$ large. Now Lemma~\ref{lem:replacements} gives a configuration without defects.
\end{proof}

\section{Merging the cycles}\label{sec:merging}

We now prove Theorem~\ref{thm:joining}. Let $\cP$ be a prepared linear forest, and let $\cP'\supseteq\cP$ be the linear forest that Theorem~\ref{thm:levels} arranges in levels. As before, a \emph{path} is a path of $\cP'$. We use the notation $l,a,B,C$ of this theorem, the walk $P$ of Section~\ref{subsec:pathwalk}, and the time $T_0$ of Lemma~\ref{lem:mix}. Distances between paths are taken in the graph of paths. Recall that its degrees are $O(n)$ and that a link joins two paths at distance at most one.

\emph{The plan.} We choose many squares of links that are far apart from each other. On each square we impose two opposite sides. We also impose sequences of links that connect the squares. All imposed links are landmarks. If we add the two missing sides of every square, then all landmarks belong to one connected graph. By Theorem~\ref{thm:landmarks} the remaining links can be chosen such that every cycle contains a landmark. Then the union of all cycles and all squares is connected, and exchanging sides of squares merges all cycles into one.

There are two things to check. The connections between the squares must be disjoint, and they must stay away from the squares except at their ends. And landmarks must be reachable from everywhere by free links, as Theorem~\ref{thm:landmarks} requires, although all paths that are used by landmarks are no longer available. This is why some of the squares serve only as targets of these walks. They are connected with the rest at one place only, on a side where the walks do not pass.

\subsection{Scales}\label{subsec:mergeparameters}
We fix constants
\[
  H_0\ll J_1\ll J_2\ll H\ll d\ll t\ll k ,
\]
each of them large in terms of the previous ones and of $a,B,C$. Their roles are listed in Table~\ref{tab:scales}. Two auxiliary exponents $F$ and $E_0$ are fixed before all of them. The exact choices are given in~\eqref{eq:mergeconstants} in Appendix~\ref{app:constants}.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}L{2.6cm}L{10.8cm}@{}}
\toprule
Constant & Role\\
\midrule
$F$ & exponent such that all connections have length less than $n^F$\\
$E_0$ & exponent of the first bound in~\eqref{eq:threescales}, larger than $2F$\\
$H_0$ & radius within which removed links must be sparse, from Proposition~\ref{prop:removal}\\
$J_1$ & radius of the neighborhood of a square that other connections avoid\\
$J_2$ & number of steps after which a connection has left its square\\
$H=20J_2$ & distance between different squares\\
$\chi=n^{-d}$ & density of the squares\\
$t$ & length of the walks to landmarks\\
$k$ & number of levels\\
\bottomrule
\end{tabular}
\par\medskip
\caption{The constants of Section~\ref{sec:merging}, in the order in which they are chosen. The connections have length about $T_0$, a power of $n$.}
\label{tab:scales}
\end{table}

For $n$ large we have $3T_0+k\le n^F$. The number $t$ is even, and it satisfies $t>2J_2$ and $at/16>d+2$. The number $k$ is larger than $10t+10J_2$ and at least the number $k_0$ of Theorem~\ref{thm:landmarks} for the parameters $a/2$, $B+1$, $d$ and $t$. It can be chosen last, because the exponents $a,B,C$ do not depend on it. By Lemma~\ref{lem:dispersionseq}, products of at least $J_1$, $J_2$ and $\frac t2$ matrices $P$ or $P^{\mathsf T}$ have entries at most
\begin{equation}\label{eq:threescales}
  n^{-E_0-5},\qquad n^{-E_0-5J_1-20},\qquad n^{-5d-200},
\end{equation}
respectively. In this section, constants may depend on $k$, and $n$ is large in terms of all of them.

\subsection{Choosing the squares}\label{subsec:squares}
We use squares of links on four paths $s_1,s_2,t_1,t_2$ of the following kind. The two \emph{sources} $s_1,s_2$ are in the same level $i$ and are used at their exits. The two \emph{targets} $t_1,t_2$ are in level $i+1$ and are used at their entries. In cyclic order the square is $s_1,t_1,t_2,s_2$. Its \emph{designated sides} are $s_1t_1$ and $s_2t_2$. They lead from an exit to an entry in the next level, so they belong to sectors. The other two sides, $s_1s_2$ and $t_1t_2$, join two exits and two entries. Since the ends of a side are at adjacent vertices, the exits of $s_1$ and $s_2$ have opposite parities, and so have the entries of $t_1$ and $t_2$.

By Theorem~\ref{thm:levels}(iii) there is such a square with any given path as one of its sources, and also with any given path as one of its targets. We fix three lists of candidates:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item for every path $u$, a square with $s_1=u$;
\item for every path $v$, a square with $t_1=v$;
\item for every path $u$ in level $0$ with even exit, a square with $s_1=u$. In this list we only keep the squares all of whose four paths are typical in the sense of Lemma~\ref{lem:mix}. A path belongs to $O(n^2)$ squares of the list, because the four paths of a square are at distance at most two. The at most $2ln^{-16}$ paths that are not typical therefore exclude $O(ln^{-14})$ squares, and at least $\frac l2$ of the $l$ squares are kept.
\end{enumerate}
Squares of the third list are called \emph{principal}; they will form a long chain. The squares of the first two lists are the targets of the walks in~\eqref{eq:accessA} and~\eqref{eq:accessZ}. From each list we select a sparse random subset. Let $A$ be the set of paths $u$ whose square in the first list is selected, $Z$ the set of paths $v$ whose square in the second list is selected, and $S$ the set of \emph{all} paths of all selected squares.

\begin{lemma}[Squares far apart]\label{lem:squares}
We can select squares such that paths of different selected squares have distance larger than $H$, such that at most $8kl\chi$ squares of the first two lists and at least $\frac14ln^2\chi$ principal squares are selected, and such that, at every path and for all $\frac t2\le j\le t$,
\begin{align}
  \tfrac12\chi\le P^j\1_A\le2\chi,&\qquad\tfrac12\chi\le(P^{\mathsf T})^j\1_Z\le2\chi,\label{eq:accinitial}\\
  U_1^j\,U_2^i\,\1_S\le n^8\chi&\qquad\text{for }0\le i\le t\text{ and }U_1,U_2\in\{P,P^{\mathsf T}\}.\label{eq:accmass}
\end{align}
\end{lemma}

\begin{proof}
Mark every candidate independently, with probability $\chi$ in the first two lists and $n^2\chi$ in the third one. Select a marked candidate if no other candidate with an index at distance at most $2H$ from its own index is marked, in any of the lists. Here the index of a square is the path $u$ or $v$ that defines it. The four paths of a square are at distance at most two from its index, so paths of different selected squares have distance larger than $2H-4\ge H$.

\step{Means}
At most $O(n^{2H})$ candidates can prevent the selection of a given one. A marked candidate is therefore selected with probability $1-O(n^{2H+2}\chi)=1-o(1)$. Every path is the index of exactly one square in each of the first two lists. Hence the means of $P^j\1_A$ and $(P^{\mathsf T})^j\1_Z$ are $(1-o(1))\chi$. A path belongs to $O(n^2)$ candidates, so it is in $S$ with probability $O(n^4\chi)$. The mean numbers of selected squares are at most $4kl\chi$ in the first two lists together, and at least $(1-o(1))\frac l2n^2\chi$ in the third one.

\step{Concentration}
Each of these quantities is a sum of indicators of selections with deterministic nonnegative coefficients; we divide the numbers of squares by $l$. The coefficients add up to $O(n^2)$. By~\eqref{eq:threescales}, and since $l\ge Nn^{-C}$, each of them is at most $4n^{-5d-200}$. Marking one candidate influences only $O(n^{2H})$ selections. It therefore changes the sum by at most $O(n^{2H-5d-200})$, and these oscillations add up to $O(n^{2H+2})$. The sum of their squares is $O(n^{4H+2-5d-200})$. With tolerance $\frac1{10}\chi=\frac1{10}n^{-d}$, inequality~\eqref{eq:mcdiarmid} bounds the probability of a deviation by $2\exp(-n^{3d+190-4H})\le2e^{-n^2}$. There are only $2^{O(n)}$ requirements.
\end{proof}

\subsection{Demands}\label{subsec:demands}
We decide which squares are to be connected. A connection starts at the exit of a target of one square and ends at the entry of a source of another square. It thus consists of links from exits to entries, like a walk of $P$.

By Lemma~\ref{lem:squares} there are more principal squares than others. Assign a principal square to every selected square of the first two lists, injectively. We make the following demands (Figure~\ref{fig:chain}).
\begin{itemize}[leftmargin=2em]
\item For a square of the first list, with sources $s_1=u\in A$ and $s_2$: start at $t_2$, the target on the \emph{other} designated side, and go to one of the two sources of the assigned principal square.
\item For a square of the second list, with targets $t_1=v\in Z$ and $t_2$: start at one of the two targets of the assigned principal square, and go to $s_2$, the source on the \emph{other} designated side.
\item Order the principal squares: first those that were assigned to a square of the first list, then those without assignment, then those assigned to a square of the second list. For any two consecutive ones, start at a target of the first and go to a source of the second.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\foreach \x in {0,4.6,9.2}{
 \begin{scope}[xshift=\x cm]
 \draw[gray,dashed] (0,0)--(0,1.3) (1.5,0)--(1.5,1.3);
 \foreach \y in {0,1.3}{\draw[line width=1.6pt,-{Latex[length=1.8mm]}] (0,\y)--(1.5,\y);}
 \foreach \y in {0,1.3}{\node[any] at (0,\y) {}; \node[any] at (1.5,\y) {};}
 \end{scope}}
\node[above left] at (0,1.3) {$s_1$}; \node[below left] at (0,0) {$s_2$}; \node[above right] at (1.5,1.3) {$t_1$}; \node[below right] at (1.5,0) {$t_2$};
\draw[add,-{Latex[length=2mm]}] (1.6,-.02) to[bend right=22] (4.5,-.02);
\draw[add,-{Latex[length=2mm]}] (6.2,1.32) to[bend left=22] (9.1,1.32);
\draw[add,-{Latex[length=2mm]}] (3.4,2.35) node[left,black]{from the first list} to[bend left=15] (4.5,1.4);
\draw[add,-{Latex[length=2mm]}] (10.8,-.05) to[bend left=15] (12.0,-.95) node[right,black]{to the second list};
\end{tikzpicture}
\caption{Three principal squares of the chain. Designated sides are bold, the other two sides of each square are dashed. The connections (blue) start at targets and end at sources. A connection may arrive on one designated side of a square, and the next one may leave from the other. The square itself connects them.}
\label{fig:chain}
\end{figure}

In a principal square we may choose between the two sources, or between the two targets, unless one of them has been used by the assignment. We use this freedom to make all demands \emph{admissible} in the sense of Lemma~\ref{lem:mix}. For squares of the first list, the starting point is given. The two sources of the principal square are typical, and their exits have opposite parities, so Lemma~\ref{lem:mix}(i) applies. For squares of the second list we use Lemma~\ref{lem:mix}(ii) in the same way, since the entries of the two targets have opposite parities. Now consider two consecutive principal squares. If a target of the first one has been used, then it was assigned to a square of the second list, and so was the next one in the order. In this case no source of the second square has been used. Hence we have a free choice at one of the two ends. We first fix the other end, avoiding a path that has been used, and then apply Lemma~\ref{lem:mix}.

Every path is an end of at most one demand. Moreover, the following holds for the squares of the first two lists. Only one demand touches such a square. In the first list it starts in level $i+1$, where $i$ is the level of the sources; in the second list it ends in the level of the sources. The paths of $A$ keep their entries free, and the paths of $Z$ keep their exits free.

\subsection{Disjoint connections}\label{subsec:connections}
Each demand is an admissible pair $(x,y)$. We choose a random connection for it, with the law of Lemma~\ref{lem:bridge}; its length is less than $n^F$. The connections for different demands will usually not meet, and we use the local lemma to avoid all collisions.

\begin{lemma}[Disjoint connections]\label{lem:connections}
All demands can be satisfied by sequences of links in sectors such that no path is used twice and no path of $S$ is used except at the ends of the demands. Moreover, let $\Occ$ be the union of $S$ and of all paths used by the connections. We call these paths \emph{occupied}. Then
\begin{align}
  \text{every ball of radius $H_0$ in the graph of paths}&\text{ contains at most $6J_2+4$ occupied paths,}\label{eq:Dlocal}\\
  \norm{U^j\1_{\Occ}}_\infty\le\chi\,n^{F+15}\qquad\text{for }&U\in\{P,P^{\mathsf T}\},\ \tfrac t2\le j\le t .\label{eq:Dmass}
\end{align}
Finally, consider a selected square. The only occupied paths within distance $J_1$ of its paths are its own paths and paths that occur among the first $J_2$ steps of a connection, counted from an end of this connection on this square.
\end{lemma}

The bound $6J_2+4$ in~\eqref{eq:Dlocal} depends on $J_2$, which is chosen after $H_0$. This causes no circularity. We will apply Proposition~\ref{prop:removal} with this bound in the role of $c_0$, and the radius in this proposition depends only on $a$ and $B$; only the threshold for $n$ depends on $c_0$.

\begin{proof}
Choose the connections independently for all demands, with the law~\eqref{eq:bridge}. By Lemma~\ref{lem:bridge} each of them consists of two halves, read from its two ends. Up to a factor $8$, each half is dominated by a walk of $P$ or $P^{\mathsf T}$ from the corresponding end. In the following, \emph{times} are counted from the end of the respective half.

\step{Failures of a single demand}
We say that a demand \emph{fails} if one of its halves violates one of the following conditions.
\begin{itemize}[leftmargin=2em]
\item At times $\ge J_2$ the walk has distance larger than $J_1$ from $S$.
\item At times between $1$ and $J_2$ the walk is not in $S$.
\item The walk visits every ball of radius $H_0$ at most $J_2$ times.
\end{itemize}
We show that a failure has probability $o(1)$. Recall that $J_1$ measures the neighborhood of a square and $J_2$ the number of steps needed to leave it. For the first condition, fix a position and make $J_2$ further steps. As different squares have distance larger than $20J_2$, only the neighborhood of one square can be reached. This neighborhood has $O(n^{J_1})$ elements, and~\eqref{eq:threescales} gives
\[
  \norm{U^{J_2}\1_{\{\text{distance}\le J_1\text{ from }S\}}}_\infty\le n^{-E_0-2J_1-10},
\]
and the same bound holds for more than $J_2$ steps, so that the sum over at most $n^F$ times is $o(1)$. For the second condition, only the four paths of the square at the end of the walk can be reached at times below $J_2$, each with probability $O(n^{-a})$ at any time $\ge1$. If the third condition fails, then there are two times whose difference is at least $J_2$, such that the two positions have distance at most $2H_0$. By~\eqref{eq:threescales}, the probability of this is at most $n^{2F}\cdot O(n^{2H_0})\cdot n^{-E_0-5J_1-20}=o(1)$.

\step{Conflicts between two demands}
Two demands are in \emph{conflict} if they use the same path, or if they use two paths at distance at most $2H_0$ at times that are both at least $J_2$. We show that for a given demand, the probabilities of the conflicts with all other demands add up to $o(1)$.

If both times are smaller than $J_2$, then both halves begin on the same square. There are only boundedly many such halves, and their starting points are distinct. If one of the times is positive, a collision has probability $O(n^{-a})$.

Otherwise, consider the given demand at time $j$, starting at $x$, and all other demands at time $i$, where $i$ or $j$ is at least $J_2$. The other starting points are distinct elements of $S$. Let one of them start at $x'\in S$ and follow the walk $U'\in\{P,P^{\mathsf T}\}$, while the given demand follows $U_1$. As the two demands are independent, Lemma~\ref{lem:bridge} bounds the probability that they meet at the times $j$ and $i$ by $64\sum_zU_1^j(x,z)\,(U')^i(x',z)$. Summing over $x'\in S$ we get at most $64\,(U_1^jU_2^i\1_S)(x)$, where $U_2$ is the transpose of $U'$. The last $J_2$ steps of this product can only end in the four paths of one square, so it is at most $4n^{-E_0-5J_1-20}$. If both times are at least $J_2$, we also have to consider the $O(n^{2H_0})$ paths at distance at most $2H_0$ from the position at time $j$, and apply the same bound to $U_2^i\1_S$. Summing over at most $n^{2F}$ pairs of times, we get $o(1)$, because $E_0>2F$ and $J_1>H_0$.

\step{Avoiding everything}
We apply Lemma~\ref{lem:lll}, with one variable for each demand. The unwanted events are the failures and the conflicts, and the parameter of each event is twice its probability. The parameters of all events that involve a given demand add up to $o(1)$. Hence the condition of the lemma holds, and the event $\cG$ that nothing unwanted occurs has positive probability.

Assume $\cG$. A ball of radius $H_0$ contains at most four paths of $S$. Visits at times below $J_2$ come from at most four ends on one square, because $2(H_0+J_2)<H$, and there are at most $4J_2$ of them. Visits at times at least $J_2$ come from a single demand, since there are no conflicts, and there are at most $J_2$ of them for each half. This proves~\eqref{eq:Dlocal}. The last assertion of the lemma is the first condition above, together with the distance between the squares.

\step{Masses}
Let $f$ be a row of $U^j$ with $\frac t2\le j\le t$. For the demand number $i$ let $X_i$ be the sum of $f$ over all visits of its connection, with repetitions. By~\eqref{eq:threescales}, $0\le X_i\le M_0:=n^F\cdot n^{-5d-200}$. As before, the visits at time $s$ contribute to $\sum_i\E X_i$ at most a constant times $(U^jU_2^s\1_S)_x$, where $x$ is the index of the row. For $s\le t$ this is at most $n^8\chi$ by~\eqref{eq:accmass}, and for $s>t$ the same bound holds, because $\norm{U_2^s\1_S}_\infty\le\norm{U_2^t\1_S}_\infty$. Altogether $\sum_i\E X_i=O(\chi n^{F+8})$.

We need a bound that holds conditionally on $\cG$. The quantities $e^{X_i/M_0}-1$ are nonnegative and depend on one variable each, and the factors $\Delta_i$ in~\eqref{eq:lllmoment} are at most $2$. Since $e^x-1\le2x$ on $[0,1]$,
\[
  \E\Bigl[\exp\Bigl(\sum_i\frac{X_i}{M_0}\Bigr)\,\Big|\,\cG\Bigr]\le\prod_i\Bigl(1+2\,\E\bigl(e^{X_i/M_0}-1\bigr)\Bigr)\le\exp\Bigl(\frac4{M_0}\sum_i\E X_i\Bigr).
\]
By Markov's inequality, the conditional probability of $\sum_iX_i>\frac12\chi n^{F+15}$ is at most
\[
  \exp\bigl(-\chi n^{F+15}/(4M_0)\bigr)\le e^{-n^2}.
\]
Since there are only $2^{O(n)}$ rows, some state in $\cG$ satisfies the opposite inequality for all rows. Together with~\eqref{eq:accmass} for the set $S$ itself this gives~\eqref{eq:Dmass}.

\step{Simple connections}
If a connection visits a path twice, delete the part between the two visits, and repeat this until no path occurs twice. The remaining links are still links from exits to entries in sectors, and the levels of the remaining paths do not change. All estimates remain true for the smaller set of paths, and a path that occurred among the first $J_2$ steps from an end still does so.
\end{proof}

\subsection{The landmarks}\label{subsec:landmarks}
The \emph{landmarks} are the designated sides of all selected squares and all links of the connections of Lemma~\ref{lem:connections}. No end is used by two landmarks. Indeed, a source of a square uses its exit for the designated side, and its entry at most for the arrival of a connection; for targets it is the other way round. All other paths are used by one connection only.

\begin{lemma}[Landmarks can be reached]\label{lem:system}
The paths, the sectors and these landmarks form a level system with landmarks in the sense of Definition~\ref{def:system}, for the exponents $\frac a2$ and $B+1$, with suitable weights on the free ends. The conditions~\eqref{eq:accessA}, \eqref{eq:accessZ} and~\eqref{eq:accessupper} hold for the sets $A$ and $Z$ of Section~\ref{subsec:squares}, with $c=\frac13$ and $C=6$.
\end{lemma}

\begin{proof}
\step{The weights}
In every sector we remove the row and the column of each landmark, and thus equally many rows and columns. We apply Proposition~\ref{prop:removal} to the weight in Theorem~\ref{thm:levels}(ii). Links join paths at distance at most one, so~\eqref{eq:Dlocal} implies~\eqref{eq:removal} with $2(6J_2+4)$ in place of $c_0$. We get bistochastic weights on the free rows and columns that differ from the old ones by factors $1+o(1)$ only, with gap at least $\frac12n^{-B}$. For a bistochastic weight between rows and columns, the eigenvalues of the walk are the singular values of the matrix and their negatives, so the gap is one minus the second largest singular value. By Theorem~\ref{thm:levels}(i) no sector is empty. Every row has at least $n^a$ links, and at most $6J_2+4$ of them are removed, which leaves at least two free columns. This proves the first assertion. Let $P_*$ be the matrix of free passages.

\step{Reaching $A$}
Let $x$ be a path with free exit. Before the removal, the walks of $t$ steps from $x$ to $A$ have weight at least $\frac12\chi$, by~\eqref{eq:accinitial}. A walk that avoids $\Occ$ at the times $1,\dots,t-1$ is still possible, since the entries of the paths of $A$ are free, and its weight has changed by a factor $1+o(1)$. We show that the walks that meet $\Occ$ at time $j$ have weight $o(\chi)$, for each $j$ with $1\le j<t$.

If $j\le\frac t2$, the weight is at most $2\chi\cdot(P^j\1_{\Occ})(x)$ by~\eqref{eq:accinitial}. This is $o(\chi)$, because $\norm{P\1_{\Occ}}_\infty=O(n^{-a})$ by~\eqref{eq:Dlocal}.

If $j>\frac t2$ and $t-j\ge J_1$, we use $\norm{P^{t-j}\1_A}_\infty\le4n^{-E_0-5}$. This follows from~\eqref{eq:threescales}, since the last $J_1$ steps can only lead to a single square. With~\eqref{eq:Dmass} the weight is at most $4n^{-E_0-5}\cdot\chi n^{F+15}=o(\chi)$.

If $1\le t-j<J_1$, there are no such walks at all (Figure~\ref{fig:asymmetry}). The reason is that the walk arrives from lower levels, while the connection on this square leaves towards higher levels. Suppose that a walk ends at $u\in A$, a source in level $i$. At time $j$ it is in level $i-(t-j)$ and at distance less than $J_1$ from $u$. By Lemma~\ref{lem:connections}, the only occupied paths that close to the square of $u$ are those of the square itself and those of the first $J_2$ steps of the unique connection on this square, which starts in level $i+1$. Their levels are $i,i+1,\dots,i+1+J_2$. Since $1\le t-j<J_1$ and $k>10t+10J_2$, the level $i-(t-j)$ is not among them modulo $k$. Hence the walk is not in $\Occ$ at time $j$.

Since $t$ is fixed, the total loss is $o(\chi)$. This proves~\eqref{eq:accessA} with $c=\frac13$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\foreach \x/\n in {-3/{i-3},-2/{i-2},-1/{i-1},0/{i},1/{i+1},2/{i+2},3/{i+3},4/{i+4}}{
  \draw[gray!40] (1.35*\x,-.35)--(1.35*\x,1.65); \node at (1.35*\x,-.65) {$\n$};}
\foreach \y in {0,1.3}{\draw[line width=1.6pt,-{Latex[length=1.8mm]}] (0,\y)--(1.3,\y);}
\draw[gray,dashed] (0,0)--(0,1.3) (1.35,0)--(1.35,1.3);
\draw[gray!70!black,-{Latex[length=2mm]}] (-4.05,1.1)--(-2.7,1.45)--(-1.35,1.2)--(-.08,1.3);
\draw[add,-{Latex[length=2mm]}] (1.42,0)--(2.7,.2)--(4.05,-.1)--(5.4,.1);
\foreach \x/\y in {0/0,0/1.3,1.35/0,1.35/1.3}{\node[any] at (\x,\y) {};}
\node[above=3pt] at (0,1.6) {$s_1=u\in A$}; \node[below left] at (0,0) {$s_2$};
\node[above right] at (1.35,1.3) {$t_1$}; \node[below right] at (1.35,0) {$t_2$};
\node at (-2.7,1.8) {walk to $u$}; \node[blue!70!black] at (4.05,.5) {connection};
\end{tikzpicture}
\caption{A square of the first list. The numbers are the levels. Walks to $u$ arrive from lower levels, and the only connection on the square leaves towards higher levels. Close to the square they do not meet.}
\label{fig:asymmetry}
\end{figure}

\step{Reaching $Z$}
For~\eqref{eq:accessZ} we use the same argument for the reversed walk. The connection on a square of the second list arrives in the level $i$ of the sources, and its last $J_2$ steps are in the levels $i,i-1,\dots,i-J_2$. A reversed walk that ends at a target $v\in Z$ of this square, in level $i+1$, comes from higher levels. Finally,~\eqref{eq:accessupper} follows from~\eqref{eq:accinitial}: removing steps does not increase weights, and the corrections cost a factor $1+o(1)$ in each of at most $t$ steps.
\end{proof}

\subsection{One cycle}\label{subsec:onecycle}

\begin{proof}[Proof of Theorem~\ref{thm:joining}]
We apply Theorem~\ref{thm:landmarks} to the system of Lemma~\ref{lem:system}. The condition on $t$ holds since $\frac a2\cdot\frac t8>d+2$. We obtain links between the free ends such that, together with the landmarks, they form cycles through all paths, each of which contains a landmark.

\step{A connected graph}
Consider the graph whose vertices are the paths, and whose edges are the links of all these cycles and in addition all four sides of all selected squares. We claim that it is connected. The four paths of a square are connected with each other by its sides. Every connection links two squares: every square of the first two lists is linked to a principal square, and the principal squares form a chain. Therefore all landmarks belong to one component. As every cycle contains a landmark, there is only one component.

\step{Exchanges}
We now merge the cycles by exchanging sides of squares (Figure~\ref{fig:exchange}). From now on we regard the cycles as not oriented. During the process, the following remains true for every selected square: either its two designated sides are links of the present cycles, or its four paths lie on one cycle. This is clear at the beginning.

Suppose that there is more than one cycle. The graph above is connected, so some square has paths on two different cycles. Hence its designated sides $s_1t_1$ and $s_2t_2$ are links of two different cycles. Remove these two links. Each of the two cycles becomes a chain of paths. The first chain ends with the exit of $s_1$ and the entry of $t_1$, the second one with the exit of $s_2$ and the entry of $t_2$. The other two sides $s_1s_2$ and $t_1t_2$ of the square join the two chains to one cycle. One of the chains is now traversed backwards.

After this exchange, the four paths of the square lie on one cycle, and this remains true, since cycles are only merged. The other squares are disjoint from this one, so nothing changes for them. The graph above does not change either, because it contains all sides of the squares. Every end still has exactly one link. \emph{Only links are exchanged. The paths, and in particular the edges of $M$, are never touched.} Every exchange reduces the number of cycles by one. After finitely many exchanges there is thus a single cycle through all paths.

\step{Back to the cube}
Replace every vertex of this cycle by the corresponding path of $\cP'$. The two ends of a trivial path are at the same vertex $v$, and the cycle then simply passes through $v$. We obtain a connected graph on $V$, a priori with multiple edges, in which every vertex has degree two. If an edge of $Q_n$ occurred twice, then its two ends would form a component. As there are more than two vertices, this does not happen, and we have a Hamilton cycle of $Q_n$. It contains all edges of $\cP'$, and thus all edges of $\cP$.
\end{proof}

\begin{remark}\label{rem:orientation}
One might want to keep the orientations, so that every link of the final cycle leads from an exit to an entry. This is impossible in general, for instance if $M$ is perfect. Then every path of $\cP'$ begins and ends with a matching edge and has an odd number of edges, so its two ends have opposite parities. A link from an exit to an entry also joins opposite parities. Along a sequence of such links all exits therefore have the same parity. But exits of both parities exist, by Theorem~\ref{thm:levels}(i).
\end{remark}

\part*{Part III. Matchings that nearly fill a direction}
\section{A nearly full direction}\label{sec:nearlyfull}

In this section we prove Theorem~\ref{thm:nearlyfull}: a maximal matching $M$ of $Q_n$ is contained in a Hamilton cycle if some direction has fewer than $2^{n/1000}$ free edges and $n$ is large. From the rest of the paper the proof only uses the basic notation of Section~\ref{sec:cases} and the elementary edge bound of Lemma~\ref{lem:iso}. It also uses Hall's theorem and the following theorem of Fink on perfect matchings. Letters have a new meaning in this section.

\begin{theorem}[Fink~\cite{Fin07}]\label{thm:fink}
Let $d\ge2$, and let $\mathcal M$ be a partition of the vertex set of $Q_d$ into pairs, which need not be edges. Then there is a perfect matching $\mathcal R$ of $Q_d$ such that $\mathcal M\cup\mathcal R$ is a Hamilton cycle of the complete graph on the vertices of $Q_d$.
\end{theorem}

Let $s$ be a direction with $m<2^{n/1000}$ free edges. We call the edges of direction $s$ \emph{vertical} and all others horizontal. The two \emph{floors} are the half-cubes $\{x:x_s=0\}$ and $\{x:x_s=1\}$.

\emph{The idea.} Outside a small set $T$, all vertical edges belong to $M$. We divide the two floors into subcubes, using complementary sets of directions. Then every subcube of the lower floor is joined to every subcube of the upper floor by a vertical edge, and almost all these edges belong to $M$. Near $T$ we complete $M$ by hand to a set of paths that all leave the region around $T$. In each of the remaining subcubes we apply Fink's theorem, and this joins everything into one cycle. The only difficulty is to avoid cycles that stay inside $T$, where $M$ can be arbitrary. For this purpose we order the pieces of $M$ inside $T$ and only allow connections that go down in this order.

\subsection{The small set and the subcubes}\label{subsec:nfsetup}
Let $D$ be the set of the $2m$ ends of the free vertical edges. Divide the directions other than $s$ into two sets $J_0,J_1$ with $a_j=|J_j|\ge\frac n2-2$. We divide the floor $\{x_s=j\}$ into \emph{fibers}, the subcubes whose directions are $J_j$. The \emph{label} of a fiber in this floor is the common value of its coordinates in $J_{1-j}$.

For $j=0,1$ let $\Lambda_j\subseteq\{0,1\}^{J_{1-j}}$ be a connected set, in the cube with directions $J_{1-j}$, that contains the restrictions to $J_{1-j}$ of all points of $D$, in both floors. The union of a shortest path from each of these restrictions to $0$ is such a set, and we can thus achieve $|\Lambda_j|\le L:=2m(n+1)$. Let
\[
  W_j=\{x:x|_{J_{1-j}}\in\Lambda_j\},\qquad X_j=W_j\cap\{x_s=j\},\qquad X=X_0\cup X_1,\qquad T=W_0\cap W_1 .
\]
Then $X_j$ consists of entire fibers of the floor $j$, and $D\subseteq T\subseteq X$ (Figure~\ref{fig:nearlyfull}). The membership in $W_j$ does not depend on the coordinate $x_s$. The size of $T$ is
\[
  |T|=2|\Lambda_0||\Lambda_1|\le2L^2 .
\]

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\foreach \s/\n in {0/{floor $x_s=0$},6/{floor $x_s=1$}}{
 \begin{scope}[xshift=\s cm]
 \ifnum\s=0 \fill[blue!10] (0,.9) rectangle (3.6,1.6);\fi
 \ifnum\s=6 \fill[blue!10] (1.3,0) rectangle (2.0,2.7);\fi
 \fill[red!25] (1.3,.9) rectangle (2.0,1.6);
 \draw (0,0) rectangle (3.6,2.7);
 \ifnum\s=0 \foreach \y in {.3,.6,.9,1.2,1.6,1.9,2.2,2.45}{\draw[gray!60] (0,\y)--(3.6,\y);}\fi
 \ifnum\s=6 \foreach \x in {.35,.7,1.0,1.3,1.65,2.0,2.4,2.8,3.2}{\draw[gray!60] (\x,0)--(\x,2.7);}\fi
 \draw (1.3,.9) rectangle (2.0,1.6);
 \node at (1.65,1.25) {$T$}; \node at (1.8,-.35) {\n};
 \end{scope}}
\node[left] at (0,1.25) {$X_0$}; \node[above] at (7.65,2.7) {$X_1$};
\draw[arr] (.2,-.8)--(1.4,-.8) node[right]{$J_0$}; \draw[arr] (-.9,.2)--(-.9,1.4) node[above]{$J_1$};
\end{tikzpicture}
\caption{The two floors, with the coordinates in $J_0$ drawn horizontally and those in $J_1$ vertically. The fibers are horizontal lines in the lower floor and vertical lines in the upper floor. The sets $X_0$ and $X_1$ consist of few fibers. They overlap, seen from above, in the small set $T$, which contains all free vertical edges.}
\label{fig:nearlyfull}
\end{figure}

\begin{lemma}\label{lem:nfgeometry}
The sets $T$ and $X$ have the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every matching edge that meets $T$ is contained in $T$.
\item If $x\in X\setminus T$, then $xx^s\in M$ and $x^s\notin X$.
\item The complement of $X$ is a union of entire fibers, and all its vertices are matched vertically.
\end{enumerate}
\end{lemma}

\begin{proof}
A vertex outside $D$ is matched vertically, while a covered vertex $x\in D$ is matched horizontally. Its partner is then matched horizontally as well, and therefore belongs to $D\subseteq T$. This proves (i), since $T$ contains $D$ and is invariant under $x\mapsto x^s$. For (ii), let $x\in X_j\setminus T$. Then $x\notin W_{1-j}$, so $x\notin D$ and $xx^s\in M$. The vertex $x^s$ lies in the other floor and is not in $W_{1-j}$, so it is not in $X$. Part (iii) is clear, since $D\subseteq X$.
\end{proof}

\subsection{It suffices to deal with $X$}\label{subsec:nfreduction}

\begin{lemma}\label{lem:nfclose}
Let $Z$ be a set of free edges with both ends in $X$. Suppose that every vertex of $X$ has degree two in $F=M\cup Z$, and that no component of $F$ is contained in $X$. Then $M$ is contained in a Hamilton cycle.
\end{lemma}

\begin{proof}
Outside $X$ all vertices have degree one in $F$, and their edges are vertical. Choose a perfect matching $\mathcal R_A$ of every fiber $A$ outside $X$, by edges of $A$. Then $F$ together with all $\mathcal R_A$ is a union of disjoint cycles that covers all vertices.

We modify the matchings $\mathcal R_A$, one fiber after the other. Remove $\mathcal R_A$. The vertices of $A$ now have degree one, and all others have degree two. The components that meet $A$ are therefore paths, their ends are precisely the vertices of $A$, and they define a partition $\mathcal M_A$ of $A$ into pairs. The dimension of $A$ is at least $\frac n2-2\ge2$. By Theorem~\ref{thm:fink} there is a perfect matching $\mathcal R_A'$ of the cube $A$ such that $\mathcal M_A\cup\mathcal R_A'$ is a single cycle through $A$. Replace $\mathcal R_A$ by $\mathcal R_A'$. Now all vertices of $A$ lie on the same cycle. Vertices that were on the same cycle before are still on the same cycle. When all fibers have been treated, each of them is thus contained in a single cycle.

Let $A$ be a fiber of the floor $1$ with label $\lambda\notin\Lambda_1$, and $A'$ a fiber of the floor $0$ with label $\lambda'\notin\Lambda_0$. Consider the vertical edge between the points with coordinates $\lambda$ in $J_0$ and $\lambda'$ in $J_1$. Its ends are outside $X$, so it belongs to $M$, and it joins $A$ to $A'$. For $n$ large $|\Lambda_j|\le L<2^{a_{1-j}}$, so there are such fibers in both floors. Hence all fibers outside $X$ are contained in one cycle. A vertex of $X$ lies on this cycle too, because its component in $F$ contains a vertex outside $X$. There is thus only one cycle.
\end{proof}

If $m=0$, then $X=\emptyset$, and Lemma~\ref{lem:nfclose} with $Z=\emptyset$ proves Theorem~\ref{thm:nearlyfull}. We may therefore assume $m\ge1$. It remains to find the set $Z$. Every vertex of $X\setminus T$ has its vertical matching edge, which leaves $X$. Consequently a component of $M\cup Z$ inside $X$ is contained in $T$.

\subsection{Balancing the two floors}\label{subsec:nfbalance}
Except for a few vertical edges that we choose now, all edges of $Z$ will be horizontal. For this we need as many even as odd ends in each floor.

There are as many even as odd uncovered vertices. Hence there are a floor $j_*$ and an integer $e\ge0$ such that the floor $j_*$ contains $e$ more even than odd uncovered vertices, and the other floor contains $e$ more odd than even ones. Consider the even uncovered vertices in the floor $j_*$ and the odd ones in the other floor. There are at least $2e$ of them. Let $I$ consist of $\lfloor a_j/2\rfloor$ directions of $J_j$, for $j=0$ and $j=1$, and let $\chi(x)=\sum_{i\in I}x_i$ modulo two. One of the two values of $\chi$, which we call $p$, is taken at least $e$ times on these vertices. Let $U_*$ be a set of $e$ of them with $\chi=p$. The edges $xx^s$ with $x\in U_*$ are free, and they are disjoint because $U$ is independent. Let
\[
  H=M\cup\{xx^s:x\in U_*\},\qquad\beta(x)=2-\deg_H(x),\qquad U_*^s=\{x^s:x\in U_*\}.
\]
A vertex $x^s$ with $x\in U_*$ is covered, so $\beta(x^s)=0$ and $\beta(x)=1$. Hence $\beta(x)=1+\1_{\{x\in U\}}-\1_{\{x\in U_*\cup U_*^s\}}$ for all $x$.

\begin{lemma}\label{lem:nfbalance}
With this choice of $U_*$ the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All elements of $U_*\cup U_*^s$ in the floor $j_*$ are even, all those in the other floor are odd, and $\sum_{x\in X_j}\sigma_x\beta(x)=0$ for $j=0,1$.
\item For $x\in X_j$, call a direction $i\in J_j$ \emph{available} at $x$ if $xx^i$ is free and $\chi(x^i)\ne p$. At least $\frac n4-4$ directions are available at $x$. For an available direction $i$ we have $\beta(x^i)\ge1$ and $x^i\notin U_*$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The first assertion follows from the choice of $U_*$, because $x$ and $x^s$ have opposite parities. As $X_j$ consists of entire fibers, $\sum_{X_j}\sigma_x=0$. All uncovered vertices belong to $D\subseteq X$, so all uncovered vertices of a floor are counted. In the floor $j_*$, they contribute $e$ to the sum, and the $e$ vertices of $U_*\cup U_*^s$ in this floor contribute $-e$. In the other floor all signs are reversed.

(ii) We have $\chi(x^i)=\chi(x)$ if and only if $i\notin I$. At least $\lfloor a_j/2\rfloor$ directions $i\in J_j$ therefore satisfy $\chi(x^i)\ne p$, and at most one of them is that of a matching edge. If $\beta(y)=0$, then $y\in U_*^s$, so $\chi(y)=p$, as $s\notin I$. The elements of $U_*$ also satisfy $\chi=p$.
\end{proof}

\subsection{Pieces and their order}\label{subsec:nfpieces}
By Lemma~\ref{lem:nfgeometry}(i), every component of $H$ that meets $T$ is contained in $T$. We call these components \emph{pieces}. By Lemma~\ref{lem:nfbalance}(i), a piece is a matching edge, or an uncovered vertex outside $U_*$, or a path $x,x^s,y$ with $x\in U_*$ and $x^sy\in M$; here $y\notin U_*^s$ since $y$ has the wrong parity. Every piece has two ends, the vertices with $\beta\ge1$; an uncovered vertex outside $U_*$ counts as both ends of its piece. Two different ends of a piece in the same floor have opposite parities.

We orient every piece from one of its ends, the \emph{entry}, to the other one, the \emph{exit}, and we color it red or blue. Let $h=\lfloor n/80\rfloor$.

\begin{lemma}[Colors]\label{lem:nfcolors}
For $n$ large, orientations and colors can be chosen such that for every $x\in T$ at least $2h$ available directions lead outside $T$ or to a red exit, and at least $2h$ available directions lead outside $T$ or to a blue entry.
\end{lemma}

\begin{proof}
Choose orientations and colors at random, independently and uniformly. Let $x\in T$. If at least $2h$ available directions lead outside $T$, there is nothing to prove. Otherwise more than $\frac n4-4-2h$ of them lead to ends of pieces. These ends lie in the same floor and have the same parity, so they belong to different pieces. Each of them is a red exit with probability at least $\frac14$, independently. Let $\xi$ be the number of red exits among them. Then $\E2^{-\xi}\le(\frac78)^{n/4-4-2h}$, and by Markov's inequality
\[
  \Prob(\xi<2h)\le2^{2h}\bigl(\tfrac78\bigr)^{n/4-4-2h}\le2^{-n/60}
\]
for $n$ large. The same bound holds for blue entries, and there are $2|T|\le4L^2\le2^{n/400}$ events to be avoided.
\end{proof}

\begin{lemma}[Order]\label{lem:nforder}
For $n$ large, the blue pieces can be numbered $\mathsf B_1,\mathsf B_2,\dots$ such that from the exit of every $\mathsf B_r$ at least $h$ available directions lead outside $T$ or to the entry of some $\mathsf B_{r'}$ with $r'<r$. The red pieces can be numbered $\mathsf R_1,\mathsf R_2,\dots$ such that from the entry of every $\mathsf R_r$ at least $h$ available directions lead outside $T$ or to the exit of some $\mathsf R_{r'}$ with $r'<r$.
\end{lemma}

\begin{proof}
Number the blue pieces one by one. Suppose that at some moment none of the remaining pieces can be chosen, and let $S$ be the set of their ends. From each of their exits, at least $2h$ available directions lead outside $T$ or to blue entries, and fewer than $h$ lead outside $T$ or to pieces that are already numbered. More than $h$ of them therefore lead to $S$. At least half of the elements of $S$ are exits. By Lemma~\ref{lem:iso},
\[
  \tfrac12h|S|\le\sum_{x\in S}\#\{\text{neighbors of $x$ in }S\}\le|S|\log_2|S| ,
\]
and hence $|S|\ge2^{h/2}$. For $n$ large this is more than $|T|$, a contradiction. For the red pieces, exchange entries and exits.
\end{proof}

We arrange all pieces in one order, from bottom to top: first $\mathsf B_1,\mathsf B_2,\dots$, and then the red pieces in reverse order, $\dots,\mathsf R_2,\mathsf R_1$ (Figure~\ref{fig:ladder}). The new edges will lead from the exit of a piece to the entry of a lower one, or out of $T$. Then no cycle can close inside $T$.

For this argument it is essential that every piece uses its exit only once. An uncovered vertex is the entry and the exit of its piece at the same time, and we have to keep these two roles apart. We therefore give every vertex $x\in X$ exactly $\beta(x)$ \emph{copies}. Every copy of a vertex of $T$ is either an entry or an exit. An uncovered vertex in $T\setminus U_*$ has one copy of each kind.

\begin{definition}\label{def:compatible}
Let $x,y\in X_j$ be joined by a free edge. A copy of $x$ and a copy of $y$ are \emph{compatible} if $x\notin T$, or $y\notin T$, or one of the two copies is the exit of a piece and the other one is the entry of a \emph{strictly lower} piece.
\end{definition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\footnotesize}]
\begin{scope}
\foreach \y/\n/\c in {0/{$\mathsf B_1$}/blue!12,.55/{$\mathsf B_2$}/blue!12,1.1/{$\mathsf B_3$}/blue!12,2.0/{$\mathsf R_3$}/red!14,2.55/{$\mathsf R_2$}/red!14,3.1/{$\mathsf R_1$}/red!14}{
  \fill[\c,rounded corners=2pt] (0,\y-.17) rectangle (2.0,\y+.17); \node at (-.4,\y) {\n};
  \draw[gray!70!black,-{Latex[length=1.6mm]}] (.35,\y)--(1.65,\y);}
\node at (1,1.58) {$\vdots$};
\draw[add,-{Latex[length=1.8mm]}] (1.75,3.1) .. controls (2.7,2.2) and (2.4,1.2) .. (.35,1.0);
\draw[add,-{Latex[length=1.8mm]}] (1.75,1.1) .. controls (2.5,.7) and (2.2,.35) .. (.35,.12);
\draw[add,-{Latex[length=1.8mm]}] (1.75,0)--(3.2,0) node[right,black]{out of $T$};
\node at (1.0,-.75) {(a) the order of the pieces};
\end{scope}
\begin{scope}[xshift=8.3cm,yshift=1.55cm]
\coordinate (z) at (0,1.5); \coordinate (a) at (-1.3,.75); \coordinate (b) at (-1.3,-.35); \coordinate (c) at (1.3,.75); \coordinate (d) at (1.3,-.35); \coordinate (w) at (0,-1.1);
\draw[mat] (a)--(b); \draw[mat] (c)--(d);
\draw[add,-{Latex[length=1.8mm]}] (z)--(a); \draw[add,-{Latex[length=1.8mm]}] (z)--(c); \draw[add,-{Latex[length=1.8mm]}] (b)--(w); \draw[add,-{Latex[length=1.8mm]}] (d)--(w);
\node[ev] at (z) {}; \node[od] at (a) {}; \node[ev] at (b) {}; \node[od] at (c) {}; \node[ev] at (d) {}; \node[od] at (w) {};
\node[above=2pt] at (z) {$000$}; \node[left=2pt] at (a) {$100$}; \node[left=2pt] at (b) {$110$}; \node[right=2pt] at (c) {$001$}; \node[right=2pt] at (d) {$101$}; \node[below=2pt] at (w) {$111$};
\node at (0,-2.3) {(b) why copies are needed};
\end{scope}
\end{tikzpicture}
\caption{(a) Blue pieces are below red ones, and new edges lead downwards or out of $T$. (b) A copy of $Q_3$ in one floor, with two matching edges and the uncovered vertices $000$ and $111$. The order from top to bottom is $000$, the two matching edges, $111$. All four new edges go down, but they close a cycle. The vertex $000$ has used its exit twice and $111$ its entry twice. With one entry copy and one exit copy for each of them, this is impossible.}
\label{fig:ladder}
\end{figure}

\begin{lemma}\label{lem:nfallowed}
Compatibility has the following two properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every copy of a vertex $x\in X_j$ there are at least $h$ directions $i\in J_j$ such that it is compatible with a copy of $x^i$.
\item Suppose that for $j=0,1$ the copies of the vertices of $X_j$ can be divided into pairs of compatible copies. Let $N_j$ be the set of the edges of $Q_n$ given by these pairs. Then $Z=\{xx^s:x\in U_*\}\cup N_0\cup N_1$ satisfies the assumptions of Lemma~\ref{lem:nfclose}.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $x\notin T$, then every available direction will do, by Lemma~\ref{lem:nfbalance}(ii). Let $x\in T$. An available direction that leads outside $T$ will do as well. All blue pieces are below all red ones. For the exit of a red piece and for the entry of a blue piece, the claim therefore follows from Lemma~\ref{lem:nfcolors}. For the exit of a blue piece and the entry of a red piece it follows from Lemma~\ref{lem:nforder}; note that $\mathsf R_{r'}$ is above $\mathsf R_r$ if $r'<r$.

(ii) The two copies of an uncovered vertex are not paired with two copies of the same vertex, since this vertex would be uncovered too. Different pairs thus give different edges, and every vertex of $X$ has degree two in $M\cup Z$. Suppose that a component of $M\cup Z$ is contained in $X$. Then it is contained in $T$, by Lemma~\ref{lem:nfgeometry}(ii), and it is a union of pieces. Consider the exit copy of its lowest piece. It is paired with a compatible copy of some vertex $y$. If $y\notin T$, then the component is not contained in $T$. If $y\in T$, then the other copy is the entry of a strictly lower piece, because an exit copy is not an entry. Both cases are impossible.
\end{proof}

\subsection{The perfect matchings}\label{subsec:nfhall}

\begin{lemma}\label{lem:nfhall}
For $n$ large and $j=0,1$, the copies of the vertices of $X_j$ can be divided into pairs of compatible copies.
\end{lemma}

Lemmas~\ref{lem:nfhall}, \ref{lem:nfallowed} and~\ref{lem:nfclose} together prove Theorem~\ref{thm:nearlyfull}. The proof of Lemma~\ref{lem:nfhall} applies Hall's theorem. A violating set cannot be small, because it would have to span too many edges. If it is large, then in each fiber it must contain nearly nothing or nearly everything, and by connectedness this must be the same in all fibers.

\begin{proof}
Fix $j$ and let $a=a_j$ and $\rho=4n|T|$. By Lemma~\ref{lem:nfbalance}(i) there are as many even as odd copies in $X_j$, where a copy has the parity of its vertex. Compatible copies have opposite parities. Now suppose that the assertion is false. By Hall's theorem there is a set $\mathcal A$ of even copies such that the set $\mathcal N$ of all copies compatible with an element of $\mathcal A$ satisfies $|\mathcal N|<|\mathcal A|$. Let $\mathcal A^*$ be the set of odd copies outside $\mathcal N$. The copies compatible with elements of $\mathcal A^*$ are not in $\mathcal A$, so there are fewer than $|\mathcal A^*|$ of them. This means that $\mathcal A^*$ violates the condition in Hall's theorem as well.

\step{Violating sets are large}
Let $A$ and $N$ be the sets of vertices that carry copies in $\mathcal A$ and in $\mathcal N$. Then $|N|<|\mathcal A|\le2|A|$, so $S=A\cup N$ has fewer than $3|A|$ elements. By Lemma~\ref{lem:nfallowed}(i) and Lemma~\ref{lem:iso},
\[
  h|A|\le\tfrac12|S|\log_2|S|\le\tfrac32|A|\log_2(3|A|).
\]
It follows that $3|\mathcal A|\ge2^{2h/3}$, and $|\mathcal A|>2^{n/130}$ for $n$ large. In the same way $|\mathcal A^*|>2^{n/130}$.

\step{Nearly empty or nearly full}
For a fiber $\Phi\subseteq X_j$ let $A_\Phi$ and $N_\Phi$ be the sets of vertices of $\Phi\setminus T$ whose copies are in $\mathcal A$ and in $\mathcal N$; outside $T$ every vertex has one copy. A vertex $x\in A_\Phi$ is matched vertically. For $i\in J_j$ the edge $xx^i$ is therefore free, and since $x\notin T$ the copy of $x$ is compatible with every copy of $x^i$. Hence $x^i\in N_\Phi\cup T$. For a fixed $i$ this gives $|N_\Phi|\ge|A_\Phi|-|T\cap\Phi|$. We add these inequalities over all fibers of $X_j$ except one fiber $\Phi$. Since $|\mathcal N|<|\mathcal A|$, and since $T$ carries at most $2|T|$ copies,
\begin{equation}\label{eq:nffiber}
  |N_\Phi|\le|A_\Phi|+3|T| .
\end{equation}
Let $N'$ be the set of all neighbors of $A_\Phi$ in $\Phi$. It is contained in $N_\Phi\cup T$, so $|N'|\le|A_\Phi|+4|T|$. All edges of $\Phi$ that leave $A_\Phi\cup N'$ start in $N'$, and their number is $a|N'|-a|A_\Phi|\le\rho$. By Lemma~\ref{lem:iso}, a set of at most half of the vertices of $\Phi$ is left by at least as many edges as it has elements. Therefore $A_\Phi\cup N'$ or its complement in $\Phi$ has at most $\rho$ elements. In the second case $|N'|\le2^{a-1}$ gives $|A_\Phi|\ge2^{a-1}-\rho$. Hence
\[
  |A_\Phi|\le\rho\quad\text{(\emph{nearly empty})}\qquad\text{or}\qquad|A_\Phi|\ge2^{a-1}-\rho\quad\text{(\emph{nearly full})}.
\]

\step{Conclusion}
There are at most $L$ fibers in $X_j$, and $L\rho+2|T|\le2^{n/200}$ for $n$ large. If all fibers were nearly empty, then $|\mathcal A|\le L\rho+2|T|$, contrary to the first step. Suppose that all are nearly full. In every fiber $\Phi$ we have $|N'|\ge|A_\Phi|\ge2^{a-1}-\rho$, so at most $\rho$ odd vertices of $\Phi$ are outside $N'$. An odd vertex of $\Phi\setminus T$ whose copy is in $\mathcal A^*$ is not in $N_\Phi$, and hence not in $N'$. This gives $|\mathcal A^*|\le L\rho+2|T|$, again a contradiction. Since $\Lambda_j$ is connected, there are therefore two adjacent fibers $\Phi$ and $\Phi'$ in $X_j$, that differ in one direction $i\in J_{1-j}$, such that $\Phi$ is nearly full and $\Phi'$ is nearly empty. For $x\in A_\Phi$ the edge $xx^i$ is horizontal and free, and as before $x^i\in N_{\Phi'}\cup T$. Hence $|N_{\Phi'}|\ge2^{a-1}-\rho-|T|$. For $n$ large this is impossible, since~\eqref{eq:nffiber} gives $|N_{\Phi'}|\le\rho+3|T|$.
\end{proof}

\part*{Complements}
\section{Formal verification}\label{sec:formal}

The proof has been formalized in Lean~4~\cite{Lean4}, a proof assistant, with the library Mathlib~\cite{mathlib20}. The text above does not depend on the formalization, and it can be read without it. The two were developed together, both with extensive use of AI systems (see the declaration at the end of the paper), and several proofs in this paper were rewritten after their formal versions, because these were simpler or more complete. The formalization is therefore a second check of the written proof, but not an independent one.

The formal version of Theorem~\ref{thm:main} is written with notions of Mathlib only: simple graphs, matchings, and Hamilton cycles in the graph on $\{0,1\}^n$ in which two vertices are adjacent if they differ in exactly one coordinate. It asserts the existence of $n_0$ such that for every $n\ge n_0$ and every matching of this graph there is a Hamilton cycle that contains all edges of the matching. The statement consists of three short definitions in a file that imports nothing but Mathlib (Appendix~\ref{app:leanguide}).

This statement is proved without further hypotheses. The formal proof follows the structure of this paper,
with the same three cases and the same threshold $2^{n/1000}$ between them. The general theorems that we quote are contained in Mathlib or proved as well, in the form in which they are used, among them Fink's theorem on perfect matchings, which we use in Section~\ref{sec:nearlyfull}. The proof depends on the three standard axioms of Mathlib (propositional extensionality, choice, and quotient soundness) and on no others.

A reader who wants to rely on the formalization has to check that the formal statement expresses Theorem~\ref{thm:main}, and has to trust the kernel of Lean. The formalization does not certify this text. In particular, it does not guarantee that the intermediate statements of this paper and their formal counterparts say the same thing.
For the statements listed in Appendix~\ref{app:leanguide}, such a comparison was made by an AI system, in earlier versions of this text and of the code with the same main statements. For about thirty of them it was repeated in the present versions. The differences that were found are listed there. No person has repeated the comparison.

The formal proof is contained in the Lean project that accompanies this article. The project is available under the Apache License~2.0. The code was written for version \leanversion{} of Lean and of Mathlib. The script \lean{file-check} of the project compiles the code and checks the formal statement and the list of axioms. The file \lean{file-article} gives, for each statement of Appendix~\ref{app:leanguide}, the file that contains its formal version.

The list of axioms alone is not a complete check, because it does not reveal a declaration that was added to the code without being examined by the kernel. To exclude this, one can submit the compiled code to the kernel once more, with the program \texttt{leanchecker} that comes with Lean: the command \leankernelcommand, followed by the name of a module, examines this module. It should be run for one module after the other, since it treats all modules whose names begin with the given name at the same time.
In a run of this kind on the present code, every module that contains a declaration was accepted. The compiled files of Mathlib were taken as they are, and no independent implementation of the kernel was used.

\section{Concluding remarks}\label{sec:remarks}

\emph{The threshold.} We made no attempt to compute $n_0$. Appendix~\ref{app:constants} shows why it is enormous. The reserve needs a ratio below $q^{50}$ with $q$ about $n^{-1/100000}$, and at several places a constant factor has to be smaller than a power of $n$ with a comparably small exponent. Already the inequality $n^\kappa\ge100$ means that $n\ge10^{200000}$. In addition the number of levels depends on all exponents chosen before. The fixed point argument in Lemma~\ref{lem:optimum} is not constructive, but it is applied to each matching separately and has no influence on $n_0$.

\emph{Small dimensions.} The methods of this paper say nothing about small $n$. Closing the gap between the dimensions treated by other methods and our threshold would require new ideas, and even a moderate explicit threshold would be interesting.

\emph{Prescribed pairs that are not edges.} Fink's theorem~\cite{Fin07} on perfect matchings holds for pairs of vertices that need not be adjacent. We use in an essential way that the matching consists of edges of the cube, for instance when we translate it in Section~\ref{sec:reserve}. We do not know whether our approach extends to partial matchings of the complete graph on $\{0,1\}^n$.

\emph{Hamilton paths.} One can ask for Hamilton paths with prescribed ends that contain a given matching; see~\cite{GNS18,FH26} for results and conjectures. The final part of our proof leaves much freedom in the choice of the links, but we have not pursued this question.

\emph{Algorithms.} Most steps of the proof are random choices that can be made algorithmic, or solutions of linear programs of size $2^{O(n)}$. We have not tried to turn the proof into an efficient algorithm.

\appendix
\section{Standard tools, with proofs}\label{app:tools}

This appendix contains the proofs that were postponed, standard facts in the form in which we use them, and in Appendix~\ref{app:removal} a proposition that is used at several places of the paper.

\subsection{Edges of the cube}\label{app:isoperimetry}

\begin{lemma}\label{lem:iso}
A set of $s\ge1$ vertices of a cube spans at most $\frac12s\log_2s$ edges.
\end{lemma}

This is classical~\cite{Har64,Hart76}; see also~\cite{RR19}. Here is a short proof.

\begin{proof}
We use induction on the dimension. Split the cube along a coordinate, and let $\alpha\le\beta$ be the sizes of the two parts of the set. There are at most $\alpha$ edges between the two parts. So it suffices to show that
\[
  \alpha\log_2\alpha+\beta\log_2\beta+2\alpha\le(\alpha+\beta)\log_2(\alpha+\beta),
\]
with $0\log_20=0$. After division by $\alpha+\beta$ this becomes $-x\log_2x-(1-x)\log_2(1-x)\ge2x$ for $x=\frac\alpha{\alpha+\beta}\in[0,\frac12]$. The left-hand side is concave, and equality holds at $0$ and at $\frac12$.
\end{proof}

\subsection{Concentration}\label{app:concentration}
McDiarmid's inequality~\eqref{eq:mcdiarmid} is proved in~\cite{McD89}. It goes back to the work of Hoeffding~\cite{Hoe63} and Azuma~\cite{Azu67}.

\begin{proof}[Proof of Lemma~\ref{lem:smallsums}]
Let $X$ be one of the terms, with $0\le X\le h$. By convexity $e^{tX}\le1+\frac Xh(e^{th}-1)$, so
\[
  \log\E e^{t(X-\E X)}\le\frac{\E X}h\bigl(e^{th}-1-th\bigr)\le\E X\cdot t^2h\qquad\text{if }|th|\le\tfrac12 ,
\]
because $e^z-1-z\le z^2$ for $|z|\le\frac12$. Multiplying over the independent terms and using $\E S\le1$ we get $\E e^{t(S-\E S)}\le e^{t^2h}$. Take $t=\pm\frac u{2h}$, which is allowed since $u\le1$. Markov's inequality bounds the probability of each of the events $\pm(S-\E S)>u$ by $\exp(-\frac{u^2}{2h}+\frac{u^2}{4h})$.
\end{proof}

\subsection{The local lemma with conditioning}\label{app:lll}
The Lov\'asz local lemma~\cite{EL75,Spe77} is needed in the following form, which also bounds probabilities conditionally on the absence of all unwanted events. The conditional bound is well known; see~\cite{HSS11}.

\begin{lemma}\label{lem:lll}
Let $(B_i)$ be a finite family of events, each defined by some of the variables of a family of independent random variables. Let $\Nb(i)$ be the set of all $j\ne i$ such that $B_i$ and $B_j$ use a common variable. Suppose that there are numbers $x_i\in[0,1)$ with
\[
  \Prob(B_i)\le x_i\prod_{j\in\Nb(i)}(1-x_j).
\]
Then the event $\cG$ that no $B_i$ occurs has positive probability. If an event $A$ shares variables only with the $B_i$, $i\in I_A$, then
\begin{equation}\label{eq:lllcond}
  \Prob(A\mid\cG)\le\Prob(A)\prod_{i\in I_A}(1-x_i)^{-1}.
\end{equation}
If $Z_1,Z_2,\dots$ are finitely many nonnegative random variables with finite ranges, and $\Delta_i$ is the product of $(1-x_j)^{-1}$ over all $B_j$ that share a variable with $Z_i$, then
\begin{equation}\label{eq:lllmoment}
  \E\Bigl[\prod_i(1+Z_i)\,\Big|\,\cG\Bigr]\le\E\prod_i(1+\Delta_iZ_i).
\end{equation}
\end{lemma}

\begin{proof}
For a set $I$ of indices let $\cG_I$ be the event that no $B_j$ with $j\in I$ occurs. We show by induction on $|I|$ that $\Prob(\cG_I)>0$ and $\Prob(B_i\mid\cG_I)\le x_i$ for $i\notin I$. Let $I'=I\setminus\Nb(i)$. The event $B_i$ is independent of $\cG_{I'}$, so
\[
  \Prob(B_i\mid\cG_I)\le\frac{\Prob(B_i\mid\cG_{I'})}{\Prob(\cG_I\mid\cG_{I'})}=\frac{\Prob(B_i)}{\Prob(\cG_I\mid\cG_{I'})}.
\]
Adding the conditions $j\in I\cap\Nb(i)$ one after the other, the induction hypothesis shows that the denominator is at least the product of the corresponding $1-x_j$. This proves the claim. The same quotient with $A$ in place of $B_i$ gives~\eqref{eq:lllcond}. For~\eqref{eq:lllmoment}, expand the product and write each $Z_i$ as an integral of indicators of the events $\{Z_i>s\}$. For a product of such indicators with $i\in I$, the factor in~\eqref{eq:lllcond} is at most $\prod_{i\in I}\Delta_i$.
\end{proof}

\subsection{Flows and roundings}\label{app:flows}
For a capacity function $c$ on the edges of a graph and a set $I$ of vertices, $c[I]$ is the sum of the capacities of the edges with both ends in $I$.

\begin{lemma}[Cut criterion]\label{lem:cut}
Let $H$ be a finite bipartite graph with classes $V^+,V^-$. Let demands $d_v\ge0$ with $d(V^+)=d(V^-)$ and capacities $c_e\in[0,\infty]$ be given. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a weight on $H$ with degrees $d$ that is at most $c$.
\item For every set $I$ of vertices, $\sum_{v\in I}d_v-\frac12\sum_vd_v\le c[I]$.
\item For every $J\subseteq V^-$, $\ \sum_{v\in J}d_v\le\sum_{v\in V^+}\min\bigl(d_v,\sum_{u\in J}c_{vu}\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Join a source to every $v\in V^+$ with capacity $d_v$ and every $v\in V^-$ to a sink with capacity $d_v$, and direct the edges of $H$ from $V^+$ to $V^-$. Property (i) says that there is a flow of value $d(V^+)$. By the max-flow min-cut theorem~\cite{FF56} this holds if and only if every cut has at least this capacity. A cut is given by the set $I_+\subseteq V^+$ on the side of the source and the set $J\subseteq V^-$ on the side of the sink. Its capacity is
\[
  d(V^+\setminus I_+)+c[I_+\cup J]+d(V^-\setminus J).
\]
Since $d(V^+)=d(V^-)=\frac12d(V)$, the condition that this is at least $d(V^+)$ is (ii) for $I=I_+\cup J$. For fixed $J$, minimizing over $I_+$ separately for each vertex of $V^+$ gives (iii).
\end{proof}

\begin{lemma}[Rounding]\label{lem:rounding}
Let $f\ge0$ be a weight on a finite bipartite graph and let $h>0$. Then all values and all degrees of $f$ can be rounded simultaneously to multiples of $h$, each of them to one of the two neighboring multiples. Values and degrees that are multiples of $h$ do not change.
\end{lemma}

\begin{proof}
Divide by $h$, so that $h=1$. As in the previous proof, regard $f$ as a flow from a source to a sink, whose values on the additional arcs are the degrees of $f$, and add an arc from the sink to the source to obtain a circulation. If some value is not an integer, consider the arcs with nonintegral values. By conservation, no vertex lies on exactly one such arc, so they contain a cycle, if we ignore directions. Increase the values along the arcs that are traversed forwards and decrease them along the others by the same amount, until some value becomes an integer. No value leaves the interval between its two neighboring integers. Repeat this.
\end{proof}

In particular, every bistochastic weight can be rounded, with $h=1$, to a perfect matching of its support.

\subsection{Multipliers}\label{app:multipliers}

\begin{proof}[Proof of Lemma~\ref{lem:multipliers}]
Let $I_*\subseteq I_1$ be the set of inequalities that hold with equality at $x_*$. Let $\mathcal K$ be the cone of all combinations of the $a_j$, $j\in I_0\cup I_*$, with nonnegative coefficients for $j\in I_*$. This is the set of nonnegative combinations of the finite family formed by $\pm a_j$, $j\in I_0$, and $a_j$, $j\in I_*$.

The cone $\mathcal K$ is closed. Indeed, in a nonnegative combination we can achieve that the vectors with positive coefficients are linearly independent: otherwise subtract a suitable multiple of a linear relation until a coefficient vanishes, and repeat. Hence $\mathcal K$ is a finite union of images of closed orthants under injective linear maps.

Suppose that $c\notin\mathcal K$. Let $p$ be the point of $\mathcal K$ closest to $c$, and let $g=c-p\ne0$. Moving from $p$ along $sp$, $s\ge0$, gives $\ip gp=0$. Moving along $p+su$ with $u\in\mathcal K$ and $s\ge0$ gives $\ip gu\le0$. Consequently $\ip{a_j}g=0$ for $j\in I_0$, $\ip{a_j}g\le0$ for $j\in I_*$, and $\ip cg=\norm g^2>0$. For small $s>0$, the point $x_*+sg$ satisfies all constraints and has a larger objective, a contradiction. Hence $c\in\mathcal K$. Put $y_j=0$ for $j\in I_1\setminus I_*$.
\end{proof}

Brouwer's fixed point theorem~\cite{Bro11} is used in Lemma~\ref{lem:optimum} for a box $\prod_e[0,\bar\alpha_e]$. Factors with $\bar\alpha_e=0$ can be omitted, and a box with positive side lengths is homeomorphic to a ball.

\subsection{Proof of the Poincar\'e inequality with relays}\label{app:relay}

\begin{proof}[Proof of Lemma~\ref{lem:relay}]
We write $\nu=n_\Lambda\le n$ for the dimension of $\Lambda$, and $\En=\En_\Omega(g)$. For every vertex $x\in\Lambda$ choose a relay $r(x)\in A_x$, and put $\hat g(x)=g_{r(x)}$. We first bound the variation of $\hat g$, which is defined on all of $\Lambda$. Then we return to $g$. For functions $f$ on $\Lambda$ let $\norm f^2=\sum_\Lambda f^2$.

\step{Good pairs}
Let $\{x,x^i\}$ be a good pair. By (i) and (ii), $r(x)$ and $r(x^i)$ are joined in $H$ by a path with at most $2s_0+1$ edges. Every edge of this path has an end above a vertex at distance at most $\rho_0$ from $x$ or $x^i$. Conversely, a given edge of $H$ is used for at most $2\nu(\nu+1)^{\rho_0}$ good pairs, because a ball of radius $\rho_0$ has at most $(\nu+1)^{\rho_0}$ vertices. By the Cauchy--Schwarz inequality on each path, and since $\Omega\ge n^{-C}$,
\begin{equation}\label{eq:relaygood}
  \sum_{\{x,x^i\}\text{ good}}\bigl(\hat g(x)-\hat g(x^i)\bigr)^2\le(2s_0+1)\,2\nu(\nu+1)^{\rho_0}n^C\En\le n^{C+\rho_0+2}\En
\end{equation}
for $n$ large in terms of $s_0$ and $\rho_0$.

\step{Components of degree at least two}
Decompose $\hat g=\bar g_0+\sum_ia_i\chi_{\{i\}}+g''$, where $\bar g_0$ is the mean of $\hat g$ on $\Lambda$ and $g''$ collects the components $\chi_S$ with $|S|\ge2$. By~\eqref{eq:fourier}, the sum of $(\hat g(x)-\hat g(x^i))^2$ over all pairs is $\sum_S2|S|\norm{\hat g_S}^2$, where $\hat g_S$ is the component for $S$. The pairs that are not good form a matching by Lemma~\ref{lem:lists}(i), so they contribute at most $2\norm{\hat g-\bar g_0}^2$. Together with~\eqref{eq:relaygood},
\begin{equation}\label{eq:relayhigh}
  n^{C+\rho_0+2}\En\ge\sum_{S\ne\emptyset}(2|S|-2)\norm{\hat g_S}^2\ge2\norm{g''}^2 .
\end{equation}

\step{Components of degree one}
Let $\{x,x^i\}$ be a pair counted in (iii), below an edge $st$ of $H$, where $s$ is above $x$ and $t$ above $x^i$. By (i), $s$ is adjacent to $r(x)$ and $t$ to $r(x^i)$. The difference $\hat g(x)-\hat g(x^i)$ is therefore a sum of three differences of $g$ along edges of $H$. We choose one edge $st$ for every pair. It is used once, and an edge between $s$ and $r(x)$ is used for at most $2\nu$ pairs. Hence the sum of $(\hat g(x)-\hat g(x^i))^2$ over all pairs in (iii), for all directions, is at most $3(2\nu+1)n^C\En\le n^{C+2}\En$. On the other hand this difference equals $\pm2a_i+g''(x)-g''(x^i)$. So
\[
  4a_i^2\le2\bigl(\hat g(x)-\hat g(x^i)\bigr)^2+4g''(x)^2+4g''(x^i)^2 .
\]
Pairs of the same direction are disjoint. Summing over the at least $n^{-C}|\Lambda|$ pairs of direction $i$ and over $i$, we get
\[
  4n^{-C}|\Lambda|\sum_ia_i^2\le2n^{C+2}\En+4n\norm{g''}^2 .
\]
With~\eqref{eq:relayhigh} this gives $|\Lambda|\sum_ia_i^2\le n^{2C+\rho_0+3}\En$, and therefore $\norm{\hat g-\bar g_0}^2\le2n^{2C+\rho_0+3}\En$.

\step{Back to the sites}
A site $s$ above $x$ is adjacent to $r(x)$, and an edge of $H$ is used at most twice in this way. There are at most two sites above each vertex. Hence
\[
  \sum_s(g_s-\bar g_0)^2\le4n^C\En+4\norm{\hat g-\bar g_0}^2\le12\,n^{2C+\rho_0+3}\En\le n^{C'}\En .
\]
Finally, the mean $\bar g$ minimizes the left-hand side among all constants.
\end{proof}

\subsection{One step from a small set}\label{app:onestep}
We prove Lemma~\ref{lem:dispersionseq} and Lemma~\ref{lem:onestep}. Both follow from an estimate for a single step.

\begin{lemma}\label{lem:step}
Let $P$ be a matrix with entries in $[0,\beta]$ and with row and column sums at most one. Its rows and columns are placed at vertices of a cube, at most $c_0$ rows and at most $c_0$ columns at each vertex, and nonzero entries follow edges of the cube. Let $x$ be a row vector supported on a set $A$ of rows, and let $A'$ be the set of columns that have a nonzero entry in a row of $A$. If $|A|+|A'|\le s$, where $s\ge2$, then
\[
  \norm{xP}_2^2\le8c_0^2\beta\log_2(s)\,\norm x_2^2 .
\]
\end{lemma}

\begin{proof}
Let $A_1\subseteq A$ and $A_1'\subseteq A'$, not both empty, and let $t=|A_1|+|A_1'|$. These rows and columns sit at no more than $t$ vertices. By Lemma~\ref{lem:iso} there are at most $t\log_2s$ ordered pairs of adjacent vertices among them, and each pair carries at most $c_0^2$ entries. The submatrix on $A_1\times A_1'$ therefore has at most $c_0^2t\log_2s$ nonzero entries, and one of its $t$ rows and columns has at most $\kappa=2c_0^2\log_2s$ of them.

Remove such a row or column from $A\times A'$, and repeat until nothing is left. Every nonzero entry disappears either with its row or with its column. This gives a decomposition $P=P'+P''$ on the rows of $A$, where every row of $P'$ and every column of $P''$ has at most $\kappa$ nonzero entries. Hence the row sums of $P'$ are at most $\kappa\beta$, and its column sums are at most one. By the Cauchy--Schwarz inequality,
\[
  \norm{xP'}_2^2\le\sum_v\Bigl(\sum_uP'_{uv}\Bigr)\Bigl(\sum_ux_u^2P'_{uv}\Bigr)\le\kappa\beta\norm x_2^2 .
\]
The same bound holds for $P''$, with the roles of the two factors exchanged. Finally $\norm{xP}_2^2\le2\norm{xP'}_2^2+2\norm{xP''}_2^2$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:onestep} and of Lemma~\ref{lem:dispersionseq}]
At most $c_0n$ entries in a row are nonzero. After $i'\le i$ steps the vector is thus supported on at most $n^e(c_0n)^{i'}$ states. Applying Lemma~\ref{lem:step} $i$ times, with $\beta=c_0n^{-a}$ and with $s$ a fixed power of $n$, gives~\eqref{eq:onestep}.

For Lemma~\ref{lem:dispersionseq}, start from a single state, so $\norm x_2=1$. After $j=j(a,p)$ steps, the squared norm is at most $O(n^{-aj}(\log n)^j)\le n^{-2p}$ for $n$ large, because $aj>2p+2$. Hence every entry of the product is at most $n^{-p}$. Further steps cannot increase the largest entry.
\end{proof}

\subsection{Removing sites or links}\label{app:removal}
At several places we delete a few vertices or edges from a graph that carries a spread bistochastic weight. If the places where this happens are far apart, the damage can be repaired.

\begin{proposition}[Removing sites or links]\label{prop:removal}
Let $a,B>0$ and $c_0\ge1$. There is an integer $H_0$, depending only on $a$ and $B$, and there are a threshold $n(a,B,c_0)$ and a sequence $\eps_n\to0$, depending only on $a,B,c_0$, such that the following holds for $n\ge n(a,B,c_0)$.

Let $Y$ be a bistochastic weight on a bipartite graph whose vertices are sites above vertices of $Q_n$, at most two per vertex, and whose edges lie above edges of the cube. Suppose that $Y\le n^{-a}$ and $\lambda(Y)\ge n^{-B}$. Remove equally many sites from both classes, and possibly some edges. Suppose that, for every site $v$,
\begin{equation}\label{eq:removal}
 \begin{gathered}
 \text{at most $c_0$ sites within $H_0$ steps of $v$ in the graph of $Y$}\\
 \text{are removed or incident to a removed edge.}
 \end{gathered}
\end{equation}
Then what remains of the graph carries a bistochastic weight $Y'$ with
\[
  |Y'_e-Y_e|\le\eps_nY_e\ \text{ for all remaining edges }e,\qquad\lambda(Y')\ge(1-\eps_n)\lambda(Y).
\]
\end{proposition}

Deleting a few vertices has two effects: it changes degrees, and it may reduce the spectral gap. The following lemma controls the second effect.

\begin{lemma}[Loss of energy]\label{lem:energyloss}
Let $Y$ be a weight on a finite graph with degrees $r_v>0$, walk $P$ and spectral gap $\lambda>0$, and let $j\ge1$ be an integer. Remove a set $S$ of vertices, and possibly some edges between the remaining vertices. For a remaining vertex $v$ let $h_v$ be the fraction of its degree that is lost, and let $h=0$ on $S$. Then the remaining weight $Y'$ satisfies
\begin{equation}\label{eq:energyloss}
  \lambda(Y')\ge\Bigl(1-8j^2\norm h_\infty-\frac4\lambda\norm{P^jh}_\infty\Bigr)\lambda .
\end{equation}
\end{lemma}

\begin{proof}
Let $f$ be a function on the remaining vertices. After subtracting a constant we may assume $\sum_vr_vf_v=0$, where the sum runs over the remaining vertices. Extend $f$ by zero to $S$. Then $\norm f_r^2\le\lambda^{-1}\En_Y(f)$. Since $(f_u-f_v)^2\le2f_u^2+2f_v^2$, the energy that is lost is at most $2\norm{\sqrt hf}_r^2$. Write $f=(I-P^j)f+P^jf$. First,
\[
  \norm{(I-P^j)f}_r^2\le j^2\norm{(I-P)f}_r^2\le2j^2\En_Y(f),
\]
because $|1-x^j|\le j|1-x|$ and $(1-x)^2\le2(1-x)$ on $[-1,1]$. Second, by Jensen's inequality and reversibility,
\[
  \norm{\sqrt hP^jf}_r^2\le\sum_vr_vh_v(P^jf^2)_v=\sum_vr_v(P^jh)_vf_v^2\le\norm{P^jh}_\infty\norm f_r^2 .
\]
Hence the loss is at most $8j^2\norm h_\infty\En_Y(f)+4\norm{P^jh}_\infty\norm f_r^2$, and
\[
  \En_{Y'}(f)\ge\Bigl(1-8j^2\norm h_\infty-\frac4\lambda\norm{P^jh}_\infty\Bigr)\En_Y(f).
\]
Now use $\En_Y(f)\ge\lambda\norm f_r^2$, and note that the degrees of $Y'$ are at most those of $Y$. If the bracket is negative, there is nothing to prove.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:removal}]
Let $j=j(a,B+7)$ and $H_0=j+1$. Let $v$ be a remaining site. The removed neighbors of $v$, and the other ends of the removed edges at $v$, are within one step of $v$, so $h_v\le c_0n^{-a}$ by~\eqref{eq:removal}. If $h_v\ne0$, then $v$ is adjacent to a removed site or incident to a removed edge. All degrees in the graph of $Y$ are at most $2n$, so there are at most $(2n+1)c_0$ such sites $v$ within $j$ steps of a given site. A step of the walk goes to the sites above a given vertex with probability at most $2n^{-a}$. By Lemma~\ref{lem:dispersion}, $\norm{P^jh}_\infty\le(2n+1)c_0n^{-B-7}\le n^{-B-5}$. Now Lemma~\ref{lem:energyloss} gives $\lambda(Y')\ge(1-o(1))\lambda(Y)$ for the remaining weight, before any correction.

The remaining weight has degrees $1-h$. Both classes have lost equally many sites, so $h$ has balance zero. We apply Lemma~\ref{lem:diffusion} to the remaining weight, with $z=h$ and with this $j$. The transition probabilities of its walk are still $O(n^{-a})$, and the walk follows edges of the graph of $Y$. The same calculation therefore bounds the function $f$ of that lemma after $j$ steps by $O(n^{-B-5})$. The relative change of the weights is $O(n^{-a}+n^{B+2}n^{-B-5})=o(1)$. Such a change affects energies, degrees and hence the spectral gap by factors $1+o(1)$. Finally, every site has at least $n^a$ neighbors, since $Y\le n^{-a}$, and at most $c_0$ of them are removed, so that no site becomes isolated.
\end{proof}

\subsection{Centers that are far apart}\label{app:stars}

\begin{proof}[Proof of Lemma~\ref{lem:stars}]
Consider the subgraph of $Q_n$ induced by $E$ and all neighbors of $E$. We claim that every nonempty subgraph of it has a vertex of degree less than $n^{1/8}$, if $n$ is large. Suppose that some subgraph has minimum degree at least $n^{1/8}$. Fix one of its vertices $x$ and let $j=\lceil8(C+2)\rceil+1$. Starting at $x$, make $j$ steps in the subgraph such that the distance from $x$ increases in every step. At distance $i$ from $x$, only $i$ neighbors are closer to $x$, so there are at least $n^{1/8}-i$ choices for the next step. A vertex at distance $j$ from $x$ is reached by at most $j!$ such walks. Hence the ball of radius $j$ around $x$ contains at least $\frac1{j!}\prod_{i<j}(n^{1/8}-i)$ vertices of the subgraph. For $n$ large this is more than $(n+1)n^C$. But each of these vertices is at distance at most one from an element of $E$ in the ball of radius $j+1=H_C$, and there are at most $n^C$ such elements. This is a contradiction.

By the claim we can remove the vertices one by one such that each removed vertex has fewer than $n^{1/8}$ neighbors among those still present. Assign to $s\in E$ all its allowed neighbors that are removed before $s$. When $s$ is removed, fewer than $n^{1/8}$ of its neighbors are still present, so at least $cn-n^{1/8}\ge\frac c2n$ allowed neighbors are assigned to $s$. A vertex $v$ is assigned only to elements of $E$ that are still present when $v$ is removed, and there are fewer than $n^{1/8}$ of them. The last assertion follows by counting the assigned pairs.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:stars}]
Lemma~\ref{lem:stars} assigns to every center $s$ at least $cn/2$ allowed neighbors. Distribute $t_s$ evenly over the edges from $s$ to these neighbors. Each edge receives at most $\frac4{cn}$. No edge is used twice: if $s$ and $s'$ are adjacent centers, then one of them was removed first, and only this one can be assigned to the other. Therefore the weight $Y^\star$ formed by these stars satisfies the required bound. Its degrees are $t+u$, where $u_v$ is the amount that $v$ receives as a neighbor of centers. By Lemma~\ref{lem:stars}, $u_v\le n^{1/8}\cdot\frac4{cn}=O(n^{-7/8})$.

It remains to change $Y$ into a weight $Y''$ with degrees $d-u$. As $Y^\star$ is horizontal, $t+u$ has balance zero in every region, and $-u$ has the same balance as $t$ in every region.

If there are two regions, we first apply Lemma~\ref{lem:balance} to $Y$ and $z=-u$. The relative change of the crossing edges is at most $mn^{-p}/(mn^{-B'})=n^{B'-p}$, and the degrees change by at most $3n^{B'-p}$. The remaining defect has balance zero in every region. We apply Lemma~\ref{lem:diffusion} to the horizontal part of $Y$ in every region, with the number $j$ of~\eqref{eq:starparameters}. Let $f$ be the function in that lemma. The horizontal degrees are at least $n^{-1/20}/K_0$. We can therefore write $f=f_1+f_2$, where $f_1=O(n^{-7/8+1/20})$ comes from $u$ and $f_2=O(n^{B'-p+1/20})$ comes from the change of the balance.

The horizontal walk moves to a given neighbor with probability at most $3K_0^2n^{-a}$. Since $j=j(a,B+C+3)$, all entries of its $j$th power are at most $n^{-(B+C+3)}$, by Lemma~\ref{lem:dispersion}. A ball of radius $j$ contains at most $n^C(n+1)$ vertices $v$ with $u_v\ne0$, because each of them is a neighbor of a center in the ball of radius $j+1$. Hence $\norm{P^jf_1}_\infty\le n^{C+2}\cdot n^{-(B+C+3)}\norm{f_1}_\infty$. By~\eqref{eq:diffusion} the relative change of the weights is
\[
  O\Bigl(\norm{f}_\infty+n^{B+1}\norm{P^jf_1}_\infty+n^{B+1}\norm{f_2}_\infty\Bigr)=O\bigl(n^{-7/8+1/20}+n^{B+1+B'-p+1/20}\bigr)=O(n^{-4/5}),
\]
since $p=B+B'+2$. This proves the proposition.
\end{proof}

\section{Order of the constants}\label{app:constants}

The constants are chosen in the order of the rows of Table~\ref{tab:constants}. Each of them depends only on constants that come earlier, and never on $n$, on the matching, or on random choices. (Rows 1 and 6 also contain fixed powers of $n$; there the exponent is the constant.) A \emph{precision} is an exponent $p$ such that certain errors are required to be at most $n^{-p}$. It is chosen in terms of the exponents fixed before, and it determines a number of steps of a walk by~\eqref{eq:jap}. The values given for the precisions are sufficient, and larger values are possible as well.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rL{9.3cm}L{3.9cm}@{}}
\toprule
& Constants & Where\\
\midrule
1 & $\tau=n^{-1/1000}$, then $\rho=\tau^2$, $\delta=\tau^6$, $w=1-10\delta$, $\kappa=10^{-5}$ and $q$ & \eqref{eq:tau}, \eqref{eq:parameters}\\
2 & floor exponent $B_0=33$ after the rounding to the grid & Section~\ref{subsec:parameters}\\
3 & the constants $c,C$ and the sequences $u_n(H,p)$ of the selection & Theorem~\ref{thm:selection}\\
4 & precision $10$ of the tests on representatives; exponent $300>4(10+B_0+30)$ for the size of the families; then the number of steps in their construction; $B_1=B_0+20=53$ & Lemmas~\ref{lem:representatives}, \ref{lem:cuttests}, Theorem~\ref{thm:flow}\\
5 & (S5) with $p=2B_1+3=109$ and radius $j+2$, where $j=\lfloor4(B_1+8)/\kappa\rfloor+1$; floor exponent $B_1+1$ & Lemma~\ref{lem:open}\\
6 & $\theta=n^{-1/10}$; precision $2B_1+5=111$; floor exponent $B_1+2$ & Proposition~\ref{prop:marks}\\
7 & gap exponent $2(B_1+3)+7$ of the provisional weight; precision $3B_1+20=179$; floor exponent $B_1+3$ & Proposition~\ref{prop:ends}\\
8 & two regions: Lemma~\ref{lem:small} with gap exponent $2B_1+14=120$; precision $2B_1+18=124$ in Step 7 & Proposition~\ref{prop:crossing}\\
9 & $a_0=\kappa/64$ and $B_0'=B_1+5=58$ in (P1); then the radius of Proposition~\ref{prop:removal} for these exponents; then $C_0'$ in (P4) & Theorem~\ref{thm:paths}\\
10 & precision $2B_0'+10=126$; then $a=a_0/2$, $B=2B_0'+8=124$ and $C=C_0'+1$ for the levels, not depending on $k$ & Theorem~\ref{thm:levels}\\
11 & $B_{\mathrm m}=B+C+2$, $F$, $E_0$, $H_0$, $J_1$, $J_2$, $H$, $d$, $t$, in this order & Section~\ref{subsec:mergeparameters}, \eqref{eq:mergeconstants}\\
12 & $C_1$ of Theorem~\ref{thm:circuits} for the exponents $\frac a2$ and $B+1$; then $b$, $p$, $r_1$, $k_0$ of Section~\ref{subsec:landmarkend}; then the number $k\ge\max(k_0,\,10t+10J_2+1)$ of levels & Theorems~\ref{thm:circuits}, \ref{thm:landmarks}\\
13 & $n_0$, the maximum of all thresholds & Section~\ref{subsec:threetheorems}\\
\bottomrule
\end{tabular}
\par\medskip
\caption{Order in which the constants are chosen. The threshold for case \textup{(c)}, Theorem~\ref{thm:nearlyfull}, does not depend on any of them.}
\label{tab:constants}
\end{table}

In rows 10 to 12, the letters $a,B,C$ refer to Theorem~\ref{thm:levels}; the exponents of (P1) and (P4) are written $a_0,B_0',C_0'$, as in this theorem. There are four places where a circular choice might be suspected. In row 4, the sizes of the tested lists do not depend on the number of steps used in the construction of the families. In row 5, the floor exponent $B_1$ depends neither on the radius nor on the precision in (S5). In rows 10 to 12, the exponents of Theorem~\ref{thm:levels} do not depend on $k$; only thresholds for $n$ do, and $n_0$ is chosen last. In row 11, Proposition~\ref{prop:removal} is applied with $c_0=2(6J_2+4)$, a number that is fixed after its radius $H_0$. This is allowed, because $H_0$ depends only on $a$ and $B$; only the threshold for $n$ depends on $c_0$. If there is one region, row 8 is omitted.

\subsection*{The precisions}
If a weight has gap at least $n^{-B}$, then Lemma~\ref{lem:diffusion} multiplies the remaining error, divided by the degrees, by $O(n^{B+1})$. If the crossing edges have total weight at least $mn^{-B'}$ and a balance of absolute value at most $2mn^{-p}$ has to be moved, then Lemma~\ref{lem:balance} changes the crossing weights by a fraction of at most $2n^{B'-p}$, and the degrees by $O(n^{B'-p})$. In each case the total cost has to be $o(1)$, and $O(n^{-a/4})$ in Theorem~\ref{thm:choice}, where we may assume $a\le1$.

\emph{Row 5, opening.} The floor is $n^{-B_1}$, so the horizontal gaps are at least $n^{-B_1-1}$ by Lemma~\ref{lem:gap}(i). In Proposition~\ref{prop:stars} we take $a=\frac\kappa2$, $B=B_1+1$, $B'=B_1$ and $C=3$. This gives $p=2B_1+3$ and the stated $j$. Since $H_C=42\le j+1$, the radius required for the centers is $j+1$, and for the unresolved vertices it is $j+2$.

\emph{Row 6, cutting and marking.} The floor is $n^{-B_1-1}$, so the gaps are at least $n^{-B_1-2}$, and $B'=B_1+1$. The second test in~\eqref{eq:errortests} costs $O(n^{B_1+3-p})$. The error in the balance is divided by degrees that are at least $n^{-1/100}$ and costs $O(n^{(B_1+3)+(B_1+1+1/100)-p})$. For $p=2B_1+5$ this is $O(n^{-99/100})$.

\emph{Row 7, blocks.} The provisional weight has the floor $n^{-B_1-3}$. By Lemma~\ref{lem:gap}(ii) with $C=B_1+3$ and degrees at most $4$, its gaps are at least $\frac14n^{-2B_1-13}\ge n^{-2B_1-14}$. There are at least $cm\theta^2$ marked free crossing edges, so $B'=B_1+4$. The horizontal degrees are at least a constant. The cost is $O(n^{(2B_1+15)+(B_1+4)-p})=O(n^{-1})$ for $p=3B_1+20$.

\emph{Row 8, crossing.} The horizontal weight is at least a constant times $n^{-B_1-2}$ at the beginning. Six applications of Lemma~\ref{lem:small}, the positive multipliers and the numbers $c_{uv}$ of Step~7 cost a constant factor. The floor $n^{-B_1-3}$ therefore holds throughout, for $n$ large, and the gaps are at least $n^{-2B_1-14}$. There are no crossing edges in the applications of Lemma~\ref{lem:small} and Theorem~\ref{thm:choice}. The cost in Step~7 is $O(n^{2B_1+15-p})=O(n^{-3})$ for $p=2B_1+18$.

\emph{Row 9.} The ratio exponent is halved five times and the floor exponent increases by five, starting from $\frac\kappa2$ and $B_1$: at the three steps in~\eqref{eq:exponents}, at the crossing, and at the creation of the four types.

\emph{Row 10, levels.} In Section~\ref{sec:levels} the gaps of the provisional weights are at least $\frac12n^{-2B_0'-7}\ge n^{-2B_0'-8}$ with $B_0'=58$, and there are no crossing links. The cost is $O(n^{2B_0'+9-p})=O(n^{-1})$ for $p=2B_0'+10$.

\emph{Row 11, merging.} The constants of Section~\ref{sec:merging} are chosen as follows, in this order:
\begin{equation}\label{eq:mergeconstants}
\begin{aligned}
 &F>B_{\mathrm m}+C+30,\qquad E_0=10F+100,\\
 &H_0\ \text{ the radius in Proposition~\ref{prop:removal} for the exponents $a$ and $B$},\\
 &J_1=\max\bigl(E_0+H_0+3,\ j(a,E_0+5)\bigr),\qquad J_2=\max\bigl(J_1+3,\ j(a,E_0+5J_1+20)\bigr),\\
 &H=20J_2,\qquad d=10H+100,\qquad\chi=n^{-d},\\
 &t\ \text{ even},\qquad t>2J_2,\qquad\tfrac{at}{16}>d+2,\qquad\tfrac t2\ge j(a,5d+200),\\
 &k\ge\max(10t+10J_2+1,\,k_0),
\end{aligned}
\end{equation}
where $k_0$ is the number of Theorem~\ref{thm:landmarks} for $a/2$, $B+1$, $d$ and $t$. Since $T_0\le n^{B_{\mathrm m}+24}$ by Lemma~\ref{lem:mix}, the first condition gives $3T_0+k\le n^F$ for $n$ large. The conditions that involve the numbers $j(a,p)$ of~\eqref{eq:jap} give the three bounds in~\eqref{eq:threescales}.

\section{Why two edges at an uncovered vertex are needed}\label{app:twoedges}

In Section~\ref{subsec:large} we claimed that the forest cannot always be chosen with degree at most one at every uncovered vertex. This appendix, which is not used in the proof, makes the claim precise.

\begin{proposition}[Four layers]\label{prop:fourlayers}
For every $n\ge16$ there are a maximal matching $M$ of $Q_n$, a nonempty set $H\subseteq U$ and a nonempty set $D$ of covered vertices with the following property. For all weights $f,Y\ge0$ on $R$ with $\deg_f+\deg_Y=b$ and with $r=\deg_Y$ positive everywhere,
\begin{equation}\label{eq:fourlayers}
  \bigl(1-32\,\eta(Y)\bigr)\sum_{v\in D}r_v\le\sum_{h\in H}\bigl(\deg_f(h)-1\bigr).
\end{equation}
\end{proposition}

In particular, if $\eta(Y)<\frac1{32}$, then $\deg_f(h)>1$ for at least one uncovered vertex $h$. In the matching that we construct, many uncovered vertices are surrounded by covered vertices which have little weight to spare. The proof is a duality argument: we assign prices to the vertices and compare the total price of all edges with the total demand.

\begin{proof}
\step{The matching}
Write $Q_n=Q_{15}\times Q_{n-15}$ and denote the vertices by $(x,y)$. The \emph{layer} of $x$ is its number $k$ of ones. Let $j$ be the number of ones among the first seven bits of $x$. There are $\binom7j\binom8{k-j}$ vertices $x$ with given $k$ and $j$.

We first match layer $6$ of $Q_{15}$ into layer $7$, such that all vertices of layer $7$ with $j\le3$ are covered. The following table describes a fractional solution. Its last two rows say how much weight the vertices of layer $6$ with a given $j$ send to the vertices of layer $7$ with the same $j$ and with $j+1$.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$j$ &0&1&2&3&4&5&6&7\\
\midrule
vertices in layer $6$ &28&392&1470&1960&980&168&7&0\\
vertices in layer $7$ &8&196&1176&2450&1960&588&56&1\\
weight sent to $j$   &8&176&960&1940&980&168&7&0\\
weight sent to $j+1$ &20&216&510&20&0&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
In every column the last two numbers add up to the first one. In layer $7$, the classes $j=0,1,2,3$ receive $8$, $176+20=196$, $960+216=1176$ and $1940+510=2450$, which are exactly their sizes. The other classes receive less than their size. Distribute each number evenly over all edges between the two classes concerned. By symmetry the degree is one at each vertex of layer $6$ and at the vertices of layer $7$ with $j\le3$, and it is at most one elsewhere. Rounding with Lemma~\ref{lem:rounding}, with step $1$, gives the desired matching. The vertices of layer $7$ that are not covered have $j\ge4$.

Replacing all bits by their complements, we get a matching of layer $9$ into layer $8$. The vertices of layer $8$ that are not covered by it have $j\le3$. Hence no uncovered vertex of layer $7$ is adjacent to an uncovered vertex of layer $8$, since $j$ does not decrease when a bit is changed from $0$ to $1$.

Use both matchings in all copies of $Q_{15}$ over the even vertices $y$. Over the odd vertices $y$, use a perfect matching between the layers $7$ and $8$, which exists by regularity and Lemma~\ref{lem:rounding}. Let $H$ be the set of uncovered vertices in the layers $7$ and $8$ over even $y$, and let $D$ be the set of all other vertices in these layers over even $y$. All neighbors of $H$ are covered. Complete the matching to a maximal matching $M$; then $H\subseteq U$.

\step{Prices}
Give every vertex $v=(x,y)$ the following price $\mathsf z_v$, which depends on the layer $k$ of $x$ and on the parity of $v$ in $Q_n$.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
 & $k\le6$ & $k=7$ & $k=8$ & $k\ge9$\\
\midrule
$v$ even & $0$ & $0$ & $-1$ & $-2$\\
$v$ odd & $0$ & $1$ & $2$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
The price of an edge $vw$ is $\mathsf z_v+\mathsf z_w$. Along an edge the parity changes and $k$ changes by at most one, so all prices are nonnegative. Figure~\ref{fig:prices} shows them. An edge that touches $H\cup D$ has price zero if it joins the layers $7$ and $8$ over the same even $y$, and price at least one otherwise.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.9cm,y=1.35cm,every node/.style={font=\footnotesize}]
\foreach \x/\k in {0/6,1/7,2/8,3/9}{\node at (\x,1.45) {$k=\k$};}
\foreach \x/\p in {0/0,1/1,2/1,3/0}{\draw[gray] (\x,0)--node[right=1pt]{$\p$}(\x,1);}
\draw (0,1)--node[above]{$1$}(1,1); \draw[line width=2pt] (1,1)--node[above]{$0$}(2,1); \draw (2,1)--node[above]{$1$}(3,1);
\draw (0,0)--node[below]{$0$}(1,0)--node[below]{$2$}(2,0)--node[below]{$0$}(3,0);
\foreach \x in {0,2}{\node[ev] at (\x,1) {}; \node[od] at (\x,0) {};}
\foreach \x in {1,3}{\node[od] at (\x,1) {}; \node[ev] at (\x,0) {};}
\node[left] at (-.2,1) {$y$ even}; \node[left] at (-.2,0) {$y$ odd};
\end{tikzpicture}
\caption{Prices of the edges between and inside the layers $6$ to $9$. Vertical lines stand for edges that change $y$. The bold line stands for the only edges of price zero at $H\cup D$, the set of vertices in the layers $7$ and $8$ over even $y$.}
\label{fig:prices}
\end{figure}

The edges that were added to make $M$ maximal have price zero. Indeed, every edge of positive price touches a vertex in layer $7$ or $8$. Such a vertex is covered from the start, or it belongs to $H$ and all its neighbors are covered.

\step{The balance of prices}
Let $\alpha=\binom{15}7$ and $\gamma=\binom{15}6$. Consider two copies of $Q_{15}$, one over an even and one over an odd $y$. The layers $k\ge9$ contribute opposite sums of prices in the two copies, layer $7$ contributes $\alpha$, and layer $8$ contributes $-\alpha+2\alpha$. The prices of all vertices thus add up to $2\alpha$. The prices of the edges of $M$ add up to $2\gamma$ over the even and to $2\alpha$ over the odd $y$. There are $2^{n-16}$ pairs of copies, and $b_v=2-\deg_M(v)$. Hence
\[
  \sum_{vw\in R}(f_{vw}+Y_{vw})(\mathsf z_v+\mathsf z_w)=\sum_vb_v\mathsf z_v=2^{n-16}(4\alpha-2\alpha-2\gamma)=2^{n-16}\cdot2(\alpha-\gamma)=|H| .
\]

\step{Conclusion}
Let $\Lambda=\sum_{v\in D}r_v$. A vertex of $D$ has at most eight edges of price zero, and $Y_{vw}\le\eta(Y)r_vr_w\le2\eta(Y)r_v$. Hence the edges of price zero at $D$ carry at most $16\,\eta(Y)\Lambda$ of $Y$. The edges of price zero at $H$ lead to $D$, so the same bound holds for them. An edge of positive price touches at most one vertex of $D\cup H$, and its price is at least one. Therefore
\[
  |H|\ge\bigl(\Lambda-16\,\eta(Y)\Lambda\bigr)+\Bigl(\sum_{h\in H}r_h-16\,\eta(Y)\Lambda\Bigr).
\]
With $r_h=2-\deg_f(h)$ this is~\eqref{eq:fourlayers}.
\end{proof}

\section{Guide to the formalization}\label{app:leanguide}

Tables~\ref{tab:lean1}, \ref{tab:lean2} and~\ref{tab:lean3} relate the main statements of this paper to their formal counterparts. The common prefix \lean{prefix} of the names is omitted. Names that begin with \texttt{step} and \texttt{tool} are those of the main steps and of the general tools. The folders of the Lean project follow the sections of this paper, and the file \lean{file-article} gives the file in which each name in the tables is found. A formal statement may be organized differently from its written version. The last column mentions the differences known to us that a reader might notice when comparing the two.

\begin{sloppypar}
The statement to read first is in the file \lean{file-statement}, which imports only Mathlib. Its name is \lean{AsymptoticRuskeySavage}. The file \lean{file-equivalence} proves that this statement is equivalent to the version of Theorem~\ref{thm:main} that is used in the rest of the code, and then proves the statement itself, without further hypotheses. The constant $\frac1{1000}$ in the threshold of Proposition~\ref{prop:cases} is called \lean{freeExp}.
\end{sloppypar}

Appendix~\ref{app:twoedges}, Proposition~\ref{prop:model}, Lemma~\ref{lem:dictionary} and most remarks have no formal counterpart of their own. Example~\ref{ex:perfect}, without explicit exponents, and the parity obstruction in Remark~\ref{rem:orientation} are formalized as tests (\lean{finalData_perfect}, \lean{not_oneCycle_of_perfect}); the proof does not use them. Statements that are not listed occur inside the formal proofs, sometimes in a different form. Conversely, eight of the listed names are proved, but the proof of the main theorem uses closely related lemmas in their place: \lean{toolLists}, \lean{toolPoincare}, \lean{toolTwoValues}, \lean{toolRelay}, \lean{toolMean}, \lean{toolDiffusion}, \lean{lem_demi} and \lean{finkThm}.

\begin{table}[ht]
\centering\footnotesize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}L{4.6cm}L{5.3cm}L{4.9cm}@{}}
\toprule
Statement & Formal name & Differences\\
\midrule
Theorem~\ref{thm:main} & \lean{AsymptoticRS} (statement), \lean{asymptoticRS} & \\
Proposition~\ref{prop:cases} & \lean{three_cases} & for $n\ge3$, with $\min(2^{n/1000},N/100)$ in (c)\\
Lemma~\ref{lem:lists} & \lean{toolLists}, \lean{goodPair} & that the rows are disjoint is not stated\\
Definition~\ref{def:prepared} & \lean{FinalData} (\lean{Wiring}, \lean{ManyTypes}) & available links are the pairs of positive weight\\
Proposition~\ref{prop:poincare} & \lean{toolPoincare}, \lean{toolTwoValues} & \\
Lemmas~\ref{lem:relay}, \ref{lem:gap} & \lean{toolRelay}, \lean{gap_region}, \lean{gap_relay} & \\
Definition~\ref{def:tests} & \lean{TestFamily} & \\
Lemma~\ref{lem:tests} & \lean{toolTests}, \lean{testFamily_sum} & \\
Lemma~\ref{lem:dispersion} & \lean{toolDispersion} & \\
Lemma~\ref{lem:average} & \lean{toolMean} & for $n$ large only\\
Lemma~\ref{lem:diffusion} & \lean{toolDiffusion} & \\
Theorem~\ref{thm:choice} & \lean{toolChoice}, \lean{choice_labelled} & the first name covers one graph and the second alternative in (C6) only; the second name is the general statement\\
Theorem~\ref{thm:reserve} & \lean{stepReserve} & \\
Lemma~\ref{lem:scaling} & \lean{exists_scaling} & for graphs on the vertices of $Q_n$\\
Lemma~\ref{lem:trace} & \lean{deficit}, \lean{concentration} & $6\dft$ and $20n\gamma$ in place of $4\dft$ and $12n\gamma$\\
Lemma~\ref{lem:cap}, Proposition~\ref{prop:margin} & \lean{lem_plaf}, \lean{margin} & \\
Lemma~\ref{lem:optimum}, Proposition~\ref{prop:ranks} & \lean{exists_forest_optimum}, \lean{stepOptimum} & \\
Lemma~\ref{lem:multipliers} & \lean{exists_mult} & for the program~\eqref{eq:program}\\
Theorem~\ref{thm:grid} & \lean{stepGrid} & \\
Lemma~\ref{lem:extremes} & \lean{stepExtremes} & \\
Definition~\ref{def:data} & \lean{DrawData} & $B_0$ is a parameter\\
Proposition~\ref{prop:data} & \lean{stepDrawData_of} & deduced from the three steps before it\\
\bottomrule
\end{tabular}
\par\medskip
\caption{Sections~\ref{sec:cases}--\ref{sec:selection}.}
\label{tab:lean1}
\end{table}

\begin{table}[ht]
\centering\footnotesize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}L{4.6cm}L{5.3cm}L{4.9cm}@{}}
\toprule
Statement & Formal name & Differences\\
\midrule
Theorem~\ref{thm:selection} & \lean{interfaceT} & \\
Lemma~\ref{lem:treeconcentration} & \lean{deg_cov_nonpos}, \lean{treeW_mgf}, \lean{treeW_prod_mgf} & concentration in the two cases that are used\\
Lemma~\ref{lem:certificates} & \lean{qc_le} & \\
Proposition~\ref{prop:reading} & \lean{point_two}, \lean{danger}, \lean{late_exp} & late announcements via an exponential moment\\
Theorem~\ref{thm:intervals} & \lean{law_forbidden}, \lean{marg_law_block}, \lean{law_boundR}, \lean{law_boundL}, \lean{law_exactR}, \lean{product_le} & conditional laws without quotients\\
Lemma~\ref{lem:watch} & \lean{core} & \\
Lemma~\ref{lem:watchchord} & \lean{chord_core}, \lean{chordTest_one_edge} & (ii) for the edges of a list\\
Lemma~\ref{lem:excess}, Proposition~\ref{prop:lists} & \lean{mgf_boundary}, \lean{lists_bound} & the first name is the estimate for the law on one forest; (S3) for the joint law is part of \lean{interfaceT}\\
Theorem~\ref{thm:flow} & \lean{stepFlow} & \\
Lemma~\ref{lem:stars} & \lean{toolStars} & \\
Lemmas~\ref{lem:representatives}, \ref{lem:cuttests} & \lean{stepNets}, \lean{stepCutTests} & \\
Proposition~\ref{prop:stars} & \lean{stars_correct} & only in the case used in Lemma~\ref{lem:open}, with $16/n$ in place of $4/(cn)$\\
Lemma~\ref{lem:open}, Proposition~\ref{prop:marks} & \lean{stepOpen}, \lean{stepMarks} & \\
Lemma~\ref{lem:blocklaw}, Proposition~\ref{prop:ends} & \lean{exists_blockLaw}, \lean{stepPlaces} & \\
Lemma~\ref{lem:small} & \lean{toolSmall} & \\
Proposition~\ref{prop:crossing} & \lean{stepCross} & stated for all data with the properties that are used\\
Theorem~\ref{thm:paths} & \lean{finalData_one_region_exp}, \lean{stepTypes}, \lean{finalData_of_steps} & one and two regions separately in the first two; the last one combines all steps\\
\bottomrule
\end{tabular}
\par\medskip
\caption{Sections~\ref{sec:selection}--\ref{sec:crossing}.}
\label{tab:lean2}
\end{table}

\begin{table}[ht]
\centering\footnotesize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}L{4.6cm}L{5.3cm}L{4.9cm}@{}}
\toprule
Statement & Formal name & Differences\\
\midrule
Theorem~\ref{thm:joining} & \lean{stepSkeleton_of}, \lean{stepOneCycle_of}, \lean{stepJoin_of} & the conclusion is stated for $M$, not for $\cP$; assembled from the statements below\\
Theorem~\ref{thm:levels} & \lean{stepLevels} & no bound on the number of imposed links\\
Lemmas~\ref{lem:mix}, \ref{lem:bridge} & \lean{stepMix}, \lean{lem_demi} & \\
Lemma~\ref{lem:replacements} & \lean{exists_good} & \\
Theorem~\ref{thm:circuits} & \lean{stepCircuitsFixed} & $S(\mathcal C)$ is only required to be the same for the reversed circuit\\
Lemmas~\ref{lem:det}, \ref{lem:loops} & \lean{log_det}, \lean{det_pos}, \lean{cofactor}, \lean{gen_eq} & \\
Lemma~\ref{lem:dispersionseq} & \lean{toolDispersionSeq} & the number of steps is not explicit, and a bound on degrees is assumed\\
Definition~\ref{def:system} & \lean{LandmarkData}, \lean{Access} & for the paths of a linear forest in the cube\\
Theorem~\ref{thm:landmarks} & \lean{stepLandmarks} & for the paths of a linear forest in the cube\\
Lemmas~\ref{lem:shortcycles}, \ref{lem:longsegments} & \lean{cyc_count}, \lean{seg_count} & the bounds, with $R_*+1$ in place of $R_*$ in the first\\
Lemmas~\ref{lem:squares}, \ref{lem:connections} & \lean{stepCandidates}, \lean{stepPaths} & \\
Lemma~\ref{lem:system} & \lean{remaining}, \lean{access_of} & with $c=2^{-t}/4$ and $C=4\cdot2^t$\\
Section~\ref{subsec:onecycle} & \lean{sameCyc_exch}, \lean{exists_oneCyc} & \\
Theorem~\ref{thm:nearlyfull} & \lean{fewFree} & \\
Theorem~\ref{thm:fink} & \lean{finkThm} (without prefix) & \\
Lemma~\ref{lem:lll} & \lean{localLemma_pos}, \lean{localLemma_cond} & the first two assertions; \eqref{eq:lllmoment} is proved only where it is used\\
Lemma~\ref{lem:cut} & \lean{toolFlow} & (i) and (ii), finite capacities\\
Lemma~\ref{lem:rounding} & \lean{toolRounding} & \\
Proposition~\ref{prop:removal} & \lean{toolRemoval} & \\
Lemma~\ref{lem:energyloss} & \lean{energy_loss} & \\
\bottomrule
\end{tabular}
\par\medskip
\caption{Sections~\ref{sec:levels}--\ref{sec:nearlyfull} and Appendix~\ref{app:tools}.}
\label{tab:lean3}
\end{table}
\clearpage

\section*{List of notation}

Table~\ref{tab:notation} contains the notation that is used across sections. All other notation is local to a section or to a proof.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}L{3.0cm}L{9.2cm}L{1.7cm}@{}}
\toprule
Symbol & Meaning & Where\\
\midrule
$V$, $N$, $v^i$, $\sigma_v$ & vertex set of $Q_n$; $N=2^n$; $v$ with bit $i$ flipped; $+1$ for even and $-1$ for odd $v$ & \S\ref{subsec:maximal}\\
$M$, $U$, $R$, $b_v$ & maximal matching, uncovered vertices, free edges, demand $2-\deg_M(v)$ & \S\ref{subsec:maximal}\\
$M(v)$, $\Nb_H(v)$ & partner of a covered vertex $v$ in $M$; neighborhood of $v$ in the graph $H$ & \S\ref{subsec:maximal}\\
region $\Lambda$, $m$ & $V$ or one of two half-cubes; number of free edges that cross between the half-cubes & \S\ref{subsec:regions}\\
$\deg_Y$, $\eta(Y)$, $\lambda(Y)$ & degrees, ratio and spectral gap of a weight $Y$ & \S\ref{subsec:weights}, \S\ref{subsec:gap}\\
$\Dt$, (L1)--(L4) & graph of short detours; the four lists of small configurations & \S\ref{subsec:detours}\\
$\cP$, (P1)--(P4) & linear forest containing $M$, and the properties that Part~II needs & \S\ref{subsec:prepared}\\
$j(a,p)$ & number of steps after which a walk is dispersed & \eqref{eq:jap}\\
$\tau$, $\delta$, $w$, $\kappa$, $q$ & fixed small powers of $n$, and $w=1-10\delta$ & \eqref{eq:parameters}\\
$k(v)$, $S$, $\Mlev$ & rank of $v$; ends of descending and set of flat matching edges & \S\ref{sec:ordering}\\
$x$, $Y$, $r$, $\cB$ & weight on the forest; reserve and its degrees $r=b-w\deg_x$; free edges on which only a weaker ratio bound is known & \S\ref{sec:grid}\\
$G$, $d$, $\ell_v$ & selected edges; $d=b-w\deg_G$; $\ell_v=d_v/r_v$ & \S\ref{sec:selection}\\
$\cT$, $J$, $\zeta$ & unresolved vertices; chords whose path contains none of them; $\zeta=q^{1/3}$ & \S\ref{sec:selection}\\
$V_*$, $\theta$ & marked vertices; $\theta=n^{-1/10}$ & \S\ref{subsec:cutting}\\
\bottomrule
\end{tabular}
\par\medskip
\caption{Notation used across sections. Part~II uses its own notation, except for the first eight rows. In Section~\ref{sec:nearlyfull}, letters are used independently of the rest of the paper.}
\label{tab:notation}
\end{table}

\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}
\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems: Claude (Anthropic; mainly the models Opus~5.6 and Sonnet~5.6, used through Claude Code) and Astra (versions~6.2 and~6.3). They contributed to the search for the proof, including its main ideas, to the writing of the text and the figures, to the bibliography, to repeated critical readings of the argument, and to the entire Lean formalization. The author directed the work. The written proof has not been reviewed by an independent expert. The main theorem has been checked by the Lean kernel, as described in Section~\ref{sec:formal}.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}